\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{placeins}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{booktabs,enumitem,needspace}
\usepackage[width=157mm,height=244mm,headheight=15pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\definecolor{accent}{RGB}{173,65,22}
\definecolor{ink}{RGB}{29,65,87}
\hypersetup{pdfauthor={Zhou Longfei},pdftitle={Maximum-Volume Projections of a Regular Simplex},colorlinks=true,allcolors=ink}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,topsep=4pt,itemsep=3.5pt,parsep=0pt}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheoremstyle{result}{10pt plus 2pt minus 2pt}{6pt plus 1pt minus 1pt}%
  {\itshape}{}{\bfseries}{.}{0.55em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\stage}[1]{\par\addvspace{0.6\baselineskip}\Needspace{4\baselineskip}\noindent\emph{#1.}\enspace\ignorespaces}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Id}{\mathbf{1}}
\newcommand{\byline}{Zhou Longfei}
\numberwithin{equation}{section}
\usepackage{adjustbox}
\hypersetup{pdfsubject={Filliman's maximum projection conjecture and the equality cases},
 pdfkeywords={regular simplex, orthogonal projection, extremal volume, Parseval frame, entropy}}
\ifdefined\pdfglyphtounicode
\newcommand{\mapdelimiter}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
\mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
\mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
\mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
\mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
\mapdelimiter{angbracketleft}{27E8}\mapdelimiter{angbracketright}{27E9}
\mapdelimiter{radical}{221A}
\fi
\newsavebox{\displaybox}
\newcommand{\fitdisplay}[1]{%
 \sbox{\displaybox}{$\displaystyle #1$}%
 \ifdim\wd\displaybox>\linewidth\typeout{WIDE \the\inputlineno\space \the\wd\displaybox}\fi
 \adjustbox{max width=\linewidth}{\usebox{\displaybox}}}
\newcommand{\fittag}[2]{%
 \sbox{\displaybox}{$\displaystyle #2$}%
 \ifdim\wd\displaybox>\dimexpr\linewidth-35pt\relax\typeout{WIDE \the\inputlineno\space \the\wd\displaybox}\fi
 \adjustbox{max width=\dimexpr\linewidth-35pt\relax}{\usebox{\displaybox}}\tag{#1}}
\hypersetup{bookmarksdepth=2,bookmarksopenlevel=2}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Maximum-Volume Projections\\[2pt] of a Regular Simplex\par}
\medskip
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large\byline\footnote{\href{mailto:longfei.gabriel.zhou@gmail.com}{\texttt{longfei.gabriel.zhou@gmail.com}}}\par}
\end{center}

\ifdefined\Overview
\begin{center}\small\color{ink}\textbf{Proof overview and geometric reduction}\\
This version states the three technical inputs. Their proofs and the
finite verifications are in the complete article.\end{center}
\fi
\begin{abstract}
We prove Filliman's conjecture on maximum-volume projections of a
regular simplex. For a simplex with $N$ vertices and edge length
$\sqrt2$, let $1\le k<N$, $r=N-k$ and $N=ar+s$ with $0\le s<r$.
The largest $k$-dimensional volume of an orthogonal projection is
\[
                   \frac{\sqrt{a^{r-s}(a+1)^s}}{k!}.
\]
The maximizing subspaces are precisely the orthogonal sums of
the spaces of vertex differences within the blocks of a partition
into $r$ sets of sizes $a$ and $a+1$.
\end{abstract}
\begingroup\small
\par
\endgroup

\section{Introduction and main results}\label{sec:intro}
The longest shadow of a regular simplex on a line is an edge.
In a simplex with at least four vertices, projecting onto the
directions of two disjoint edges gives a square. More generally, $k$
disjoint edges give a regular cross-polytope. What replaces it
when the simplex has fewer than $2k$ vertices?

Filliman's conjecture predicts the same rule in both regimes.
Partition the vertices as evenly as possible and keep all
directions within each part. The product of the sizes determines
the volume. We prove this assertion and characterize equality.
We will reduce the question to the sign of each inner
product between projected vertices measured from their centroid.

We use the coordinate simplex and its space of directions
\[
  \Delta_{N-1}=\conv\{e_1,\dots,e_N\},\qquad U=\mathbf1^\perp\subset\R^N .
\]
The edge length is $\sqrt2$. Translation by $-\mathbf1/N$ puts
the simplex in $U$ without changing its projections onto subspaces
of $U$. For a $k$-space $H\subset U$ put
\[
 V(H)=k!\vol_k(P_H\Delta_{N-1}),\qquad
 r=N-k,\qquad N=ar+s,\quad 0\le s<r .
\]
Thus $r$ is the dimension of $H^\perp$ in $\R^N$. The codimension of $H$
in the simplex is $r-1=\dim(U\cap H^\perp)$.

For a partition $\mathcal A$ of $[N]$ into $r$ nonempty blocks let
\[
 H_{\mathcal A}=\bigoplus_{C\in\mathcal A}
        \operatorname{span}\{e_i-e_j:i,j\in C\}
 =\left\{x\in\R^N:\sum_{i\in C}x_i=0\ \text{for each }C\in\mathcal A\right\}.
\]
Call $\mathcal A$ \emph{balanced} if every block has size $a$ or $a+1$.

\Needspace{9\baselineskip}
\begin{thm}[Maximum and equality cases]\label{thm:main}
For $N\ge2$ and $1\le k\le N-1$,
\begin{equation}\label{eq:main}
          \max_{\dim H=k,\ H\subset U}V(H)^2
             =M,\qquad M=a^{r-s}(a+1)^s .
\end{equation}
Equality holds exactly when $H=H_{\mathcal A}$ for a balanced
partition $\mathcal A$ into $r$ blocks.
\end{thm}

For a simplex of edge length $d$ the maximum volume is
$(d/\sqrt2)^k\sqrt M/k!$. The subspace determines the partition,
since $e_i-e_j\in H_{\mathcal A}$ exactly when $i,j$ belong to the
same block. A labeled simplex therefore has
\[
         \frac{N!}{(a!)^{r-s}((a+1)!)^s(r-s)!\,s!}
\]
maximizing subspaces.

\subsection{Geometry of the extremizers}\label{sec:blocks}
If $i\in C$ and $|C|=d$, the projection of $e_i$ is
$e_i-\mathbf1_C/d$. The $d$ images form a centered simplex whose
edge Gram matrix at any vertex is $I_{d-1}+\mathbf1\mathbf1^\top$.
Its determinant is $d$. A singleton contributes the origin and
the empty determinant $1$.

\stage{Why the block sizes multiply}
For convex bodies $K_1,K_2$ containing zero in complementary
orthogonal spaces of dimensions $k_1,k_2$, write
$K_1\oplus K_2=\conv(K_1\cup K_2)$. For polytopes one has
\[
 (k_1+k_2)!\vol_{k_1+k_2}(K_1\oplus K_2)
    =\big(k_1!\vol_{k_1}K_1\big)\big(k_2!\vol_{k_2}K_2\big).
\]
Indeed, subdivide each polytope radially from zero. A point in the
free sum has two components on the corresponding rays, with radial
fractions adding to at most one. Away from boundaries the two radial
simplices are unique. Their join at zero has a block diagonal
determinant. Summing proves the formula, also for zero on the
boundary by using just the facets at positive height.

It follows that
\begin{equation}\label{eq:product}
 V(H_{\mathcal A})^2=\prod_{C\in\mathcal A}|C|,
 \qquad
 \max_{\substack{d_1+\cdots+d_r=N\\ d_j\in\mathbb Z_{>0}}}
             \prod_jd_j=M .
\end{equation}
Moving one vertex from a block of size $d$ to one of size $e\le d-2$
increases their product by $d-e-1$. The issue in
Theorem~\ref{thm:main} is why a subspace with no visible block
structure cannot do better.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92,font=\small,>=stealth]
\foreach \a/\b/\col in {0/1/ink,2/3/ink,4/4/accent}{
  \draw[\col,fill=\col!5,rounded corners=4pt] (\a*0.67-0.3,1.06) rectangle (\b*0.67+0.3,1.81);}
\foreach \i in {0,...,4}{
 \pgfmathtruncatemacro{\j}{\i+1}
 \node at (0.67*\i,1.43) {$\j$};}
\draw[->,ink!70] (0.34,0.98)--(0.34,0.21);
\draw[->,ink!70] (1.68,0.98)--(1.68,0.21);
\draw[->,accent] (2.68,0.98)--(2.68,0.21);
\node at (0.34,-0.08) {$\pm u$};
\node at (1.68,-0.08) {$\pm v$};
\node[accent] at (2.68,-0.08) {$0$};
\begin{scope}[shift={(6.05,0.74)}]
 \filldraw[fill=ink!6,draw=ink,thick] (-1.3,0)--(0,1.3)--(1.3,0)--(0,-1.3)--cycle;
 \draw[ink!60,dashed] (-1.3,0)--(1.3,0) (0,-1.3)--(0,1.3);
 \foreach \x/\y/\pos/\name in {1.3/0/right/1,-1.3/0/left/2,0/1.3/above/3,0/-1.3/below/4}{
   \fill[ink] (\x,\y) circle (2pt) node[\pos,outer sep=2pt] {$\name$};}
 \fill[accent] (0,0) circle (2pt) node[below right] {$5$};
\end{scope}
\begin{scope}[shift={(10.56,0.74)}]
 \filldraw[draw=ink,fill=ink!6,thick] (-1.1,-0.7)--(1.1,-0.7)--(0,1.76)--cycle;
 \fill[ink] (-1.1,-0.7) circle (2pt) node[below] {$1,2$};
 \fill[ink] (1.1,-0.7) circle (2pt) node[below] {$3,4$};
 \fill[accent] (0,1.76) circle (2pt) node[above] {$5$};
\end{scope}
\node[ink] at (1.33,-1.28) {Partition};
\node[ink] at (6.05,-1.28) {$H_{\mathcal A}$};
\node[ink] at (10.56,-1.28) {$U\cap H_{\mathcal A}^\perp$};
\end{tikzpicture}
\caption{A balanced partition for $N=5$, $k=2$. The middle projection
onto $H_{\mathcal A}$ has area $1$. The projection on the right is
onto $U\cap H_{\mathcal A}^{\perp}$. Its three distinct vertices have
multiplicities $2,2,1$.}\label{fig:example}
\end{figure}

When $N\ge2k$ the nontrivial blocks are $k$ pairs. Their images
are orthogonal segments and their free sum is a regular
cross-polytope. For $2r<N<3r$ the counts are instead
\[
             3r-N\ \text{segments},\qquad N-2r\ \text{triangles}.
\]
For $N=13$ and $k=8$ we get two segments, three triangles and $M=108$.

\stage{The complementary projection}
Projecting onto $U\cap H_{\mathcal A}^{\perp}$ identifies all labels
in each block. The resulting $(r-1)$-simplex has $r$ distinct
vertices with the original block multiplicities. The minimum theorem
of \cite{minimum} identifies exactly the balanced choices as
minimizers. We use it only for the following consequence.

\begin{cor}\label{cor:orthogonal}
For $1\le k\le N-2$, taking orthogonal complements in $U$ gives
a bijection between the maximizing $k$-spaces and the minimizing
$(r-1)$-spaces. At each maximizing $H$,
\[
 V(H)\,\big((r-1)!\vol_{r-1}(P_{U\cap H^\perp}\Delta_{N-1})\big)=\sqrt N .
\]
\end{cor}
\begin{proof}
The two families are indexed by the same partitions. In dimension
$r-1$ the normalized minimum in \cite{minimum} is $\sqrt{N/M}$.
Multiply by $\sqrt M$ from \eqref{eq:main}.
\end{proof}

\subsection{An equivalent question about angles}\label{sub:angles}

One can state the whole problem without specifying a candidate
volume. The reference point for the angles is the projected centroid.
For $H\subset U$, write $x_i=P_H e_i$ and $w_i=P_{H^\perp}e_i$,
taking the complement in $\R^N$.

\begin{thm}[Angle criterion]\label{thm:angle}
Theorem~\ref{thm:main} is equivalent to the following assertion for
every $N$ and $1\le k<N$. At every maximizing $k$-space,
\begin{equation}\label{eq:angle}
                 \langle x_i,x_j\rangle\le0\qquad (i\ne j).
\end{equation}
In fact an arbitrary $H\subset U$ satisfies \eqref{eq:angle} if
and only if $H=H_{\mathcal A}$ for some partition, possibly unbalanced.
\end{thm}
\begin{proof}
Put $Q=P_{H^\perp}$, so $Q_{ij}=\langle w_i,w_j\rangle$.
Since the two Gram matrices add to $I$, \eqref{eq:angle} says
that $Q$ is entrywise nonnegative. Now $Q\mathbf1=\mathbf1$ and
$Q^2=Q$ give the cancellation
\begin{equation}\label{eq:signed}
 \sum_{i,j}Q_{ij}\|w_i-w_j\|^2
       =2\tr Q-2\tr Q^2=0 .
\end{equation}
Every positive entry therefore joins equal columns. Distinct
columns are orthogonal. They span an $r$-space, so there are
exactly $r$ classes of equal columns. Every vector in the range of
$Q$ is constant on these classes, and dimension gives equality of
the two spaces. Thus $H=H_{\mathcal A}$. Conversely $Q$ for such a
partition averages within each block, so is nonnegative.

If every maximizer satisfies \eqref{eq:angle}, the product comparison
\eqref{eq:product} forces balance and determines the value. Conversely
Theorem~\ref{thm:main} gives \eqref{eq:angle} at every maximizer.
\end{proof}

\subsection{Earlier results and related problems}\label{sec:history}

\stage{Complementary projections}
Filliman \cite[Conjectures A and B]{filliman} proposed both the
balanced multiplicities for the minimum and the orthogonality of
the two extremal projections. In the notation of the survey of
Nayar and Tkocz \cite[Conjecture 7]{survey} and of Pandis
\cite[Conjecture 1.1]{pandis}, the simplex dimension is $N-1$ and the
dimension of the minimizing space is $r-1$.

There is an instructive comparison with the unit cube. There the
volumes of the two complementary projections agree for \emph{every}
subspace \cite{mcmullen}. In a zonotope the projection volume is
the sum of the absolute maximal minors of its generators. Orthogonal
completion pairs these minors one by one. For the simplex, a
radial decomposition uses only some of the minors. Identifying this
subset and controlling how it changes are central to our proof.

\stage{Dimension and codimension}
Filliman's exterior algebra method \cite{exterior,filliman} makes
volume linear in exterior coordinates within a fixed combinatorial
type. The cases of the maximum recorded in \cite[Section 3.2]{survey}
include $k=1,2,N-2$, also $k=N-3$ for $N\le9$ and $(N,k)=(7,3)$.
For a unit vector $u\in U$ the hyperplane formula of
Pandis \cite[Theorem 1.2]{pandis} reads
\[
      (N-2)!\vol_{N-2}(P_{U\cap u^\perp}\Delta_{N-1})
                              =\frac{\sqrt N}{2}\|u\|_1 .
\]
Suppose $u$ has $d$ positive and $e$ negative coordinates.
Each sign class carries half of $\|u\|_1$ because $\sum u_i=0$.
By the Cauchy--Schwarz inequality the positive coordinates
contribute at least $(\|u\|_1/2)^2/d$ to $\|u\|_2^2$.
Adding the corresponding bound for the negative coordinates gives
\[
  1\ge\frac{\|u\|_1^2}{4}\left(\frac1d+\frac1e\right),
       \qquad V(U\cap u^\perp)^2\le\frac{Nde}{d+e}.
\]
The right side increases in each count. It is largest at
$d+e=N$, $|d-e|\le1$, with equality for a constant on each sign
class. This recovers the integer product for $r=2$.

In codimension two, the planar Gale diagram in
\cite[Section 3]{filliman} has led to several recent approaches.
Eriksson \cite{eriksson2}, Ye \cite{ye} and Fang \cite{fang}
report the full $r=3$ result, using respectively a skew-symmetric
matrix, compression of weighted diagrams and a cyclic equation.
Eriksson also treats $k=3$ for $N\ge6$ \cite{erikssonk} and
$r=4$ for $N\ge27$ \cite{eriksson3}. We use none of these special
cases as inputs.

\stage{Frames, volumes and determinants}
Ivanov \cite{frames} studies first variations of projections in
tight frame coordinates. For the cross-polytope, his volume results
\cite{ivanovlow,ivanov} concern the hull of the vectors \emph{and}
their negatives. In particular, for $\sum x_ix_i^\top=I_k$ the
normalized volume of this symmetric hull is at most $2^k$.
Here the unsymmetrized list in the range $N\ge2k$ has sharp
bound $2^{k/2}$. The argument below combines a Gaussian
integral on radial cones with a conditional determinant estimate
obtained by deleting one complementary column.

\stage{The minimum in the complementary dimension}
The opposite extremum gives a numerical comparison.
The projection bound for bodies in L\"owner position of
Alonso-Guti\'errez and Brazitikos \cite[Theorem 1.2]{alonso},
applied to the $(r-1)$-dimensional projections of $\Delta_{N-1}$
and rescaled to circumradius $\sqrt{(N-1)/N}$, gives
\[
 (r-1)!\vol_{r-1}(P_L\Delta_{N-1})
       \ge \sqrt N\,(r/N)^{r/2}\qquad(\dim L=r-1,\ L\subset U,\ r\ge2).
\]
The sharp lower bound $\sqrt{N/M}$ in \cite{minimum} improves
this by the factor $\sqrt{(N/r)^r/M}$. Exactly this factor must
be recovered in our upper bound for the complementary dimension.
The proof uses the squared minors of a projection, a determinantal
probability measure in the sense of Lyons \cite{lyons}. We derive
the needed identities directly.

\subsection{Proof strategy}\label{sec:strategy}

\stage{The price of one more vertex}
If block sizes could be real, the answer in \eqref{eq:product}
would be $(N/r)^r$. For $\theta=s/r$ the loss from requiring integers is
\begin{equation}\label{eq:rounding}
 \log\frac{(N/r)^r}{M}
   = r\big[\log(1+\theta/a)-\theta\log(1+1/a)\big].
\end{equation}
At fixed fractional part this loss grows linearly with the rank.
The chord in Figure~\ref{fig:gap} suggests how to recover it.
Extend the logarithm of the proposed answer affinely to \emph{all}
counts $n\ge r$, keeping $a,r$ fixed,
\[
       \log M_a(n)=r\log a+(n-ar)\log b,\qquad b=(a+1)/a .
\]
Adding a vertex now always costs $\log b$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.9cm,y=5cm,>=Stealth,font=\small]
  \draw[->,ink!75] (-0.04,0)--(1.1,0) node[right] {$v$};
  \draw[->,ink!75] (0,-0.035)--(0,0.54);
  \draw[ink,very thick,domain=0:1,samples=70,smooth,variable=\t]
     plot (\t,{ln(1+\t/2)});
  \draw[accent,thick] (0,0)--(1,{ln(1.5)});
  \draw[thin,densely dashed] (0.6,0) -- (0.6,{0.6*ln(1.5)});
  \draw[black,line width=1.1pt] (0.6,{0.6*ln(1.5)})--(0.6,{ln(1.3)});
  \draw[thin,densely dashed] (1,0)--(1,{ln(1.5)});
  \node[below left] at (0,0) {$0$};
  \node[below] at (0.6,0) {$3/5$};
  \node[below] at (1,0) {$1$};
  \draw[ink,thin] (0.35,{ln(1.175)})--(0.23,0.325);
  \node[ink,above] at (0.23,0.325) {$\log(1+v/2)$};
  \draw[accent] (0.76,{0.76*ln(1.5)})--(0.85,0.165);
  \node[accent,below,fill=white,inner sep=1pt] at (0.85,0.165) {$v\log(3/2)$};
  \draw[thin] (0.6,0.2528)--(0.536,0.416) node[above] {gap per block};
  \begin{scope}[shift={(1.24,0.245)}]
    \node[anchor=west,align=left,inner sep=0pt] at (0,0) {
       $N=13,\quad r=5$\\[5pt]
       \textcolor{ink}{$(13/5)^5=118.81376$}\\[5pt]
       \textcolor{accent}{$2^2\,3^3=108$}};
  \end{scope}
\end{tikzpicture}
\caption{The loss in \eqref{eq:rounding} for $a=2$. At $v=3/5$ the
vertical distance is $\frac15\log(118.81376/108)$. Both numbers on
the right are in units of squared normalized volume.}\label{fig:gap}
\end{figure}

To use that price we must be free to change the count. At each
$n\ge r$ maximize normalized volume over frames with orthonormal
rows, adjoining zero to the hull. Call this maximum $U_{n,n-r}$.
An \emph{attaining pair} consists of a count $N$ maximizing
$U_{n,n-r}^2/M_a(n)$ and a maximizing frame there. We will prove
that such a frame is centered.

\stage{Two laws with common marginals}
Complete the frame to an orthogonal matrix by $r$ rows $W$.
The squared maximal minors of $W$ sum to one. The absolute
minors on a subfamily, the positive bases, sum to $V$. These
two sums give laws $\nu,p$ after normalization. Varying a single
column shows that both include label $i$ with probability
$q_i=\|w_i\|^2$. For the balanced example with $N=13$, both laws
are uniform on the $108$ ways to take one label per block.
In general equality of the marginals leaves the joint laws undetermined.

Deleting or duplicating a column forces $1/(a+1)\le q_i\le1/a$.
Thus each $1/q_i$ is a possible real block size. The total distance
above the chord, weighted by $q_i$, is
$\Delta=H(q)-\log M_a(N)$, where $H(q)=-\sum_iq_i\log q_i$.
A disjoint family of events gives a second quantity
$D_2=H(q)/2-\log V\ge0$. Since the balanced examples give ratio one,
\begin{equation}\label{eq:strategy}
       0\le 2D_2=\Delta-\log\!\left(V^2/M_a(N)\right)\le\Delta .
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
 box/.style={draw=ink!75,fill=ink!3,rounded corners=2pt,align=center,
     text width=6.05cm,inner xsep=6pt,inner ysep=6pt,line width=0.55pt},
 wide/.style={box,text width=13.05cm},
 arr/.style={->,draw=ink!85,line width=0.6pt}]
\node[wide] (A) at (0,0) {\textbf{Maximize over counts}\quad
  $V^2/M_a(N)=\Lambda\ge1$ \quad at fixed $a,r$};
\node[box] (B) at (-3.5,-1.45) {\textbf{Variation of the frame}\\[2pt]
  $p_i=\nu_i=q_i$, \quad $Q\mathbf1=\mathbf1$};
\node[box] (C) at (3.5,-1.45) {\textbf{Variation of the count}\\[2pt]
  $a\le 1/q_i\le a+1$};
\node[wide] (D) at (0,-2.95) {\textbf{Entropy and volume}\quad
  $0\le 2D_2=\Delta-\log\Lambda\le\Delta=\sum_i\delta_a(q_i)$};
\node[wide,draw=accent,fill=accent!4] (E) at (0,-4.54)
  {\textbf{One comparison}\quad Section~\ref{sec:comparison}\\[3pt]
   Distribute a lower bound for $D_2$ among the labels.\\
   An interior marginal would force $2D_2>\Delta$.};
\node[box] (F) at (-3.5,-6.27) {\textbf{Optimal value}\\[2pt]
   $\Delta=D_2=0$, \quad $\Lambda=1$};
\node[box] (G) at (3.5,-6.27) {\textbf{Rigidity}\\[2pt]
   $D_2=0\ \Rightarrow\ \mathcal I(Q)=0$};
\node[wide] (H) at (0,-7.73) {\textbf{Return to the prescribed count}\quad
  Equality precisely for balanced partitions};
\draw[arr] (A.south -| B.north)--(B.north);
\draw[arr] (A.south -| C.north)--(C.north);
\draw[arr] (B.south)--(B.south |- D.north);
\draw[arr] (C.south)--(C.south |- D.north);
\draw[arr] (D)--(E);
\draw[arr] (E.south -| F.north)--(F.north);
\draw[arr] (F)--(G);
\draw[arr] (F.south)--(F.south |- H.north);
\draw[arr] (G.south)--(G.south |- H.north);
\end{tikzpicture}
\caption{The common argument. Only the highlighted comparison
requires different estimates in different ranges. The trace defect
$\mathcal I(Q)$ detects nonorthogonal, distinct column directions.}
\label{fig:flow}
\end{figure}

\stage{Where strictness comes from}
Each label accounts for a nonnegative share of $\Delta$. We bound
$D_2$ from below and redistribute this bound along pairs with
weights $Q_{ij}^2$. The total is unchanged. Each label then receives
at least half its share of $\Delta$, with a strict gain whenever
$a<1/q_i<a+1$. By \eqref{eq:strategy} no such label can occur.

At $a=1$ we compare two estimates on radial cones. At $a=2$
the sign of a product of three correlations matters, so we group
terms by triples. For $a\ge3$ we work one row at a time. The
triples and the rows at three through six lead to finite covers
independent of the rank.

At equality the Gaussian estimate forces
orthogonality on positive bases. A two-label replacement then
gives \eqref{eq:angle}. The balanced examples give ratio one at
every prescribed count in the interval, so they recover the
fixed-count problem in Figure~\ref{fig:flow}. All logarithms are natural.

\FloatBarrier
\section{Two laws on complementary bases}\label{sec:geometry}

Moving columns at fixed count determines the inclusion probabilities.
Changing the count constrains their range and the joint law.

\subsection{The frame problem at a fixed count}\label{sub:geometry-1}

Choose an orthonormal basis of $H$ as the rows of $X$. The map
$X|_H$ is an isometry and the projected vertices have coordinates
$x_i=Xe_i$. The conditions on $X$ are
\[
          XX^\top=I_k,\qquad X\mathbf1=0 .
\]
The second condition couples all column variations. Release it and
keep zero in the hull by defining, for $n>k\ge1$,
\begin{equation}\label{eq:enlarged}
 \begin{aligned}
  \mathcal V(Y)&=k!\vol_k\conv\{0,y_1,\ldots,y_n\},\\
  U_{n,k}&=\max\{\mathcal V(Y):Y\in\R^{k\times n},\ YY^\top=I_k\}.
 \end{aligned}
\end{equation}
Use $U_{n,0}=1$. Compactness gives a maximum. The centered lists
are admissible and already contain zero in their hull.

Multiplication by $(YY^\top)^{-1/2}$ restores orthonormal rows
when $Y$ has full row rank. Undoing this change of variables gives
the inequality that we differentiate throughout the paper,
\begin{equation}\label{eq:whiten}
        \mathcal V(Y)\le U_{n,k}\sqrt{\det(YY^\top)} .
\end{equation}
If $Y$ loses rank both sides vanish.

Fix a maximizing frame $X$ for $n=N$. Write $V=U_{N,k}$,
$r=N-k$, and complete $X$ by $r$ orthonormal rows $W$.
We use the notation
\[
 \begin{gathered}
  w_i=We_i,\qquad e=W\mathbf1,\qquad
  Q=W^\top W,\qquad P=X^\top X=I-Q,\\
  q_i=Q_{ii}=\|w_i\|^2,\qquad 1-q_i=\|x_i\|^2,\qquad \sum_iq_i=r .
 \end{gathered}
\]
For $B\subset[N]$, $|B|=r$, let $W_B$ contain the columns in $B$
in increasing order and put $d_B=|\det W_B|$. The \emph{positive
bases} form the family
\[
     {\cal B}=\{B:|B|=r,\ d_B>0,\ W_B^{-1}e>0\}.
\]
Positivity here and below is coordinatewise and strict.

\begin{lem}[Radial volumes]\label{lem:radial}
At a fixed-count maximum with $k\ge1$ every facet of the enlarged
hull at positive height from zero is a simplex. Its set of labels
is the complement of a positive basis, and every positive basis
occurs this way. In particular
\begin{equation}\label{eq:radial}
          V=\sum_{B\in{\cal B}}d_B,\qquad
          \sum_{|B|=r}d_B^2=1,\qquad V^2\le\binom Nr .
\end{equation}
\end{lem}

\begin{proof}
We select a decomposition by minimizing linear costs. The rule may
break ties in several ways. At a maximum the total volume assigned
to each label is independent of the rule. This will exclude ties
on every full cell.

\stage{Selecting the cells}
For $x\in\conv\{0,x_1,\ldots,x_N\}$ consider the compact fiber
\[
   u\ge0,\qquad Xu=x,\qquad \mathbf1^\top u\le1.
\]
Minimize $\mathbf1^\top u$ first. On the minimizing set minimize
a finite ordered list of linear costs, one at a time, ending with
all coordinate functions. This selects a unique vector. Call a label
set $F$ admissible for this order if no direction
\[
    Xd=0,\qquad d_j\ge0\ (j\notin F)
\]
has negative first nonzero cost, including the initial sum.
The support of the selected vector is admissible, since a
sufficiently short step along such a direction would improve it.

Conversely, a feasible vector supported in an admissible $F$ is
selected, by taking the difference with any better competitor.
The columns in $F$ are independent, since one sign of a dependence
would improve the costs. Thus the cells
$\conv(\{0\}\cup\{x_j:j\in F\})$ cover the hull,
and any two meet in the cell on their common labels by uniqueness.
The full cells alone still cover it. Indeed their union is closed,
and the remaining cells have zero volume in a full-dimensional
convex body. Write $\mathcal T$ for the admissible $k$-sets.

\stage{One scale determines a marginal}
Scale $x_i$ by $t>0$, leaving the other columns fixed. The full
cones retain their disjoint interiors, since their rays are unchanged.
The scaled cells lie in the new hull. Put
\[
  A=\frac1V\sum_{\substack{F\in\mathcal T\\i\in F}}|\det X_F|,
  \qquad b=\|x_i\|^2 .
\]
By \eqref{eq:whiten} and the rank-one determinant formula,
\[
      (1+(t-1)A)^2\le 1+(t^2-1)b.
\]
Taking $t=1+(A-b)/2>0$ gives
$(A-b)^2(1+(A^2-b)/4)\le0$. Since $0\le b\le1$, this proves
\begin{equation}\label{eq:facet-marginal}
       \sum_{\substack{F\in\mathcal T\\i\in F}}|\det X_F|
                             = V\|x_i\|^2 .
\end{equation}

\stage{Eliminating ties}
Insert $-u_i$ immediately after the initial sum. Among full cells
omitting $i$, this change can only remove admissible sets.
Indeed a competing direction has $d_i\ge0$. If it improved the
old order, it still improves the new one. Yet the total weight of
the cells omitting $i$ is $V(1-b)$ for both orders by
\eqref{eq:facet-marginal}. Every such cell has positive weight,
so none is removed.

Consequently for every $F\in\mathcal T$ we have
\[
   0\ne d\in\ker X,\quad d_j\ge0\ (j\notin F)
   \quad\Longrightarrow\quad \mathbf1^\top d>0.
\]
A negative sum is already excluded. For a zero sum some
$i\notin F$ has $d_i>0$ by independence on $F$, and the inserted
cost would remove $F$.

\stage{Faces and complementary bases}
Let $x_j^\top y\le1$ for all $j$. If there are tight labels,
take their average with equal positive weights. It belongs to a
full cell. Its coefficients in that cell sum to one by pairing
with $y$. Subtract the cell coefficients from the averaging weights.
The difference must vanish by the strict implication.
Thus all tight labels lie in one independent set. In particular a
positive-height facet has exactly $k$ labels. Also
$W\lambda=e$, $\lambda\ge0$, gives
$\lambda=\mathbf1-X^\top y$ for such a $y$, so every nonnegative
representation uses at least $r$ labels.

For a full cell $F$, solve $X_F^\top y=\mathbf1$.
For $i\notin F$, subtract from $e_i$ the coefficient vector
representing $x_i$ on $F$. The strict implication gives
$1-x_i^\top y>0$. Thus $F$ exposes a facet and $B=F^c$ is a
positive basis, since $|\det W_B|=|\det X_F|$ by complementary
minors. Conversely, extend a positive solution on $B$ by zero.
Then $\lambda=\mathbf1-X^\top y$ and, for each candidate direction
on $F=B^c$, $\mathbf1^\top d=\lambda^\top d>0$ unless $d=0$.
Here independence on $F$ follows again from complementary minors.
Each full cell contributes $d_{F^c}$ to the normalized volume,
giving the first equality in \eqref{eq:radial}. We will use the
Cauchy--Binet formula in the following form. For a real matrix
$A$ with $r$ rows and column weights $s_j$,
\[
 \det(A\diag(s)A^\top)
     =\sum_{|B|=r}\det(A_B)^2\prod_{j\in B}s_j .
\]
Indeed the minor of $A\diag(s)$ on $B$ picks up precisely the
indicated product. With $A=W$ and all weights one the determinant
is $1$. The Cauchy--Schwarz inequality on the positive bases now
gives $V^2\le|\mathcal B|\sum_{B\in\mathcal B}d_B^2\le\binom Nr$.

For later use, all these simplicial facets persist for every
matrix $Y$ sufficiently close to $X$. The exposing vectors
$Y_F^{-\top}\mathbf1$ depend continuously on $Y$ and all
inequalities off $F$ are strict. Cones over distinct such facets
have disjoint interiors, since each ray has a unique outer endpoint.
Hence
\begin{equation}\label{eq:touch}
  \sum_{F\in\mathcal T}|\det Y_F|
                 \le\mathcal V(Y)\le V\sqrt{\det(YY^\top)} .
\end{equation}
Both outer functions are differentiable near $X$ and agree at $X$.
\end{proof}

In dimension zero the only basis is the full set and the three
relations in \eqref{eq:radial} still hold. We can now compare the
two probability measures
\begin{equation}\label{eq:laws}
        p_B=\frac{d_B}{V}\mathbf1_{\{B\in{\cal B}\}},\qquad
        \nu_B=d_B^2,\qquad \xi_i=\mathbf1_{\{i\in B\}} .
\end{equation}
Write $p_S,\nu_S$ for the probabilities of including $S$, using
one or several subscripts for its labels. On positive bases write
$\lambda(B)$ for $W_B^{-1}e$ extended by zeros outside $B$.

\begin{prop}[Common marginals]\label{prop:common}
At a fixed-count maximum, $p\ll\nu$ and
\[
  \nu_S=\det Q_{SS},\qquad
  p_i=\nu_i=q_i,\qquad
  \nu_{ij}=q_iq_j-Q_{ij}^2\quad(i\ne j).
\]
\end{prop}
\begin{proof}
The supports give absolute continuity. Apply the weighted
minor formula to $W$ with weights $1+z_i$. For the second
expansion use $\det(I+AB)=\det(I+BA)$ to move $W^\top$ to
the left, then expand $\det(I+Q\diag(z))$ by principal minors.
Thus
\[
 \mathbb E_\nu\prod_{i\in B}(1+z_i)
 =\det(I+W\diag(z)W^\top)
 =\sum_{S\subset[N]}\det Q_{SS}\prod_{i\in S}z_i .
\]
Compare coefficients, with empty determinant one. The remaining
identity follows from \eqref{eq:facet-marginal}, since
$p_i=1-\|x_i\|^2$. For $k=0$ every label occurs.
\end{proof}

\subsection{Varying the number of labels}\label{sub:geometry-2}
A deletion in $W$ need not leave a centered complementary problem.
We first give an upper bound in which the objective vector can be
chosen independently of the columns.

\begin{lem}[An arbitrary objective]\label{lem:anyobjective}
Let $D$ be $r$ by $n$ with $n\ge r$, and let $e'\in\R^r$. Then
\begin{equation}\label{eq:anyobjective}
       \sum_{\substack{|B|=r,\ \det D_B\ne0\\ D_B^{-1}e'>0}}
                    |\det D_B|\le U_{n,n-r}\sqrt{\det(DD^\top)} .
\end{equation}
\end{lem}
\begin{proof}
At deficient rank the sum is empty. Otherwise whiten $D$ and
transform $e'$ by the same matrix. Positivity is unchanged and the
minor factor is exactly the inverse of the square root on the right.

Take an orthonormal row basis of $\ker D$. The radial simplices
indexed by complements of the indicated bases have disjoint
interiors. Indeed an intersection would give two coefficient vectors
$\alpha,\beta$, each strictly positive on its own complement and
zero elsewhere, with $\alpha-\beta=D^\top v$. Pairing with the two
extended positive solutions $\lambda,\mu$ gives
\[
       0>\lambda^\top(\alpha-\beta)=e'^\top v
                   =\mu^\top(\alpha-\beta)>0 .
\]
Thus the sum of the normalized volumes is bounded by the volume of
the enlarged hull. Apply complementary minors. When $n=r$ there is
at most one term.
\end{proof}

Fix integers $a\ge1$, $r\ge1$. For the rest of this subsection set
\[
 m=a+1,\quad b=m/a,\quad M_a(n)=a^r b^{n-ar},
 \qquad \Lambda=\max_{n\ge r}\frac{U_{n,n-r}^2}{M_a(n)} .
\]
By \eqref{eq:radial} the numerator is at most $\binom nr$, which
grows polynomially in $n$ for fixed $r$. Hence the maximum is
attained. On $ar\le n\le mr$, including both endpoints,
\eqref{eq:product} gives $U_{n,n-r}^2\ge M_a(n)$, so $\Lambda\ge1$.

\begin{prop}[Replacement inequality]\label{prop:copy}
At an attaining pair $(N,X)$, for integers $d_i\ge0$ and scales
$t_i>0$ one has
\[
\fittag{G1}{
\left(\mathbb E_p\prod_{i\in B}d_i t_i\right)^2
 \le b^{\sum_i(d_i-1)}\mathbb E_\nu\prod_{i\in B}d_i t_i^2 .
}\label{calc:geometry-G1}
\]
\end{prop}
\begin{proof}
Form $D$ from $d_i$ copies of $t_iw_i$ for each $i$. Put
$n=\sum d_i$ and keep the objective $e=W\mathbf1$. No basis
contains two copies of a label. Multiplying a column by a positive
scalar preserves membership in the positive family. Consequently
\[
 \begin{aligned}
 \text{positive minor sum of }D
      &=V\,\mathbb E_p\prod_{i\in B}d_it_i,\\
 \det(DD^\top)&=\mathbb E_\nu\prod_{i\in B}d_it_i^2 .
 \end{aligned}
\]
Use \eqref{eq:anyobjective} and
$U_{n,n-r}^2\le\Lambda M_a(n)=V^2 b^{n-N}$.
If $n<r$ or rank is lost, both expectations vanish.
\end{proof}

\stage{The leverage interval}
Set all scales equal to one. Changing just one multiplicity gives
\[
 \begin{array}{lll}
  d_i=0& (1-q_i)^2\le b^{-1}(1-q_i)&\Longrightarrow\quad q_i\ge1/m,\\[2pt]
  d_i=2& (1+q_i)^2\le b(1+q_i)&\Longrightarrow\quad q_i\le1/a .
 \end{array}
\]
The first conclusion includes $q_i=1$. Summing gives
\[
\fittag{G2}{
       \ell=1/m\le q_i\le u=1/a,\qquad ar\le N\le mr.
}\label{calc:geometry-G2}
\]
All complementary columns are nonzero. For $a\ge2$ also $k>0$
and all primal columns are nonzero. With $d_i=1$ and $t_i=\exp z_i$ the logarithmic form of
\eqref{calc:geometry-G1} has equality at $z=0$. For either law the gradient and
Hessian of $\log\mathbb E e^{z^\top\xi}$ at zero are the mean
and covariance of $\xi$. The two sides agree to first order,
recovering the common marginals. Along every line through zero,
the difference of the right and left sides has a local minimum.
The factor two in the right exponent is squared on differentiating
twice, whereas the square on the left contributes a factor two.
Thus
\[
 C=\operatorname{Cov}_p(\xi)\preceq2\operatorname{Cov}_\nu(\xi)
    =2[\diag q-Q\circ Q]\preceq2\diag q .
\]
Here $Q\circ Q$ is the Gram matrix of $w_i\otimes w_i$.

\stage{Stationarity at a fixed count}
We can obtain the whole mean inverse from a family of rank-one
changes. In this argument $(N,X)$ need only maximize volume at its own
count. Write $E_B$ for insertion of the $B$-coordinates, with zeros
in the remaining positions. Fix $y\in\R^r$ and $d\in\ker W$. For
$W(t)=W+t y d^\top$ the scatter determinant is exactly
\[
 \det(W(t)W(t)^\top)=1+t^2\|d\|^2\|y\|^2 .
\]
On each old positive basis put $\lambda_B=W_B^{-1}e$ and $u=W_B^{-1}y$. The determinant is
multiplied by $1+t d^\top E_Bu$. At the unchanged objective
$e$ the coefficient vector becomes
\[
       \lambda_B-\frac{t\,d^\top\lambda}{1+t d^\top E_Bu}\,u .
\]
It stays strictly positive for all sufficiently small $|t|$, uniformly
over the finitely many old bases. Apply Lemma~\ref{lem:anyobjective}
and retain just those bases on the left. After division by $V$ we get
\[
  1+t d^\top\mathbb E_p(E_BW_B^{-1}y)
        \le \sqrt{1+t^2\|d\|^2\|y\|^2}.
\]
The right side has derivative zero at $t=0$ and touches
the left side there. The linear coefficient therefore vanishes.
The expectation therefore lies in $(\ker W)^\perp$, and its image
under $W$ is $y$. Since $WW^\top=I_r$, this proves
\[
\fittag{G3}{
               \mathbb E_p E_B W_B^{-1}=W^\top .
}\label{calc:geometry-G3}
\]

\stage{Why the maximizing frame is centered}
Apply \eqref{calc:geometry-G3} to $e$. The vector
$Q\mathbf1=\mathbb E_p\lambda$ is nonnegative with positive sum,
since $r>0$. It belongs to $\ker X$. Normalizing by its sum proves
$0\in\conv\{x_1,\ldots,x_N\}$. Subtract the column mean from every
$x_i$. The ordinary hull is translated and still contains zero.
Its normalized volume remains $V$, while the new scatter determinant
is
\[
       \det\left(I-\frac{(X\mathbf1)(X\mathbf1)^\top}{N}\right)
                    =1-\frac{\|X\mathbf1\|^2}{N}.
\]
By \eqref{eq:whiten} this determinant is at least one. Consequently
\[
       X\mathbf1=0,\qquad Q\mathbf1=\mathbf1,\qquad
       w_i^\top e=1,\qquad\mathbb E_p\lambda_i=1 .
\]
In particular all $w_i$ are nonzero. The equal positive weights on
the $x_i$ now put zero in the interior of their full-dimensional hull.

Write $u_i=w_i/\sqrt{q_i}$, $\rho_{ij}=u_i^\top u_j$ and
$x_{ij}=\rho_{ij}^2$. The common identity for all rows is
\[
                     \sum_iq_i u_i u_i^\top=I_r .
\]

\subsection{The Gaussian integral at a fixed count}\label{sub:geometry-7}
The next estimate needs only isotropy, $q_i>0$ and the common
marginals of Proposition~\ref{prop:common}.

\begin{prop}[Continuous bound and deficit]\label{prop:real}
For every $n>k\ge0$,
\[
               U_{n,k}^2\le\left(\frac n{n-k}\right)^{n-k}.
\]
More precisely, at a fixed-count maximum $V=U_{N,k}$,
$2\log V\le H(q)$.
\end{prop}
\begin{proof}
Let $\phi,\Phi$ be the standard normal density and distribution
function, and put $h=\log(\phi/\Phi)$. For every remaining
label define $F_i(t)=\Phi(t/\sqrt{q_i})^{q_i}$ and take independent
uniform coordinates $z_i$ on $(0,1)$. For a positive basis $B$
consider the event that some $y\in\R^r$ satisfies
\[
 z_i=F_i(w_i^\top y)\quad(i\in B),\qquad
 z_i<F_i(w_i^\top y)\quad(i\notin B).
\]
Such a $y$ uniquely minimizes $e^\top y$ subject to
$w_i^\top y\ge F_i^{-1}(z_i)$. Indeed, $e$ is a strictly positive
combination of the active columns, so equality of objectives forces
equality on $B$. The strict inequalities then identify $B$. Thus
the events are disjoint.

\stage{The choice of density}
The absolute Jacobian of $y\mapsto z_B$ is
$d_B\prod_{i\in B}F_i'(w_i^\top y)$. Integrate the free coordinates
over their intervals to obtain the event probability
\[
 d_B\int_{\R^r}
   \prod_i F_i(w_i^\top y)
   \prod_{i\in B}\frac{F_i'(w_i^\top y)}{F_i(w_i^\top y)}\,dy .
\]
The logarithmic derivative at an active
constraint is $\sqrt{q_i}\exp h(u_i^\top y)$. The other factor
contains the normal density in dimension $r$, since
\[
 \prod_i \phi(u_i^\top y)^{q_i}
       =(2\pi)^{-r/2}\exp\left(-\tfrac12 y^\top
                          \sum_i q_i u_i u_i^\top y\right)
       =(2\pi)^{-r/2}e^{-\|y\|^2/2}.
\]
Using $\Phi=\phi e^{-h}$ and $d_B=Vp_B$ on the event family, we
can therefore write the sum of the probabilities as
\begin{equation}\label{eq:threshold}
 \begin{aligned}
  &\mathbb E_{p,G}\exp L_B(G)\le1,\qquad G\sim\mathcal N(0,I_r),\\
  &L_B(y)=\log V+\tfrac12\sum_i\xi_i\log q_i+
                      \sum_i(\xi_i-q_i)h(u_i^\top y).
 \end{aligned}
\end{equation}
Here $G$ is independent of $B$. For each $y$, averaging over $p$ gives the constant
$\log V-H(q)/2$. This also proves integrability. The positive
parts are bounded by $e^{L_B}$ and the difference of the two
averaged parts is constant. Jensen's inequality for the
concave logarithm gives
\[
 \mathbb E_{p,G}L_B(G)
 \le \mathbb E_p\log\mathbb E_G e^{L_B(G)}
 \le \log\mathbb E_{p,G}e^{L_B(G)}\le0 .
\]
The first step fixes the basis. Keeping its gain gives
\begin{equation}
\fittag{G9}{
\begin{gathered}
 D_2=\tfrac12H(q)-\log V=-\mathbb E_{p,G}L_B(G)\\
 \ge\mathbb E_p\big[\log\mathbb E_G e^{L_B(G)}
                       -\mathbb E_G L_B(G)\big]\ge0,\qquad
 H(q)=-\sum_iq_i\log q_i .
\end{gathered}
}\label{calc:geometry-G9}
\end{equation}
Finally the $N$ entries of $q$ have mean $r/N$.
The concavity of $x\mapsto-x\log x$ gives $H(q)\le r\log(N/r)$.
\end{proof}

\subsection{A geometric test for equality}\label{sec:rigidity}

Consider first any orthogonal projector $Q=W^\top W$ of rank $r$
with $Q\mathbf1=\mathbf1$. Each $q_i$ is positive since $w_i^\top e=1$.
A reversible transition matrix on the labels is
\begin{equation}\label{eq:chain}
 \pi_{ij}=q_j x_{ij}=\frac{Q_{ij}^2}{q_i},\qquad
 \sum_j\pi_{ij}=1,\qquad q_i\pi_{ij}=Q_{ij}^2=q_j\pi_{ji}.
\end{equation}
We use the invariant measure $q$ of mass $r$. Write $\Pi=(\pi_{ij})$
and $\mathcal E_B=\sum_{i\in B}u_i u_i^\top-I_r$.

\begin{prop}[Trace defect]\label{prop:trace}
For the squared-minor law and ordered pairs of labels,
\begin{equation}\label{eq:trace}
 \mathcal I(Q):=\tr(\Pi-\Pi^2)
   =\sum_{i,j} Q_{ij}^2(1-x_{ij})
   =\mathbb E_\nu\|\mathcal E_B\|_F^2 .
\end{equation}
It vanishes exactly when $Q$ averages on the blocks of a partition.
Each of $\Pi^2=\Pi$ and positivity of every nonsingular basis
is also equivalent to this vanishing.
\end{prop}
\begin{proof}
We have $\tr\Pi=r=\sum_{i,j}Q_{ij}^2$ and
$\pi_{ij}\pi_{ji}=Q_{ij}^2 x_{ij}$. For any $r$-set,
$\|\mathcal E_B\|_F^2=\sum_{i,j\in B,\,i\ne j}x_{ij}$ by expanding the trace.
Now $\nu_{ij}=q_iq_j(1-x_{ij})$ by the determinant expansion in
Proposition~\ref{prop:common}, valid for every such $W$.

Vanishing forces each $x_{ij}$ to be zero or one.
Parallel columns coincide since $w_i^\top e=1$, so $Q$ is
nonnegative. Theorem~\ref{thm:angle} gives block averaging. Conversely block averaging gives $\Pi=Q$,
$\Pi^2=\Pi$, and every basis chooses one label per block and is positive.
Idempotence alone makes the trace defect zero.

To quantify the converse, let $A_{ij}$ denote selection of exactly
one of $i,j$. Write $T=\nu(A_{ij})=q_i+q_j-2\nu_{ij}$ and
$M'=\nu(A_{ij}\setminus\mathcal B)$. For $0\le u\le1$,
\begin{equation}\label{eq:missing}
   -2u Q_{ij}\le u^2 T+(1-u^2)M',
       \qquad (-Q_{ij})_+^2\le M'T .
\end{equation}
Indeed, for $|S|=r-1$ put $d_S(z)=\det[z,W_S]$ in a fixed order.
Expand $\det(I+zz^\top)$ by the Cauchy--Binet formula
for $[z,W]$. The minors avoiding $z$ contribute $\det(WW^\top)=1$,
leaving $\sum_S d_S(z)^2=\|z\|^2$. Polarizing in $z$ gives $Q_{ij}=\sum_S xy$ for $x=d_S(w_i)$, $y=d_S(w_j)$.
Restrict to $S$ avoiding both labels. If $xy<0$, at least one
extension is missing. By Cramer's rule the coefficients at the
two possible new labels are $d_S(e)/x$ and $d_S(e)/y$.
They cannot both be positive. For a missing $i$ use
$-2uxy\le x^2+u^2y^2$ and interchange the roles for a missing $j$.
Summation proves the first bound. Since $2|Q_{ij}|\le T$, taking
$u=(-Q_{ij})_+/T$ gives the second when $T>0$.
Thus $\nu(\mathcal B)=1$ forces $Q\ge0$ entrywise.
\end{proof}

\stage{How the two laws constrain each other}
At an attaining pair, change the two multiplicities to $2,0$ in
\eqref{calc:geometry-G1}. Taking $2z\le 1+z^2$ for
$z=1+q_i-q_j-p_{ij}$ and reversing the change gives
$2p_{ij}\ge\nu_{ij}+|q_i-q_j|$. Consequently
\begin{equation}\label{eq:comparison-energy}
 \mathcal I(Q)+\sum_{i\ne j}x_{ij}|q_i-q_j|
 \ \le\ 2\mathbb E_p\|\mathcal E_B\|_F^2\ \le\ 4\mathcal I(Q).
\end{equation}
For the upper bound apply the covariance inequality following
\eqref{calc:geometry-G2} to each entry of
$\mathcal E_B=\sum_i(\xi_i-q_i)u_i u_i^\top$ and sum the variances.

Return to an attaining pair with $a\ge1$. Now every $q_i$ lies
in \eqref{calc:geometry-G2}. Because $\sum q_i=r$,
\[
\fittag{G10}{
 \begin{gathered}
   \Delta=H(q)-\log M_a(N)=\sum_i\delta_a(q_i),\qquad
   \delta_a(q)=q\log\frac1{aq}-(1-aq)\log b,\\
                  2D_2=\Delta-\log\Lambda\le\Delta .
 \end{gathered}
}\label{calc:geometry-G10}
\]
The function $\delta_a$ vanishes at both endpoints of the interval
and has second derivative $-1/q$. In particular $\Delta>0$ is
equivalent here to the existence of an interior marginal.

\begin{prop}[Rigidity at an attaining pair]\label{prop:rigidity}
The following conditions are equivalent,
\[
   \Delta=0\quad\Longleftrightarrow\quad D_2=0
   \quad\Longleftrightarrow\quad\mathcal I(Q)=0
   \quad\Longleftrightarrow\quad X\text{ has row space }H_{\mathcal A}\text{ with }\mathcal A\text{ balanced}.
\]
Each implies $\Lambda=1$.
\end{prop}
\begin{proof}
If $\Delta=0$, then $D_2=0$ by \eqref{calc:geometry-G9}--\eqref{calc:geometry-G10}.
If $D_2=0$, then $\mathbb E L_B(G)=0$ and $\mathbb E e^{L_B(G)}\le1$.
Since $e^t-1-t$ vanishes only at zero, continuity and full Gaussian
support give $L_B(y)=0$ for every positive basis and every $y$.
Its Hessian at one point suffices,
\[
       0=\nabla^2 L_B(0)=h''(0)\mathcal E_B,\qquad h''(0)=2/\pi-1\ne0.
\]
Here $\Phi(0)=1/2$ and $\phi'(0)=0$ in $h=\log(\phi/\Phi)$.
Use \eqref{eq:comparison-energy} and Proposition~\ref{prop:trace}.
On a block of size $d$ the diagonal is $1/d$, so
\eqref{calc:geometry-G2} forces $d\in\{a,a+1\}$.
These sizes give $\Delta=0$ and $V^2=M_a(N)$.
\end{proof}

\stage{Why optimality matters}
For example take $Q$ to be the direct sum of the circulant with
first row $(3,2,0,-1,0,2)/6$ and the $3$ by $3$ averaging matrix.
Squaring the circulant gives itself and its trace is three.
Thus $N=9$, $r=4$, $a=2$, and $Q\mathbf1=\mathbf1$.
All diagonal entries are endpoints, so $\Delta=0$, yet $Q$ has
a negative entry and $\mathcal I(Q)=8/9$. The implication to a partition uses optimality.
\section{The common comparison}\label{sec:comparison}

The chord fixes the required gain at each label. Geometry supplies
a lower bound on $D_2$ that we may redistribute without changing its sum.

\subsection{From a local inequality to the maximum}

Fix an attaining pair. For a real function $f$ on the labels put
\[
  T_i(f)=\sum_j Q_{ij}^2(f_j-f_i)=q_i[(\Pi-I)f]_i .
\]
Symmetry gives $\sum_i T_i(f)=0$. For a scale $s_0>0$ consider
a vector $C$ satisfying
\begin{equation}\label{eq:local}
 \boxed{\quad \sum_i C_i\le s_0D_2,\qquad
   C_i\ge\frac{s_0}2\delta_a(q_i)+T_i(f)
   \quad\text{for all }i.\quad}
\end{equation}
We require strict inequality at each $i$ with $\delta_a(q_i)>0$.
A single strict inequality whenever $\Delta>0$ would suffice.

\begin{lem}[Local comparison]\label{lem:comparison}
Every attaining pair with $r\ge3$ and $ar<N<(a+1)r$ admits
a scale, potential and vector as in \eqref{eq:local}, with the
stated strictness.
\end{lem}

Section~\ref{sub:estimates} gives the inputs to the lemma.
\begin{proof}[Proof of Theorem~\ref{thm:main} from Lemma~\ref{lem:comparison}]
If $\Delta>0$, summation in \eqref{eq:local} gives
\[
       \tfrac{s_0}2\Delta<\sum_i C_i\le s_0D_2
                         \le \tfrac{s_0}2\Delta ,
\]
a contradiction. The endpoints need no comparison. There
\eqref{calc:geometry-G2} and $\sum_iq_i=r$ force a constant diagonal.
This also covers $r=1$.

For $r=2$, a nonzero linear functional vanishing at $e$ has opposite
strict signs on the two members of every positive basis. Each sign
class has total leverage one by Proposition~\ref{prop:common}.
No column remains since $q_i>0$. Thus \eqref{calc:geometry-G2}
forces each class to have $a$ or $a+1$ equal entries.

Thus every attaining pair has $\Delta=0$. Proposition~\ref{prop:rigidity}
gives $\Lambda=1$ and balanced blocks. At each prescribed count
$ar\le n\le(a+1)r$ the balanced example gives
\[
 M_a(n)\le\max_{\dim H=n-r,\ H\subset\mathbf1^\perp}V(H)^2
         \le U_{n,n-r}^2\le\Lambda M_a(n)=M_a(n).
\]
Every maximizing projection is consequently an attaining pair,
so the same rigidity applies to it. The converse is \eqref{eq:product}.
\end{proof}

For fixed $C,s_0$ the best constant margin on a component of
$Q_{ij}\ne0$ is the mean of $C_i-s_0\delta_a(q_i)/2$ there.
Indeed $T$ is symmetric with
$-\sum_i f_i T_i(f)=\tfrac12\sum_{i,j}Q_{ij}^2(f_i-f_j)^2$.
Its range consists of the vectors with zero component sums, so it
can remove exactly the deviations from those means.

\subsection{Three ways to prove the local comparison}\label{sub:estimates}

\stage{A comparison on vertices}
At $a=1$ put $h_i=1-q_i$,
$A_i=h_i\log(1/(2h_i))$ with $A_i=0$ at $h_i=0$,
and $A=\sum_i A_i$. The required estimate is
\begin{equation}\label{eq:vertex-input}
 D_2\ge\Delta/2+\left(\tfrac12-\kappa/\pi\right)A,\qquad
 \kappa=0.937+50/79<1.570<\pi/2 .
\end{equation}
Take $s_0=1$, $f=0$ and
$C_i=\delta_1(q_i)/2+(1/2-\kappa/\pi)A_i$.
The gain is positive exactly when $0<h_i<1/2$.

\stage{A comparison on triples}
At $a=2$ the input is a number $\mathcal L_T$ for each unordered
triple $T$ with
\begin{equation}\label{eq:triple-input}
  3D_2\ge 3\Delta/2+\sum_{|T|=3}\mathcal L_T,\qquad \mathcal L_T\ge0 .
\end{equation}
The last inequality is strict if two correlations are nonzero
and the three directions are not all equal. Set $s_0=3$, $f=0$ and
\[
     C_i=\tfrac32\delta_2(q_i)+\tfrac13\sum_{T\ni i}\mathcal L_T .
\]
If $1/3<q_i<1/2$, then $\sum_{j\ne i}q_jx_{ij}=1-q_i>1/2$,
while each summand is at most $1/2$. Two distinct neighbors
give a triple through $i$. The three directions cannot all coincide,
since the sum of their leverages exceeds one. This gives strictness
at the required label.

\stage{A comparison on rows}
Use $m=a+1$, $t_i=1/q_i-a$ and $y_i=\sum_j x_{ij}=a+v_i$.
By \eqref{eq:chain}, $v_i=\sum_j\pi_{ij}t_j\in[0,1]$. Write
\begin{equation}\label{eq:target}
   P_a(v)=\tfrac m2[\log(1+v/a)-v\log b],\qquad
   F_i=\tfrac m2\sum_jx_{ij}\delta_a(q_j).
\end{equation}
The choice $f_i=P_a(t_i)$ gives the identities
\begin{equation}\label{eq:transport}
 \begin{aligned}
 \tfrac m2\delta_a(q_i)+T_i(f)&=q_i F_i,&
 F_i&=\sum_j\pi_{ij}P_a(t_j)\le P_a(v_i),&
 \sum_iq_iF_i&=\tfrac m2\Delta .
 \end{aligned}
\end{equation}
Indeed $q_jP_a(t_j)=m\delta_a(q_j)/2$. Under the probability
weights $\pi_{ij}$ the mean of $t_j$ is $v_i$. Since $P_a$ is
concave, Jensen's inequality gives the middle bound. Thus it
suffices to prove the following lemma.

\begin{lem}[Row bounds]\label{lem:rows}
For an attaining pair with $a\ge3$ and $r\ge2$ there are numbers $L_i$ satisfying
\begin{equation}\label{eq:ledger}
       \sum_iq_i L_i\le mD_2,\qquad L_i\ge F_i ,
\end{equation}
strictly in the second inequality when $0<v_i<1$.
\end{lem}

Take $s_0=m$ and $C_i=q_iL_i$. An interior $t_i$ makes $v_i$
interior since $\pi_{ii}=q_i>0$. The additional term used at three
has exactly the same origin, since $T_i(1/q)=q_i y_i-1$.

\begin{proof}[Proof of Lemma~\ref{lem:comparison} from the estimates]
The three choices exhaust the positive integers $a$ and verify
both inequalities and strictness in \eqref{eq:local}.
\ifdefined\Overview
The complete article proves \eqref{eq:vertex-input} on radial cones,
Lemma~\ref{lem:rows} by rounding and by finite comparisons, and
\eqref{eq:triple-input} by a signed cubic estimate.
\else
Section~\ref{sec:first} proves \eqref{eq:vertex-input}.
Sections~\ref{sec:rowsummary}--\ref{sec:finite} prove
Lemma~\ref{lem:rows}. Section~\ref{sec:triad} proves
\eqref{eq:triple-input} with the required strictness.
Section~\ref{sec:auxiliary} supplies the geometric estimates used
there. Appendix~\ref{sec:verification} describes the finite verifications.
\fi
\end{proof}

\ifdefined\Overview
\else
\subsection{A uniform bound in terms of the trace defect}\label{sub:tilt}
The trace defect also measures the cost of rounding. The next
estimate holds even without optimality. Readers following the
proof of Lemma~\ref{lem:comparison} may go directly to
Section~\ref{sec:first}.

\begin{prop}\label{prop:trace-tilt}
Let $Q$ be any rank-$r$ orthogonal projector on $\R^N$ fixing
$\mathbf1$, $N\ge1$. For \emph{any} integer $a\ge1$, let
$\Delta_a=H(q)-\log M_a(N)$ and $\lambda_a=(a+1)\log b-1$. Then
\begin{equation}\label{eq:tilt}
       \boxed{\quad \Delta_a+\frac{(\Delta_a)_+^2}{2N}
                             \le\lambda_a\,\mathcal I(Q).\quad}
\end{equation}
\end{prop}
\begin{proof}
Write $\alpha=\log b$, $\lambda=\lambda_a$ and
$\ell_a(y)=\log a+(y-a)\alpha$. The density $ae^t$ on
$[0,\alpha]$ has mass one and mean $\lambda>0$.
First we prove a scalar bound for $0\le x_j\le1$, $y=\sum_j x_j$,
\begin{equation}\label{eq:row-normalization}
         \sum_j x_j e^{-\lambda(1-x_j)}\le e^{\ell_a(y)} .
\end{equation}
Outside $(a,a+1)$ the left side is at most $y\le e^{\ell_a(y)}$
by concavity of $\log$ (the zero case is immediate).
Inside, put $y=a+v$. Convexity of $x e^{\lambda(x-1)}$ gives
a maximum with at most one fractional entry, by moving two
fractional entries to an endpoint at fixed sum. Apply Jensen's
inequality to the convex function $t\mapsto e^{(v-1)t}$ under the
density $ae^t$ above. Since its mean argument is $\lambda$, we get
\[
 a+v e^{\lambda(v-1)} \le a+v\int_0^\alpha e^{(v-1)t}ae^t\,dt
           =a e^{\alpha v}.
\]
The left side is the maximum. This proves \eqref{eq:row-normalization}.

\stage{Keeping the diagonal}
Let $R(z)=e^z-1-z$ and define
\[
 z_{ij}=\log(1/q_j)-\ell_a(y_i)-\lambda(1-x_{ij}) .
\]
Equation~\eqref{eq:row-normalization} gives
$\sum_j\pi_{ij}e^{z_{ij}}\le1$. Since $\sum_iq_i y_i=N$ by
\eqref{eq:chain}, we have $\sum_iq_i\ell_a(y_i)=\log M_a(N)$.
Consequently
\[
 \sum_iq_i z_{ii}=\Delta_a,\qquad
 \sum_{i,j}Q_{ij}^2 z_{ij}=\Delta_a-\lambda\mathcal I(Q).
\]
Subtracting the second sum from the exponential bound yields
\begin{equation}\label{eq:tilt-loss}
 \begin{aligned}
 \lambda\mathcal I(Q)-\Delta_a
 &=\sum_iq_i\left(1-\sum_j\pi_{ij}e^{z_{ij}}\right)
                  +\sum_{i,j}Q_{ij}^2 R(z_{ij})\\
 &\ge \sum_i q_i^2R(z_{ii})\ge \frac{(\Delta_a)_+^2}{2N}.
 \end{aligned}
\end{equation}
For the last step use $R(z)\ge(z_+)^2/2$. The Cauchy--Schwarz
inequality gives $(\Delta_a)_+^2\le(\sum_i q_i(z_{ii})_+)^2
\le N\sum_i q_i^2(z_{ii})_+^2$.
\end{proof}

\stage{Keeping the positive support}
For finite laws $P\ll Q$ write
$D_{\rm KL}(P\Vert Q)=\sum_{P_j>0}P_j\log(P_j/Q_j)$
for their relative entropy. Put $q_B^\times=\prod_{i\in B}q_i$, $c=\nu(\mathcal B)>0$ and
$\nu_+=\nu|_{\mathcal B}/c$. Since $\nu_B=V^2p_B^2$ on
$\mathcal B$ and $\mathbb E_p\log q_B^\times=-H(q)$,
\begin{equation}\label{eq:joint-div}
 2D_2=2\log(1/c)+2D_{\rm KL}(p\Vert\nu_+)
                  -\mathbb E_p\log(q_B^\times/\nu_B).
\end{equation}
Hadamard's determinant inequality gives
$\nu_B=\det Q_{BB}\le\prod_{i\in B}Q_{ii}=q_B^\times$.
The last term is therefore nonpositive. To retain it we change
weights on the same support.
For $x_{ij}=\rho_{ij}^2$ define
\[
 L_B=\sum_{i\in B}\sum_j q_jx_{ij}(1-x_{ij}),\qquad
 J_B=\sum_{i\ne j\in B}x_{ij}\frac{\nu_{ij}}{p_{ij}} .
\]
The pairs are ordered. The transfer behind \eqref{eq:comparison-energy}
gives $\nu_{ij}\le2p_{ij}$, so null pairs contribute zero.
By \eqref{eq:trace} both statistics have $p$-mean $\mathcal I(Q)$.
For $t\in\R$ put
\[
 f_B=\tfrac{\lambda_a}{2}[(1-t)L_B+tJ_B],\qquad
 m_B=\sqrt{\nu_B q_B^\times}\,e^{f_B},\qquad
 Z_t=\sum_{B\in\mathcal B} m_B .
\]
On this family $p_B/m_B=e^{-f_B}/(V\sqrt{q_B^\times})$. Hence
\begin{equation}\label{eq:joint-partition}
 2D_2=\lambda_a\mathcal I(Q)-2\log Z_t+
    2D_{\rm KL}\bigl(p\Vert m|_{\mathcal B}/Z_t\bigr).
\end{equation}
In particular, \eqref{eq:strategy} and \eqref{eq:tilt} give
$\log Z_t\ge\Delta^2/(4N)$ for \emph{every} $t$ at an attaining pair.

\begin{cor}[Equivalent conditions at the maximum]\label{cor:criteria}
Each assertion, quantified over all attaining pairs, is equivalent
to Theorem~\ref{thm:main}.
\begin{enumerate}
\item $\nu(\mathcal B)=1$, equivalently $\mathcal I(Q)=0$.
\item $Z_t\le1$ for some $t\in\R$.
\item $\lambda_a\mathcal I(Q)\le2D_2$.
\item The local comparison \eqref{eq:local} holds with its stated strictness.
\end{enumerate}
\end{cor}
\begin{proof}
For block averaging $L_B=J_B=0$ and $m_B=\nu_B$ on positive
bases. This proves the first implication by Proposition~\ref{prop:trace}.
Equation~\eqref{eq:joint-partition} gives the next. By
\eqref{eq:strategy} and \eqref{eq:tilt} the third forces $\Delta=0$,
so $C=f=0$ works in the fourth. The fourth yields the theorem by
summation and rigidity. Conversely the theorem gives balanced blocks
at every attaining pair, with $Q=I$ if $k=0$.
\end{proof}

\FloatBarrier
\section{The vertex estimate on radial cones}\label{sec:first}
At $a=1$, deleting a complementary column selects the radial
simplices through the corresponding projected vertex. We compare two estimates of the same second moment to prove
\eqref{eq:vertex-input}.

Fix $r\ge1$ and maximize over counts with $a=1$. In this section
$N$ denotes an attaining count and $k=N-r$. Thus
\[
 V^2=\Lambda\,2^k\ge2^k,\qquad
 h_i=\|x_i\|^2=1-q_i\in[0,1/2]
\]
by \eqref{calc:geometry-G2}. The case $k=0$ gives only zeros.
For $k>0$ write $F=B^c$. Denote the induced laws on $F$ by
$\sigma_F=p_{F^c}$ and $\mu_F=\nu_{F^c}=|\det X_F|^2$.
Both include $i$ with probability $h_i$, and
$V\sigma_F=|\det X_F|$ on the radial facets.

\stage{Two quantities on the projected vertices}
Put $v_i=x_i/\sqrt{h_i}$ when $h_i>0$ and $v_i=0$ otherwise.
With $z_{ij}=v_i^\top v_j$, we have
\[
 \sum_j h_jv_jv_j^\top=I_k,\qquad
 \sum_j h_jz_{ij}^2=1\quad(h_i>0).
\]
The mean of $\sum_{i\in F}v_i$ under $\sigma$ is
$b_*=\sum_i h_i v_i$. Define
\[
 A=\sum_{h_i>0}h_i\log\frac1{2h_i},\qquad
 S=\mathbb E_\sigma\Big\|\sum_{i\in F}v_i-b_*\Big\|^2-k .
\]
Thus $A\ge0$ measures the departure from the desired lengths.
We will compare two estimates for the same centered second moment,
\begin{equation}\label{eq:cross-squeeze}
 \frac A2+\frac12\log\Lambda\le\frac S\pi,\qquad
                S\le\left(0.937+\frac{50}{79}\right)A .
\end{equation}
Since $\tfrac12\log\Lambda=\Delta/2-D_2$, these are exactly the
bounds needed in \eqref{eq:vertex-input}.

\subsection{A translated Gaussian on the radial cones}

Let $Y_i$ be independent absolute values of standard normal
variables, independent of $F$, and put $c=\mathbb E Y_i=\sqrt{2/\pi}$.
For a radial facet $F$ the map
\[
                  y\longmapsto Z_F(y)=\sum_{i\in F}y_i v_i
\]
takes the open positive orthant onto the open cone over that facet.
The cones are disjoint by Lemma~\ref{lem:radial}, and no such $F$
contains an index with $h_i=0$. The Jacobian is
$V\sigma_F\prod_{i\in F}h_i^{-1/2}$.

Integrate the Gaussian with mean $cb_*$ and covariance $I_k$
over these cones. Dividing the transformed density by the product
of the half-normal densities contributes a factor $2^{-k}$ and
gives
\[
 2^{k/2}\ge V\,\mathbb E_{\sigma,Y}\exp\left\{
    -\frac12\sum_{i\in F}\log(2h_i)
    +\frac12\left(\sum_{i\in F}Y_i^2-\|Z_F(Y)-cb_*\|^2\right)\right\}.
\]
The diagonal squares cancel. Independence on distinct indices gives
\[
 \mathbb E_Y\left[\sum_{i\in F}Y_i^2-\|Z_F(Y)-cb_*\|^2\right]
     =c^2\left(k-\Big\|\sum_{i\in F}v_i-b_*\Big\|^2\right).
\]
The exponent is integrable since the family of facets is finite
and the half-normal variables have finite second moments.
Averaging over $F$ gives $A/2$ from the logarithms and
$-c^2S/2=-S/\pi$ from the squares. Jensen's inequality for the
exponential therefore gives $2^{k/2}\ge V\exp(A/2-S/\pi)$.
Take logarithms and use
$V^2/2^k=\Lambda$ to get the first inequality in \eqref{eq:cross-squeeze}.

\subsection{Deletion and a conditional determinant}

Fix $i$ with $h_i>0$. Write $u(F)=\sum_{j\in F}u_j$ for arbitrary
real weights. In \eqref{calc:geometry-G1} take $d_i=0$, all other
multiplicities one and $t_j=e^{-u_j/2}$. Multiplying by the
common exponential factor gives
\begin{equation}\label{eq:cross-delete}
  2\left(\mathbb E_\sigma\mathbf1_{\{i\in F\}} e^{u(F)/2}\right)^2
         \le\mathbb E_\mu\mathbf1_{\{i\in F\}} e^{u(F)} .
\end{equation}
The factor $2$ is the exact cost of changing the count.

The conditional law $\mu(\,\cdot\mid i\in F)$ is again a squared-minor
law. To see this, replace $w_i$ by zero in $W$. The sum of squared
maximal minors is now $h_i>0$, since precisely the terms with
$i\notin B$ survive. Whiten the rows and take an orthonormal
complement $J$. Complementary minors give the asserted conditional
law for $J$. Its $i$th column has squared length one. For $j\ne i$,
the squared length is
\[
 \Pr_\mu(j\in F\mid i\in F)
       =\frac{h_i h_j-P_{ij}^2}{h_i}=h_j(1-z_{ij}^2),
\]
by Proposition~\ref{prop:common} and $P=I-Q$.

Separate the certain factor $e^{u_i}$ by putting $u'_i=0$ and
$u'_j=u_j$ otherwise. Apply the Cauchy--Binet formula to $J$
with weights $e^{u'_j}$. The weighted Gram matrix is positive
definite, so we can sum $\log x\le x-1$ over its eigenvalues.
Using the squared lengths of the columns of $J$ gives
\[
 \begin{aligned}
 \log\mathbb E_\mu[e^{u(F)}\mid i\in F]
 &=u_i+\log\det(J\diag(e^{u'_j})J^\top)\\
 &\le u_i+\sum_j h_j(1-z_{ij}^2)(e^{u_j}-1).
 \end{aligned}
\]
Condition on $i\in F$, an event of probability $h_i$ under
both laws. By Jensen's inequality for $x\mapsto e^{x/2}$ the
left side of \eqref{eq:cross-delete} is at least
$2h_i^2\exp(\mathbb E_\sigma[u(F)\mid i\in F])$.
Divide by $h_i$ and take logarithms to get
\[
 \mathbb E_\sigma[u(F)\mid i\in F]\le
       -\log(2h_i)+u_i+\sum_j h_j(1-z_{ij}^2)(e^{u_j}-1).
\]
For each $i$ take $u_j=t z_{ij}$ with $t=79/50$, multiply by
$h_i$ and sum. The diagonal terms $tk$ cancel, leaving
\begin{equation}\label{eq:cross-upper}
 t(S+\|b_*\|^2)\le A+
      \sum_{i,j} h_i h_j(1-z_{ij}^2)(e^{t z_{ij}}-1).
\end{equation}

\subsection{Three polynomial inequalities}

We retain the sign of $z$ in the exponential. Put
\[
 \begin{aligned}
 P_0(x)&=60+24x+3x^2,& D(x)&=60-36x+9x^2-x^3,\\
 C(z)&=(1+z)(12.6+10.4912z-1.447912z^2),&
 K(z)&=C(z)/D(tz).
 \end{aligned}
\]
Both $P_0$ and $D$ are positive for $x\le t$. For $L(x)=\log(P_0(x)/D(x))-x$ we have
$L'(x)=3x^5/(P_0(x)D(x))$. Hence $L(x)\ge L(0)=0$. Substituting $P_0(tz)/D(tz)$ for $e^{tz}$ gives, for $|z|\le1$,
\begin{equation}\label{eq:cross-kernel}
  (1-z^2)(e^{tz}-1)\le t\{z+z^2-z^2 K(z)\}.
\end{equation}
Here $K(1)=2$ and $K\ge0$, since the quadratic factor of $C$ is
concave and positive at both ends. As
$\sum_{i,j}h_i h_j z_{ij}=\|b_*\|^2$ and
$\sum_{i,j}h_i h_j z_{ij}^2=k$, it remains to prove
\begin{equation}\label{eq:cross-remainder}
             \sum_{i,j} h_i h_j z_{ij}^2 K(z_{ij})\ge k-0.937 A .
\end{equation}

\stage{Lower bounds for the kernel}
For each row of the following array we have
$K(z)\ge\alpha-0.42\beta z^2$ on $[-1,1]$.
All decimals in this calculation are exact.
\[
 \begin{array}{c|ccc|rrrrrr}
 \ell&\alpha&\beta&\rho&\multicolumn{6}{c}{\lfloor 10^4\gamma_j\rfloor,\quad 0\le j\le5}\\ \hline
 1&0.126&1.86&0.225&14149&68100&57329&627420&172435&30812\\
 2&0.089&0.57&0.43&4653&14545&88848&257113&60586&9442\\
 3&0.03136&0.098&0.765&130&1553&98981&74452&12592&1623
 \end{array}
\]
For a direct check set $u=z+\rho$ and expand
$C(z)-(\alpha-0.42\beta z^2)D(tz)=\sum_{j=0}^5 c_j u^j$.
In the ordered list
\[
       1,\quad (u-0.1)^2,\quad u^2,\quad (1-z)u^2,\quad
                    u^4,\quad (1-z)u^4
\]
the coefficients of this polynomial are
\[
 (\gamma_j)_{j=0}^5 =
 \left(c_0+\tfrac1{20}c_1,-5c_1,c_2+5c_1+(1+\rho)c_3,
                  -c_3,c_4+(1+\rho)c_5,-c_5\right).
\]
All coefficients are positive and the six polynomials are
nonnegative on the interval. This proves all three bounds.

\subsection{Summation along a row}

The weight multiplying $K(z_{ij})$ in a fixed row is proportional
to $h_j z_{ij}^2$. To use this weight as the variable in all three
bounds, set $g(h)=0.3(0.42-h)_+$. Then
\begin{equation}\label{eq:cross-credit}
 K(z)+g(h)\ge\alpha_\ell-\beta_\ell h z^2
                  \qquad(0\le h\le1/2,\ |z|\le1).
\end{equation}
For $h\ge0.42$ the right side is at most the preceding lower bound
for $K$. For smaller $h$ multiply that bound by $h/0.42$
and use $K\ge0$ and $\alpha_\ell\le0.126$.
The added terms will cancel by symmetry.

Fix $i$ with $h=h_i>0$. Put $x=1/2-h$, $w_j=h_j z_{ij}^2$ for
$j\ne i$, and $d(x)=0.126x-1.874x^2$. We claim
\begin{equation}\label{eq:cross-row}
 \begin{aligned}
 1-2h+0.937\log(2h)+(1-h)g(h)
 &\le d(x)_+\\
 &\le\sum_{j\ne i}w_j\{K(z_{ij})+g(h_j)\}.
 \end{aligned}
\end{equation}
For the first inequality use $\log(1-2x)\le-2x-2x^2$.
When $x\le0.08$ the extra term vanishes. For $x\ge0.08$ the
resulting upper bound is $-0.012+0.252x-1.574x^2<0$.

For the second inequality let $f_\ell(w)=w(\alpha_\ell-\beta_\ell w)$.
By \eqref{eq:cross-credit}, any group of entries of total weight
$y$ contributes at least $f_\ell(y)$ for each $\ell$, since every
weight in the group is at most $y$. We use
\[
 \begin{gathered}
 0\le w_j\le1/2,\qquad \sum_{j\ne i}w_j=1/2+x,\qquad d(x)<0.00212,\\
 f_3(0.18+x)-d(x)=1.776x^2-0.12992x+0.0024696>0 .
 \end{gathered}
\]
The two strict bounds follow by completing squares. If $x\ge0.068$
then $d(x)\le0$, so suppose $0\le x<0.068$. Let $v$ be a largest
weight and $y=1/2+x-v$ the sum of the others.

\begin{enumerate}
\item For $v\le0.27$, the third bound gives at least
$\tfrac12(0.03136-0.098\cdot0.27)>0.00212$.
\item For $0.27\le v\le0.32$, use the third bound separately on
$v$ and the other entries. Since $f_3(0.32)=0$,
\[
 f_3(v)+f_3(y)-f_3(0.18+x)
           =2\cdot0.098(0.32-v)(v-0.18-x)\ge0.
\]
\item For $v\ge0.32$, discard its nonnegative contribution.
Now $x\le y\le0.18+x$. On $[0,0.033]$ the function $f_1$ increases,
so $f_1(y)\ge f_1(x)\ge d(x)$ there. On $[0.033,0.12]$ use $f_2$,
and on $[0.12,0.20]$ use $f_3$. Each is concave and exceeds $0.00212$
at both endpoints of its indicated interval. For $y\ge0.20$,
$f_3$ decreases, giving $f_3(y)\ge f_3(0.18+x)>d(x)$.
\end{enumerate}

Multiply \eqref{eq:cross-row} by $h_i$ and restore the diagonal
term using $K(1)=2$. On summing over $i$, the terms involving $g$
cancel because
\[
 \sum_i h_i(1-h_i)g(h_i)=
                \sum_{i\ne j}h_i h_j z_{ij}^2 g(h_j).
\]
This proves \eqref{eq:cross-remainder}, hence the upper bound in
\eqref{eq:cross-squeeze} by \eqref{eq:cross-upper} and
\eqref{eq:cross-kernel}.

This proves \eqref{eq:vertex-input}. In particular for $N\ge2k$
the maximizing frames have $k$ opposite pairs in mutually orthogonal
directions, of length $1/\sqrt2$, and $N-2k$ zero columns. Indeed the
balanced blocks have just these difference spaces.

\section{The row estimate and its ingredients}\label{sec:rowsummary}
For Lemma~\ref{lem:rows} the task is to bound the exact $F_i$
in \eqref{eq:target}. The label $i$ of a fixed row will be called
its \emph{pole}. We write $K_i=\sum_jx_{ij}(1-x_{ij})$.
Using $P_a(v_i)$ instead of $F_i$ is convenient for large $a$.
At three the difference matters.

\subsection{Changing the measure in the deficit}
Let $\Gamma$ be the standard normal law, and for each basis choose
a nonsingular Gaussian $\Gamma_B$. Changing density in the inner
expectation in \eqref{calc:geometry-G9} gives
\begin{equation}\label{eq:changeGaussian}
 D_2\ge\mathbb E_p\left[
    \mathbb E_{\Gamma_B} L_B-\mathbb E_\Gamma L_B
             - D_{\rm KL}(\Gamma_B\Vert\Gamma)\right].
\end{equation}
Here $D_{\rm KL}(P\Vert Q)=\int\log(dP/dQ)\,dP$.
We will also use the same change of measure for finite laws.
If $P\ll Q$ and $f$ is integrable under $P$, restricting the integral
to $\{dP/dQ>0\}$ and applying Jensen's inequality for $\log$ gives
\[
 \log\mathbb E_Q e^f\ge
 \log\mathbb E_P\!\left[\frac{e^f}{dP/dQ}\right]
        \ge\mathbb E_P f-D_{\rm KL}(P\Vert Q).
\]
For \eqref{eq:changeGaussian} take $P=\Gamma_B$, $Q=\Gamma$
and $f=L_B$ separately for each basis.
The bound $|h(x)|=O(1+x^2)$ proved below using
\eqref{eq:tail-mixture} ensures integrability under every
$\Gamma_B$ as well. For mean $\mu$
and covariance $\Sigma$ the subtracted term is
\[
                 \tfrac12\left(\|\mu\|^2+
                         \tr(\Sigma-I-\log\Sigma)\right).
\]
This separates the cost of moving the mean from that of changing
the covariance. Appendices~\ref{sec:translation}, \ref{sec:score3}
and \ref{sec:cubic} exploit these two choices.

\subsection{The two quadratic quantities}
Write
\[
 A=\sum_{j\in B}u_j u_j^\top,\quad E=A-I,\quad
 S_i=u_i^\top A u_i,\qquad
 s_i=\sum_j\rho_{ij}(\xi_j-q_j).
\]
Then $0\preceq A\preceq mI$, $\mathbb E A=I$ and
\[
 \mathbb E\tr E^2=\sum_{i\ne j}p_{ij}x_{ij},\qquad
 \sum_i q_i s_i^2=\left\|\sum_i(\xi_i-q_i)u_i\right\|^2 .
\]
The first identity uses the selected Gram matrix, whose diagonal is
one. The second retains the signs of the inner products.
The first choice in \eqref{eq:changeGaussian} is therefore
\[
   \Sigma=(I+0.38E)^{-1},\qquad
   \mu=-\gamma\sum_i(\xi_i-q_i)u_i .
\]
As $E$ has spectrum in $[-1,a]$, this matrix is positive definite.
For $5\le a\le6$ we bound the variances away from zero by truncation.
At $a=3$ we also vary the threshold distributions. In both cases
we still average over the same positive bases.

For later use put $\rho=0.276$, $\psi_\rho(t)=t^2/(1+\rho t)$.
Define the basic row terms
\[
 D_i=\frac{d}{q_i}\sum_{j\ne i}x_{ij}p_{ij},\qquad
 Z_i=mg\,\mathbb E\left[\left(1-\frac{\xi_i}{mq_i}\right)
                             u_i^\top\psi_\rho(E)u_i\right].
\]
Here $d,g>0$ depend on $a$. In $Z_i$ the prefactor is nonnegative
by \eqref{calc:geometry-G2}. The spectral measure of $E$ at $u_i$ has mean $S_i-1$.
Since $\psi_\rho''(t)=2/(1+\rho t)^3>0$ on the spectrum,
Jensen's inequality gives
$u_i^\top\psi_\rho(E)u_i\ge\psi_\rho(S_i-1)$.
Thus $Z_i$ detects a departure of the selected sum $S_i$ from one,
even if the pole is absent.

\stage{A lower bound in terms of fractional entries}
The transfer between two labels admits a useful refinement.
Write $q=q_i$, $y=a+v_i$, $z=K_i/y\in[0,1]$. For $d>0$ and
$0\le\eta\le d(1-q)/2$,
\begin{equation}\label{eq:K}
 D_i+\eta(y-1/q)\ge\frac{d K_i}{2y}.
\end{equation}
Usually we take $\eta=0$. The freedom to change $\eta$ will
account for the extra term at three.

Indeed put $w=qz+2\eta/d\in[0,1]$. The two replacements of
Section~\ref{sub:geometry-3} give, for $j\ne i$,
\[
  2p_{ij}\ge qq_j(1-x_{ij})+|q_j-q|
  \ge q^2(1-x_{ij})+w(q_j-q)
\]
since $|w-q(1-x_{ij})|\le1$. Multiply by $x_{ij}$ and sum.
The omitted diagonal term on the right vanishes. By isotropy
the sum on the right is $q^2K_i+w(1-qy)=qz+(2\eta/d)(1-qy)$,
which proves \eqref{eq:K}.
The estimate $K_i\ge v_i(1-v_i)$ follows by maximizing the sum
of squares on a cube at fixed sum. This estimate alone loses too much
when one entry is fractional and the others are near zero or one.

\subsection{Choice of the bounds}\label{sec:choice}
There are three choices of $L_i$. They differ in how much
information about a selected basis is needed.

\stage{Four through six}
For $a=4$ use Appendix~\ref{sec:translation}. For $5\le a\le6$
use its extension in Appendix~\ref{sec:wide}. In all these cases
$L_i$ is the sum of $D_i$, the signed term $B_i$ of
Appendix~\ref{sec:translation}, and the following division of the
spectral term,
\[
        (1-\chi)Z_i+
        \frac{\chi g(a+1/\rho)}{q_i}\mathbb E R_i^{\rm gain}.
\]
Here $\chi=1261007895663739/4503599627370496$ is the binary64
value of $0.28$. The identity in Appendix~\ref{sec:estimators}
preserves the sum with weights $q_i$.

\stage{Seven and above}
At $a\ge7$ we change the variance without translating the Gaussian.
Section~\ref{sec:large} gives the resulting $L_i$ explicitly. It
uses the row probabilities, \eqref{eq:transport} and the definition
of $A$ from this section.

\stage{Three}
At $a=3$ take the larger of the two row estimates in
Appendix~\ref{sec:score3}, adding $0.014[(3+v_i)q_i-1]/q_i$.
The extra terms sum to zero with weights $q_i$ by isotropy.
The two threshold parameters are chosen separately at each label
before drawing the basis. The simultaneous estimate in that appendix
therefore proves the first part of \eqref{eq:ledger} also at $a=3$.

The remaining task is to compare $L_i$ with $F_i$.
Section~\ref{sec:large} proves the stronger $L_i>P_a(v_i)$ in the
interior for $a\ge7$. Section~\ref{sec:finite} returns to the exact
comparison at three through six.

\section{Rounding and the error of a selected sum}\label{sec:large}

In a balanced configuration a basis selects one member of each block.
Round the entries of a row to zeros and ones and count the selected
ones. A discrepancy in this count forces a deviation of the selected
sum from one unless rounding errors compensate for it. Even when
the count is exactly one, we can estimate the loss in terms of the
squares of the individual errors. We keep part of this contribution before
using the count. This is what allows the two estimates to be
combined without counting a deviation twice.

We first give a uniform estimate for $a\ge11$. For $a=10$ and $a=9$
we also keep the direction of the discrepancy. At nine, the
three-label estimate of Section~\ref{sub:geometry-3} controls the
cross terms of errors with this sign. At eight we use a change
that leaves just one of several labels and retain the Gram
matrix in the bound on the cross terms. At seven we compare
two overlapping sets of labels and keep a signed inner product
on the event of a single large selection.

\begin{prop}\label{prop:rounded}
Put $m=a+1$ and $c=0.88+0.363(a+0.44)$. At every attaining pair with
$a\ge11$ and $ar<N<(a+1)r$,
\begin{equation}\label{eq:direct}
    2a(a+0.6)\Delta\le \frac{10000}{1529}\,c(m+3.5)D_2 .
\end{equation}
Consequently $\Delta\le0$ at every attaining pair with $a\ge11$.
\end{prop}

Indeed $2D_2\le\Delta$ by \eqref{calc:geometry-G10}. The strict
margin already holds at the first quotient. For $z=a-11$,
\[
 4\cdot0.1529\,a(a+0.6)-c(m+3.5)
     =0.033+3.16294z+0.2486z^2 .
\]
At the two endpoints the leverage bounds and $\sum_iq_i=r$
force constant leverages. It remains to prove \eqref{eq:direct}.
All decimals in this section are exact.

\subsection{The cost of a fractional row length}\label{sub:rounded}
The logarithmic gap in \eqref{eq:transport} has a useful
factorization. For $0\le v\le1$, differentiate
$\log(a+tv)-v\log(a+t)$ and integrate from zero to one. This gives
\[
 \log(a+v)-(1-v)\log a-v\log(a+1)
   =v(1-v)\int_0^1\frac{t\,dt}{(a+tv)(a+t)}.
\]
For $0\le x\le1$ the chord bound is
$1/(a+x)\le(1-x/m)/a$. Apply it to \emph{both} factors. The
integral is at most $H(v)/a^2$, where
\[
 H(v)=\tfrac12-\frac{1+v}{3m}+\frac{v}{4m^2}.
\]
For $a\ge3$, $H(v)\le H(0)$ and $(a+v)H(v)\le mH(1)$.
For the latter, put $h=1/(3m)-1/(4m^2)$ and use
$H(v)=H(1)+h(1-v)$ with $mh\le H(1)$. Since
$2(a+0.6)H(0)\le a$ and $2(a+0.6)mH(1)\le a(a+0.4)$, we have
\begin{equation}\label{eq:direct-price}
 2a(a+0.6)\frac{2P_a(v)}{m}
      \le v(1-v)\min\left\{1,\frac{a+0.4}{a+v}\right\}.
\end{equation}
The first bound will be applied to a spectral loss. The second
will cancel the row length in \eqref{eq:K}.

\subsection{A Gaussian estimate in the variance variable}

Put
\[
   \Psi(\lambda)=\frac{(\lambda-1)^2}{\lambda+3.5},
   \qquad \tau(\lambda)=\frac{3}{\lambda+2}
   \qquad(\lambda\ge0).
\]
The covariance $\tau(A)$ in \eqref{eq:changeGaussian} will give
\begin{equation}\label{eq:direct-trace}
               \mathbb E_p\tr\Psi(A)\le\frac{10000}{1529}D_2 .
\end{equation}

Write $S(x)=\Phi(-x)$ and $\ell(x)=h(-x)=\log(\phi(x)/S(x))$.
To study $\ell(x)+\ell(-x)$ define, for $z\ge0$,
\[
 w_z(t)=\frac{e^{-zt^2/2}}{1+t^2},\qquad
 M_j(z)=\int_0^1t^jw_z(t)\,dt,\qquad R(z)=\frac{M_2(z)}{M_0(z)}.
\]
The key identity is
\begin{equation}\label{eq:tail-mixture}
        \pi S(x)S(-x)=e^{-x^2/2}M_0(x^2).
\end{equation}
At zero both sides equal $\pi/4$. Differentiation under the integral
is valid on every compact $z$-interval and gives $M_j'=-M_{j+2}/2$.
The derivative on the right is
$-xe^{-x^2/2}(M_0+M_2)(x^2)$. Integrating $\phi$ from $0$ to $x$
gives $x\phi(0)(M_0+M_2)(x^2)=1/2-S(x)$, so this is also the
derivative on the left.

Under the density $w_z/M_0(z)$ on $[0,1]$ we have
\[
 -2R'(z)=\operatorname{Var}(t^2)=M_4(z)/M_0(z)-R(z)^2 .
\]
Because $w_z$ decreases, integration by parts gives
$\int_0^1F'w_z\ge0$ for $F(t)=t^3(1-t^2)$. Hence
$M_4\le3M_2/5$ and $0\le-2R'\le3R/5-R^2\le9/100$.

We also need the decay bound $R(z)\le1/(3.65+0.51z)$. Put
$B(z)=e^{z/2}[M_0(z)-(3.65+0.51z)M_2(z)]$. Differentiating
and subtracting the integral of the derivative of
$0.51t(1-t^2)w_z(t)$ gives
\[
\begin{aligned}
 2e^{-z/2}B'(z)
 &=M_0-(5.67+0.51z)M_2+(3.65+0.51z)M_4\\
 &=\int_0^1\frac{(1-t^2)(0.49-2.14t^2-3.65t^4)}{1+t^2}
          w_z(t)\,dt .
\end{aligned}
\]
At zero, $M_0=\pi/4$, $M_2=1-\pi/4$ and $M_4=\pi/4-2/3$.
Thus $B(0),B'(0)>0$ using $\pi>3.1415$. The integrand at
zero changes sign once, from positive to negative, say at $t_0$.
Multiplication by $e^{-zt^2/2}$ therefore leaves the integral
at least $e^{-zt_0^2/2}$ times its value at zero. This proves
$B'\ge0$ and hence the decay bound.

Up to an additive constant the average of $\ell(x)$ and $\ell(-x)$
is $G(x^2)$, where by \eqref{eq:tail-mixture}
\[
 G(z)=-z/4-\tfrac12\log M_0(z),\quad
 G'(z)=(R(z)-1)/4,\quad -9/800\le G''(z)\le0 .
\]
For a standard normal $Z$, write $u=Z^2$ and
$\alpha=-\mathbb E[uG'(u)]$. We claim $\alpha\ge0.1992$.
Put $b=3.65+0.51u$ and $h=0.223-0.0105u$. The decay bound and
$1/b\ge 2h-bh^2$ give
\[
 -uG'(u)\ge\frac u4\left(1-\frac1{3.65}
                 +\frac{0.51u}{3.65}(2h-bh^2)\right).
\]
By Gaussian integration by parts the first five moments of $u$
are $1,3,15,105,945$. The expectation on the right is therefore
$727502203/3650000000>0.1992$.

For $s\ge0$ write $D(s)=\mathbb E[\ell(sZ)-\ell(Z)]$.
These expectations exist. Indeed $\ell(x)\ge\log\phi(x)$, and the
bound on the sum of opposite values gives a quadratic upper bound.
By symmetry $D(s)=\mathbb E[G(s^2Z^2)-G(Z^2)]$.
Taylor's theorem bounds the remainder after the linear term
between $-9(s^2-1)^2Z^4/1600$ and zero. Since
$\mathbb E Z^4=3$, we obtain
\[
 -\alpha(s^2-1)-\tfrac{27}{1600}(s^2-1)^2
                 \le D(s)\le -\alpha(s^2-1).
\]

Fix a basis of positive mass and take $\Gamma_B$ centered with
covariance $\tau(A)$. For a unit vector $u$, the new variance
$s^2=u^\top\tau(A)u$ is a weighted average of the eigenvalues of
$\tau(A)$. Thus $(s^2-1)^2\le u^\top(\tau(A)-I)^2u$.
Use the lower bound on $D$ for the selected terms in
\eqref{eq:threshold}, the upper bound for the subtracted terms,
and $\sum_i q_i u_i u_i^\top=I$. The change of measure, including
its cost, gives at least the following contribution per eigenvalue
$\lambda$ of $A$, with $t=1-\tau(\lambda)=(\lambda-1)/(\lambda+2)$,
\[
 0.1992(\lambda-1)t-\frac{27}{1600}\lambda t^2
               +\frac{t+\log(1-t)}{2}
       \ \ge\ 0.1529\Psi(\lambda).
\]
Here $(\lambda-1)t\ge0$ allows us to use the lower bound on
$\alpha$. The difference vanishes at one. Its derivative is
\[
 \frac{(\lambda-1)P(\lambda)}
      {160000(\lambda+2)^3(\lambda+3.5)^2},
 \qquad
 \begin{aligned}
 P(4+x)={}&21762+39627x\\
 &+x^2(205977+61240x+4708x^2).
 \end{aligned}
\]
For $x\ge0$ positivity is immediate. On $[-4,0]$ the bracket is
at least $35000$, and $21762+39627x+35000x^2$ has negative
discriminant. Summing and averaging proves \eqref{eq:direct-trace}.

\subsection{Rounding and the diagonal of the pair sum}\label{sub:diagonal}
In the proof of Proposition~\ref{prop:rounded} assume $a\ge11$.
For distinct $j,l$ write $p_{jl}$ and $\nu_{jl}$ for their joint
inclusion probabilities. First observe that
\begin{equation}\label{eq:direct-pair}
  q_jq_l(1-x_{jl})=\nu_{jl}\le 2p_{jl},\qquad mp_{jl}\le \rho:=0.1371 .
\end{equation}
Take unit scales in \eqref{calc:geometry-G1} and use the
arithmetic--geometric mean inequality. Twice the $p$-moment is at
most the $\nu$-moment plus the growth factor. The two transfers
$(2,0)$ and $(0,2)$ give $2p_{jl}\ge\nu_{jl}+|q_j-q_l|$.
For duplication $(2,2)$ and deletion $(0,0)$, respectively, we get
\[
   2p_{jl}-\nu_{jl}\le b^{\pm2}-1\mp(q_j+q_l),\qquad b=1+1/a .
\]
For $a\ge12$, add the two inequalities to cancel the marginal
terms. Using $\nu_{jl}\le1/a^2$ gives
\[
 mp_{jl}\le\frac m4\left((b-b^{-1})^2+\frac{2}{a^2}\right)
           =\frac{(2a+1)^2+2m^2}{4a^2m}\le\rho .
\]
The last inequality follows on expanding at $a=12$.

At $a=11$ keep $s=q_j+q_l$. For $l_0=1/12$ and $h_0=1/11$,
$2\nu_{jl}\le q_j^2+q_l^2\le(h_0+l_0)s-2h_0l_0$, by the
leverage interval. Consequently
\[
 4p_{jl}\le(h_0+l_0)s-2h_0l_0+
       2\min\{b^2-1-s,b^{-2}-1+s\}.
\]
The right side is largest at $s=(b^2-b^{-2})/2$. This gives
$mp_{jl}\le210145/1533312<\rho$.

We use the following loss at a pole $i$,
\begin{equation}\label{eq:direct-count}
 C_i(B)=C(S_i),\qquad C(y)=\min\{5.03\Psi(y),\,0.88|y-1|\}.
\end{equation}
The linear term controls selected poles in the final summation.
Our goal for one row is
\begin{equation}\label{eq:direct-row}
         v_i(1-v_i)\le m\mathbb E_p C_i+0.1815 K_i .
\end{equation}

Fix the row and abbreviate $x_j=x_{ij}$, $y=\sum_jx_j=a+v_i$,
$S=S_i=\sum_{j\in B}x_j$, $K=K_i$, $g=v_i(1-v_i)$ and
$L=m\mathbb E_p C(S)$. Round at one half and choose a single sign
$\epsilon\in\{-1,1\}$ before drawing $B$,
\[
 b_j=\Id_{\{x_j>1/2\}},\quad n=\sum_j b_j,\quad
 t=\epsilon(n-y)=|n-y|,\qquad f_j=\epsilon(b_j-x_j).
\]
Keep both the absolute and the positive errors. Write
\[
 \begin{aligned}
 u_j'&=|f_j|,& u&=\sum_j u_j', & D&=\sum_j f_j^2,\\
 e_j&=[f_j]_+,& d&=\sum_j e_j=(u+t)/2, & D_+&=\sum_j e_j^2 .
 \end{aligned}
\]
Thus $0\le t\le u$, $D_+\le D\le u/2$ and $K=u-D$.
The last identity follows from $x_j(1-x_j)=|f_j|-f_j^2$.
For any $s\ge0$,
\begin{equation}\label{eq:round-price}
 g\le st+(1-s)^2/4,\qquad
 g\le t(1-t)\quad\text{if }t\le1.
\end{equation}
Indeed $t$ is at least the distance to the nearer endpoint of
$[a,a+1]$. At that distance $x$ the value $x(1-x)$ is $g$.
Use the tangent of slope $s$ and then $x\le t$.
If $t\le1$ and $0<v_i<1$, $n$ must be one of the two endpoints.
At $v_i=0,1$ the second bound follows from $g=0$.

For a nonnegative list $w$ denote its ordered pair sum by
$P_B(w)=\sum_{j,l\in B,\ j\ne l}w_jw_l$.
By \eqref{eq:direct-pair},
\begin{equation}\label{eq:round-pairs}
 m\mathbb E_p P_B(w)\le \rho\left[\Big(\sum_j w_j\Big)^2-\sum_j w_j^2\right].
\end{equation}

\stage{The diagonal estimate}
Let $U=\sum_{j\in B}u_j'$, $D_B=\sum_{j\in B}f_j^2$ and
$P=P_B(u')=U^2-D_B$. We claim
\[
     D_B-P\le\min\{1/4,(S-1)^2\}.
\]
The first bound is $2D_B-U^2\le U-U^2$. For the second, if
$\sum_{j\in B}b_j=1$, expand $(\sum_{j\in B} f_j)^2$ and
bound each cross term below by the negative of its absolute value.
Otherwise $|S-1|\ge1-U$. When $U\ge1$ the first calculation
already gives $D_B-P\le0$. For $U\le1$ use $U\le1/2+P$.
Indeed the first two inclusion--exclusion terms for independent
events of probabilities $2u_j'$ give $2U-2P\le1$. Hence
$(1-U)^2\ge U^2-2P=D_B-P$.

For $z=|S-1|$, both $5.03z^2/(z+4.5)$ and $0.88z$ dominate
$1.006\min(1/4,z^2)$, by splitting at $z=1/2$. Consequently
$C(S)\ge1.006(D_B-P)$. Taking expectations, using $mq_j\ge1$
for the diagonal and \eqref{eq:round-pairs} for the other terms, gives
\begin{equation}\label{eq:round-diagonal}
                  L\ge1.006Z,\qquad Z=(1+\rho)D-\rho u^2.
\end{equation}

\stage{A joint estimate for the count and the squared errors}
Put
\[
 T=\epsilon\Big(\sum_{j\in B}b_j-1\Big),\qquad E_B=\sum_{j\in B}e_j,
 \qquad \theta=(23t-u)/22 .
\]
Then $T\le |S-1|+E_B$. Since $\mathbb E_p S=1$ by isotropy and
$1\le mq_j\le12/11$, the two signs of $f_j$ give
\[
       m\mathbb E_p T=\sum_j mq_j f_j
          \ge d-\tfrac{12}{11}(u-d)=\theta .
\]
The table specifies seven lower bounds. The interval and the last two
columns will be used when we eliminate $D$.
\[
\begin{array}{@{}c@{\quad}rr@{\quad}rr@{\quad}rr@{\quad}r@{}}
\toprule
 {}[l,h] & A_0 & b & c_0 & j & w & s & \mu\\
\midrule
 {}[0.15,0.29]    & 0.88 & 1.366 & 0.744  & 3.45 & 1.006 & 0   & 0.0004\\
 {}[0.29,0.5]     & 0.852 & 1.262 & 0.662 & 2.1  & 1    & 0    & 0.0008\\
 {}[0.5,0.85]     & 0.787 & 1.081 & 0.562 & 1.3  & 0.61  & 0.1   & 0.0024\\
 {}[0.85,1.2]    & 0.655 & 0.819  & 0.431 & 0.75  & 0.48  & 0.1   & 0.0027\\
 {}[1.2,1.42]   & 0.516 & 0.603  & 0.334 & 0.5   & 0.44  & 0.1   & 0.0014\\
 {}[1.42,1.51]  & 0.4875& 0.5626 & 0.3173& 0.465 & 0.31  & 0.06  & 0.0005\\
 {}[1.51,1.75]  & 0.474 & 0.545  & 0.308 & 0.45  & 0    & 0.1   & 0.0011\\
\bottomrule
\end{array}
\]
Each row has $0\le A_0\le0.88$, $A_0\le b<5.03$ and
$(3.5b+A_0)^2\le18(5.03-b)(b-A_0)$. Thus
\begin{equation}\label{eq:round-support}
                       C(S)\ge A_0T-bE_B .
\end{equation}
For $T\le0$ this follows from nonnegativity. Otherwise $T\ge1$
by integrality. The right side is at most $A_0z$ and at most
$bz-(b-A_0)$, where $z=|S-1|$. The discriminant inequality
bounds the latter by $5.03z^2/(z+4.5)$.

To use the diagonal estimate and the count together, set aside
part of the loss \emph{on each basis}. For $0\le w\le1.006$ put
\[
 R_B=C(S)-w(D_B-P).
\]
Then $R_B\ge0$ and $m\mathbb E_p R_B\le L-wZ$. When $T\ge1$
we have $D_B\le D T$ and $P\ge P_B(e)$. Consequently
\[
 R_B\ge(A_0-wD)T-bE_B+wP_B(e).
\]
The last term recovers part of the cost of bounding $E_B^2$.

First, take the first support, $w=0.184$ and $E_B\le d$.
For $\theta\ge0$ this gives
\begin{equation}\label{eq:round-small}
 L\ge(0.88-1.366d-0.184D)\theta+0.184Z .
\end{equation}
If the coefficient of $\theta$ is negative, $R_B\ge0$ suffices.
Otherwise $R_B$ dominates that coefficient times $T$ for either
sign of $T$.

Next use the indicated $w$ in each row. We have $w\le j$ and
$b^2\le4j(A_0-c_0)$, hence
\[
 bE_B\le A_0-c_0+jE_B^2,\qquad E_B^2\le D_++P_B(e).
\]
For $T\ge1$ we obtain
$R_B\ge(c_0-wD-jD_+)T-(j-w)P_B(e)$. If the coefficient
of $T$ is nonnegative, the same bound holds for $T\le0$.
Taking expectations gives
\[
 L-wZ\ge(c_0-wD-jD_+)\theta-(j-w)\rho(d^2-D_+).
\]
For a negative coefficient and $\theta\ge0$ the right side is
nonpositive, so the inequality still holds. When $\theta\ge\rho$
the coefficient of $D_+$ is nonpositive. Replace $D_+$ by $D$ to get
\begin{equation}\label{eq:round-tests}
 L\ge(c_0-(j+w)D)\theta-(j-w)\rho(d^2-D)+wZ .
\end{equation}

\subsection{Eliminating the sum of squares}\label{sub:window}
Put $\kappa=0.1815$. Suppose, contrary to \eqref{eq:direct-row},
that $L+\kappa(u-D)<g$. Since $\kappa u/2<g\le\min(t,1/4)$,
we have $u<3$ and $0\le\theta\le t\le u$.
Combine \eqref{eq:round-diagonal} with $L\ge0$, giving the former
weight $\kappa/[1.006(1+\rho)]$. This eliminates $D$ and gives
\[
             \kappa(u-0.121u^2)<g\le1/4 .
\]
The left side exceeds $1/4$ on $[1.75,3]$ by concavity.
Thus $u<1.75$. On any interval $l\le u\le h$, use
$u^2\le(l+h)u-lh$ in \eqref{eq:round-diagonal}. For $s\ge0$,
\eqref{eq:round-price} now gives
\[
 0\le D\le D_s(l,h):=
 \frac{st+(1-s)^2/4-\kappa u+0.1379226((l+h)u-lh)}{0.9624226}.
\]

\stage{Small count discrepancy}
For $\theta\le0.15$ we have $u\le1.32$. Indeed on $[1.32,1.75]$
a check at both endpoints and concavity give
\[
   \kappa(u-0.121u^2)>\frac{22\cdot0.15+u}{46}+\frac1{16}
                \ge t/2+1/16\ge g .
\]
In this case $t\le1$. The coefficient $0.184(1+\rho-\theta)-\kappa$
of $D$ from \eqref{eq:round-small} is nonnegative. We would have
\[
 (0.88-1.366d)\theta-0.184\rho u^2+\kappa u-t(1-t)<0 .
\]
For fixed $\theta$ substitute $t=(22\theta+u)/23$. The left side
is concave in $u\in[\theta,1.32]$. At $u=\theta$ it equals
$\theta(0.0615-0.3912264\theta)\ge0$. At $u=1.32$ it decreases on
$[0,0.15]$ and exceeds $0.011$ at $0.15$, a contradiction.

\stage{The seven intervals}
Suppose $\theta\ge0.15$ and $t\le1$. By \eqref{eq:round-tests}
we would have $Q<0$, where
\[
\begin{aligned}
 Q={}&c_0\theta-\rho(j-w)d^2-w\rho u^2+\kappa u-t(1-t)\\
    &+\big[w(1-\theta)-j(\theta-\rho)-\kappa\big]D .
\end{aligned}
\]
In the first interval the bracket is positive since $\theta\le0.29$,
so use $D=0$. In all other intervals check both $D=0$ and
$D=D_s(l,h)$. The choices cover every $D$ by affinity.

For clarity, the last column of the table gives lower bounds
that can be verified with rational operations alone. After each
substitution write $Q=A t^2+B(u)t+C(u)$. Here $A>0$ and
$F(u)=C(u)-B(u)^2/(4A)$ is a concave quadratic. The two values
$F(l),F(h)$ both exceed the listed $\mu$. One direct way to
reproduce the test is to take $C=Q(0,u)$,
$B=(Q(1,u)-Q(-1,u))/2$ and $A=Q(1,u)-B-C$.
For example, on the first interval $A=0.9162319$ and
$F(0.15)>0.000475$, $F(0.29)>0.00417$. Thus $Q>0$ throughout.

\stage{Discrepancy at least one}
Finally let $1\le t\le u\le1.75$. Use the last support in
\eqref{eq:round-tests} with $w=0$ and $D\le D_0(1,1.75)$.
The resulting lower bound on $L+\kappa(u-D)$ is
\[
 0.308\theta-0.45\big[(\theta-\rho)D_0(1,1.75)+\rho d^2\big]
       +\kappa\big[u-D_0(1,1.75)\big].
\]
It is concave in $t$ for fixed $u$, and concave in $u$ along
each of $t=1$ and $t=u$. Its three vertex values exceed $0.29$,
contradicting $g\le1/4$. This proves \eqref{eq:direct-row}.

\subsection{Summing over the poles}
Fix $B$. Write $J_B=\tr((A-I)^2)$ and $R_i=u_i^\top\Psi(A)u_i$.
The selected Gram matrix has diagonal one, so
\[
 J_B=\sum_{i\in B}(S_i-1)
     =\sum_{\substack{i,j\in B\\i\ne j}}x_{ij}.
\]
Write $T_i=\sum_{j\ne i}p_{ij}x_{ij}$, so
$\sum_iT_i=\mathbb E_p J_B$. Combining \eqref{eq:direct-price}
with \eqref{eq:direct-row} and $q_i K_i\le2(a+v_i)T_i$
from \eqref{eq:K}, we obtain
\[
  2a(a+0.6)\frac{2q_i P_a(v_i)}{m}
    \le mq_i\mathbb E_p C_i+0.363(a+0.4)T_i .
\]
We may enlarge $0.4$ to $0.44$. This makes $c\ge5.03272>5.03$.

Since $\Psi(s)=s-5.5+20.25/(s+3.5)$ is convex on $[0,\infty)$,
$\Psi(S_i)\le R_i$ by the spectral theorem. Thus $C_i\le cR_i$
at every pole. For $i\in B$ we also have $S_i\ge1$ and
$C_i\le0.88(S_i-1)$. Splitting $m q_i$ into
$\xi_i=\Id_{\{i\in B\}}$ and the nonnegative remainder yields
\[
 \begin{aligned}
 m\sum_i q_i C_i
   &\le c\sum_i(mq_i-\xi_i)R_i+0.88J_B\\
   &= c\,\tr\big((mI-A)\Psi(A)\big)+0.88J_B\\
   &= c(m+3.5)\tr\Psi(A)-0.363(a+0.44)J_B .
 \end{aligned}
\]
In the last line we used $(A+3.5I)\Psi(A)=(A-I)^2$.
After averaging, the negative term cancels the entire pair
contribution. Equations \eqref{eq:transport} and
\eqref{eq:direct-trace} now give
\[
 2a(a+0.6)\Delta
  \le c(m+3.5)\mathbb E_p\tr\Psi(A)
  \le\tfrac{10000}{1529}c(m+3.5)D_2 .
\]
This proves Proposition~\ref{prop:rounded}. In Lemma~\ref{lem:rows}
we can therefore take
\[
 L_i=\frac{0.1529m}{c(m+3.5)}
       \left(m\mathbb E_p C_i+0.363(a+0.44)T_i/q_i\right).
\]
Then $\sum_i q_i L_i\le m D_2$. The strict coefficient comparison
in Proposition~\ref{prop:rounded} gives $L_i>P_a(v_i)\ge F_i$ whenever
$0<v_i<1$. At the endpoints nonnegativity suffices.
\hfill$\square$

\subsection{One allocation for signed tests and counts}\label{sub:common}
For $7\le a\le10$, separate the cases in which the pole is
present and absent. If $S_i<1$, the pole is necessarily absent.
The full spectral estimate is then available, even when a smaller
linear bound is needed on the other side.

\stage{A spectral estimate on a finite interval}
Suppose $2\le a\le10$. Set
\[
 \Phi_*(x)=\frac{(x-1)^2}{x+2.5},\qquad
 R_i^*=u_i^\top\Phi_*(A)u_i,\qquad J_B=\tr((A-I)^2) .
\]
We claim
\begin{equation}\label{eq:short-spectrum}
 \mathbb E_p\!\left[0.68 J_B+52.11\,\tr\Phi_*(A)\right]\le424D_2 .
\end{equation}
To see why the extra trace term is useful, note that $J_B$ is
exactly the cost of the pairs selected together. The bounded
interval $0\le x\le m\le11$ allows a positive coefficient of
$(x-1)^2$ in addition to the rational term.

In the variance calculation of Section~\ref{sec:large} use
$\tau(x)=2.75/(x+1.75)$ and $z=1-\tau(x)$. The desired scalar inequality is
\[
 F(x):=424\left[0.1992(x-1)z-\frac{27}{1600}xz^2+
       \frac{z+\log(1-z)}2\right]-0.68(x-1)^2-52.11\Phi_*(x)\ge0 .
\]
Here $F(1)=0$ and $F(11)=7072486/21675-212\log(51/11)>0$.
For the latter use $w=20/31$ and the bound
$\tfrac12\log(51/11)\le\sum_{j=0}^6 w^{2j+1}/(2j+1)+w^{15}/(1-w^2)$.
The derivative is $(x-1)P(x)/[625(2x+5)^2(4x+7)^3]$. With $h=x-2$,
\[
 \begin{aligned}
 P(x)&=2760480+5459373h\\
     &\quad+h^2(25742220+8064664h-375072h^2-217600h^3).
 \end{aligned}
\]
On $[-2,0]$ the bracket is at least $8000000$, which gives a
positive quadratic. On $[0,6]$ replace $h^3$ by $36h$ and
$h^2$ by $6h$ in its negative terms. The result is positive.
For $x\ge8$ the polynomial decreases, since all nonconstant
coefficients in powers of $x-8$ are negative. Thus on $[1,11]$
the minimum of $F$ occurs at an endpoint, and on $[0,1]$ it
occurs at one. This proves \eqref{eq:short-spectrum}.

\stage{What one pole can test}
The spectral term retains the signs in the projection geometry.
Completing the square, for every vector $z$ in the complement,
\begin{equation}\label{eq:signed-res}
 R_i^*\ge 2\langle(A-I)u_i,z\rangle-\langle(A+2.5I)z,z\rangle .
\end{equation}
In particular the first term uses
$\sum_{j\in B}\rho_{ij}\langle u_j,z\rangle$.
Equality holds at $z=(A+2.5I)^{-1}(A-I)u_i$.
Restricting $z$ to the span of $u_i$ gives $R_i^*\ge\Phi_*(S_i)$.

For any $C\ge0$ with $C(m+2.5)\le52.11$, allocate
\begin{equation}\label{eq:common-cost}
 Y_i=\mathbb E_p\!\left[(mq_i-\xi_i)C R_i^*
               +\xi_i(C+0.68)(S_i-1)\right].
\end{equation}
Both terms are nonnegative. Isotropy and
$(A+2.5I)\Phi_*(A)=(A-I)^2$ give
\[
 \sum_iY_i=\mathbb E_p\!\left[C(m+2.5)\tr\Phi_*(A)+0.68J_B\right]
       \le424D_2 .
\]
We have kept one $Y_i$ for every possible choice of $z$ in
\eqref{eq:signed-res}. The same $Y_i$ pays for every linear cap $W\ge0$.
Indeed set
\[
 U_W(s)=
 \begin{cases}
 C\Phi_*(s),&s<1,\\
 \min\{C\Phi_*(s),W(s-1)\},&s\ge1 .
 \end{cases}
\]
Use $U_W(S_i)\le C R_i^*$ on $mq_i-\xi_i$ and
$U_W(S_i)\le W(S_i-1)$ on $\xi_i$. Then
\begin{equation}\label{eq:all-caps}
 mq_i\mathbb E_p U_W(S_i)+(C+0.68-W)T_i\le Y_i .
\end{equation}

\stage{Four consequences of the allocation}
The common scale is fixed by $L_i=mY_i/(424q_i)$. In particular
the inequalities
\[
 \sum_iY_i\le424D_2,\qquad
 Y_i\ge212.01q_i\left[\log(1+v_i/a)-v_i\log b\right]
\]
imply Lemma~\ref{lem:rows}, since $2\cdot212.01>424$ and
$P_a(v_i)>0$ in the interior. The second bound is a statement
about one pole. All tests at that pole must concern the same
$Y_i$. The appropriate choices are summarized below.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}\toprule
$a$ & $C$ & Extra information retained & Proof\\\midrule
10 & $3.86$ & Direction of the count error & \S\ref{sub:ten}\\
9 & $4.783$ & Slack in both transfers & \S\ref{sub:nine}\\
8 & $4.53$ & One label replacing a whole set & \S\ref{sub:eight}\\
7 & $1737/350$ & Two overlapping replacements & \S\ref{sub:seven}\\
\bottomrule
\end{tabular}
\end{center}
At nine the resolvent shift changes from $2.5$ to $2.9$ and the
selected coefficient becomes $4.45$. The same trace estimate still
applies, as verified in Section~\ref{sub:nine}.
Propositions~\ref{prop:ten}, \ref{prop:nine}, \ref{prop:eight}
and~\ref{prop:seven} prove the four row inequalities.
Together with Proposition~\ref{prop:rounded} this settles
Lemma~\ref{lem:rows} for $a\ge7$.

\section{The finite row comparisons}\label{sec:finite}
At $3\le a\le6$ a bound on the count alone loses too much
information. We record the counts jointly with the signed score.
The number of entries we need is independent of the rank.

\subsection{A row as a distribution on events}
Order $x_j=x_{ij}$ by decreasing value, putting the pole first in
case of ties. The leading $c$
positions include the pole $i$ and a set $H$ of $c-1$ other labels.
Here $c$ equals $a$ or $a-1$. Denote the next two labels by $j,j'$
and the remaining labels by $T_*$. A \emph{mask} is the value of
\[
      n=\left(\xi_i,\ \sum_{h\in H}\xi_h,\ \xi_j,\ \xi_{j'}\right).
\]
There are at most $8c$ values. Write $\langle Y\rangle_n$ for
the integral of $Y$ over this event with respect to $p$.
For $n=(i',h',j_1,j_2)$ put $p_n=\langle1\rangle_n$,
$x_l=x_{il}$, $z=x_j$, $t=x_{j'}$. Then
\begin{equation}\label{eq:mask}
 \begin{aligned}
 \langle S_i-1\rangle_n
  &=(i'-1+h'+j_1z+j_2t)p_n-d_n+G_n,\\
 d_n&=\left\langle\sum_{h\in H}(1-x_h)\xi_h\right\rangle_n,\qquad
 G_n=\left\langle\sum_{l\in T_*}x_l\xi_l\right\rangle_n .
 \end{aligned}
\end{equation}
At $a=c=4$, for example, a mask $(0,1,0,0)$ contributes $G_n-d_n$.
Thus the deficiency of the selected leading entry and the mass
selected farther down the row enter with opposite signs. We also
keep $\langle s_i\rangle_n$ on this very event.

\stage{From a support to a row}
Put $\sigma_n=\langle s_i\rangle_n$. For instance, integrating
$(s_i-\lambda)^2\ge0$ gives the linear lower bound
$2\lambda\sigma_n-\lambda^2p_n$ for $\langle s_i^2\rangle_n$.
For a tangent in $S_i-1$ use \eqref{eq:mask}.
A null event contributes zero throughout. Summing over masks
recovers the unconditional moments.

\subsection{A certificate on each box}

\begin{lem}[Computer-assisted comparison]\label{lem:finite}
Let $3\le a\le6$ and $r\ge2$. At any attaining pair the quantities
of Section~\ref{sec:choice} satisfy $L_i>F_i$ for every row
with $0<v_i<1$. At the endpoints $L_i\ge0$.
\end{lem}
\begin{proof}
Suppose $L_i\le F_i$ at an interior pole. We show how to
construct a single point $X$ of the program on a box containing that row.
Its coordinates need only satisfy the relaxed inequalities. No
converse construction from a solution of the program is needed.

\stage{Choose a box}
Proposition~\ref{prop:ends} handles both endpoints and leaves
$1/2048\le v_i\le1-1/2048$ and $x_{a-1}>0.34$ in decreasing order.
The four coordinates are the total leading deficit, the next two
entries and the tail sum. At three we also subdivide $q_i$.
The order and sign choices are in Sections~\ref{sub:rows-2}
and~\ref{sub:rows3-1}, with the adjustments of Appendix~\ref{sec:wide}.
On a shared face use the reference values of whichever child is chosen.

\stage{Evaluate the variables}
Use the given projection for every product and the original law $p$
for every integral. Products satisfy the four rectangle inequalities
formed from the endpoints in use when each inequality is introduced.
The pair, deletion and conditional tests constrain these same integrals
(Appendices~\ref{sec:rows} and~\ref{sec:rows3}).
Split the integrated score, $\sigma_n=\sigma_n^+-\sigma_n^-$ with
$\sigma_n^\pm=\max(\pm\sigma_n,0)$. In a constraint with a lower
right-hand bound, replacing $\lambda\sigma_n$ by
$A_-\sigma_n^-+A_+\sigma_n^+$ is valid for both signs exactly when
$-A_-\le\lambda\le A_+$. Thus both stored coefficients round upwards.

\stage{Charge each event once}
On a mask take its actual integrated cost. Every lower support
holds for this value simultaneously, and a null mask costs zero.
Write $q=q_i$. At four through six multiply the failing comparison
by $q/q_0\ge1$, where $q_0$ is the lower leverage endpoint.
This cancels the variable denominator in the selected terms.
Other nonnegative costs may keep multiplier one
(Sections~\ref{sub:rows-3} and~\ref{sub:rows-6}).

At three the reference $q_*$ can exceed $q$. Retain the full
factor $q$ in \eqref{calc:rows3-7}. The curvature bound
\eqref{calc:rows3-9} then permits the positive rescaling in
\eqref{calc:rows3-10}, with precisely the mask costs of
\eqref{calc:rows3-5}. Either tilt may be used since a failure
of the larger estimate implies failure of both.

The cost bounds give the caps $U$ in the same two constructions.
Set the auxiliary slack to zero. Rounding coefficients up in the
constraints, right sides down and objective coefficients down
preserves
\[
             0\le X\le U,\qquad AX\ge b,\qquad c_0+c^\top X\le0 .
\]

\stage{The best correction for fixed weights}
Given $y\ge0$, write
\[
    c^\top X=y^\top AX+(c-A^\top y)^\top X .
\]
Use $X_j\ge0$ for nonnegative reduced costs and $X_j\le U_j$
for the others. The resulting lower bound for the objective is
\begin{equation}\label{eq:dual}
          c_0+b^\top y-\sum_j U_j\big((A^\top y)_j-c_j\big)_+ .
\end{equation}
The sum accounts for the exact minimum of the residual over
the box, even if some $U_j$ vanish. We require a bound strictly
above $10^{-11}$. Section~\ref{sub:rows-9} specifies the rounding
and the test on the stored coefficients.

\stage{Exhaustion}
Each binary split retains both children. Table~\ref{tab:cover}
counts a direct test once, including its internal subdivisions.
Empty boxes violate the ordering or interval constraints.
In each row the first two counts sum to the last three, and
the verification terminates with no pending boxes.
\end{proof}

\begin{table}[ht]\centering\small
\caption{Reference covers for Lemma~\ref{lem:finite}. The final column uses \eqref{eq:dual}.}\label{tab:cover}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$a$&Roots&Splits&Empty&Direct&Dual\\\midrule
3 & 14 & 89\,398 & 1 & 735 & 88\,676\\
4 & 11 & 151\,556 & 8 & 733 & 150\,826\\
5 & 11 & 12\,731 & 5 & 183 & 12\,554\\
6 & 11 & 3\,350 & 2 & 173 & 3\,186\\
\bottomrule\end{tabular}\end{table}

Summing the common allocation of Section~\ref{sec:choice} now
proves Lemma~\ref{lem:rows} in the finite range.

\FloatBarrier
\section{The triple estimate and the signed cubic term}\label{sec:triad}
Fix $a=2$, $r\ge2$ and a pair attaining $\Lambda$, so
$2r\le N\le3r$. Write $H_B$ for the centered Gram matrix and $G$
for the share of the target at one label,
\[
 H_B=(\rho_{ih})_{i,h\in B}-I,\qquad G(q)=\tfrac32\delta_2(q)
           =\tfrac32[-q\log(2q)-(1-2q)\log(3/2)] .
\]
The aim is $3D_2\ge\sum_i G(q_i)=3\Delta/2$, strictly if
$\Delta>0$. At this quotient we will compare the two sides
on triples of labels. The basic reason is the determinant identity
\begin{equation}\label{eq:sign}
  \frac{\nu_{ihj}}{q_iq_hq_j}
   = \det\begin{pmatrix}
       1&x&u\\x&1&v\\u&v&1
     \end{pmatrix}=1-x^2-u^2-v^2+2xuv ,
\end{equation}
where $x=\rho_{ih}$, $u=\rho_{ij}$ and $v=\rho_{hj}$.
Pair minors alone do not see the sign of $xuv$.

\stage{Three steps in the comparison}
The Gaussian estimate retains $(H_B^3)_{ii}$ on each selected
label. Expanding it gives $xuv$ multiplied by a triple probability
under $p$. We then change two labels in \eqref{calc:geometry-G1}
and track a third. This introduces \eqref{eq:sign} under $\nu$.
Finally, isotropy lets us distribute the two-label terms over
triples so that only the geometry and the joint law of those
three labels remain. In symbols, we will prove
\[
   3D_2-\tfrac32\Delta
      \ \ge\ \sum_{\{i,h,j\}}\mathcal L_{ihj}\ \ge\ 0 .
\]
The first step is global. The second is a uniform inequality
in a fixed number of variables.

\subsection{An estimate with a linear predictor}\label{sec:predict}
For a positive basis put
\[
  S_i=\sum_h\rho_{ih}^2\xi_h,\qquad
  s_i=\sum_h\rho_{ih}(\xi_h-q_h).
\]
The estimate treats selected and absent labels differently. At
an absent label we want a lower tangent to a square involving
$s_i$. Its slope may depend on the basis. Choosing it affine in
the other indicators will keep the expectation of degree at most
three. We specify the coefficients first. With $h$ now denoting
a piecewise linear function on the leverage interval, let
\[
 \begin{aligned}
 h(q)&=\min\{1,26(q-1/3),16(1/2-q)\},&
 t_i&=0.026 h(q_i),\\
 c_i&=0.122151+1.14t_i(0.62+0.171q_i),&
 d_i&=0.03269938+0.268584 t_i(1-0.45q_i),\\
 e_i'&=0.00625+0.078t_i,&
 \sigma_i&=0.02128h(q_i),\\
 A_i&=2-(94/97)h(q_i).
 \end{aligned}
\]
Here $e_i'$ is a scalar and $t_i$ is a tilt of the threshold
distribution. The tilt vanishes at the two endpoints of the
leverage interval.
\begin{lem}\label{lem:cubic}
For any real random variables $z_i$ on the bases with $z_i\le 0.31$,
\begin{equation}\label{eq:cubic}
\begin{aligned}
3D_2\ge{}&
   -3.21\sum_iq_it_i^2+0.14\,\mathbb E_p\sum_i\xi_i s_i\\
 &+\mathbb E_p\sum_i q_i(1-\xi_i)
       \{2z_i[s_i+\sigma_i(S_i-1)]-A_i z_i^2\}\\
 &+\mathbb E_p\sum_{i\in B}
       [c_i(H_B^2)_{ii}-d_i(H_B^3)_{ii}+e_i'(H_B^2)_{ii}^2].
\end{aligned}
\end{equation}
\end{lem}
Appendix~\ref{sec:cubic} proves the estimate. The last term is
the square of a diagonal entry. For $i\in B$ the relevant entries are
\[
   (H_B^2)_{ii}=\sum_{h\ne i}\rho_{ih}^2\xi_h,\qquad
   (H_B^3)_{ii}=\sum_{\substack{h,j\ne i\\h\ne j}}
             \rho_{ih}\rho_{hj}\rho_{ji}\xi_h\xi_j .
\]
Even after multiplication by $\xi_i$ both the square of the
first expression and the second expression have degree at most
three. A diagonal entry of $H_B^4$ would involve another label.

\stage{Distributing terms among neighbors}

For distinct $i,h$ write
\[
 w_{ih}=\frac{q_h\rho_{ih}^2}{1-q_i},\qquad
 \ell_{ih}=1-\tfrac12(q_i+q_h)(1+\rho_{ih}^2).
\]
We have $\sum_{h\ne i}w_{ih}=1$. If $\ell_{ih}=0$, then
$q_i=q_h=1/2$ and $\rho_{ih}=1$, by centering. The common column
direction is orthogonal to all others by isotropy. Exactly one of
the two labels occurs in every basis. For both rows $s_i=0$ and
$S_i=1$, the terms on selection vanish, and $t_i=G(q_i)=0$.
Use $z_i=0$ on these rows. In what follows omit the pair as a
choice of the two changed labels. The original laws and rank remain
unchanged. Any other pair involving one of these labels has zero
weight.

\subsection{From a sum over bases to a sum over triples}\label{sec:ordered}
The weight $w_{ih}$ distributes a term of row $i$ among its
neighbors $h$. A second weight $z$ will distribute a term of
the pair $i,h$ among the remaining indices $j$.

Fix an ordered triple $(i,h,j)$ of distinct labels and abbreviate
\[
 \begin{gathered}
   q=q_i,\quad t=q_h,\quad a_0=q_j,\qquad
   x=\rho_{ih},\quad u=\rho_{ij},\quad v=\rho_{hj},\\
   p=p_{ih},\quad \nu=qt(1-x^2),\quad T=p_{ihj},\qquad
   w=w_{ih},\quad \ell=\ell_{ih},\quad
   z=\frac{a_0(u^2+v^2)}{2\ell}.
 \end{gathered}
\]
The lower-case $z$ without a subscript is this second weight.
It is symmetric in the two changed labels.
In sums over the outside index $j$, isotropy gives
\begin{equation}\label{eq:balance}
 \sum_j z=1,\qquad
 \sum_j a_0uv=x(1-q-t),\qquad
 \sum_j a_0(u^2-v^2)=(t-q)(1-x^2).
\end{equation}
For example, isotropy gives
\[
     \sum_{j\ne i,h}a_0u^2=1-q-tx^2,\qquad
     \sum_{j\ne i,h}a_0v^2=1-t-qx^2 .
\]
Their sum is $2\ell$, explaining the denominator of $z$.

\stage{Choosing the predictor}
Take $f_{ih}(m)=f(q,t,x,m)$ for $m=0,1$, specified in
Appendix~\ref{sec:angular}. This function is at most $0.31$.
Set $z_i=\sum_{h\ne i} w_{ih}f_{ih}(\xi_h)$ on the remaining rows.
For $m=0,1$ let $D_m$ be the probability of $\xi_i=0,\xi_h=m$
under $p$, and let $M_m$ be the part on which $\xi_j=1$. Thus
\[
 \begin{aligned}
 (D_0,D_1)&=(1-q-t+p,t-p),\\
 (M_0,M_1)&=(a_0-p_{ij}-p_{hj}+T,p_{hj}-T).
 \end{aligned}
\]
We separate the terms in which the two neighbors in a product
coincide from those in which they differ. Write $f_m=f_{ih}(m)$
and $g_m=f_{ij}(m)$. The pair contribution $B_{ih}$ and the
ordered triple contribution $C_{ihj}$ are
\begin{equation}\label{eq:ordered}
\begin{aligned}
 B_{ih}={}&x^2p[c_i-d_i(1-q-t)+e_i'x^2]\\
 &+w\{0.14[q(1-q)+x(p-qt)]-3.21 qt_i^2-G(q)\}\\
 &+qw\sum_{m=0}^1D_m f_m
   \{2[-q+x(m-t)+\sigma_i(-1+x^2m)]-w A_i f_m\},\\[2pt]
 C_{ihj}={}&e_i'x^2u^2T-d_i xuv(T-a_0p)+0.14wu(p_{ij}-a_0q)\\
 &+qw\sum_{m=0}^1 f_m\left\{2[(u+\sigma_i u^2)M_m-u a_0D_m]\right.\\
 &\hspace{90pt}\left.{}-\frac{a_0u^2}{1-q}A_i[g_0(D_m-M_m)+g_1M_m]\right\}.
\end{aligned}
\end{equation}
\stage{Checking the expansion}
The right side of \eqref{eq:cubic} less $\sum_iG(q_i)$ is
\begin{equation}\label{eq:orderedidentity}
         \sum_{i,h,j\ {\rm distinct}}\big(zB_{ih}+C_{ihj}\big).
\end{equation}
For instance, on the event $\xi_i=0,\xi_h=m$ the integral of
$f_{ij}(\xi_j)$ is $g_0(D_m-M_m)+g_1M_m$. In the expansion
\[
    z_i^2=\sum_{h\ne i}w_{ih}^2 f_{ih}(\xi_h)^2+
       \sum_{\substack{h,j\ne i\\h\ne j}}
                  w_{ih}w_{ij} f_{ih}(\xi_h) f_{ij}(\xi_j),
\]
the two sums give the last terms of $B_{ih}$ and $C_{ihj}$,
respectively. The same separation gives the two terms with $e_i'$.
The remaining predictor terms follow by inserting $s_i$ and
$S_i-1$ on the two events. For the cubic term we have transferred
a quantity with zero sum,
\[
         d_i xp\sum_{j\ne i,h} a_0uv-d_i x^2p(1-q-t)=0 ,
\]
by \eqref{eq:balance}. This is why the centered probability
$T-a_0p$ occurs in \eqref{eq:ordered}.

\subsection{Changing the two labels together}\label{sec:change}
To complement \eqref{eq:orderedidentity}, we need restrictions on
$T$ that also involve $\nu_{ihj}$. We apply the replacement
inequality to an unordered pair in three ways,
\[
 \begin{array}{@{}lccc@{}}
 \toprule
 \text{change}&d_i&d_h&\text{change of count}\\ \midrule
 \text{delete both}&0&0&-2\\
 \text{double }i\text{ and delete }h&2&0&0\\
 \text{double }h\text{ and delete }i&0&2&0\\ \bottomrule
 \end{array}
\]
The two copies in a doubling have equal scale. For a chosen orientation let $d$ be $0$ or $2$
and define the total scale $\beta$ by
\[
       \beta=0\quad(d=0),\qquad
       \beta=2+\omega(1-x^2)\quad(d=2).
\]
Here $\omega$ is the coefficient close to $0.82$ specified in
Appendix~\ref{sec:angular}. On a basis define the weights
\[
 k=(1+(\beta-1)\xi_i)(1-\xi_h),\qquad
 L=(1+(\beta^2/d-1)\xi_i)(1-\xi_h)
\]
with $0/0=0$. Put
\[
 Z=\mathbb E_p k,\qquad V_*=\mathbb E_\nu L,\qquad
 M_j^*=\mathbb E_p k\xi_j,\qquad \mu_j=\mathbb E_\nu L\xi_j/V_* .
\]
Both denominators $Z,V_*$ are positive. Indeed, if
$1-q-t+p=0$, then $q=t=1/2$ and $p=0$. The bound $2p\ge\nu$
forces $|x|=1$, hence $x=1$ by centering. This is precisely the
omitted pair. Thus a positive basis avoids both labels, and its
squared minor is positive as well.

The two changed laws and their outside inclusion probabilities are
\[
     \frac{k\,dp}{Z}\ \longmapsto\ \frac{M_j^*}{Z},
        \qquad
     \frac{L\,d\nu}{V_*}\ \longmapsto\ \mu_j .
\]
For deletion, for example, they give
\[
 \frac{M_j^*}{Z}
   =\frac{a_0-p_{ij}-p_{hj}+T}{1-q-t+p},\qquad
 \mu_j=\frac{a_0-\nu_{ij}-\nu_{hj}+\nu_{ihj}}{1-q-t+\nu}.
\]
Thus the same change of labels compares the two triple inclusion
probabilities with the same marginals and signed Gram data.

\stage{The cost of changing the outside marginals}
The changes on the pair are fixed. The other multiplicities and
scales remain free in \eqref{calc:geometry-G1}. Optimizing the first
gives the function $I$ below. The determinant bound for the second
gives three possible divergence estimates. For $0\le y,m\le1$ let
\[
 \begin{aligned}
 I(y)&=\sup_{0<d'\le2}
 \left\{y\log d'-\log\left[(3/2)^{\lfloor d'\rfloor-1}
              (1+(d'-\lfloor d'\rfloor)/2)\right]\right\},\\
 D(y,m)&=y\log(y/m)-y+m,\qquad K(y,m)=D(y,m)+D(1-y,1-m),\\
 K_+(y,m)&=\mathbf1_{\{y\ge m\}}K(y,m),\qquad
 K_-(y,m)=\mathbf1_{\{y\le m\}}K(y,m).
 \end{aligned}
\]
Use the usual limiting conventions for relative entropy and set
the inactive one-sided term to zero. For each $F=D,K_+,K_-$ define
\begin{equation}\label{eq:fee}
 \mathcal E_F(i,h,j;d)
   =Z\left[I(M_j^*/Z)+F(M_j^*/Z,\mu_j)
                 +z\log\frac{Z^2}{(3/2)^{d-2}V_*}\right].
\end{equation}
\begin{lem}\label{lem:fee}
For fixed changed labels, orientation, $d$ and $F$ we have
$\sum_{j\ne i,h}\mathcal E_F(i,h,j;d)\le0$.
\end{lem}
\begin{proof}
The choice of $F$ is held fixed as $j$ varies.
Lemma~\ref{lem:conddiv} in Appendix~\ref{sec:conditional} gives a conditional version of
\eqref{calc:geometry-G1}. Apply it to the probability $kp/Z$ with squared-minor
tilt $L$. Use the prescribed multiplicities $d,0$ at the two
changed labels, using limits for deleted labels, and optimize all
other multiplicities. On the support of $kp$,
$\log L=2\log k-\xi_i\log d$, with the last term taken to be
zero for $d=0$. The terms in $\log k$ cancel against twice the
relative entropy of $kp/Z$ with respect to $p$. The sum of the
two multiplicity terms is $\mathbb E_{kp/Z}[\xi_i\log d]-
(d-2)\log(3/2)$. The result follows on multiplying by $Z$ and
using $\sum_j z=1$.
\end{proof}

\subsection{The uniform comparison}\label{sec:localtest}
We can now add two kinds of terms to \eqref{eq:orderedidentity}.
The balances in \eqref{eq:balance} sum to zero. Each of the three
changes in Lemma~\ref{lem:fee} gives a nonpositive sum. Adding
either type with the correct coefficients preserves a lower
bound on the deficit.

Write $w_0=w_{ih}+w_{hi}$. Form a sum $\mathcal L$ for each
unordered triple. First add $z B_{ih}+C_{ihj}$ in all six orders.
For each of its three unordered pairs put
\[
 \begin{aligned}
 R_0&=z(1-q-t)x-a_0uv,\\
 R_1&=10(t-q)[z(t-q)(1-x^2)-a_0(u^2-v^2)] .
 \end{aligned}
\]
Add the following terms once for this pair,
\begin{equation}\label{eq:add}
 \begin{aligned}
 &-w_0\sum_{\ell'=0}^1 R_{\ell'}
       [b_{\ell'}+6(p-\nu)b_{\ell'+2}]\\
 &\quad+w_0\sum_F\big[
     \alpha_F\mathcal E_F(i,h,j;0)
     +\beta_F\{\mathcal E_F(i,h,j;2)+\mathcal E_F(h,i,j;2)\}\big].
 \end{aligned}
\end{equation}
Here $b_j,\alpha_F,\beta_F$ are functions of $x$ and the unordered
pair $\{q,t\}$ alone, and $\alpha_F,\beta_F$ are nonnegative. Their values are given
in Appendix~\ref{sec:angular}. Both $R_0$ and $R_1$ are invariant
under reversing the pair and sum to zero by \eqref{eq:balance}.
The last line has nonpositive sum over $j$ by Lemma~\ref{lem:fee}.
Thus
\begin{equation}\label{eq:sumtri}
            3D_2-3\Delta/2\ \ge\ \sum_{\{i,h,j\}}\mathcal L .
\end{equation}
The direction of this inequality uses the plus sign before
the entropy contributions in \eqref{eq:add}.

\stage{The remaining local problem}
The local data are the three marginals, three signed correlations
and four further inclusion probabilities. They are subject to
constraints from a common projector. For example, with
$\gamma=\|w_i-w_h\|^2$ the midpoint section of a lifted simplex
gives
\[
                \gamma^2\le\tfrac34(\gamma+2\nu_{ih})
                          \qquad\text{(Section~\ref{sec:midpoint})}.
\]
Thus even the admissible distances carry information from the
volume maximum. We can enlarge the local domain by imposing just
the necessary restrictions of Appendix~\ref{sec:angular}.

\begin{lem}[Computer-assisted triple comparison]\label{lem:angles}
At every attaining pair, $\mathcal L\ge0$. The inequality is strict
if at least two of the three correlations are nonzero and the three
unit columns are not all equal.
\end{lem}
\begin{proof}
Suppose at most one correlation is nonzero. On a pair with $x=0$
we have $w_{ih}=w_{hi}=0$, so its contribution vanishes.
On a pair with $x\ne0$ either the pair is omitted or $z=u=v=0$.
In the latter case the ordered terms and balances vanish and the
remaining terms in \eqref{eq:fee} are nonnegative. For the remaining case,
Appendix~\ref{sec:angular} derives the admissible domain and
specifies the functions. Appendix~\ref{sec:corner} proves the
comparison directly near three equal columns.
Appendices~\ref{sec:coordinates} and \ref{sec:arithmetic} give
the lower bounds and the exhaustive verification over the rest
of the domain.
\end{proof}

Together, \eqref{eq:sumtri} and Lemma~\ref{lem:angles} prove
\eqref{eq:triple-input}, including its strictness condition.

\section{Geometric estimates for two and three labels}\label{sec:auxiliary}

Throughout, $(N,X)$ attains $\Lambda$ and $a,r\ge2$. Thus $k\ge2$.
The primal hull is simplicial and contains zero in its interior.

\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lll@{}}\toprule
Input & Quantity controlled & Result\\\midrule
Integer replacements & Inclusion probabilities & \S\ref{sub:geometry-3}\\
Basis exchange and lifting & Mixed moments and distances & \S\ref{sub:geometry-4}\\
An auxiliary column & Pair probability from above & \eqref{calc:geometry-G6}\\
Two scaled copies & A vector in $\ker Q$ & \eqref{calc:geometry-G8}, \eqref{calc:geometry-G8a}\\
\bottomrule\end{tabular}
\end{center}

\subsection{Pair and triple bounds from integer changes}\label{sub:geometry-3}

At unit scales write $d(B)=\prod_{l\in B}d_l$. Taking square
roots in \eqref{calc:geometry-G1} and applying the arithmetic--geometric
mean inequality gives the linear comparison
\[
        2\mathbb E_p d(B)\le b^{\sum_l(d_l-1)}+\mathbb E_\nu d(B).
\]
For $i\ne j$ put $\nu_{ij}=q_iq_j(1-\rho_{ij}^2)$,
$R_{ij}=2p_{ij}-\nu_{ij}$ and $z=q_i+q_j$. The two changes
$(2,0),(0,2)$ give the lower bound below. Changes $(2,2),(0,0)$
give the upper bounds,
\[
\fitdisplay{
|q_i-q_j|\le R_{ij}\le\min(2u+u^2-z,\ z-2\ell+\ell^2).
}
\]
For all $a\ge2$ we have $q_iq_j\ge u(z-u)$. The ratio of the minimum above to $2u(z-u)$
first increases and then decreases. Indeed $2\ell-\ell^2\ge u$. The crossing is at $z_*=u+\ell+(u^2-\ell^2)/2$. Using
$u-\ell=u\ell$, the denominator minus the numerator there is
\[
  2u(z_*-u)-(2u+u^2-z_*)=
       (u-\ell)\left[u(u+\ell)-\tfrac12(u-\ell)\right]\ge0 .
\]
Thus the ratio is at most one. Adding $1/2$ to its value at
the crossing gives $79/58$ for $a=2$ and $493/338$ for $a=4$.
We conclude that
\[
\fitdisplay{
p_{ij}\le (B-\rho_{ij}^2/2)q_i q_j,\qquad
 B=\begin{cases}1.37&a=2,\\1.47&a=4,\\1.50&\text{otherwise}.\end{cases}
}
\]

\stage{Three simultaneous changes}
For distinct $i,j,h$, the change $(3,0,0)$ gives
\[
\fitdisplay{
2p_{jh}+4p_{ijh}\le q_j+q_h-2q_i+4(p_{ij}+p_{ih})
                          -2(\nu_{ij}+\nu_{ih})+\nu_{jh}+2\nu_{ijh}.
}
\]
The required
estimate on the squared-minor law follows directly from three
Gram entries. Put
\[
\begin{gathered}
 R=q_iq_jq_h,\quad L=q_iQ_{jh}^2,\quad
 Y=q_hQ_{ij}^2,\quad Z=q_jQ_{ih}^2,\quad T=Q_{ij}Q_{ih}Q_{jh}.
\end{gathered}
\]
Each of $L,Y,Z$ belongs to $[0,R]$, and
\[
 LYZ=RT^2,\qquad \nu_{ijh}=R-L-Y-Z+2T\ge0.
\]
We claim $4T\le R+3L$. For $L=R$ use $|T|=\sqrt{YZ}\le R$.
For $L<R$, square $2\sqrt{YZ}\le Y+Z\le R-L+2T$ and multiply
by $L$. The resulting inequality factors as
\[
      (R-L)\big[(4T-2L)^2-4RL\big]\le0.
\]
Hence $4T-2L\le2\sqrt{RL}\le R+L$. Expanding the claim in minors gives
\[
 q_i\nu_{jh}+2\nu_{ijh}\le 2q_h\nu_{ij}+2q_j\nu_{ih}.
\]
Since $0<q_i\le1$ and $2q_h,2q_j\le3q_i$ by
\eqref{calc:geometry-G2}, we obtain
$\nu_{jh}+2\nu_{ijh}\le3(\nu_{ij}+\nu_{ih})$.
Using the pair lower bounds on
$q_j+q_h-2q_i$ gives
\[
\fittag{G4}{
p_{jh}+2p_{ijh}\le3(p_{ij}+p_{ih}).
}\label{calc:geometry-G4}
\]

\subsection{Mixed first moments and the sign of a correlation}\label{sub:geometry-4}

Two identities below use the same cancellation. Let $D$ have
columns in an open linear half-space of $\R^r$ and suppose the
objective $z$ has no nonnegative representation on fewer than $r$
columns. Sum over bases $B$ with $D_B^{-1}z>0$. Put
$A_B=E_BD_B^{-1}$, $b_B=|\det D_B|$ and $s_T=\prod_{j\in T}s_j$.
For real weights $s_j$, including zeros, we claim
\begin{equation}\label{eq:cancel-weights}
 \sum_{B\ni i} b_B s_{B-i}(A_BDs)_i=\sum_B b_B s_B .
\end{equation}

\stage{Pairing exchanges}
The difference is the sum over $B,j$ of
\[
 b_B s_{(B\cup\{j\})-i}\big[(A_B D_j)_i-\delta_{ij}\big].
\]
Terms with $j\in B$ vanish. Otherwise the nonnegative representations of $z$
on $B+j$ form a bounded segment.
Indeed one can increase the new coefficient from zero, and a
positive functional on the columns bounds every coefficient.
At the other endpoint exactly one old label $k$ leaves, by the
support assumption. With $u=A_B D_j$ we have $u_k>0$, so
$C=B-k+j$ is a basis. By Cramer's rule $u_k$ is the
determinant ratio for replacing column $k$ by $D_j$. Solving
$D_j=\sum_{l\in B}u_lD_l$ for $D_k$ gives the second identity in
\[
 b_C=u_k b_B,\qquad A_C D_k-e_k=(e_j-u)/u_k .
\]
The reverse exchange $(C,k)$ has the same monomial and cancels
$(B,j)$. This proves \eqref{eq:cancel-weights}.

\stage{Deleting a weight}
For the mixed moment we need only fixed-count maximality and
$r>0$. Set $D=W$ and $z=e$. Section~\ref{sub:geometry-1}
excludes representations on fewer than $r$ labels, and centering
in Section~\ref{sub:geometry-2} gives $w_j^\top e=1$ for every $j$.
Take $i\ne j$ and set $s=\mathbf1-e_j$.
Dividing \eqref{eq:cancel-weights} by $V$ gives
\[
 \mathbb E_p[\lambda_i(1-\xi_j)]-Q_{ij}=1-q_j .
\]
Indeed $(A_Bw_j)_i=0$ on $j\in B$, and its mean is $Q_{ij}$
by \eqref{calc:geometry-G3}. As $\mathbb E_p\lambda_i=1$
and $\lambda_i\xi_i=\lambda_i$, this includes the diagonal in
\[
\fittag{G5}{
\mathbb E_p[\lambda_i\xi_j]=q_j+\delta_{ij}-Q_{ij}.
}\label{calc:geometry-G5}
\]
In particular $Q_{ij}\le\min(q_i,q_j)$ for distinct labels. Indeed $\lambda_i\xi_j\ge0$, and the same bound holds after
interchanging the labels.

\stage{Lifting the vertices}
For $k>0$, cone from $x_i$ over each facet $F=B^c$ not containing it.
These simplices tile the hull up to their boundaries. Writing
$X_F^\top n_F=\mathbf1$, the normalized simplex volume is
\[
 |\det(x_\ell-x_i)_{\ell\in F}|
   =|\det X_F|(1-x_i^\top n_F)=Vp_B\lambda_i .
\]
Facets containing $x_i$ give zero. By
\eqref{calc:geometry-G5} the mean incidence vector of labels omitted by this
triangulation is $q-Qe_i$, now using the ambient coordinate vector. Lift all labels to
heights $h\in\mathbb R^N$. The upper and lower graphs in each fiber of the lifted hull
contain between them the two affine interpolants of the heights in the respective
triangulations from $i,j$. The integral of their difference is the volume times the
difference of the averages of vertex heights, averaged with the simplex fractions. The
extra factor $k+1$ in the new factorial cancels the divisor $k+1$ of a simplex average.
Writing $\widetilde K_h$ for the lifted hull, we obtain
\[
        (k+1)!\vol_{k+1}\widetilde K_h
                    \ge V\left|(Qe_i-Qe_j)^\top h\right|.
\]

\stage{Restoring the rank}
Take $h=Qe_i-Qe_j$. If this is zero the distance claim is immediate. Otherwise the
scatter determinant of the lifted list is $\|h\|^2$, since $Xh=0$. The new complementary
rank is $r-1$. Include zero and take the free sum with a centered simplex block of size
$a$ in an orthogonal space of dimension $a-1$. This restores rank $r$ at count $N+a$ and
multiplies factorial-normalized volume by $\sqrt a$ by Section~\ref{sec:blocks}. The added block has
identity scatter. The count and dimension have changed as follows,
\[
      (N,k)\ \longrightarrow\ (N,k+1)\
                    \longrightarrow\ (N+a,k+a) .
\]
At the last count we can use the defining maximum at rank $r$.
After whitening this gives
\[
      aV^2\|h\|^4\le b^a V^2\|h\|^2 .
\]
Hence
\[
\fitdisplay{
\gamma_{ij}=\|w_i-w_j\|^2=\|h\|^2\le b^a/a .
}
\]
A nonpositive correlation would give $\gamma_{ij}\ge2(1+\sqrt{x_{ij}})/m$. Consequently
$\rho_{ij}>0$ if $x_{ij}$ is at least $0.473$ for $a=2$, $0.337$ for $a=3$, or $0.277$ for
$a\ge4$. Indeed $(b^m/2-1)^2$ is strictly below the respective threshold, since
$(1+1/a)^{a+1}$ decreases in $a$.

\subsection{An auxiliary column for doubling and deletion}\label{sub:geometry-5}

For $i\ne j$, delete $i$ and double $j$ at unit scales. Write $D$ for the new list,
$e'=D\mathbf1=e-w_i+w_j$, $\delta=q_j-q_i$, $p=p_{ij}$,
$\nu=\nu_{ij}$ and $\gamma=\|w_i-w_j\|^2$.
At objective $e$ the new positive minor sum divided by $V$ is
$1-p+\delta$. We will obtain a further contribution by adjoining
the single auxiliary column $-e'$.

\stage{Pulling the auxiliary vertex}
For a list $A$ let $F(A,z)$ denote the positive minor sum in
\eqref{eq:anyobjective}. We first show that, for every $z$,
\[
          F([D,-D\mathbf1],z)\le \max_y F(D,y).
\]
Both sides vanish at deficient rank. Otherwise write
$A=[D,-D\mathbf1]$, mark its last label by $*$ and let $Y$ have
orthonormal rows spanning $\ker A$. The packing argument of
Lemma~\ref{lem:anyobjective}, before maximizing over row spaces, gives
\[
       F(A,z)\le\sqrt{\det(AA^\top)}\,\mathcal V(Y).
\]
We realize the right hand side using only bases that omit $*$.

Use the cell rule of Lemma~\ref{lem:radial} on $Y$. On each fiber
of $Y$ the sum of the coefficients is constant because $A\mathbf1=0$.
Use $-\alpha_*$ as the next cost, followed by the coordinate costs.
For every full cell $F$ let $B=F^c$. Then $A_B$ is invertible.
For each $\ell\in B$ choose the unique $u$ with
$A_B^\top u=e_\ell$ in the coordinates of $B$.
The vector $g=A^\top u$ is a feasible direction from the relative
interior of the cell, since $(g_j)_{j\in B}=e_\ell$ and $Yg=0$.
Its first nonzero cost must be positive. This already excludes
$*\in B$, by taking $\ell=*$.

There are only finitely many such directions. A single cost vector
$c$ satisfies $c^\top g>0$ for all of them. Indeed give successive
costs the weights $1,\epsilon,\epsilon^2,\ldots$ and choose
$\epsilon>0$ sufficiently small. It follows that
\[
       (A_B^{-1}Ac)_\ell=u^\top Ac=c^\top g>0.
\]
Thus all these complements contribute to $F(D,Ac)$.
The cells cover the radial hull, and complementary minors give
$\sum_F|\det A_{F^c}|=\sqrt{\det(AA^\top)}\,\mathcal V(Y)$.
This proves the comparison.

\stage{The extra contribution}
Consider an old positive basis containing $i$ and $j$ with
$\lambda_i<1$. Replace $w_i$ by $-e'=w_i-e-w_j$.
Multilinearity multiplies the absolute determinant by $1-\lambda_i$.
In the original order the coefficients for $e$ on the new list are
\[
             \frac{\lambda_B+\lambda_i e_j}{1-\lambda_i}.
\]
They are strictly positive. There are two choices of the copy of
$j$, and the new bases use the auxiliary label. Distinct old
bases give distinct new sets, as deleting the auxiliary label and
restoring $i$ recovers the original labels. Therefore
\[
\begin{aligned}
 1-p+\delta+2\mathbb E_p[\xi_i\xi_j(1-\lambda_i)_+]
   &\le F([D,-e'],e)/V\\
   &\le\sqrt{\det(DD^\top)}=\sqrt{1-\nu+\delta}.
\end{aligned}
\]
Here the last inequality is Lemma~\ref{lem:anyobjective} at the
original count, and the determinant follows by expanding the
squared minors with multiplicities $(0,2)$. This includes rank loss.
Replace the positive part by the lower bound $1-\lambda_i$.
The mixed moment \eqref{calc:geometry-G5} gives
\[
  \mathbb E_p[\xi_i\xi_j(1-\lambda_i)]
         =p-\mathbb E_p[\lambda_i\xi_j]=p-q_j+Q_{ij}.
\]
Using the tangent to the square root at one we obtain
$1+p-\gamma\le1+(\delta-\nu)/2$. Reverse the roles to obtain
\[
\fittag{G6}{
p\le\gamma-(\nu+|\delta|)/2.
}\label{calc:geometry-G6}
\]

\subsection{A vector comparison for two copies}\label{sub:geometry-6}

The scalar bound \eqref{calc:geometry-G6} can be supplemented by
a constraint in the original projection space. It will control
how a pair interacts with \emph{all} the other columns. The first
step is a vector version of Lemma~\ref{lem:anyobjective}.

\begin{lem}[A bound for a displaced objective]\label{lem:displaced}
Let $D_*$ be an $r$ by $N$ matrix of rank $r$ whose columns lie in
an open linear half-space. Suppose $e_*$ has no nonnegative representation on fewer than
$r$ of the columns. Sum over the bases $B$ with $D_{*,B}^{-1}e_*>0$, writing
\[
\fitdisplay{
F=\sum_B|\det D_{*,B}|,\quad
 C=\sum_B|\det D_{*,B}| E_B D_{*,B}^{-1},\quad
 v=D_*\mathbf1-e_* .
}
\]
With $V=U_{N,N-r}$ one has
\[
\fittag{G7}{
C D_*\mathbf1=F\mathbf1,\qquad
 \|F\mathbf1-Ce_*\|^2\le V^2 v^\top\operatorname{adj}(D_*D_*^\top)v .
}\label{calc:geometry-G7}
\]

\end{lem}
\begin{proof}
Taking $D=D_*$, $z=e_*$ and $s=\mathbf1$ in \eqref{eq:cancel-weights}
gives the identity. It remains to bound $\|Cv\|$.

\stage{A polyhedron in one lower rank}
For the norm bound we may suppose $v\ne0$. Rotate the rows to put $v$ in the last
direction. In these coordinates write $D_*=(D^\top,a)^\top$ and $e_*=(D\mathbf1,c)$,
with $D$ having $r-1$ rows. First assume that every maximal minor of $D$ is nonzero and
$D\mathbf1$ lies in no span of fewer than $r-1$ columns.
Each vertex of $\{x\ge0:Dx=D\mathbf1\}$ then has support $J$
of size $r-1$. Write $x_J$ for the extended basic solution and
$b_J=|\det D_J|$. On each $r$-set the feasible line, if it meets the orthant, gives a
segment or a ray. At $J$ each $l\notin J$ gives an outgoing direction. Its weight
and the sum at that vertex are
\[
   g_{Jl}=b_J(e_l-E_JD_J^{-1}D_l),\qquad
                 \sum_{l\notin J}g_{Jl}=b_J(\mathbf1-x_J).
\]
For any test row $y^\top$ the expansion in the last row gives
\[
   |y^\top g_{Jl}|=
    \left|\det\begin{pmatrix} D_J & D_l\\ y_J^\top & y_l \end{pmatrix}\right|.
\]
At the other end of a segment the same columns occur in a
different order. The outgoing directions point opposite ways,
so the two weighted vectors cancel. At the infinite end of a ray
assign the negative of the vector at the finite end.

\stage{A bound independent of the choice of ends}
Choose any subset of ends, taking all or none at each finite
vertex. Write $g$ for the sum of the chosen vectors. To maximize
$y^\top g$ for generic $y$, observe that the contribution at $J$ is
$b_J(y^\top\mathbf1-y^\top x_J)$. Thus we take the vertices below
height $y^\top\mathbf1$ and the infinite ends of negative slope.

Only edges crossing that height survive cancellation. A crossing
is a strictly positive basic solution for
$D_y=(D^\top,y)^\top$ at $D_y\mathbf1$, and every such solution
gives a crossing. The selected end lies below the height, so its
contribution is the \emph{positive} absolute minor computed above.
By Lemma~\ref{lem:anyobjective},
\[
 y^\top g\le \sum_{B:\, D_{y,B}^{-1}D_y\mathbf1>0}|\det D_{y,B}|
 \le V\sqrt{\det D_yD_y^\top}
 =V\sqrt{\det DD^\top}\,\|\operatorname{proj}_{\ker D}y\|.
\]
The last equality subtracts from $y$ its projection onto the row
space of $D$. The bound holds for every fixed choice of ends and,
by continuity, every $y$. Taking $y=g$ gives
$\|g\|\le V\sqrt{\det DD^\top}$.

\stage{Recovering the desired vector}
Now use row $a^\top$ and height $c$, retaining the same rule at infinity. The
support assumption excludes ties at vertices, and the half-space condition excludes flat
rays. The crossing edges now correspond exactly to the bases in $F$. For a crossing with support $B$ the chosen vector lies in
$\ker D$, is supported on $B$, and has $a$-component
$|\det D_{*,B}|$. Hence it equals
$|\det D_{*,B}| E_BD_{*,B}^{-1}e_r$, where $e_r$ is the last
unit vector. Summing gives $C e_r$. Since $\det DD^\top$ is the last principal cofactor, multiplication by
$\|v\|$ proves the bound for $\|Cv\|$.

\stage{Removing genericity}
Approximate $D$ by generic matrices, updating $D\mathbf1$ in $e_*$ and holding $a,c$
fixed. The excluded conditions are finitely many proper polynomial equalities. All
nonnegative basic solutions remain bounded by evaluation against a fixed positive
covector. A limit at a singular support or with a vanishing basic coefficient would
yield a representation on fewer than $r$ labels, by reducing along a dependence if
necessary. All strict bases persist with their orientations. Thus the asserted bound
passes to the limit.

\end{proof}

\Needspace{0.76\textheight}
\subsection{A joint restriction in the primal space}\label{sec:vector}
Return to the attaining pair. For $i\ne h$ put
\[
\fitdisplay{
\begin{gathered}
 q=q_i,\quad t=q_h,\quad b_0=Q_{ih},\quad A=t-b_0,\quad B=q-b_0,\\
 \gamma=A+B,\quad p=p_{ih},\quad \nu=qt-b_0^2,\quad
 z=\mathbb E_p[\lambda\xi_i\xi_h],\\
 \theta=p\mathbf1-z+P(Ae_i+Be_h).
 \end{gathered}
}
\]
By \eqref{calc:geometry-G5}, $z_i=A,z_h=B$ and $Qz=p\mathbf1$. In particular
\[
\fittag{G8}{
\begin{gathered}
 Q\theta=0,\qquad \theta_i=\theta_h=p-\nu,\qquad
 \theta_l\le p-AQ_{li}-BQ_{lh}\quad(l\ne i,h),\\
 \|\theta\|^2\le\gamma(2p-\nu-|q-t|).
 \end{gathered}
}\label{calc:geometry-G8}
\]
We prove the last assertion in the stronger form
\[
\fittag{G8a}{
\|\theta\|^2\le\gamma(2p-\nu+t-q)+2A(p+t-q)y+
                     [A(t+b_0)-\nu/2]y^2,\qquad y\ge-1.
}\label{calc:geometry-G8a}
\]
Taking $y=0$ in both orientations gives \eqref{calc:geometry-G8}, since the same vector occurs.

\stage{Varying the common scale}
For $x>0$ use the matrix $D_*$ obtained by deleting $h$ and giving $i$ two copies of
scale $(1+x)/2$, with $e_*=e$. The count is unchanged. Removing $h$ preserves rank by
$t<1$. The open half-space persists, and fewer than $r$ copies cannot represent $e$.
Here $v=xw_i-w_h$. The right side of \eqref{calc:geometry-G7}, divided by $V^2$, is
\[
\fitdisplay{
x^2q+t-2xb_0+\nu\big[(1+x)^2/2-1-x^2\big].
}
\]
Indeed it is the coefficient of $s$ in the determinant of
$I+[(1+x)^2/2-1]w_iw_i^\top-w_hw_h^\top+s vv^\top$.

\stage{Computing the displaced vector}
Expanding $(1+x\xi_i)(1-\xi_h)$ gives $F/V=1+xq-t-xp$.
At either copy of $i$ the scale cancels that of the basic
solution, leaving $(Ce/V)_i=1-t+b_0$. By \eqref{calc:geometry-G5},
an outside coordinate is $1+x(q-Q_{li})-(t-Q_{lh})-xz_l$.
Thus $(F\mathbf1-Ce)/V$ is obtained from
\[
        Qw-x\theta,\qquad w=x(1-A)e_i-(1+xB)e_h ,
\]
by repeating entry $i$ and removing entry $h$. Indeed, the entries
of $Qw-x\theta$ at these two positions are $x(q-p)-b_0$ and
$x(b_0-p)-t$, respectively. Since $Q\theta=0$, the squared norm
after this change is
\[
   \|Qw\|^2+x^2\|\theta\|^2+[x(q-p)-b_0]^2-[x(b_0-p)-t]^2 .
\]
Comparing, dividing by $x^2$ and setting $y=1/x-1$ gives \eqref{calc:geometry-G8a},
including the endpoint by a limit. This calculation also covers equal columns, for which
$p=\nu=0$ and $\theta=0$.

In \eqref{calc:rows3-2} we test this vector against
$P(e_i+e_h)$. Appendices~\ref{sec:angular} and~\ref{sec:corner}
also use a third coordinate.

\clearpage
\appendix
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\jot}{3pt}
\phantomsection
\addcontentsline{toc}{section}{Guide to the appendices}
\markboth{Guide to the appendices}{}
\section*{Guide to the appendices}
Each title and page number links to the corresponding proof.

\begin{center}
\small
\newcommand{\guideentry}[1]{\ref{sec:#1}&\hyperref[sec:#1]{\nameref*{sec:#1}}&\pageref{sec:#1}\\}
\newcommand{\guidepart}[1]{\addlinespace[4pt]\multicolumn{3}{@{}l}{\color{ink}\textbf{#1}}\\[1pt]}
\renewcommand{\arraystretch}{1.00}
\begin{tabular*}{0.98\linewidth}{@{}l@{\hspace{1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
&Appendix&Page\\\midrule
\guidepart{Gaussian estimates and changes of law}
\guideentry{normal}
\guideentry{translation}
\guideentry{estimators}
\guideentry{interpolation}
\guidepart{Common boundary estimates and the rows at four through six}
\guideentry{ends}
\guideentry{rows}
\guideentry{wide}
\guidepart{Refinements for $a=3$}
\guideentry{score3}
\guideentry{spectrum}
\guideentry{ends3}
\guideentry{rows3}
\guidepart{The signed triple comparison for $a=2$}
\guideentry{cubic}
\guideentry{conditional}
\guideentry{angular}
\guideentry{corner}
\guideentry{coordinates}
\guideentry{arithmetic}
\guidepart{Verification and the four intermediate rounding estimates}
\guideentry{verification}
\guideentry{prices}
\guideentry{seven}
\bottomrule
\end{tabular*}
\end{center}

\stage{Dependencies of the estimates}
For $a\ge11$ use Section~\ref{sec:large}.
At $7\le a\le10$ read Appendix~\ref{sec:prices}, with
Appendix~\ref{sec:seven} for the last two counts at seven.
For $3\le a\le6$ read \ref{sec:normal}--\ref{sec:rows}.
The boundary proof in \ref{sec:ends} uses the score and cost
bounds of \ref{sec:wide} at five and six and the tilted estimate
of \ref{sec:score3}--\ref{sec:ends3} at three.
Appendix~\ref{sec:rows3} supplies the extra constraints at three.
The argument at $a=2$ uses the normal estimates of
\ref{sec:normal}, the threshold family in \ref{sec:score3}
and interpolation from \ref{sec:interpolation}.

\stage{Notation}
The common formulas \eqref{calc:geometry-G1}--\eqref{calc:geometry-G3}
and \eqref{calc:geometry-G9}--\eqref{calc:geometry-G10} are in
Section~\ref{sec:geometry}. The additional geometric estimates
\eqref{calc:geometry-G4}--\eqref{calc:geometry-G8a} are in
Section~\ref{sec:auxiliary}. A pole is a fixed row label.
A mask records the selections in a few positions, sometimes by
their count in a group. All mask integrals vanish on null events.

\par\addvspace{0.6\baselineskip}\noindent\emph{Numerical conventions.}\enspace
Finite decimals in analytic inequalities denote rationals.
A binary64 parameter or subdivision boundary denotes its exact
represented value. All interval tests retain the common endpoints.
\clearpage

\section{One-dimensional normal integrals}\label{sec:normal}
We give the scalar normal estimates used in the translation and threshold arguments. All
integral bounds below use integer sums and rational enclosures.

Use a scalar standard normal $Z$ with density $\phi$ and distribution function $\Phi$. Let
\[
\fitdisplay{
\begin{gathered}
\lambda(x)=\phi(x)/\Phi(x),\qquad h=\log\lambda,\\
m(x)=-h'(x)=x+\lambda(x),\qquad v(x)=m'(x)=1-\lambda(x)m(x).
\end{gathered}
}
\]
The letter $m$ is local to this appendix. The probability density on $t>0$ proportional
to $\exp(xt-t^2/2)$ has normalizer $\Phi(x)/\phi(x)$. Differentiation gives mean $m$ and
variance $v$. Thus $m>0$ and $0<v<1$.

\stage{Monotonicity of the variance}
The survival function $R(t)=\Phi(x-t)/\Phi(x)$ has
strictly increasing hazard $\lambda(x-t)$, since $\lambda'=-\lambda m<0$. Therefore
$R(s+t)<R(s)R(t)$ for $s,t>0$. Integrating over the quadrant gives
\[
 \tfrac12\mathbb E t^2=\int_0^\infty uR(u)\,du
       <\left(\int_0^\infty R(u)\,du\right)^2=m^2,\qquad
 v'=\lambda(m^2-v)>0 .
\]
The bounds on $v$ show that $m$ and $\lambda$ grow at most
linearly. The formula for $\lambda'$ then gives polynomial bounds of every fixed
derivative order and $h$ has at most quadratic growth. All Gaussian differentiations and
integrations by parts below are justified on compact subintervals of positive variances.

\stage{Change of variance}
For $f(s)=\mathbb E h(\sqrt sZ)$ and $\mu(s)=\mathbb E m(\sqrt sZ)$ the identities used are
\[
\fitdisplay{
-f'(s)=\tfrac12\mathbb E v(\sqrt sZ),\quad
 -\frac{f''(s)}2=\frac{\mathbb E[(Z^2-1)v(\sqrt s Z)]}{8s},\quad
 \mu'(s)=\frac{\mathbb E[Z v(\sqrt s Z)]}{2\sqrt s}.
}
\]
Set $s_-=25/63$, $s_+=50/31$. At one the check gives $\mu(1)>0.903$ and $0.4043<\mathbb E
v(Z)<0.405$. On $[s_-,s_+]$ it gives $0.092\le \mu'\le 0.108$ and
\[
\fitdisplay{
0.00484 \le -f''(s)/2\le C+0.006(1-s)_+,\qquad
 C+0.006(1-s_-)/3\le 0.00875 .
}
\]
Taylor's formula with density $2(1-t)$ at $1+t(s-1)$, $0\le t\le1$, therefore gives
\[
\fitdisplay{
-0.00875(s-1)^2\le f(s)-f(1)-f'(1)(s-1)\le-0.00484(s-1)^2.
}
\]
The same bounds give monotonicity of $\mathbb E v(\sqrt s Z)$ on this interval. In
particular it is below $0.405$ for $s\le1$ in the interval.

\subsection{Finite check}

The mesh for $x$ has denominator $M=4096$, the mesh for $Z$ on $[0,5]$ has denominator
$M/2$, and the variance mesh denominator is $D=1024$. Each variance cell meeting
$[s_-,s_+]$ is used in full, even if an endpoint lies outside it.

\stage{The density and its tails}
Compute lower and upper
bounds for $\pi$ by Machin's identity $16\arctan(1/5)-4\arctan(1/239)$ using alternating
partial sums. Integer square tests enclose $1/\sqrt{2\pi}$. At every $0\le x=j/M\le
13/2$, bound $e^{-x^2/2}$ by the partial sums through orders 179 and 180. Taylor's
remainder has the requisite sign for all such $x$. Integrate the same bounds from zero
to $x$, putting a factor $x/(2k+1)$ on the $k$th term. All stored endpoints have
denominator $10^{48}$ with floors for lower and ceilings for upper operations.
Reflection gives $\Phi$ on the negative mesh. Division and the displayed identities give
enclosures of $m,v$ there and on the positive mesh. Positivity of all denominators is
asserted. The additional check on $v'$ uses $\lambda$ at the left endpoint, $m$ at the
right and $v$ at the left.

\stage{Values at variance one}
For the values at one,
integrate the positive and negative arguments together, using the monotonicity of $m,v$
separately on each half. Drop the positive tails for the lower bounds. For an upper
bound on the expectation of $v$ the two tail probabilities suffice.

\stage{Derivatives in the variance}
For the variance
derivatives, on each interval $l\le Z\le u$ of the positive mesh enclose both $\sqrt s
Z$ and $-\sqrt s Z$ by rounding the absolute values out to the $x$ mesh. The code uses
integers bracketing $2\sqrt s$ in units $10^{-12}$ to select the two mesh indices. The
largest possible index is checked. For the odd weight use $v(\sqrt s Z)-v(-\sqrt s Z)$
and the mass $\phi(l)-\phi(u)$. Beyond 5 the integral is between zero and $\phi(5)$. For
the even weight use $v(\sqrt s Z)+v(-\sqrt s Z)$ and the signed mass
$l\phi(l)-u\phi(u)$, reversing the endpoints of the product when this mass is negative.
No mesh interval crosses 1 in its interior. The even tail is between zero and
$10\phi(5)$. The code keeps the common factor $M/2$ on the even masses until division.
Both resulting integrals are checked positive before dividing by the variance factors.

\stage{Integration over a cell}
On the variance cell
$[j/D,(j+1)/D]$ subtract $0.006(1-(j+1)/D)_+$ from the upper bound on $-f''/2$ and take
the maximum over all cells. This is the constant $C$ above. The assertion on $C$ applies
to the integrated Taylor remainder, including the endpoint $s_-$. The same calculation
gives $C\le0.0073$ for use in Appendices~\ref{sec:score3} and~\ref{sec:cubic}.

\section{A translated Gaussian estimate}\label{sec:translation}
We prove the translated row estimate at $a=4$. The argument also fixes notation for the
other quotients. We work at a maximizing pair across counts as in
Sections~\ref{sub:geometry-1}--\ref{sub:geometry-2}, and set $m=a+1$. The proof through
the row estimate needs only those hypotheses giving the Gaussian identity, the common
incidence marginals, the leverage window and isotropy. The numerical constants in
inequalities are rationals.

\subsection{Statement}

Let $u_i=w_i/\sqrt{q_i}$, $R_i=u_i u_i^\top$, $x_{ij}=(u_i^\top u_j)^2$ and
$p_{ij}=\mathbb E_p\xi_i\xi_j$, where $p$ is the determinant law on the strict positive
bases. Use
\[
\fitdisplay{
\begin{gathered}A=\sum_i \xi_iR_i,\quad E=A-I,\quad M_B=\sum_i(\xi_i-q_i)u_i,\quad
 s_i=u_i^\top M_B,\quad S_i=u_i^\top A u_i,\\
\Sigma=(I+\tau E)^{-1},\quad \delta_i=u_i^\top(\Sigma-I)u_i,\quad
              \tau=0.38,\quad \rho=0.276.\end{gathered}
}
\]
Here $\rho$ is a scalar parameter in a rational function and $\delta_i$ is the variance change. Write
\[
\fitdisplay{
D_i=\frac{2mc}{q_i}\sum_{j\ne i}x_{ij}p_{ij},\qquad
 Z_i=m g\,\mathbb E_p\left[(1-\xi_i/(m q_i))
               u_i^\top E^2(I+\rho E)^{-1}u_i\right].
}
\]
Define a score contribution $B_i=\mathbb E_p B_i^{\rm loc}$ by
\[
\fitdisplay{
B_i^{\rm loc}=
 \begin{cases}
 \max\{b s_i^2,\ b_0(s_i-\ell_0\delta_i)^2\}&\xi_i=0,\\
 \max\{b_1s_i^2,\ b_2(s_i-\ell_1|\delta_i|)_+^2\}&\xi_i=1 .
 \end{cases}
}
\]
For $a=4$ use the following coefficients,
\[
\begin{gathered}
 (c,g,\gamma)=(0.00956,0.02570,0.29),\\
 (b,b_0,\ell_0,b_1,b_2,\ell_1)=(0.845,1.090,0.067,0.258,0.754,0.416).
\end{gathered}
\]

\begin{prop}[Translation at the fourth quotient]\label{prop:translation}
With these choices the row contributions satisfy
\[
\fittag{B.1}{
\boxed{\displaystyle
             m D_2\ge\sum_i q_i(D_i+Z_i+B_i).}
}\label{calc:translation-1}
\]
\end{prop}
Here $d=2mc$ in the notation of the main text. At $a=3$ we will use the stronger version
of \hyperref[sec:score3]{the tilted estimate}.

\subsection{Scalar inputs}

Write $h=\log(\phi/\Phi)$ for the normal reverse log hazard, $v=-h''$, and for a scalar
standard Gaussian $Z$ use
\[
\fitdisplay{
f_0(s)=\mathbb E h(\sqrt sZ),\quad \mu(s)=\mathbb E[-h'(\sqrt s Z)],
 \quad \theta(s)=\mathbb E[-h'''(\sqrt sZ)].
}
\]
The interval $1/2.52\le s\le1/0.62$ covers every $\sigma_i=1+\delta_i$ because $0\preceq
A\preceq m I$. On this interval the bounds needed are
\[
\fittag{B.2}{
\begin{gathered}
   0<v<1,\quad v'>0,\quad \mu(1)>0.903,\quad -f_0'(1)>0.20215,\\
   -0.00875(s-1)^2\le f_0(s)-f_0(1)-f_0'(1)(s-1)\le-0.00484(s-1)^2,\\
   0.092\le\frac{\mu(s)-\mu(1)}{s-1}\le 0.108,\qquad
                \mathbb E v(\sqrt s Z)\le 0.41\quad(s\le1).
 \end{gathered}
}\label{calc:translation-2}
\]
At $s=1$ interpret the slope by continuity. Appendix~\ref{sec:normal} gives
\eqref{calc:translation-2} on this entire interval. We use the upper bound $0.405<0.41$
for the mean of $v$ at variance one. The remaining scalar calculations in this appendix
use rational arithmetic and enclosures of natural logarithms.

\subsection{Translation and the sign of the selected variance}

Apply \eqref{eq:changeGaussian} with $\Gamma_B=\mathcal N(-\gamma M_B,\Sigma)$.
By isotropy the part of the cost coming from the mean can be
distributed among individual labels. More precisely,
\[
 D_{\rm KL}(\Gamma_B\Vert\Gamma)=
       \frac{\gamma^2}2\sum_i q_i s_i^2+
       \frac12\tr(\Sigma-I-\log\Sigma),\qquad
 \sum_i q_i s_i^2=\|M_B\|^2 .
\]
The linear term of the translation at variance one contributes
$\gamma\mu(1)\|M_B\|^2$. We first account for this gain and
the cost of the mean. The covariance cost will be treated separately.

\stage{The sign at a selected label}
For a selected label one always has $\delta_i\le0$. In fact, if $G_B$ is the Gram matrix
of the selected unit vectors then $G_B-I$ has diagonal zero. The diagonal of
$G_B(I+\tau(G_B-I))^{-1}$ at the selected slot equals $\sigma_i$ by matrix
multiplication. Expansion to first order with the exact rational remainder gives
\[
\fittag{B.3}{
|\delta_i|=\tau(1-\tau)
       [(G_B-I)^2(I+\tau(G_B-I))^{-1}]_{ii}\le\tau(S_i-1).
}\label{calc:translation-3}
\]
In \eqref{calc:translation-3} the slot $i$ refers to the selected index. The last bound
uses the spectral lower bound $1-\tau$ and $[(G_B-I)^2]_{ii}=S_i-1$.

Put $k=0.108$, $w=0.59$, $k_s=(1-1/m)(0.00875+k^2/(2w))$ and
$B_*=m(0.903\gamma-\gamma^2/2)$. In the covariance contribution reserve a loss
$k_s\delta_i^2$ in units of $D_2$ on each selected label. The first part covers its
scalar remainder in \eqref{calc:translation-2}. For unselected labels retain the lower
credit $0.00484 q_i\delta_i^2$. The linear covariance change uses
$\sum_i(\xi_i-q_i)\delta_i=\operatorname{tr}E(\Sigma-I)\le0$.

We verify the remaining score contribution at a single label in units of $mD_2/q_i$.
Write $s=s_i$, $\delta=\delta_i$.

\stage{An absent label}
When absent,
the multiplier of $h$ is negative, so concavity allows its tangent for a lower bound.
With $k'\in[0.092,0.108]$ from \eqref{calc:translation-2} the available amount is at least
\[
\fitdisplay{
B_*s^2-m\gamma k'\delta s+m(0.00484)\delta^2.
}
\]
Subtract $bs^2$ or $b_0(s-\ell_0\delta)^2$. Both remainders are positive semidefinite,
checked by determinants at the endpoints of the interval for $k'$. The matrix is affine
in $k'$.

\stage{A selected label with $s<0$}
When selected
with $s<0$, the slope error $\gamma(\mu(\sigma_i)-\mu(1))s$ is nonnegative by
\eqref{calc:translation-2}--\eqref{calc:translation-3}. Bound the translation remainder
by $-\gamma^2 s^2/2$ before multiplying by $m(1/q_i-1)$. Thus the contribution is at
least $(B_*-ma\gamma^2/2)s^2\ge b_1s^2$.

\stage{A selected label with $s\ge0$}
When selected
with $s\ge0$, every intermediate translation is nonpositive. Monotonicity of $v$,
\eqref{calc:translation-3} and \eqref{calc:translation-2} bound the expected curvature
in modulus by $0.41$ along the entire segment. Put $d=1/q_i-1\in[0,a]$. The coefficient
of $\delta^2$ left from the reserve $m k_s/q_i$ after paying the selected scalar
remainder is at least
\[
\fitdisplay{
m\left[(1/q_i-1)\frac{k^2}{2w}
       +\left(1-\frac1{m q_i}\right)\left(0.00875+\frac{k^2}{2w}\right)\right].
}
\]
Dropping the nonnegative second term leaves a lower bound for the contribution of
\[
\fitdisplay{
B_*s^2+md\left[-0.41\gamma^2s^2/2-\gamma k|\delta|s+\frac{k^2}{2w}\delta^2\right].
}
\]
It suffices to compare at $d=0,a$ by affinity. The first endpoint works since
$B_*\ge\max(b_1,b_2)$ and $s\ge0$. At $d=a$, completing the square gives the first
selected bound using $0.41+w=1$. For the second put $B_+=B_*-ma(0.41)\gamma^2/2$. When
$s>\ell_1|\delta|$ use $B_+\ge b_2$, $2B_+\ell_1\ge ma\gamma k$ and $B_+\ell_1^2\le ma
k^2/(2w)$, and otherwise use nonnegativity from the first bound.

\subsection{The covariance term}

The terms remaining after the reserve in units of $D_2$ are bounded below by
\[
\fitdisplay{
\operatorname{tr}F(E)-k_s\sum_{i\in B}\delta_i^2,\qquad
 F(x)=0.20215x(1-\sigma)-\tfrac12(\sigma-1-\log\sigma),\quad
                       \sigma=(1+\tau x)^{-1}.
}
\]
We bound this from below by $\operatorname{tr}L(E)$ where
\[
\fitdisplay{
L(x)=2c x^2+\frac{a-x}{m}\frac{g x^2}{1+\rho x}.
}
\]
\stage{Reduction to a measure on two points}
The spectral measure at each selected Gram slot is a probability on $[-1,a]$ of mean
zero. The slot variance change is the integral of $(1-\tau)x/(1+\tau x)$. The required
inequality for one measure is concave in its weights, as it subtracts a positive
multiple of a squared integral. Therefore it suffices to check a single atom at zero and
two atoms $-u,v$ with weights $v/(u+v),u/(u+v)$, $0<u\le1$, $0<v\le a$. Put
\[
\fitdisplay{
D(x)=(1+\tau x)^2[F(x)-L(x)]/x^2
}
\]
with the continuous value at zero. The test is
\[
\fitdisplay{
D(-u)\frac{(1+\tau v)^2}{v}+D(v)\frac{(1-\tau u)^2}{u}
                       \ge k_s \tau^2(1-\tau)^2(u+v).
}
\]
\stage{A rational majorant for the logarithm}
Only the logarithm keeps the two-point test from being polynomial.
For $y>-1$ define
\[
\begin{aligned}
 N_h(y)&=\tfrac12(2+y)^4+\tfrac23 y(2+y)^3+\tfrac13 y^2(2+y)^2
            +\tfrac4{15}y^3(2+y)+\tfrac15 y^4+h y^5,\\
 E_h(y)&=\frac{y}{1+y}+\frac{y^2 N_h(y)}{(1+y)^2(2+y)^4}-\log(1+y).
\end{aligned}
\]
Both errors vanish at zero. The derivatives factor as
\[
 E_0'(y)=-\frac{y^6(5y+6)}{5(1+y)^3(2+y)^5},\qquad
 E_{3/35}'(y)=\frac{y^7(3y+4)}{35(1+y)^3(2+y)^5}.
\]
Thus $E_h(y)\ge0$ for $h=0$ on the negative side and for $h=3/35$
on the positive side. With $y=\tau x$, put $S=(1+\rho x)(2+y)^4$ and
\[
\begin{aligned}
 B_h(x)={}&0.20215\tau(1+y)S-\tfrac12\tau^2(1+\rho x)N_h(y)\\
 &-(1+y)^2(2+y)^4\left[2c(1+\rho x)+g(4-x)/5\right].
\end{aligned}
\]
Substitution gives $S D(x)\ge B_h(x)$ for $x\ne0$ on the appropriate
side. The difference is $S(1+y)^2 E_h(y)/(2x^2)$.

\stage{Four polynomial checks}
Write $d_0=7/10000$, $k_0=k_s\tau^2(1-\tau)^2$ and
\[
 J(x)=\big[d_0(1+\tau x)^2-k_0x(1+x)\big]S
                 +x(1-\tau)^2 B_{3/35}(x).
\]
The following lower bounds hold for every Bernstein coefficient
in the indicated degree on each interval.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
Polynomial & Interval & Degree & Lower bound \\\midrule
$B_0-d_0 S$ & $[-1,0]$ & 7 & $0.000013$\\
$B_{3/35}$ & $[0,4]$ & 7 & $0.0165$\\
$J$ & $[0,5/2]$ & 8 & $0.0023$\\
$J$ & $[5/2,4]$ & 8 & $0.0021$\\\bottomrule
\end{tabular}
\end{center}
For a direct check, substitute $x=l+(r-l)t$ on $[l,r]$ and write
the result as $\sum_{i=0}^n a_i t^i$. The $j$th coefficient is
$\sum_{i\le j}a_i\binom ji/\binom ni$ by the binomial theorem.
These 34 rational comparisons are reproduced in the supplement.
The basis functions $\binom nj t^j(1-t)^{n-j}$ are nonnegative
and sum to one.

It follows that $D(-u)\ge d_0$ and $D(v)\ge0$. Multiply the test
by $v$ and use $(1-\tau u)^2/u\ge(1-\tau)^2$ and $u+v\le1+v$.
The remaining difference is at least $J(v)/S(v)\ge0$.
The atom at zero has zero cost.

Finally $\operatorname{tr}E^2=\sum_{i\ne j}\xi_i\xi_j x_{ij}$ and $I-A/m=\sum
q_i(1-\xi_i/(mq_i))R_i$. Thus $m\mathbb E_p\operatorname{tr}L(E)=\sum q_i(D_i+Z_i)$.
Combining the translation and covariance contributions proves
\eqref{calc:translation-1}.

\section{Spectral and conditional estimates}\label{sec:estimators}
We assume a maximizing pair across counts and use the notation of
\hyperref[sec:translation]{the Gaussian translation}. Multiplicities and scales below
refer to the across-count comparison \eqref{calc:geometry-G1}. All expectations use $p$
unless stated otherwise. We write $b=(a+1)/a$ in this appendix. To avoid a conflict, the
unshifted score coefficient denoted by $b$ in the Gaussian comparison will not occur
below.

\subsection{Redistributing the spectral term}

At each positive basis let $G_B$ be the Gram matrix of its $r$ selected unit vectors, in
basis order. It has the same eigenvalues as $A$. For $i\in B$ put $K_B=I+\rho(G_B-I)$,
$v=(G_B)_{B-i,i}$, and
\[
\fitdisplay{
T_i=\|v\|^2=S_i-1,\quad
 R_i^*=[(G_B-I)^2 K_B^{-1}]_{ii},\qquad
 R_i^{\rm gain}=R_i^*-\frac{T_i}{1+a\rho}.
}
\]
Here $\rho$ is the scalar $0.276$ in the translation. Set the gain to zero off the
selected set. It is nonnegative by $K_B\preceq (1+a\rho)I$. With $Z_i$ from
\eqref{calc:translation-1} of that comparison,
\[
\fittag{C.1}{
\sum_i q_i Z_i
   =g\,\mathbb E\operatorname{tr}\frac{(aI-(A-I))(A-I)^2}{I+\rho(A-I)}
   =g(a+1/\rho)\sum_i\mathbb E R_i^{\rm gain}.
}\label{calc:estimators-1}
\]
Fractions in a single symmetric matrix are defined spectrally. The last equality follows
on each eigenvalue $x$ of $A-I$ from
$(a-x)/(1+\rho x)=(a+1/\rho)[1/(1+\rho x)-1/(1+a\rho)]$.
Consequently one can assign any fixed fraction of the total spectral term to the
selected positions by \eqref{calc:estimators-1}, retaining the rest in the original
assignment. The fraction in this argument is common to the rows.

Choose $n\ge1$ other selected slots. If $H$ is the sum of
their squared correlations with $i$, then
\[
\fittag{C.2}{
R_i^*\ge\frac{H}{1+\rho(n-1)-\rho^2 H}.
}\label{calc:estimators-2}
\]
Indeed put $z=v^\top(K_B)_{-i,-i}^{-1}v$. The Schur complement of $(K_B)_{-i,-i}$ is
$1-\rho^2 z>0$ and block inversion gives $R_i^*=z/(1-\rho^2 z)$. Restricting the test
vectors for $z=\sup_w(2v^\top w-w^\top(K_B)_{-i,-i}w)$ to the subset proves $z\ge
H/(1+\rho(n-1))$, since the restricted Gram matrix has trace $n$. This proves
\eqref{calc:estimators-2} and positivity of its denominator. At $n=0$ take the lower
bound zero. There is no need for the unselected vectors to be orthogonal to the subset.

\subsection{Weighted changes of law}

Let $\pi$ be any probability on the support of $p$, with marginals $h_j=\mathbb
E_\pi\xi_j$. For $0\le h\le1$ and $q>0$ define
\[
\fitdisplay{
C_q(h)=h\log(h/q)-h+q+
 \max_{d=1,2,\ldots}\{h\log d-(d-1)\log b\}
       +\mathbf1_{\{h=0\}}\log b ,
}
\]
with $0\log0=0$. For every positive definite $r$ by $r$ matrix $D$,
\[
\fittag{C.3}{
\boxed{\quad 2\,D_{\rm KL}(\pi\Vert p)\ge
 \sum_j C_{q_j}(h_j)+\log\det D-\sum_j h_j\log(u_j^\top D u_j).\quad}
}\label{calc:estimators-3}
\]
Choose multiplicities $d_j\ge1$ whenever $h_j>0$, and zero otherwise. Let $c_j>0$ on the
former coordinates and zero elsewhere. Use $t_j=c_j/d_j$ on surviving columns in the
comparison. A basis of positive $\pi$-mass contains only
labels with $h_j>0$. Restrict the expectation under $p$ to these
bases and use the logarithmic inequality of
Section~\ref{sec:rowsummary} with $f(B)=\sum_{j\in B}\log c_j$.
The squared expectation accounts for the factor two in
\[
\fitdisplay{
2\sum_j h_j\log c_j-2D_{\rm KL}(\pi\Vert p)
 \le\sum_j(d_j-1)\log b+\log\det\left(\sum_{d_j>0}q_j
                  (c_j^2/d_j)u_j u_j^\top\right).
}
\]
Here and below the terms with $h_j=c_j=0$ vanish on the left. The scatter is positive
definite since at least one basis survives. Bound its log determinant by
$\operatorname{tr}(D\,\mathrm{scatter})-r-\log\det D$ using $\log x\le x-1$ on the
conjugated matrix. Optimize at $c_j^2=d_j h_j/(q_j u_j^\top D u_j)$ for $h_j>0$. Use
$\sum h_j=\sum q_j=r$ and maximize each remaining summand over the multiplicities. This
gives \eqref{calc:estimators-3}.

\subsection{A simultaneous bound on the leading patterns and the remaining score}

Fix a pole $i$ and put $x_j=(u_i^\top u_j)^2$, $\rho_j=u_i^\top u_j$. Divide the indices
into a leading set $I$ and its complement $T$. Put
\[
\fitdisplay{
W=\sum_T x_j,\qquad Y=\sum_T \rho_j(\xi_j-q_j),\qquad
 U=\sum_T x_j\xi_j .
}
\]
For $j\in I$ use any $d_j\in\mathbb Z_{\ge0}$ and $c_j>0$ if $d_j>0$, $c_j=0$ otherwise.
Put $d'_j=c_j^2/d_j$ on surviving slots and zero on deleted slots. Write
$c(B)=\prod_{j\in I\cap B} c_j$. Take any $\alpha>-1$ and $s\in\mathbb R$. If
$C_q(h)\ge\kappa(h-q)^2$ on the entire leverage window, then
\[
\fittag{C.4}{
\begin{aligned}
 2\log\mathbb E_p[c(B)\exp(sY-\alpha U/2)]\ \le\
 &-\log(1+\alpha)+s^2 W/\kappa\\
 &+\sum_{j\in I}\{(d_j-1)\log b+q_j[d'_j(1+\alpha x_j)-1]\}.
\end{aligned}
}\label{calc:estimators-4}
\]
One may replace $\alpha U$ on the left by $\sum_T\xi_j\log(1+\alpha x_j)$ for a stronger
estimate. The row computations use the refinements in the interpolation proof, equations
\eqref{calc:interpolation-3}--\eqref{calc:interpolation-4}.

To prove the stronger version, take $D=I_r+\alpha u_i u_i^\top$ in
\eqref{calc:estimators-3} and tilt $p$ by the nonnegative integrand on the left,
normalized to a probability. With zero total mass interpret the left side as $-\infty$.
At positive total mass, twice the log expectation equals twice the new mean of the log
integrand minus twice the relative entropy. On $T$ the logarithm involving $D$ cancels,
leaving terms bounded by
\[
\fitdisplay{
2s\rho_j(h_j-q_j)-C_{q_j}(h_j)\le s^2x_j/\kappa.
}
\]
For each $j\in I$ the surviving-coordinate inequality is
\[
\fitdisplay{
h_j\log(c_j^2(1+\alpha x_j))-C_{q_j}(h_j)
       \le(d_j-1)\log b+q_j[d'_j(1+\alpha x_j)-1].
}
\]
Use the indicated term of the integer maximum and $h\log(L/h)+h\le L$ at
$L=q_jd'_j(1+\alpha x_j)$. The inequality also holds at a deleted slot, since its
marginal vanishes and $C_{q_j}(0)=q_j+\log b$. This proves \eqref{calc:estimators-4}.
The exponent involving $q_j$ on the right cannot be replaced without adjustment by a
centered determinant expression with a standalone $\alpha$. In that convention the
standalone term is $\alpha\sum_I q_j x_j$.

A linear consequence uses any partition into events $E_n$ on which $c(B)=c_n$ is
constant. At any real slopes $r_n$ it bounds
\[
\fitdisplay{
\sum_n c_n e^{r_n}\big[
       (1-r_n)p(E_n)+\mathbb E_p\mathbf1_{E_n}(sY-\alpha U/2)\big]
}
\]
above by the exponential of half the right side of \eqref{calc:estimators-4}. This
follows from the tangent to the exponential at each $r_n$. Allowing a separate slope on
each pattern does not permit changing $s$, $\alpha$, or any individual multiplicity
between patterns. A selected subset of events can be used in the sum since the original
integrand is nonnegative.

\subsection{A covariance consequence with an additional moment}

Let $Z=(\xi_I,U,Y)$ and write $\Sigma_Z$ for its $p$ covariance. For $j\in I$ let $v_j$
be the corresponding coordinate vector of $\mathbb R^{|I|+2}$ and for $j\in T$ take
$v_j=(0,\ldots,0,x_j,\rho_j)$. Set $b_i'=\sum_j q_jx_j v_j$. Then
\[
\fittag{C.5}{
\Sigma_Z\ \preceq\ 2\left(\sum_j q_jv_j v_j^\top-b_i'(b_i')^\top\right).
}\label{calc:estimators-5}
\]
Indeed $C\preceq 2C_\nu$ by the scale Hessian. For any coefficients $a_j$ the subtracted
quadratic form of the entrywise square of $Q$ is
$\|\sum q_ja_j u_j u_j^\top\|_F^2\ge(\sum q_j x_j a_j)^2$ after testing against $u_i
u_i^\top$. Apply this to $a_j=\langle z,v_j\rangle$. The covariance of the means
conditioned on any partition may replace the left side by total variance. The same
signed third moment $\sum_T q_j\rho_j^3$ occurs in two places on the right of
\eqref{calc:estimators-5}.

\subsection{Stronger estimates for a projected sum}

For $a=4,3$ set $\beta=0.191,0.246$, respectively, and $A_0=1.425$. Then throughout the
leverage window and $0\le h\le1$ we have
\[
\fittag{C.6}{
C_q(h)\ \ge\
 \max\left\{\frac{(h-q)^2}{A_0q+\beta},
            \frac{3(h-q)^2}{2(h+2q)}\right\}.
}\label{calc:estimators-6}
\]
\stage{The second bound}
Use multiplicity one alone. Subtract the rational function from $t\log
t-t+1$ in the variable $t=h/q$, using $q=1$ in the rational function. The difference has
value and derivative zero at one. Its second derivative $1/t-27/(t+2)^3$ is nonnegative
by the arithmetic--geometric mean inequality, and the endpoint follows by continuity.

\stage{The first bound}
Use the following integer multiplicities $d$, testing both
choices at a shared endpoint.
\[
\begin{array}{c|cc|ccc}
 a&u&v&d\ \text{on }[0,u]&d\ \text{on }[u,v]&d\ \text{on }[v,1]\\ \hline
 4&0.322&0.6&1&2&4\\
 3&0.4151&0.8&1&2&3
\end{array}
\]
On the first interval the ratio of the cost for $d=1$ to
$(h-q)^2$, extended across $h=q$, is
\[
                 \int_0^1\frac{1-s}{q+s(h-q)}\,ds .
\]
It decreases in $h$, so only $u$ has to be checked. On the other
two intervals the difference between the chosen cost and the
desired lower bound has second derivative
$1/h-2/(A_0q+\beta)\le0$. Check both ends of each interval.

This leaves five tests per quotient. Divide the leverage
interval into $64$ equal parts for each test. At fixed $h$ replace
$h\log(dh/q)$ by its tangent in $q$ at each cell midpoint, bounding the logarithm below.
The remaining difference is concave in $q$ as the subtracted quadratic over a positive
affine denominator is convex. This justifies the endpoint test. The logarithm bounds
reduce to $[1,2]$ by powers of two and use the odd series through degree 79 with the
error bound of Appendix~\ref{sec:verification}.

Here are three variants of \eqref{calc:estimators-4}. Set $T_q=\sum_{j\in T}q_j x_j$,
$0\le x_j\le t_*$ on $T$. Replace the exponential in \eqref{calc:estimators-4} by
$\exp(sY+(\gamma-\alpha/2)U)$ and replace $s^2W/\kappa$ on the right by $R$. The
following choices are valid.
\[
\fittag{C.7}{
\begin{array}{c|c|c|c}
  &s&\gamma&R\\\hline
 \mathrm{i}&\text{any real}&0&s^2(A_0 T_q+\beta W)\\
 \mathrm{ii}&\text{any real}&-s^2/3&4s^2 T_q/3\\
 \mathrm{iii}&0&v/(2t_*)&[(e^v/d-1)T_q+(d-1)W\log b]/t_*
\end{array}
}\label{calc:estimators-7}
\]
Line iii is for $t_*>0$, $v\in\mathbb R$, and $d$ a positive integer. To see the first
two bounds, use \eqref{calc:estimators-3} as in \eqref{calc:estimators-4}. The remaining
contribution at each $j\in T$ beyond the head and matrix terms is at most
\[
\fitdisplay{
2s\rho_j(h_j-q_j)+2\gamma x_j h_j-C_{q_j}(h_j).
}
\]
Complete the square using each denominator in \eqref{calc:estimators-6}. In the second
comparison the coefficient of $x_j h_j$ cancels. For the third use nonnegativity to
retain $x_j/t_*$ times the cost at multiplicity $d$, then use $vh-C_q(h)\le
q(e^v/d-1)+(d-1)\log b$. The argument works even if the cost at this single multiplicity
is negative. When $W=0$ the first two inequalities hold with $Y=U=0$. No limit using a
reciprocal of $t_*$ is necessary.

\section{Real multiplicities and conditional costs}\label{sec:interpolation}
These comparisons hold at any maximizing pair across counts. Use the notation and the
determinant comparison of \hyperref[sec:estimators]{the two-law estimates}, and let
$\ell=1/(a+1)$, $u=1/a$, $b=(a+1)/a$. We give the general interpolation first and then
prove the sharper cost at $a=4,3$.

\subsection{An exact comparison at real multiplicities}

Define the continuous function
\[
\fitdisplay{
f(d)=b^{n-1}(1+(d-n)/a),\qquad n=\lfloor d\rfloor,\quad d\ge0 .
}
\]
At zero it equals $b^{-1}$. For every real vector $d\ge0$ and every vector of positive scales $t$,
\[
\fittag{D.1}{
\boxed{\displaystyle
    \left(\mathbb E_p\prod_{j\in B}d_jt_j\right)^2\ \le\
       \prod_j f(d_j)\ \mathbb E_\nu\prod_{j\in B}d_jt_j^2 .}
}\label{calc:interpolation-1}
\]
We give a deterministic interpolation argument. Put
$A(d)=\mathbb E_p\prod_{j\in B}d_jt_j$,
$C(d)=\mathbb E_\nu\prod_{j\in B}d_jt_j^2$ and
$L(d)=\prod_j f(d_j)>0$. For a real scalar $s$ consider
\[
                 2s A(d)\le s^2 L(d)+C(d).
\]
At integer vectors this follows by completing a square in
\eqref{calc:geometry-G1}, including when the list loses rank.
With $s$ fixed, both sides are affine in each count on every unit
interval. Interpolating one coordinate at a time proves the inequality
for every $d\ge0$. Taking $s=A(d)/L(d)$ gives
\eqref{calc:interpolation-1}.

For $0\le h\le1$ put
\[
\fitdisplay{
K(h)=\sup_{d\ge0}\{h\log d-\log f(d)\},\qquad
 C_q^+(h)=h\log(h/q)-h+q+K(h).
}
\]
Use $0\log0=0$ and $h\log0=-\infty$ for $h>0$. In \eqref{calc:estimators-3} of
\hyperref[sec:estimators]{the two-law estimates} replace $C_q$ by $C_q^+$. Its proof
goes through verbatim with \eqref{calc:interpolation-1}. The choice $d=1$ gives
$K(h)\ge0$, and all the integer terms are available, including deletion. A finite recipe
for the supremum on $[0,1]$ is to check each interval $[n,n+1]$ for $0\le n<a$. For
$0<h<1$ use the point $h(a-n)/(1-h)$ clipped to this interval. This follows by
differentiating $h\log d-\log f(d)$. At $h=0$ use zero and at $h=1$ use $a$. For $n\ge
a$ the expression is nonincreasing, so no larger value is missed.

Write $k(h,p)=h\log(h/p)+(1-h)\log((1-h)/(1-p))$. The first two intervals yield
\[
\fittag{D.2}{
K(h)\ge
 \begin{cases}
 k(h,\ell),&0\le h\le\ell,\\
 k(h,u),&u\le h\le2\ell .
 \end{cases}
}\label{calc:interpolation-2}
\]
For the first take $d=ah/(1-h)$ and for the second take $d=(a-1)h/(1-h)$. We use
\eqref{calc:interpolation-2} for $a=4,3$.

\subsection{A sharper quadratic comparison}

For $a=4,3$, $q\in[\ell,u]$ and $0\le h\le1$,
\[
\fittag{D.3}{
\boxed{\displaystyle C_q^+(h)\ge\frac{3(h-q)^2}{4q+2u}.}
}\label{calc:interpolation-3}
\]
The constant at $q=u$ is sharp as $h$ increases to $u$. Indeed for $\ell\le h\le u$ the
maximum in $K$ is zero. For $0<d\le1$ and on $[1,2]$ this follows by the derivative
test. On each later interval $[n,n+1]$, $n\ge2$, the derivative is nonpositive for $h\le
u$.

For $h\le u$ use the second bound in \eqref{calc:estimators-6} of
\hyperref[sec:estimators]{the two-law estimates}. For $u\le h\le2\ell$, put $D=h-q$,
$H=h-u$, $s_*=q+3D/5$. The remainder
\[
\fitdisplay{
A(h)=h\log(h/q)-h+q-\frac{3(h-q)^2}{2(h+2q)}
}
\]
has value and first derivative zero at $q$ and
\[
\fitdisplay{
A''(s)=\frac{(s-q)^2(s+8q)}{s(s+2q)^3}.
}
\]
The factor $(1+8q/s)(s+2q)^{-3}$ is convex as a product of two positive decreasing
convex functions. In $A(h)=\int_q^h(h-s)A''(s)\,ds$ the
weight $(h-s)(s-q)^2$ has integral $D^4/12$. For $D>0$ its
normalization has mean $s_*$. Jensen's inequality bounds the
average of the convex factor below by its value at $s_*$, giving
\[
\fitdisplay{
A(h)\ge \frac{D^4}{12}\frac{1+8q/s_*}{(s_*+2q)^3}.
}
\]
At $D=0$ both sides vanish. Also $k(h,u)\ge2H^2$ since its
value and first derivative vanish at $u$ and its second derivative
in $h$ is $1/[h(1-h)]\ge4$. The
difference between the desired rational expression and the one in $A(h)$ is $3H
D^2/[2(h+2q)(u+2q)]$. It is covered by $A(h)+2H^2$ using the arithmetic--geometric mean
inequality, since
\[
\fitdisplay{
\frac23\frac{(1+8q/s_*)(h+2q)^2(u+2q)^2}{(s_*+2q)^3}>\frac94.
}
\]
To check this put $t=h/q\in[1,2]$, $z=1+3(t-1)/5$. The function $(1+8/z)(t+2)^2/(z+2)^3$
decreases, as its logarithmic derivative is
$-4.8/[z(z+8)]+2/(t+2)-1.8/(z+2)<0$ using $z\le\min(t,1.6)$. Take $t=2$, $u/q\ge1$ and
$q\ge1/5$. This proves \eqref{calc:interpolation-3} in the middle range.

For $2\ell\le h\le1$ split at $h_*=0.6$ for $a=4$ and $0.8$ for $a=3$. Use $d=2$ on the
first part and $d=a$ on the second. The difference to be checked is concave in $h$ since
$1/h\le 6/(4q+2u)$ there. At $2\ell$ the previous proof used precisely $d=2$. For each
of the three remaining endpoint tests we use eight equal leverage intervals. On each
leverage cell the tangent estimate for $-\log q$ and the concavity after subtraction of
a quadratic over a positive affine denominator justify checking only its two endpoints,
as in \hyperref[sec:estimators]{the original cost check}.

\subsection{Joint exponential tests}

In \eqref{calc:estimators-4} and \eqref{calc:estimators-7} of
\hyperref[sec:estimators]{the two-law estimates}, any leading multiplicity may now be
real and nonnegative, with cost $\log f(d_j)$ in place of $(d_j-1)\log b$. Write
$U,Y,W,T_q,t_*$ as there. For the exponential $\exp(sY+(\gamma-\alpha/2)U)$ the
following choices of the upper term $R$ and of $\gamma$ are valid.
\[
\fittag{D.4}{
\begin{array}{c|c|c}
 s&\gamma&R\\\hline
 \text{any}&0&s^2(4T_q+2uW)/3\\
 \text{any}&-s^2/3+\log d/(2t_*)&4s^2 T_q/3+W\log f(d)/t_*\\
 0&v/(2t_*)&[(e^v/d-1)T_q+W\log f(d)]/t_*
\end{array}
}\label{calc:interpolation-4}
\]
The last two tests take $t_*>0$, $d>0$ and the last uses any $v\in\mathbb R$. In the
second line use the rational lower bound $3(h-q)^2/[2(h+2q)]$ for the Poisson term only.
In addition, retain $(x_j/t_*)[h_j\log d-\log f(d)]$ from $K(h_j)$. The coefficient of
$h_j$ cancels after completing the square as before. The first line uses
\eqref{calc:interpolation-3}, and the third is the test in Appendix~\ref{sec:estimators}
with \eqref{calc:interpolation-1}. All inequalities use the same original law. A bound
maximizing over tests on a row is valid, while addition of bounds on the same quantity
requires a separate justification.

\section{A common boundary estimate for the row programs}\label{sec:ends}

The ordering of the row already pays for much of the entropy
gap near $v=0,1$. When this bound falls short, a basis must
sometimes miss the first $a$ labels near zero or select at least
two of the first $a+1$ near one. Either event forces a large
signed score.

\begin{prop}[Reduction to interior rows]\label{prop:ends}
Fix an attaining pair across counts with $r\ge2$ and $3\le a\le6$.
Put $m=a+1$, $\epsilon=1/2048$. At a pole $i$
order $x_j=x_{ij}$ decreasingly, with the pole first in a tie.
Write $v=v_i$, $K=K_i$, $P=P_a$ and take $L_i$ from
Section~\ref{sec:choice}. If $0<v<1$ and $L_i\le F_i$, then
\[
        \epsilon<v<1-\epsilon,\qquad x_{a-1}>0.34 .
\]
At $v=0,1$ one has $L_i\ge F_i=0$.
\end{prop}

\subsection{The common inputs}
We use two lower bounds on the \emph{same} $L_i$.
Let $B_i^{\rm loc}$ denote the local score contribution before expectation, with
tilt zero at three. Then
\[
\fittag{E.1}{
 L_i\ge \frac{0.081 K}{2(a+v)}+\mathbb E_p B_i^{\rm loc},\qquad
 L_i\ge \frac{0.095 K}{2(a+v)}-0.00061 .
}\label{calc:ends-1}
\]
At three take \eqref{calc:ends3-2} at $0$ and $0.012$, since
$4.2(0.012)^2<0.00061$. At four through six use
\eqref{eq:K} with $d=0.0956$ or $0.097$ and discard the
nonnegative spectral costs. In these three cases the first
bound also holds with $0.081$ replaced by $d$.

Write $s=s_i$ and let $\delta_i$ be the variance change. On an
absent pole $B_i^{\rm loc}\ge0.73s^2$. At a selected pole
$|\delta_i|\le0.38(S_i-1)$ and
\[
 B_i^{\rm loc}\ge b_+(s-c_+|\delta_i|)_+^2,\qquad
 (b_+,c_+)=
 \begin{cases}
 (0.693,0.416)&a=3,4,\\
 (0.72,0.66)&a=5,6 .
 \end{cases}
\]
These are weakenings of \eqref{calc:score3-4}, \eqref{calc:score3-6}
and the bounds in Appendices~\ref{sec:translation} and \ref{sec:wide}.
In particular $B_i^{\rm loc}\ge0$, which settles $v=0,1$ by \eqref{eq:transport}.

Condition the basis law on an event $A$ of probability $p>0$.
Its relative entropy with respect to the original law is
$\log(1/p)$, since the density on $A$ is $1/p$. Write
$h_j=\mathbb E[\xi_j\mid A]$. In \eqref{calc:estimators-3} take
the identity matrix. Each cost is at least
$\tfrac32(h_j-q_j)^2$ by \eqref{calc:interpolation-3} at three
and four and by Section~\ref{sub:wide-cost} at five and six.
Thus $\sum_j(h_j-q_j)^2\le\tfrac43\log(1/p)$.
For a group $T$ put $W=\sum_{j\in T}x_j$. The Cauchy--Schwarz
inequality for the correlations and marginal displacements gives
\[
\fittag{E.2}{
 \left|\sum_{j\in T}\rho_{ij}(h_j-q_j)\right|
 \le \sqrt{W\sum_{j\in T}(h_j-q_j)^2}
 \le \sqrt{\tfrac43 W\log(1/p)} .
}\label{calc:ends-2}
\]

\stage{A small leading entry}
If $x_{a-1}\le0.34$, the entries from that position on sum to at
least $2+v$. Thus $K\ge0.66(2+v)$. In \eqref{calc:ends-1} the
second bound now exceeds the tangent to $P$ at $t=0.46$.
Indeed the difference
\[
 \frac{0.095\cdot0.66(2+v)}{2(a+v)}-0.00061-P(t)-P'(t)(v-t)
\]
is concave and exceeds $0.0005$ at $v=0,1$ for $a=3,4,5,6$.
At either endpoint the tangent equals
$\tfrac m2[z-\log(1+z)]$ for $z=(v-t)/(a+t)$. To check the eight
rational bounds use
$z-\log(1+z)\le z^2/2-z^3/(3(1+z))$, obtained by integrating
$u-u^2/(1+u)$ from $0$ to $z$.

\subsection{Missing the first group}
Suppose $0<v\le\epsilon$. Set $L=\sum_{j\le a}(1-x_j)$,
$W=\sum_{j>a}x_j=v+L$. With $z=x_m$ the ordering gives
\[
       K\ge zL+(1-z)W=L+(1-z)v .
\]
We compare with $P(v)\le p_0v$, where $p_0=P'(0)$.
If $L\ge8v$, then $K\ge8v$. For $L\le8v$ every leading deficit
and every outside entry is at most $9\epsilon$, so
$K\ge0.99(v+2L)$. Thus $L\ge2.95v$ suffices by
\[
             \frac{0.081(0.99)(6.9)}{2(a+\epsilon)}>p_0 .
\]

Otherwise write $x=L/v$. By isotropy the probability of missing
all $a$ labels is at least
\[
 1-\sum_{j\le a}q_j
   =\sum_{j>a}q_j x_j-\sum_{j\le a}q_j(1-x_j)
   \ge W/m-L/a=(1-x/a)v/m\ge v/240 .
\]
All leading correlations are positive by Section~\ref{sub:geometry-4}.
On this event their contribution to $s$ is at most $-(1-W/a)$
since $\sqrt{x_j}\ge x_j$. By \eqref{calc:ends-2} the outside
conditional mean has magnitude at most
$\sqrt{(16/3)v\log(240/v)}<0.185$, since $W\le4v$.
Thus the conditional mean of $s$ is below $-0.81$.
The pole is absent on this event. Jensen's inequality for the
square gives a conditional mean of $s^2$ at least $(0.81)^2$.
Multiplying by the event probability and adding the first term
of \eqref{calc:ends-1} gives
\[
 \frac{L_i}{v}\ge
 \frac{0.081(0.99)(1+2x)}{2(a+\epsilon)}
       +0.73(0.81)^2\frac{1-x/a}{m}>p_0 .
\]
The last comparison is affine in $x$, with endpoints $0,2.95$.

\subsection{Hitting the first group at least twice}
Suppose $0<h=1-v\le\epsilon$. Put $L'=\sum_{j\le m}(1-x_j)$
and $W=\sum_{j>m}x_j=L'-h$. Now $P(v)\le p_1h$, with
$p_1=-P'(1)$. The same ordering bound gives $K\ge vL'$.
For $L'\le8h$ we also have $K\ge(1-8\epsilon)(2L'-h)$.
Thus $L'\ge4.5h$ suffices, splitting at $8h$ and using
\[
                 \frac{0.081(1-8\epsilon)8}{2m}>p_1 .
\]

In the remaining range write $x=L'/h\in[1,4.5]$,
$n=\sum_{j\le m}\xi_j$, $A=\{n\ge2\}$, $p=\Pr(A)$ and
$l=\mathbb E(n-1)_+$. Two lower bounds on the same excess
count are essential. Isotropy gives $l\ge\mathbb E n-1\ge L'/m-W/a$.
When the pole occurs, every further selection contributes to this
excess. Thus the pair inequality gives
\[
 l\ge\sum_{j\le m,\,j\ne i}p_{ij}\ge\frac{L'}{2m^2},\qquad
 \frac lh\ge\max\left\{\frac{1-x/m}{a},\frac{x}{2m^2}\right\}
       \ge\frac1{a+2m}\ge\frac1{20}.
\]
In particular $0<p\le l$. On $A$ the leading correlations are
positive and their part of $s$ is at least
$(1-L')n-1-L'/a\ge0.994(n-1)$. By \eqref{calc:ends-2} the outside
contribution integrated over $A$ has magnitude at most
\[
       l\sqrt{(14/3)h\log(20/h)}<0.156l ,
\]
since $W\le3.5h$. For $p\ge h/20$ use $p\le l$ directly.
For smaller $p$ use that $p\sqrt{\log(1/p)}$ increases up to $h/20$.

At a selected pole $S_i-1\le n-1+3.5\epsilon$ on $A$. Hence
$c_+|\delta_i|\le\sigma(n-1)$ with $\sigma=0.159$ at three and
four and $0.252$ at five and six. The bound
$B_i^{\rm loc}\ge b_+(s-\sigma(n-1))_+^2$ on $A$ also holds if the pole is absent.
Put $Y=(s-\sigma(n-1))_+$. The preceding bounds give
$\mathbb E[\mathbf1_A Y]\ge(0.994-0.156-\sigma)l$. The
Cauchy--Schwarz inequality gives
$p\,\mathbb E[\mathbf1_A Y^2]\ge(\mathbb E[\mathbf1_A Y])^2$.
Since $p\le l$, it follows that
\[
 \mathbb E B_i^{\rm loc}\ge b_+(0.994-0.156-\sigma)^2l^2/p
     \ge\gamma l,\qquad
 \gamma=\begin{cases}0.30&a=3,4,\\0.245&a=5,6.\end{cases}
\]
Consequently
\[
 \frac{L_i}{h}\ge
 \frac{0.081(1-8\epsilon)(2x-1)}{2m}
 +\gamma\max\left\{\frac{1-x/m}{a},\frac{x}{2m^2}\right\}>p_1 .
\]
Check the endpoints $1,4.5$ and the intersection $2m^2/(a+2m)$
when it lies between them. All comparisons with $p_0,p_1$
above have margin greater than $0.0005$ using the logarithm
bounds of Appendix~\ref{sec:verification}. The two bounds
involving $v\log(240/v)$ and $h\log(20/h)$ take their maxima
at $\epsilon$. The rational checks are in \texttt{estimates/endpoints.py}.
This proves Proposition~\ref{prop:ends}.

\Needspace{16\baselineskip}
\section{The common finite comparison}\label{sec:rows}
A row violating the desired inequality determines a probability
distribution on finitely many events. We describe its variables
and the constraints they satisfy at $a=4$. The proof uses them
in the following order.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Question & Sections\\\midrule
Which rows can fail? & \ref{sub:rows-1}--\ref{sub:rows-2}\\
What information does one event retain? & \ref{sub:rows-3}--\ref{sub:rows-5}\\
What is the smallest possible contribution? & \ref{sub:rows-6}--\ref{sub:rows-8}\\
How is a strict lower bound certified? & \ref{sub:rows-9}\\\bottomrule
\end{tabular}
\end{center}
Appendices~\ref{sec:wide} and~\ref{sec:rows3} specify the changes
for the other quotients. Binary64 thresholds are shared at every
interface. Tangency points and common fractions can be chosen
arbitrarily within the stated domains.

\subsection{From the entropy gap to an individual pole}\label{sub:rows-1}

Use Sections~\ref{sec:rowsummary} and \ref{sec:finite} with
$a=4$, $m=5$, $\ell=1/m$, $u=1/a$, $b=m/a$.
Fix the pole $i$. Write $r_l=u_i^\top u_l$, $x_l=r_l^2$,
$R_l=u_lu_l^\top$, $P=I-Q$ and $v=v_i$. Order by decreasing $x_l$,
putting $i$ first in a tie. We have $\sum_l q_lx_l=1$ and
$\sum_l x_l=a+v$. All expectations use $p$ unless indicated.
For $v_0\in[0,1]$ and $q_*=(a+v_0)^{-1}$, expansion of
\eqref{eq:target} gives the identity
\[
\fittag{F.1}{
\begin{aligned}
 F_i&=P_0+P_0'(v-v_0)-J_*,\\
 P_0&=\frac m2\left[\log(1+v_0/a)-v_0\log b\right],\qquad
 P'_0=\frac m2(q_*-\log b),\\
 J_*&=\frac m2\sum_l x_l\,[q_l\log(q_l/q_*)-q_l+q_*]\ge0 .
 \end{aligned}
}\label{calc:rows-1}
\]
We retain $J_*$ to account for the variation of the leverages
within the row. Dropping it at $v_0=v$ recovers $F_i\le P_a(v)$.
The allocation uses the single value of $\chi$ in
Section~\ref{sec:choice} for every pole.

\subsection{Domain of the fourth-quotient cover}\label{sub:rows-2}

Order the positions as $i$, a group $H$ of $k=c-1$ further labels, explicit labels
$j,t'$, and the residual set $T_*$. Define
\[
\fitdisplay{
\begin{gathered}
d_h=1-x_h\quad (h\in H),\qquad L=\sum_H d_h,\quad
 z=x_j,\quad t=x_{t'},\\
w=\sum_{T_*}x_l,\qquad
 z+t+w-L=a-c+v .
\end{gathered}
}
\]
Here $c$ counts labels. It is unrelated to the coefficient $c$ in
the Gaussian estimate. A lower bound on the $x_h$ in $H$ is denoted by $y$. We use the signs supplied by
Section~\ref{sub:geometry-4}. The inequality $\|w_i-w_l\|^2\le b^a/a$ and $\ell\le
q_l,q_i$ exclude $r_l\le0$ when $x_l>(b^m/2-1)^2$. In particular $x_l\ge 0.277$ suffices
at $a=4$, and $x_l\ge 0.337$ at $a=3$. The strict numerical separation from the true
threshold is important at the endpoints.

Let $s_0$ be the upper endpoint of the enclosure of $0.277$ used
by the code. Proposition~\ref{prop:ends} gives
$x_3>0.34>0.277001\ge s_0$ at every failing interior pole.

\stage{The four possible orderings}
For all remaining rows every label in the group $H$ has positive
sign in the following cover. Write $R$ and $Z_0$ for the binary64
inputs $0.76$ and $0.43$, respectively. The thresholds are shared at boundaries.

\begin{center}\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.16}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}cccc@{}}\toprule
Mode & $c$ & Restriction on the leading entries & Additional constraints\\\midrule
0 & 4 & $x_4\ge s_0$ & $z=x_5\le Z_0$\\
1 & 4 & $x_4\ge R$ & $z=x_5\ge Z_0$\\
2 & 3 & $x_3\ge s_0$ & $z=x_4\le s_0$\\
3 & 3 & $x_3\ge s_0$ & $Z_0\le z=x_4\le R$, $t=x_5\ge Z_0$\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

To see coverage, suppose $x_3>s_0$. If $x_4\le s_0$ use mode 2. Otherwise $x_5\le Z_0$
gives mode 0, and $x_5>Z_0$ gives mode 1 or 3 according as $x_4\ge R$ or $x_4<R$. In the
last branch $x_4\ge x_5>Z_0$ as required. All signs of $j,t'$ are tried, restricting the
corresponding $x$ to $[0,s_0]$ if a negative sign is used. This gives eleven roots. A
zero correlation may be assigned either sign. There is a residual label even in rank two
since $N\ge ar\ge8$. In this cover $1/2048\le v\le1-1/2048$. The excluded intervals are
proved analytically in Appendix~\ref{sec:ends}.

Trimming intersects the defining affine relation with the box in each variable, requires
$t\le z$, $y\ge\max(z,1-L)$ as a lower bound, $L\le k(1-y)$ and $z\le1-L/k$. These
intersections preserve every ordered row, since $y$ is a lower bound for each leading
entry and $z$ is at most their average. Lower bounds before constructing the program are
\[
\fittag{F.2}{
\begin{aligned}
 K&\ge L+(1-z)(a-c+v)+(z-t)(t+w),\\
 K&\ge yL+z(1-z)+t(1-t)+(1-\min(t,w))w.
 \end{aligned}
}\label{calc:rows-2}
\]
For the second bound, a head entry contributes at least $y(1-x_l)$,
and a residual entry is at most both $t$ and $w$. In fact the
second expression dominates the first pointwise. Substitution of
$a-c+v=z+t+w-L$ gives their difference as
\[
                (y-z)L+\big(t-\min(t,w)\big)w\ge0 .
\]
We retain both expressions for interval evaluation because the
balance relation need not hold between independently chosen
endpoints. Use
\eqref{eq:K} with $\eta=0$ and the tangent in \eqref{calc:rows-1}
above. A direct acceptance requires strict separation of interval endpoints. Every split
is into two closed boxes sharing their splitting coordinate.

\subsection{Variables and feasible points of the finite program}\label{sub:rows-3}

The following definitions describe a feasible point supplied by a putative row. In
particular a feasible point returned by an optimizer need not have this origin. Group
the bases by masks $n=(i',h',j',t'')$ giving the pole indicator, the number selected in
$H$, and the indicators of the two explicit positions. Denote averaging with the mask
indicator by $\langle\cdot\rangle_n$. For each mask use
\[
\fitdisplay{
\begin{gathered}
 p_n=\langle1\rangle_n,\quad d_n=\left\langle\sum_H d_h\xi_h\right\rangle_n,
 \quad z_n=z p_n,\quad t_n=t p_n,\quad s_n=\langle s_i\rangle_n,\\
 U=\sum_{T_*}x_l\xi_l,\qquad G_n=\langle U\rangle_n,\quad
 b_n=\langle\sum_{T_*}\alpha_l\xi_l\rangle_n,\quad G_n=w b_n .
 \end{gathered}
}
\]
Here $\alpha_l=x_l/w$ when $w>0$. At $w=0$ put unit weight on one residual label. The
integrated nonpole selected mass $H_n$ and centered mass $S_n$ in the program are
\[
\fitdisplay{
H_n=h'p_n-d_n+j'z_n+t''t_n+G_n,\qquad S_n=H_n+(i'-1)p_n.
}
\]
Thus $S_n=\langle S_i-1\rangle_n$. The deficit satisfies
\[
\fitdisplay{
\max(0,L-(k-h')(1-y))p_n\le d_n\le\min(L,h'(1-y))p_n .
}
\]
Take the positive and negative parts of $s_n$ after integration.
For either sign put $f_l=\pm r_l$. Use $d_l=1$, $t_l=e^{f_l/2}$
in \eqref{calc:geometry-G1}. The Cauchy--Binet formula with
weights $e^{f_l}$ turns the squared-minor expectation into a
determinant. Subtracting the linear term $\sum_l q_l f_l$ in
the exponent centers the score. The trace bound
$\log\det A\le\tr(A-I)$ then gives
\[
 (\mathbb E_p e^{\pm s_i/2})^2
 \le e^{-\sum_l q_l f_l}\det\Big(\sum_l e^{f_l}q_lR_l\Big)
 \le \exp\Big(\sum_l q_l f_l^2\Big)=e ,
\]
since $e^t\le1+t+t^2$ for $|t|\le1$ by the exponential series.
Integrating $e\,t\le e^t$ on each mask gives $|s_n|\le2/\sqrt e<2$.
Also $\sum s_n=0$ and $\sum p_n=1$.

The common sums in the code denote
\[
\fitdisplay{
q_H=\sum_H q_h,\quad D_H=\sum_H q_h d_h,\quad
 Q_z=zq_j,\quad Q_t=tq_{t'},\quad T=\sum_{T_*}q_lx_l,\quad T_n^*=\sum_{T_*}\alpha_l q_l .
}
\]
Each is obtained by summing its corresponding incidences over masks. In particular
$T=wT_n^*$, and $q_i+q_H-D_H+Q_z+Q_t+T=1$. Products of scalar variables on rectangles
are relaxed by expanding the four products of the nonnegative distances from their two
endpoints (the McCormick inequalities). For $D_H$ use the leverage bounds on both $d_h$
and its complement $1-y-d_h$. The caps used for the variables in the dual residual
calculation follow directly from $k\le3$, $a+v\le5$, the mask definitions and the
leverage window.

Let $q_0,q_1$ be the lower and upper bounds of the pole leverage box, $q_0>0$. Multiply
the comparison by $q_i/q_0$. For the determinant and the selected Gram contribution the
factor cancels the original denominator $q_i$. For all other nonnegative contributions,
including $J_*$, use the lower multiplier one. For the upper bound $P_0+P_0'(v-v_0)$
keep the full factor $q_i/q_0$, introducing the product $v q_i$. For each of the five
sets $\{i\},H,\{j\},\{t'\},T_*$ write $X=\sum x_l$ and $Q_X=\sum q_l x_l$ in that set.
Its part of $J_*$ is bounded below by zero and every tangent
\[
\fittag{F.3}{
\frac m2\,[\log(\lambda/q_*)Q_X-(\lambda-q_*)X],\qquad\lambda>0.
}\label{calc:rows-3}
\]
Use one variable per group and one per mask cost. In a failing row
take the true contributions. To bound them, write $U=P_0+P'_0(v-v_0)$.
Then
\[
 U\le\frac m2\left(\frac{v_0}a+\frac{v-v_0}{a+v_0}
                       -\frac{v}{a+1}\right)\le\frac1{2a}.
\]
Indeed, bound the middle fraction above by replacing its denominator
with $a$ if $v\ge v_0$ and with $a+1$ otherwise.
Even allowing $q_0\ge1/8$, the sum of the nonnegative charges is at most
$q_iU/q_0\le 8/(2a^2)<1$ for $a\ge3$. This bounds every integrated cost
without bounding the cost at each basis.

\subsection{Pair constraints and the mixed correction}\label{sub:rows-4}

The elementary bounds on pair and weighted incidences for distinct labels $l,h$ are
\[
\fittag{F.4}{
\begin{aligned}
 \nu_{lh}&=q_lq_h(1-(u_l^\top u_h)^2),\quad \gamma_{lh}=\|w_l-w_h\|^2,\\
 \nu_{lh}+|q_l-q_h|&\le 2p_{lh}\le 2\gamma_{lh}-\nu_{lh}-|q_l-q_h|,\\
 p_{lh}&\le (B-(u_l^\top u_h)^2/2)q_l q_h,\qquad
 B=\begin{cases}1.47&a=4,\\1.50&a=3.\end{cases}
 \end{aligned}
}\label{calc:rows-4}
\]
Use Sections~\ref{sub:geometry-3}--\ref{sub:geometry-5}, retaining the
squared-correlation term in the pair cap. The lower bound follows from
\eqref{calc:geometry-G1}, and the first upper bound is \eqref{calc:geometry-G6}. The
exchange argument uses the same-count comparison, independent of $a$. The bound
$3(p_{ij}+p_{it'})\ge p_{jt'}+2p_{ijt'}$ is the three-label comparison
\eqref{calc:geometry-G4}. Equal columns have zero pair mass, and all these inequalities
continue to hold.

Here are the sums used by the checker.

\stage{Lower bounds on joint selection}
Sum the lower
bound against the pole over $H$, or use a single explicit label. The respective losses
are $D_H,q_j-Q_z,q_{t'}-Q_t$. The absolute difference may be taken after summation.
Lower-bound $q_i$ by $q_0$ in the nonnegative term, or use the lower McCormick bounds on
this product. For a single explicit label the bounds also follow by writing $q_iq_j=e
q_j+(q_i-e)q_j$ for $e=q_0,q_1$ and using $\ell$ or $u$ in the second term. For the
$\alpha$-weighted or $x$-weighted residual average, use $x_l\le
x_*=\min(t_{\max},w_{\max})$. In the $x$-weighted difference keep $T-q_i w$, writing
$q_iw=e w+(q_i-e)w$ with the indicated interval for the last $w$.

\stage{Upper bounds on residual incidences}
The cap in
\eqref{calc:rows-4} with the squared term omitted bounds every weighted hit of a
residual label with an explicit label or member of $H$. Bound one of the two leverages
by $u$ or the pole upper bound as appropriate. This gives the caps on $\sum_n f_n G_n$
and $\sum_n f_n b_n$ for any one of the four mask counts $f_n$. The first sum is $w$
times the second. The lower bound on the second when $f_n=i'$ is $q_0\ell(1-x_*)/2$. The
bounds for $z p_{ij},t p_{it'}$ use the same principle. In particular $p_{ij}\le
(B-z_{\min}/2)u q_1$ for $a=4$. The same inequality holds for $a=3$ with the corresponding
$B$.

\stage{Distances from the pole}
Since
$(\sqrt{q_l}-\sqrt{q_h})^2\le|q_l-q_h|/2$ on this leverage window, the exchange bound
gives $p_{lh}\le 2u(1-u_l^\top u_h)-\nu_{lh}/2$. In particular
\[
\fitdisplay{
\sum_H p_{ih}\le \left(\frac{2u}{1+\sqrt y}-q_0\ell/2\right)L,\qquad
 \sum_{\{h,h'\}\subset H}p_{hh'}\le\frac{2ku}{1+\sqrt y}L .
}
\]
For the second use $\sum_{h<h'}\|u_h-u_{h'}\|^2\le k\sum_H\|u_h-u_i\|^2$. The distance
bound from Section~\ref{sub:rows-2} gives the additional constraint
$q_i+q_j+2\sqrt{q_0\ell z}\le b^a/a$ when $r_j<0$, and similarly at $t'$.

\stage{The two explicit positions}
For an explicit
position with entry $X=z$ or $t$, write its label as $j_*$ and set $p'=\sum_H p_{h
j_*}$, $d'=\sum_H d_h p_{h j_*}$. Resolve $u_h,u_{j_*}$
along $u_i$ and perpendicular to it. By the Cauchy--Schwarz
inequality the perpendicular components have inner product of
magnitude at most $\sqrt{d_h(1-X)}$. Adding the parallel bound
$\sqrt{(1-d_h)X}$ and squaring gives
\[
\fitdisplay{
1-(u_h^\top u_{j_*})^2\ge f_X(d_h),\qquad
 f_X(d)=\left[\sqrt{(1-X)(1-d)}-\sqrt{X d}\right]_+^2.
}
\]
The function $f_X$ is convex and nonincreasing on $[0,1]$. Before it reaches zero this
follows on expanding the square, since $\sqrt{d(1-d)}$ is concave, and the one-sided
derivatives match at the zero for $0<X<1$. At $X=0,1$ the
functions are $1-d$ and $0$. Jensen's inequality gives an
average of at least $f_X(L/k)$ with uniform weights. With weights
$L-d_h$ of positive total the mean deficit is
$(L^2-\sum d_h^2)/((k-1)L)\le L/k$. Since $f_X$ decreases,
the same lower bound applies. Thus
\[
\fitdisplay{
2p'\ge\ell q_{j_*} k f_X(L/k)+|q_H-kq_{j_*}|,\qquad
 2(Lp'-d')\ge\ell q_{j_*}(k-1)L f_X(L/k).
}
\]
At zero total weight both sides of the second bound vanish. The code uses $L_{\max}$ on its left.
In addition $d'\le Bu D_H$, $d'\le Bu L q_{j_*}$ and $p'\le 2u^2 k$ by
\eqref{calc:rows-4}.

\subsubsection*{Using the vector from positive bases}

For a pair $i,h$ with $h\in H$ write $p=p_{ih}$, $\nu=\nu_{ih}$, $A_*=q_h-Q_{ih}$,
$B_*=q_i-Q_{ih}$, $\gamma=A_*+B_*$. By the mixed identity \eqref{calc:geometry-G5} and
the endpoint estimate \eqref{calc:geometry-G8},
\[
\fittag{F.5}{
\begin{gathered}
 A_*,B_*\ge0,\quad
 Q\theta=0,\quad\theta_i=\theta_h=p-\nu,\quad
 \theta_l\le p-A_*Q_{li}-B_*Q_{lh}\quad(l\ne i,h),\\
 \|\theta\|^2\le\gamma(2p-\nu).
 \end{gathered}
}\label{calc:rows-5}
\]
These facts use full matrix stationarity, the signs of the positive basis coefficients
and the norm bound for changes of endpoints. For this estimate the list and count in
\eqref{calc:geometry-G7} stay fixed. It applies at both quotients. For $G=\{i,h\}$ or
$G=\{i\}\cup H$ and any $v'\ge0$, completing a square with $-\gamma v'P\mathbf1_G$ gives
\[
\fitdisplay{
2p-\nu\ge -2v'\sum_{G}\theta_l-(v')^2\gamma\|P\mathbf1_G\|^2 .
}
\]
When $\gamma=0$ both sides vanish, so no division is made in this case.

In fact $\ell d_h\le\gamma\le 2u d_h/(1+\sqrt y)$.
Put $x=\max(\sqrt{q_i},\sqrt{q_h})$ and
$z'=\min(\sqrt{q_i},\sqrt{q_h})$. Since $xr_h\le z'$,
\[
 2x^2(1-r_h)-\gamma=(x-z')(x+z'-2xr_h)\ge0 .
\]
The lower bound follows from $\gamma\ge2xz'(1-r_h)$.
The stored coefficient $u(3-\sqrt y)/(1+\sqrt y)$ is therefore
conservative. For $G=\{i,h\}$ use $\|P\mathbf1_G\|^2\le2-2\ell(1+\sqrt
y)$. For the larger set, used only at $L_{\max}<1$, we have $u_h^\top u_{h'}\ge1-L$ for
every pair in $H$. In fact for $d+d'\le1$,
$\sqrt{(1-d)(1-d')}\ge1-d-d'+\sqrt{dd'}$ by squaring and $d+d'\ge2\sqrt{dd'}$. For this larger $G$ use
\[
\fitdisplay{
\begin{aligned}
 \|P\mathbf1_G\|^2&\le c-\ell\max(1+k\sqrt y,\ c-L/(1+\sqrt y))^2,\\
 -\sum_G\theta_l&\ge 2\nu+(c-2)\ell^2(1-L)d_h-cp .
 \end{aligned}
}
\]
For the first project $\sum_G w_l$ onto $u_i$. For the second use \eqref{calc:rows-5} on
each further member, with both cross entries of $Q$ at least $\ell(1-L)$. Summing over
$h$ and using $\sum_H\nu_{ih}\ge q_0 D_H$ gives the asserted inequalities even when a
triple has zero inclusion probability.

\subsection{Simultaneous deletions, including a random extra label}\label{sub:rows-5}

Take $G$ to consist of $i,H$, optionally one or both explicit positions, and optionally
a single label chosen independently with probabilities $\alpha_l$ on $T_*$. Let
$A_1,A_0$ be the probabilities of exact intersections $\{i\},\varnothing$ under $p$,
averaged over this auxiliary choice. Use $\nu_1,\nu_0$ for the corresponding averages
under $\nu$. When the extra label is included the mask masses for an allowed mask become
$p_n-b_n$.

Replace the labels of $G$ by $m$ copies of $i$ at a common positive scale. For every
scale $t>0$ apply \eqref{calc:geometry-G1} before averaging
over the extra label. Write $Y$ for $mt$ times the probability
of selecting $i$ alone in $G$, plus the probability of avoiding $G$,
for a fixed choice of this label. The Cauchy--Schwarz inequality
gives $(mtA_1+A_0)^2=(\mathbb E Y)^2\le\mathbb E Y^2$. Thus
\[
\fitdisplay{
(mt A_1+A_0)^2\le b^{m-|G|}(mt^2\nu_1+\nu_0) .
}
\]
The ratio on the left after division by $mt^2\nu_1+\nu_0$
is a squared scalar product divided by a squared norm. Use the
vectors $(\sqrt{m\nu_1}\,t,\sqrt{\nu_0})$ and
$(\sqrt m A_1/\sqrt{\nu_1},A_0/\sqrt{\nu_0})$.
Choosing $t$ to make them parallel, or taking a limit at zero
or infinity, gives
\[
\fittag{F.6}{
\frac{m A_1^2}{\nu_1}+\frac{A_0^2}{\nu_0}
                \le b^{m-|G|}.
}\label{calc:rows-6}
\]
A zero denominator forces the matching numerator to vanish
since $p\ll\nu$. Omit such coordinates before optimizing and
interpret $0/0$ as zero in \eqref{calc:rows-6}.

\stage{Selecting the pole alone}
Conditional on including $i$ under $\nu$, avoidance of the other labels in $G$ has
determinant of identity minus their projected Gram matrix, with columns projected
perpendicular to $u_i$. This follows by inclusion-exclusion on inclusion determinants
and taking a Schur complement at $q_i>0$. Thus $\nu_1/q_i$ is bounded by the
average product of $1-q_l(1-x_l)$ over the other labels, by
Hadamard's inequality for this positive semidefinite matrix. The factors for $H$ have product at
most
\[
\fitdisplay{
1-D_H+\frac{k-1}{2k}D_H^2\le 1-\left(1-\frac{k-1}{2k}D_{\max}\right)D_H,
 \qquad D_{\max}=uL_{\max}.
}
\]
Indeed put $b_h=q_hd_h$, so $\sum_H b_h=D_H$.
The first two terms of inclusion--exclusion for independent
events with probabilities $b_h$ bound $\prod_H(1-b_h)$ above by
$1-D_H+\tfrac12(D_H^2-\sum_H b_h^2)$. The Cauchy--Schwarz
inequality gives $\sum_H b_h^2\ge D_H^2/k$. An explicit appended factor has loss $d=q_j-Q_z$ or $d=q_{t'}-Q_t$.
For the auxiliary label the mean loss can be replaced below by $(1-x_*)T_n^*$. Each
factor has loss in some interval $[d_-,d_+]$. The affine upper bound $U_1$ on the
product is updated to
\[
\fitdisplay{
(1-d_-)U_1-l_{\min}(d-d_-).
}
\]
Here $l_{\min}$ is a nonnegative lower bound on the \emph{majorizing product} formed
from the affine bound for $H$ and the exact or relaxed appended factors. Update it by
multiplying by $1-d_+$. This recurrence follows by expanding the majorizing product at
$d_-$. It never uses a positive lower bound on $\nu_1$. The argument applies also to
$k=1$, in which case the leading product consists of just one factor.

\stage{Avoiding the entire group}
For $\nu_0$ write the avoidance determinant as $\det(I-\sum_G q_l R_l)$. Its pole entry
is at most the sum of $q_l x_l$ outside the deterministic portion of $G$. This equals
$T$ plus the omitted $Q_z,Q_t$. The block on the orthogonal complement has determinant
at most the product of $1-d_-$ for the appended positions.
Indeed let $V$ contain the columns $\sqrt{q_l}u_l$ projected
perpendicular to $u_i$. Use $\det(I-VV^\top)=\det(I-V^\top V)$.
Hadamard's inequality bounds the latter by the product of its
diagonal entries, and the omitted factors are in $[0,1]$. The whole matrix is positive semidefinite, so
multiplying these bounds gives an upper bound $U_0$ for $\nu_0$, also in the singular
case. For the auxiliary factor the lower bound $\ell(1-x_*)$ is individual.

For any $\lambda>0$ and $e'\ge0$, \eqref{calc:rows-6} now implies
\[
\fittag{F.7}{
2 A_1\le\lambda q_i+
       \frac{b^{m-|G|}U_1-l_{\min}(2e'A_0-(e')^2U_0)}{m\lambda}.
}\label{calc:rows-7}
\]
Indeed $m A_1^2/q_i$ is at most the numerator by \eqref{calc:rows-6}, first bounding the
positive product term above and the subtracted product term below, then taking a tangent
to $A_0^2/\nu_0$. The coefficient in front of the subtraction can use $l_{\min}$ because
we first upper-bound $\nu_1/q_i$ by the majorizing product in a product with a
nonnegative factor $b^{m-|G|}-A_0^2/\nu_0$. Apply the arithmetic--geometric mean
inequality. All choices of $\lambda,e'$ in the code are tests of the same probabilities.
No contributions from different choices are added in the objective.

\subsection{Lower bounds within a mask}\label{sub:rows-6}

For a possible failure assign each mask a nonnegative cost covering its integrated
contributions from the unscaled score and $(1-\chi)Z_i$, and from the selected Gram gain
rescaled by $q_i/q_0$. The determinant contribution $d\,\sum_{i'=1}H_n/q_0$ is global in
the program, with $d=0.0956$. Set $\rho=0.276$, $\tau=0.38$ and use $g$ and the score
coefficients of \hyperref[sec:translation]{the translation proof}. At any real $\lambda$
the spectral inequality
\[
\fitdisplay{
E^2(I+\rho E)^{-1}\succeq (2\lambda-\rho\lambda^2)E-\lambda^2 I
}
\]
holds by squaring at each eigenvalue. Therefore the integrated scalar lower bound for the pole is
\[
\fitdisplay{
R_n=(2\lambda-\rho\lambda^2)S_n-\lambda^2 p_n.
}
\]
Use coefficient $(1-\chi)mg(1-i'/(m q_0))_+$ on this expression. Even for a negative
tangent this gives a lower estimate since the exact spectral integrand is nonnegative.

For the selected credit the subset tests in \eqref{calc:estimators-2} of the
redistribution proof apply to the selected members in $H$, augmented by either or both
selected explicit labels. If $n_0$ slots are used and their mass is $h_0$, take a
tangent to $h_0/(1+\rho(n_0-1)-\rho^2h_0)$. All derivatives of the form
$d[h/(v-ph)]/dh=v/(v-ph)^2$ in the code are evaluated as $(1+p h/(v-ph))^2/v$. There is
also a test using the entire mass $T_i=S_i-1$ when selected,
\[
\fittag{F.8}{
R_i^*\ge\frac{T_i}{1+a\rho-(\rho^2+\rho/a)T_i}.
}\label{calc:rows-8}
\]
To see this, write $\Gamma$ for the selected Gram block with the pole removed and $v$
for the vector of its correlations with the pole. The Schur complement in
$mI-G_B\succeq0$ yields $\Gamma\preceq mI-vv^\top/a$. Block inversion in the resolvent
gives
\[
\fitdisplay{
R_i^*=v^\top[(1-\rho)I+\rho\Gamma-\rho^2vv^\top]^{-1}v.
}
\]
Replacing the positive matrix being inverted by its upper bound gives
\eqref{calc:rows-8}, using $\|v\|^2=T_i$. The denominator stays positive since $T_i\le
a$ and $0<\rho<1$. This includes the empty complement. From each tested lower bound
subtract $H_n/(1+a\rho)$ after integration, and multiply by $\chi g(a+1/\rho)/q_0$. Zero
is a separate option. Only one bound at a time is used in a mask inequality.

For the score the unshifted bound uses the integral of $2\lambda s_i-\lambda^2$ for any
real $\lambda$, with the appropriate coefficient. With $\lambda\ge0$ the same test is a
lower bound for a squared positive part. At a selected slot use $s_i-\ell_1\tau(S_i-1)$
by \eqref{calc:translation-3} of the translation proof. At an absent slot write
\[
\fitdisplay{
\delta_i=-\tau(S_i-1)+\tau^2u_i^\top E^2(I+\tau E)^{-1}u_i .
}
\]
On the negative-score side use $-s_i-\ell_0\tau(S_i-1)$. On the positive side take the
tangent with input $s_i+\ell_0\tau(S_i-1)$, subtracting from the spectral coefficient
\[
\fitdisplay{
2b_0\lambda\ell_0\tau^2 (1-\rho)/(1-\tau).
}
\]
This is valid since $(1+\rho x)/(1+\tau x)\le(1-\rho)/(1-\tau)$ on $[-1,a]$. The test is
used only if the remaining coefficient is nonnegative. There is a common cost for all
the alternatives within a mask.

\subsection{Direct conditional bounds}\label{sub:rows-7}

Write $I$ for the first $c$, $c+1$ or $c+2$ positions, using only choices with positive
leading signs. Let $U_*$ bound $\sum_{l\notin I}x_l$ from above, with $0<U_*\le1$, and
let $Y=\sum_{l\notin I}r_l(\xi_l-q_l)$. Use the events $F$ of no hit, or at least two
hits, in $I$. Set $p_F=\Pr_p(F)$. For positive probability we have
\[
\fittag{F.9}{
2\log(1/p_F)\ge \frac a{2U_*}(\mathbb E[Y\mid F])^2+C_F.
}\label{calc:rows-9}
\]
For the no-hit event an admissible $C_F$ is
\[
\fitdisplay{
1-uU_*+|I|\log b-\log U_*-1+U_*.
}
\]
For the multiple-hit event one may take
\[
\fitdisplay{
2\log 3-|I|(u/2+\log b)+\log(1-\beta)-2\log(1-\beta x_{\min}),
   \quad 0\le\beta<1,\quad x_{\min}\le\min_I x_l .
}
\]
Zero may always replace either lower bound.

Indeed use the change of law \eqref{calc:estimators-3} of the two-law estimates with the
conditional probability and \hyperref[sec:interpolation]{the improved cost}. On the
outside set put $h_l=\mathbb E[\xi_l\mid F]$.
The Cauchy--Schwarz inequality gives
$(\mathbb E[Y\mid F])^2\le U_*\sum_{l\notin I}(h_l-q_l)^2$.
Now use the cost bound $\tfrac a2(h_l-q_l)^2$ at three and four. On no hit the inside costs sum to $\sum_I q_l+|I|\log b$, and the
matrix $D=I_r+(1/U_*-1)R_i$ contributes at least $-\log U_*-(1/U_*-1)U_*$ by
$\log(1+x)\le x$. On multiple hits use multiplicity two and $C_q^+(h)\ge h\log
3-q/2-\log b$ on $I$, which follows from the tangent to the Poisson term at $3q/2$. Here
$h$ denotes a conditional marginal. The choice $D=I_r-\beta R_i$ gives the stated
additional credit by retaining at least two inside hits.

For a tangent point $p_0>0$ set $H=-2\log p_0-C_F>0$. By \eqref{calc:rows-9}, for either sign,
\[
\fittag{F.10}{
\pm\mathbb E[\mathbf1_FY]
       \le\sqrt{2U_* /(aH)}\,[(H-1)p_F+p_0].
}\label{calc:rows-10}
\]
For example, first use $\sqrt h\le(h+H)/(2\sqrt H)$ at $h=-2\log p_F-C_F$, then take the
upper tangent for $-p_F\log p_F$. This extends to $p_F=0$. In the no-hit case
lower-bound the left side for the positive sign using $\sum_I q_l r_l\ge1-uU_*$. In the
multiple case use the negative sign. Lower-bound the selected leading coordinates by
$1-d_h/(1+\sqrt y)$ on $H$ and by chords of the square root on the explicit labels.
Upper-bound the center by
\[
\fitdisplay{
1-\ell \sum_{l\notin I}x_l+
       u\left(\frac L2+\sum_{l\in I\setminus(\{i\}\cup H)}(\sqrt{x_l}-x_l)\right).
}
\]
This follows from isotropy and $\sqrt x-x\le(1-x)/2$. Estimate $\sqrt x-x$ on an
interval by the product $\sqrt x(1-\sqrt x)$ and the upper bound $1/4$. These are
precisely the two linear tests in \eqref{calc:rows-10}.

\subsection{Joint exponential tests}\label{sub:rows-8}

These tests retain all masks, and use $I=\{i\}\cup H\cup\{j,t'\}$. For each of the four
types take a multiplicity $d_l\ge0$ and a scale parameter $b'_l>0$ if $d_l>0$. On
deleted coordinates take $b'_l=0$. Define $c_l=\sqrt{d_l b'_l}$ and $c(B)=\prod_{I\cap
B}c_l$. The parameters on $H$ are constant within that group. With $U$ from
Section~\ref{sub:rows-3} and $V_*=\sum_I q_l r_l$, the inequality used is
\[
\fittag{F.11}{
\begin{gathered}\mathbb E\!\left[c(B)\exp\left(s\left(s_i-\sum_I r_l\xi_l\right)
                            +g_* U\right)\right]
 \le \exp D,\\
 D=-\tfrac12\log(1+\alpha)+\tfrac12\sum_I
       \{\log f(d_l)+q_l[b'_l(1+\alpha x_l)-1]\}
       +k_w w+k_T T-sV_* .\end{gathered}
}\label{calc:rows-11}
\]
Here $\alpha>-1$, $f$ is the interpolated cost and $D$ is scalar. This is the
simultaneous bound \eqref{calc:estimators-4} with the three refinements
\eqref{calc:interpolation-4}, after moving the mean. With $x_0>0$ an upper bound on all
residual $x_l$, the available choices are
\[
\fitdisplay{
\begin{array}{c|c|c|c}
  &g_*+\alpha/2 & k_w&k_T\\\hline
 0&0& s^2 u/3&2s^2/3\\
 1&\log d/(2x_0)-s^2/3&\log f(d)/(2x_0)&2s^2/3\\
 2&v'/(2x_0)&\log f(d)/(2x_0)&(e^{v'}/d-1)/(2x_0).
\end{array}
}
\]
The last row requires $s=0$, the last two require $d>0$, and $v'$ is unrestricted. The
code may enlarge $x_0$ even at zero residual mass. The formula remains valid with
arbitrary counts of residual labels. Each test uses one common set of parameters for the
whole law.

For the square root on an interval $[l,r]$ use tangent $(v+x/v)/2$ with any $v>0$ as a
majorant and $(pq+x)/(p+q)$ with $0\le p\le\sqrt l$, $q\ge\sqrt r$ as a minorant. The
latter follows by factoring $(\sqrt x-p)(q-\sqrt x)$. At $r=0$ use zero. Thus the
leading explicit terms in the exponent on the left can be bounded below and those on the
right above, respecting the sign of $sr_l$. For $H$ use
\[
\fitdisplay{
d_h/2\le 1-r_h\le d_h/(1+\sqrt y).
}
\]
Consequently the upper exponent is affine,
\[
\fitdisplay{
D^+=k_c+c_0 q_i+c_H q_H+c_d D_H+c_j q_j+c_x Q_z+
                          c_t q_{t'}+c_y Q_t+k_T T+k_w w .
}
\]
The lower integrated log of the integrand in a mask is also affine, in
$p_n,s_n,d_n,G_n,z_n,t_n$. Omit the masks containing a deleted position. For any offset
$o$, subtract $o p_n$ in the lower integrated log, obtaining $M_n$, and subtract $o$ in
the upper exponent. For any real tangency points $v_n$ a valid lower bound on the left
of \eqref{calc:rows-11} multiplied by $e^{-o}$ is
\[
\fittag{F.12}{
\sum_n e^{v_n}[(1-v_n)p_n+M_n].
}\label{calc:rows-12}
\]
A mask can be omitted since its unapproximated term is nonnegative. These tangents use
unconditional integrated quantities and also hold at $p_n=0$.

To enclose $D^+$ for the chord on the right, use arbitrary real shifts $h_1,h_2$ and write it exactly as
\[
\fittag{F.13}{
\begin{aligned}
 k_c+h_1&+(c_0-h_1)q_i+(c_H-h_1)q_H+h_2(a-c+v)\\
 &+[(c_d+h_1)\bar q_H+h_2]L\\
 &+[c_j+(c_x-h_1)z]q_j-h_2 z+
   [c_t+(c_y-h_1)t]q_{t'}-h_2t\\
 &+[(k_T-h_1)T_n^*+k_w-h_2]w ,
 \end{aligned}
}\label{calc:rows-13}
\]
with $\bar q_H=D_H/L$ if $L>0$, and any leverage in the window otherwise. This uses the
two exact identities in Sections~\ref{sub:rows-2}--\ref{sub:rows-3}. The extrema on each
rectangle of the two relevant variables may be bounded at its corners by separate
affinity. Intersecting the resulting intervals over shifts gives $[l,r]$ containing
$D^+$. On that interval use the chord for $\exp(D^+-o)$, or the constant $e^{r-o}$ when
narrow. An empty intersection or a very wide range causes the test to be skipped. The
linear inequality uses the resulting affine upper bound minus \eqref{calc:rows-12}. The
numerical selection of tilts, including the use of trial values of probability ratios,
only proposes specific valid tests \eqref{calc:rows-11}. In particular, no assertion of
optimality of those tilts enters the proof.

\subsection{Verification of a linear lower bound and of coverage}\label{sub:rows-9}

For the nonnegative coordinates of Section~\ref{sec:finite}, use
both directions of each equality. The extra slack column consists
of ones, has cap zero and price $2500$. For any $\lambda\ge0$
the bound \eqref{eq:dual} reads
\[
\fittag{F.14}{
c_0+\lambda^\top b+\sum_j U_j\min(0,c_j-(\lambda^\top A)_j).
}\label{calc:rows-14}
\]
Keep all entries, including repeats, in rows of positive weight.
The interval lower endpoint must exceed the binary64 threshold
$10^{-11}$. In the rational replay the exact sum must also
dominate that endpoint and exceed $1/10^{11}$.

\stage{Finding weights}
The simplex solver in HiGHS proposes row multipliers. We take
their positive parts and evaluate \eqref{calc:rows-14} with the
stored rows, including every residual term. The solver status
determines whether to try these weights. The lower bound follows
from \eqref{calc:rows-14} for any nonnegative weights, irrespective
of the accuracy of the proposed solution. Appendix~\ref{sec:verification}
describes the exact check.

\stage{Rounding the constraints}
Each basic arithmetic operation and square root used in an
interval expression is enclosed by extending the rounded
result by one representable number on each side, with exact
zero operations allowed. The implementation checks round-to-nearest
and gradual underflow. For logarithms and exponentials we load the
binary64 argument exactly into MPFR, evaluate at precision $64$
with directed rounding and convert to binary64 in the same
direction. All tangent points, split priorities and choices of
which inequalities to use can be selected numerically. Once
selected, their parameter restrictions and coefficients are
checked on the entire box. The exact choice of $\chi$ is given
in Section~\ref{sec:choice}. At three, the code checks that halving
each endpoint of the interval for $L$ is exact before using these
halves in the constraints for a group of size two. In the
exponential tests the intersection starts with the whole line.

\section{The row comparison at five and six}\label{sec:wide}
The construction at four has two ingredients that depend on the
quotient. We truncate the covariance to keep it uniformly positive,
then adjust the leading set and the bounds on residual variables.

\subsection{A uniform spectral estimate}
For $a=5,6$ we use the same scalar normal estimates
as Appendix~\ref{sec:translation}. Write $\tau=0.38$, $\rho=0.276$ and
\[
 \sigma(x)=\max\{25/63,(1+\tau x)^{-1}\},\qquad \Sigma=\sigma(E).
\]
At a selected slot one still has
$-\tau(S_i-1)\le\delta_i\le0$.
The first inequality holds for the untruncated function and raising
a spectral value preserves it. The second follows by integration
against the selected Gram measure of mean zero, using
$(1+x)\sigma(x)\le1+(1-\tau)x$. For $x\le4$ this follows by
multiplication by $1+\tau x$. For $x\ge4$ compare the slopes.

Take $\gamma=1.45/m$ in the translation. Use
\[
 B_i^{\rm loc}=
 \begin{cases}
 0.9s_i^2 & i\notin B,\\
 \max\{0.25s_i^2,0.72(s_i-0.11a|\delta_i|)_+^2\} & i\in B.
 \end{cases}
\]
In the absent alternative of Appendix~\ref{sec:translation} this
sets $b=b_0=0.9$ and $\ell_0=0$. There is no use of a shifted absent
estimate after truncation. In units of $D_2$ the selected variance
reserve can be increased to $k_*=0.01864$, since
$0.00875+0.108^2/(2\cdot0.59)<0.01864$. Since $u_i$ is a unit vector, the Cauchy--Schwarz inequality
gives $\delta_i^2\le\|(\Sigma-I)u_i\|^2$. Summing over the selected
labels yields $\sum_{i\in B}\delta_i^2\le\tr A(\Sigma-I)^2$.
Consequently the required scalar estimate is
\begin{equation*}
 \begin{aligned}
 F_*(x)&=0.20215x(1-\sigma(x))-\tfrac12(\sigma(x)-1-\log\sigma(x))
                      -k_*(1+x)(1-\sigma(x))^2,\\
 (a+1)F_*(x)&\ge d x^2+(a-x)g\,\psi_\rho(x),\qquad -1\le x\le a .
 \end{aligned}
\end{equation*}
Here $(d,g)=(0.097,0.0245)$. Summing on the spectrum gives
the two terms $D_i,Z_i$ in Section~\ref{sec:rowsummary}, by the same
trace identities as before.

\stage{Verification of the spectral estimate}
We check this estimate by rational arithmetic.
Put $A_0=5$. After division by $x^2$, with the continuous value at zero,
the difference is affine in $a$. We check nonnegative slope and
positivity at $a=\max(A_0,x)$.

On $[-1,4]$ put $s=(1+\tau x)^{-1}$ and $t=1-s$. Then
\[
 F_*(x)/x^2=0.20215\tau s-\tau^2s^2
       \left[\frac12\sum_{j\ge0}\frac{t^j}{j+2}+k_*(1+x)\right].
\]
The sum is $\int_0^1u/(1-tu)\,du$, increasing in $t$.
On each interval of length $1/2048$ evaluate an upper bound at the
right endpoint, using terms through degree $20$ and adding
$t^{21}/(23(1-t))$ if $t>0$. The alternating remainder is favorable
for $t\le0$. Bound the two occurrences of $s$ in the respective
directions and use the left endpoint for $g/(1+\rho x)$ and
$(A_0-x)g/(1+\rho x)$. All tests are strict.

On $x\ge4$ write $F_*(x)\ge px-q$ by taking an upper bound for
$\log(63/25)$ in $q$. The slope test reduces to positivity of
$(px-q)(1+\rho x)-g x^2$ at four with positive linear and quadratic
coefficients. For $4\le x\le A_0$ the polynomial
\[
       f(x)=(A_0+1)(px-q)(1+\rho x)
                         -x^2[d(1+\rho x)+g(A_0-x)]
\]
has all four cubic Bernstein coefficients positive on each unit
interval, using the endpoint values and first derivatives.
For $x\ge A_0$ it suffices that
$(p-d)x^2+(p-q)x-q$ be positive and increasing from $A_0$ onwards.
The logarithm bounds here use the odd series through degree 79 in
$(t-1)/(t+1)$ for $\log t$ and the geometric remainder.
We also check the translation determinants and selected
square comparisons of Appendix~\ref{sec:translation} for $a=5,6$.

\subsection{Conditional costs}\label{sub:wide-cost}
For $a\ge5$ the cost of Appendix~\ref{sec:estimators} satisfies
$C_q(h)\ge2(h-q)^2$. For $h\le1/5$ this follows from curvature
at least five for the Poisson term. For $h\ge1/5$ subtract $2(h-q)^2$
and differentiate in $q$ to obtain $(h-q)(4-1/q)\le0$. Thus use
$q=1/5$ and the largest cost $\log(6/5)$. On $[1/5,1/3]$ use the
decreasing divided difference for multiplicity one, evaluated at
$1/3$. On $[1/3,1]$ use multiplicity two and concavity of the
difference. We check the three endpoints by rational logarithm bounds.
In the first line of the exponential tests of
Section~\ref{sub:rows-8} take $k_w=s^2/4$ and $k_T=0$.
In Section~\ref{sub:rows-7} replace $a/(2U_*)$ by $2/U_*$, including the
changed factor in the tangent bound.

\subsection{The modified linear programs}
Proposition~\ref{prop:ends} gives $x_{a-1}>0.34$ and restricts
$v$ to the same interval as at four. The sign threshold $0.277$
still works since $(b^m/2-1)^2<0.277$ for $a=5,6$.
Use the four order ranges of
Appendix~\ref{sec:rows} with the leading sizes $4,3$ replaced by
$a,a-1$, the position numbers shifted accordingly and the initial
bound on $w$ increased to $a$. The same ordering argument proves
coverage. At five and six the initial choices of sign give eleven
roots.
In the pair upper bounds relax $B=1.50$ to $1.55$.
The leverage interval becomes $[1/m,1/a]$.
In the residual checks use upper bound $m$ in place of four or five
for total masses or deficits when needed. Each integrated cost can
also be bounded by $m$ at a failing point since the nonnegative
contributions sum to at most the rescaled entropy bound there. The remaining
arguments use $k=c-1$, $0\le L\le k$ and $k/a\le1$, so the product,
subset and simultaneous deletion estimates are unchanged.

\section{Tilted thresholds at the third quotient}\label{sec:score3}
At $a=3$ we choose a threshold parameter separately for each row. We use the geometric
reduction, the estimates of Appendix~\ref{sec:normal} and the derivative calculation
below. The parameters are chosen before sampling a basis.

\subsection{Variables and a row inequality}\label{sub:score3-1}

At an attaining pair as in Sections~\ref{sec:geometry} and~\ref{sec:auxiliary} put
\[
\fitdisplay{
\begin{gathered}
A=\sum_{j\in B}u_ju_j^\top,\quad E=A-I,\quad
  M_B=\sum_j(\xi_j-q_j)u_j,\\
s_i=u_i^\top M_B,\quad
  S_i=u_i^\top A u_i,\quad d_i=1/q_i-1 .
\end{gathered}
}
\]
The basis $B$ has law $p$, and $\xi_i$ is its incidence. We have $0\preceq A\preceq4I$
by isotropy, $2\le d_i\le3$ and $\mathbb E E=0$. Use
\[
\fitdisplay{
\tau=0.38,\quad \gamma=0.416,\quad k=0.0145,\quad \rho=0.276,\qquad
 \Sigma=(I+\tau E)^{-1},\quad \delta_i=u_i^\top(\Sigma-I)u_i.
}
\]
Define $\psi_z(x)=x^2/(1+zx)$. On $[-1,3]$ use the functions
\[
\fittag{H.1}{
\begin{aligned}
 \sigma(x)&=(1+\tau x)^{-1},\\
 F(x)&=4\{0.20215x(1-\sigma(x))-(\sigma(x)-1-\log\sigma(x))/2\},\\
 G(x)&=0.105\sup_{-0.30\le y\le0.12}
  \{\psi_\rho(y)+\psi_\rho'(y)(x-y)\}.
 \end{aligned}
}\label{calc:score3-1}
\]
Thus $G$ is nonnegative, convex, equal to $0.105\psi_\rho$ in the middle interval and
affine on the two remaining intervals. We use
\[
\fittag{H.2}{
G(x)\ge (0.105/7)\psi_\tau(x).
}\label{calc:score3-2}
\]
On the middle interval compare the two linear denominators. On each outer interval
subtract a convex function from an affine one and check both endpoints.

Write $\alpha_i$ for the spectral probability measure of $E$ at $u_i$. At each selected
slot write $\beta_i$ for the spectral probability measure at the corresponding unit
coordinate of the selected Gram matrix $(u_j^\top u_h)_{j,h\in B}$ \emph{minus
identity}. For such slots,
\[
\fittag{H.3}{
\int x\,d\beta_i=0,\qquad \int x^2\,d\beta_i=S_i-1,\qquad
  d\alpha_i(x)=(1+x)d\beta_i(x).
}\label{calc:score3-3}
\]
Indeed the matrix with the selected unit columns intertwines the two matrices. This
proves the last identity for every polynomial and hence for all functions on the finite
spectrum. The first two are the indicated diagonal entries of the first and second
powers. In particular
\[
\fittag{H.4}{
\delta_i=-\tau(1-\tau)\int\psi_\tau\,d\beta_i\le0,\qquad
 |\delta_i|\le\frac{\tau(S_i-1)}{1+\tau(S_i-1)}\quad(i\in B).
}\label{calc:score3-4}
\]
Here the identity follows by expanding $(1+x)\sigma(x)$ through first order. The bound
follows from Jensen's inequality for the convex function
$\sigma$. The mean under $\alpha_i$ is $S_i-1$, so
$1+\delta_i=\int\sigma\,d\alpha_i\ge\sigma(S_i-1)$.
For every slot, selected or absent,
\[
\fittag{H.5}{
\delta_i=-\tau(S_i-1)+\tau^2\int\psi_\tau\,d\alpha_i.
}\label{calc:score3-5}
\]

Choose $t_i\in\{0,0.012\}$ independently \emph{for each label}, keeping it fixed over
all bases. In a single row abbreviate $q=q_i$, $d=d_i$, $s=s_i$, $\delta=\delta_i$,
$t=t_i$. Let
\[
\fitdisplay{
\begin{aligned}
 K&=4(0.903\gamma-\gamma^2/2),\\
 A_d&=K-4\gamma^2[t(2.15+d)+0.405d/2],\\
 C_d&=2\gamma(0.108d+1.58t),\quad h_d=C_d/A_d,\quad \ell=0.057 .
 \end{aligned}
}
\]
Use the following score amounts, where the suprema include zero. The unshifted absent
coefficient $b_t$ is $0.73$ at $t=0$ and $0.96$ at $t=0.012$.
\[
\fittag{H.6}{
\begin{aligned}
 B^-&=\max\left\{b_t s^2,\
       1.25\sup_{-\infty<\lambda\le 0.30}
                      [2\lambda(s-\ell\delta)-\lambda^2]\right\},\\
 B^+&=\max\left\{0.075 s^2,\
       0.638\sup_{0\le\lambda\le 0.21}[-2\lambda s-\lambda^2],\
       A_d(s-h_d|\delta|)_+^2\right\}.
\end{aligned}
}\label{calc:score3-6}
\]
The superscripts refer to absence and presence. In the following formula the term $U_i$
does not depend on the choice of $t$ and applies at all labels.
\[
\fittag{H.7}{
\begin{aligned}
 U_i&=4(0.47)\tau^2\int\psi_\tau\,d\alpha_i,\\
 L_i(t) &= -4.2t^2 + t\mathbb E U_i\\ &{}+\mathbb E\left[
 \begin{cases}
   \int G\,d\alpha_i+B^- & i\notin B,\\[2pt]
   \displaystyle\frac1q\left\{
     \int [ F-(1-q(1+x))G]\,d\beta_i(x)
             -4k\delta^2-4t\delta\right\}+B^+ & i\in B .
 \end{cases}\right]
\end{aligned}
}\label{calc:score3-7}
\]
\begin{prop}[A separate tilt for each row]\label{prop:tilt}
For every choice of the $t_i$, with the same spectral function $G$
for all rows,
\[
\fittag{H.8}{
4D_2\ \ge\ \sum_i q_i L_i(t_i).
}\label{calc:score3-8}
\]
\end{prop}
In particular we can take the better bound in each row.
This is where independent choices of the parameters enter.
The proof requires a scalar estimate uniform in the tilt.

\subsection{Scalar check for the threshold tilt}\label{sub:score3-2}

We use a variation of the construction in \eqref{eq:threshold}. Put
$\lambda_0=\phi/\Phi$, $h=\log\lambda_0$, $Z$ scalar standard normal. For $0<t\le0.015$
define
\[
\fitdisplay{
b^*_t=t^{-1}\log\frac{\mathbb E\lambda_0(Z)}
                       {\mathbb E\lambda_0(Z)e^{-tZ^2}},\qquad
 k_t(x)=\int_x^\infty\lambda_0(s)\frac{1-e^{t(b^*_t-s^2)}}t\,ds .
}
\]
Set $a_t=k_t'$, $A_t^*(v)=\mathbb E k_t(\sqrt v Z)$ and $B_t^*(v)=\mathbb E a_t(\sqrt v
Z)$. The definition gives $B_t^*(1)=0$. On $1/2.52\le v\le1/0.62$,
\[
\fittag{H.9}{
\begin{gathered}
 k_t''(x)\ge-2.3,\quad t[A_t^*(1)+b_t^*-1]\ge-1.05t^2,\quad
 (A_t^*)'(1)\ge0.47,\quad (A_t^*)''(v)\ge0.70,\\
                    -1.58\le (B_t^*)'(v)\le-0.87 .
 \end{gathered}
}\label{calc:score3-9}
\]
Both the sign and the lower bound on the absolute value in the last estimate are used
below. We give details of the finite check so that the calculation is self-contained.

Put $M_j=\mathbb E[Z^j\lambda_0(Z)]$ and weight the standard
normal law by $\lambda_0(Z)/M_0$. Under this probability law,
$b_t^*$ is $-1/t$ times the logarithm of the mean of $e^{-tZ^2}$.
Jensen's inequality for the exponential gives the upper bound
$M_2/M_0$. For the lower bound use $-\log u\ge1-u$ at this mean
and $e^{-y}\le1-y+y^2/2$ at $y=tZ^2$. Thus
\[
\fitdisplay{
1.17<(M_2-tM_4/2)/M_0\le b^*_t\le M_2/M_0<1.24.
}
\]
The two strict bounds follow from the moment enclosures below. For $D(x)=b^*_t-x^2$ one
has $a_t(x)=\lambda_0(x)(e^{tD(x)}-1)/t$. \stage{A common curvature estimate}
The same argument will cover Appendix~\ref{sec:cubic}.
In fact, for any $0<t\le 0.030$ and $b_t^*\le1.24$,
\[
                         k_t''(x)\ge-1222/625>-2.3 .
\]
Write $D=b_t^*-x^2$ and $E=e^{tD}\le (1-0.030\cdot1.24)^{-1}<1.04$.
Differentiation gives
\[
 k_t''=\lambda_0'(x)(E-1)/t-2x\lambda_0(x)E .
\]
Use $-1\le\lambda_0'\le0$. For $x\ge0$, the normal density bound
$\lambda_0(x)e^{x^2/2}\le 4/5$ follows from $\Phi(x)\ge1/2$
and $\phi(0)<0.4$. In particular both $\lambda_0(x)$ and
$x\lambda_0(x)$ are at most $4/5$, since $e^{x^2/2}\ge1+x^2/2\ge x$.

If $D\ge0$, then $0\le(E-1)/t\le DE$. On the positive half-line,
\[
 D+2x\lambda_0(x)\le 1.24-x^2+1.6x\le1.24+0.8^2 .
\]
For $x<0$ the second term in the derivative is favorable.
The loss is at most $1.04(1.24+0.8^2)=1222/625$. If $D<0$,
the first term is nonnegative and $E<1$. The loss is at most $1.6$.

\stage{The penalty at unit variance}
Integrating in the opposite
order with $\lambda_0\Phi=\phi$ gives $tA_t^*(1)=\mathbb E[1-e^{tD(Z)}]$. The bound
$e^{tD}\le 1+tD+0.51t^2D^2$ and $\mathbb E D(Z)^2=2+(1-b_t^*)^2$ prove the penalty.
Polynomial growth justifies these integral manipulations.

Differentiating the normal density and integrating by parts gives
\[
\fitdisplay{
\begin{gathered}
(A_t^*)'(1)=\tfrac12\mathbb E Za_t(Z),\qquad
 (A_t^*)''(v)=\frac{\mathbb E[Z(Z^2-3)a_t(\sqrt v Z)]}{4v^{3/2}},\\
(B_t^*)'(v)=\frac{\mathbb E[(Z^2-1)a_t(\sqrt v Z)]}{2v}.
\end{gathered}
}
\]
\stage{Finite rectangle}
Evaluate the bounds on the normal grid of Appendix~\ref{sec:normal}
with denominator $4096$ and amplitude scale $10^{48}$. Subdivide
\[
        0\le z\le5,\qquad \frac{645}{1024}\le\sqrt v
        \le\frac{1302}{1024}
\]
in steps of $1/1024$ on each axis. Round products outwards to
the grid. For positive arguments $x>5$ use
$0<\lambda_0(x)<10^{-5}$ and $x\le\lambda_0(-x)\le x+1/x$ by integration by parts in the
normal tail. At arguments of the two signs bound the sum and the difference of
$\lambda_0$ by monotonicity, and multiply by the interval for the common factor in
$a_t$, between $D$ and $D+0.51(0.015)D^2$. The auxiliary integer scale is $10^9$. The
Gaussian masses use the difference of the enclosed distribution functions, and signed
polynomial factors use both endpoints with interval products. At $\sqrt v=1$ calculate
the first derivative separately.

\stage{The two tails}
For $z\ge5$, $x=\sqrt v z\ge3$, the absolute sum of the two $a_t$ values is at most
$(x+1/x+0.8)x^2\le 4z^3$. Their difference $a_t(x)-a_t(-x)$ is positive. The paired sum
is negative. Thus this tail is favorable both for the lower bounds on the two $A_t^*$
derivatives and for the \emph{upper} bound on $(B_t^*)'$. For the opposite bound on
$(B_t^*)'$ charge $4\cdot733\phi(5)/(2\cdot0.39)$ using $\phi(5)<1/600000$ and the fifth
moment on the half-tail. For $M_0,M_2,M_4$ use $\lambda_0(z)+\lambda_0(-z)\le2z$ there.
The three moments follow by integration by parts,
\[
   \int_5^\infty(z,z^3,z^5)\phi(z)\,dz=\phi(5)(1,27,733).
\]

\subsection{Applying the change of measure}\label{sub:score3-3}

For $t_i>0$ give label $i$ the threshold distribution
\[
\fitdisplay{
{\cal F}_i(\sqrt{q_i}x)
  =\exp\left(-q_i\int_x^\infty\lambda_0(s)e^{t_i(b_{t_i}^*-s^2)}\,ds\right).
}
\]
Place its left limit at an atom at $-\infty$. For $t_i=0$ use $\Phi(x)^{q_i}$. Make the
thresholds independent. The proof of \eqref{eq:threshold} with finite active
coordinates goes through since $-\infty$ gives strict slack. The log integrand $L_B(y)$
of that proof is replaced by
\[
\fitdisplay{
L_B(y)+\sum_i t_i\{\xi_i(b^*_{t_i}-(u_i^\top y)^2)+q_i k_{t_i}(u_i^\top y)\},
}
\]
where zero terms are omitted. The exponential expectation under $p$ and the standard
normal is at most one.

Write $\widetilde L_B$ for this new log integrand. Keep the
basis law $p$ and replace the standard normal by
$\Gamma_B=\mathcal N(-\gamma M_B,\Sigma)$. The change of measure
in Section~\ref{sec:rowsummary} bounds the new expectation of
$\widetilde L_B$ above by the mean relative entropy. Subtracting
the original mean $\mathbb E_{p,\Gamma}L_B=-D_2$ gives
\[
 D_2\ge\mathbb E_p[\mathbb E_{\Gamma_B}\widetilde L_B
            -\mathbb E_\Gamma L_B]-\mathbb E_p D_{\rm KL}(\Gamma_B\Vert\Gamma),
\]
where the subtracted term is
$\tfrac12\mathbb E_p[\gamma^2\|M_B\|^2+\tr(\Sigma-I-\log\Sigma)]$.
For the original $h$ terms use $f(v)=\mathbb E h(\sqrt v Z)$, $\mu(v)=\mathbb
E[-h'(\sqrt v Z)]$ and $v_0(x)=-h''(x)$. By \hyperref[sec:normal]{the normal estimates},
with $\sigma_i=1+\delta_i$,
\[
\fitdisplay{
\begin{gathered}
 -f'(1)>0.20215,\quad \mu(1)>0.903,\quad
  0.092\le\frac{\mu(\sigma_i)-\mu(1)}{\delta_i}\le0.108,\\
 -0.00875\delta_i^2\le f(\sigma_i)-f(1)-f'(1)\delta_i\le-0.00484\delta_i^2 .
 \end{gathered}
}
\]
Interpret all slopes at zero by continuity. We will also use $0<v_0'<0.31$ on the line
and $\mathbb E v_0(\sqrt{\sigma_i}Z)\ge0.38$, with upper bound $0.405$ if $\sigma_i\le1$.
For the lower bound use $\mathbb E v_0(\sqrt s Z)=-2f'(s)$, integrate the upper bound on
$-f''/2$ from Appendix~\ref{sec:normal} and use $C\le0.0073$, $\sigma_i\ge1/2.14$. The
resulting lower bound is at least
\[
\fitdisplay{
0.4043-4[0.0073+0.006(1-1/2.14)](1-1/2.14)>0.38 .
}
\]
The grid in Appendix~\ref{sec:normal} also proves the derivative bound on $[-6.5,6.5]$.
For $x>6.5$ use $v_0'(x)\le2\phi(x)(x+0.8)^2$ and monotonicity of this upper bound. At
$-x$ use $-x+\lambda_0(-x)\le1/x$ to get $v_0'(-x)\le(x+1/x)/x^2$.

Work in units of $4D_2$. The linear variance term uses
$\sum(\xi_i-q_i)\delta_i=\operatorname{tr}E(\Sigma-I)\le0$, supplying
$\operatorname{tr}F(E)$ after the covariance cost. The linear translation with
coefficient $\mu(1)$ and the cost of the mean supply at least $K\sum q_i s_i^2$, since
$\sum(\xi_i-q_i)s_i=\|M_B\|^2=\sum q_i s_i^2$. At each selected label subtract
$4k\delta_i^2$ from the covariance bound, freeing this amount in the score calculation.

For the tilt at a label, in units divided further by $q_i$, the increment after
expectation is at least the expectation of
\[
\fitdisplay{
-4.2t^2+4t\left[
 -\xi_i\delta/q+0.47\delta+0.35\delta^2
 -\gamma b'\delta s-\gamma^2(1.15+\xi_i/q)s^2\right],
                 \qquad -1.58\le b'\le-0.87 .
}
\]
For the translation, Taylor's theorem and
$k_t''\ge-2.3$ give
$k_t(x-\gamma s)\ge k_t(x)-\gamma s k_t'(x)-1.15\gamma^2s^2$.
At $x=\sqrt{1+\delta}\,Z$ the mean derivative is
$B_t^*(1+\delta)=b'\delta$ by \eqref{calc:score3-9} and
$B_t^*(1)=0$. The variance term contributes at least
$(A_t^*)'(1)\delta+0.35\delta^2$ above its value at one.
The replacement of $(A_t^*)'(1)$ by $0.47$ is made \emph{after averaging} since
\eqref{calc:score3-5} gives $\mathbb E\delta_i=\tau^2\mathbb
E\int\psi_\tau\,d\alpha_i\ge0$. This also gives the term $tU_i$ in
\eqref{calc:score3-7}.

\subsection{The two score estimates}\label{sub:score3-4}

For an absent label the remaining contribution is bounded below by
\[
\fitdisplay{
[K-4t\gamma^2(1.15)]s^2 - 4\gamma a'\delta s+
                           4(0.00484+0.35t)\delta^2 ,
 \qquad 0.092-1.58t\le a'\le0.108-0.87t .
}
\]
Here concavity of $h$ is used with the negative multiplier. For $s\le1$ add
$[2\gamma^2(0.38)-4\gamma^3(0.31)/6]s^2$ to this lower bound. In fact for $s\le0$ the
intermediate curvature $v_0$ increases along the positive translation. For $0<s\le1$
integrate its lower linear estimate using $v_0'\le0.31$, which produces the factor $1/6$.
The first quadratic dominates $b_t s^2$. The augmented one dominates
$1.25(s-\ell\delta)^2$ for $s\le1$. Check positive semidefiniteness at both endpoints in
$a'$. For $s>1$ the tangents in \eqref{calc:score3-6} are covered by $b_t s^2$ using
$|\delta|\le0.62$ and the upper cap $0.30$. In detail, $s-\ell\delta>0.30$, and the maximum
tangent divided by $s^2$ is at most $1.25[0.60(1+0.62\ell)-0.09]$ by scaling $s$ down to
one.

For a selected label with $s\ge0$ every intermediate translation is nonpositive and
$\sigma_i\le1$, so the translated curvature is at most $0.405$ in mean. Using
\eqref{calc:score3-4}, the contribution is bounded below by
\[
\fitdisplay{
A_d s^2-2C_d|\delta|s+H_d\delta^2,\qquad
 H_d=4[(1+d)k-0.00875d+0.35t].
}
\]
This dominates $0.075s^2$ by checking the determinant at $d=2,3$ and using affinity. In
particular completing the square gives the shifted positive part in
\eqref{calc:score3-6}. For $s<0$ the slope term is favorable. The unshifted bound uses
\[
\fitdisplay{
B_d=K-4\gamma^2[t(2.15+d)+d/2]\ge0.075
}
\]
since $v_0\le1$. A second lower bound in this case is
$[A_d-4d\gamma^3(0.31)|s|/6]s^2$ from the same derivative estimate as above. This gives
$0.638s^2$ for $|s|\le1$ and the tangents capped at $0.21$ for $1\le |s|\le4$. For $|s|>4$
the first bound suffices for all capped tangents. The unused tangents when $s\ge0$ are
nonpositive. These rational comparisons, including $A_d\ge0.693$ and $h_d\le0.412$, are
checked by rational arithmetic.

Finally $\sum_i q_i\alpha_i$ and $\sum_{i\in B}\beta_i$ are both the eigenvalue counting
measure, by isotropy and equality of the two spectra with multiplicities. Thus
\[
\fitdisplay{
\operatorname{tr}F(E)=\sum_{i\notin B}q_i\int G\,d\alpha_i+
       \sum_{i\in B}\int [F(x)-(1-q_i(1+x))G(x)]\,d\beta_i(x)
}
\]
by \eqref{calc:score3-3}. This proves \eqref{calc:score3-7}--\eqref{calc:score3-8}. No
different assignment of the same trace has been added.

\subsection{Linear tests within a mask}\label{sub:score3-5}

The last score in \eqref{calc:score3-6} can use $A_{d_*}$ and $h_{d_*}$ with
$d_*=1/q_0-1$ for a lower bound $q_0\le q_i$ in the leverage window. Indeed $A_d$
decreases and $h_d$ increases with $d$. The upper bound on $|\delta|$ in
\eqref{calc:score3-4} is concave in $S_i-1$. Any tangent to that upper bound can be used
in a positive-part test with nonnegative slope.

For an absent label use the tangent to $\psi_\tau$ at any point of $[-1,3]$ in
\eqref{calc:score3-5} when $\lambda\le0$ in \eqref{calc:score3-6}. When $\lambda>0$,
\eqref{calc:score3-2} shows that the subtracted term can be taken from the same spectral
contribution, replacing the coefficient of $G$ by
\[
\fitdisplay{
1-2(1.25)\lambda\ell\tau^2\,7/0.105 .
}
\]
Use this test only when this coefficient is nonnegative. Then tangents of $G$ supply the
remaining spectral term. The term $tU_i$ can use any tangent to $\psi_\tau$ at an absent
label. At selected labels we may drop $tU_i$ by nonnegativity. All such tests are affine
in the mask mass and the integrated $S_i-1,s_i$. Each uses only one of the alternatives
in \eqref{calc:score3-6}.

\section{Spectral inequalities for a selected position}\label{sec:spectrum}
We certify the selected term in \eqref{calc:score3-7} of \hyperref[sec:score3]{the
third-quotient comparison}. Use its functions $F,G,\psi_\tau$, constants
$\rho=0.276,\tau=0.38,k=0.0145$ and spectral measure $\beta$ at a selected Gram slot. This
is a probability of mean zero on $[-1,3]$. Put
\[
\fitdisplay{
T=\int x^2\,d\beta=S_i-1,\qquad R_z=\int\psi_z\,d\beta,\qquad
 \delta=-\tau(1-\tau) R_\tau .
}
\]

Each row of the array \texttt{directions} gives
$(q_*,a,b,z_1,c_1,\ldots,z_4,c_4)$, interpreted as the binary64 values compiled from the
literals. The letters $a,b$ in this appendix are local coefficients. The first line uses
$t=0$. The other lines use $t=0.012$. Every line has $a\le0$, $0\le z_j<1$, $c_j\ge0$,
$\sum_jc_j\le1.5$.

\begin{lem}[Computer-assisted spectral bounds]\label{lem:spectralrows}
For any line and all $q\in[q_*,1/3]$,
\[
\fittag{I.1}{
\int[F(x)-(1-q(1+x))G(x)]\,d\beta-4k\delta^2-4t\delta
               \ \ge\ a+bT+\sum_{j=1}^4 c_j R_{z_j}.
}\label{calc:spectrum-1}
\]
\end{lem}
In particular one can use $0.081T$ at zero tilt and $0.095T$ at tilt $0.012$, taking the
first and second lines respectively. These weaker constants use the strict separations
between the binary64 entries and the displayed decimal rationals. The spectral estimate
is separate from any subsequent finite covering of the row laws.

\subsection{Reduction to a rectangle}

Since $G\ge0$ we need only $q=q_*$. The difference in \eqref{calc:spectrum-1} is concave
in the weights of $\beta$, since the only nonlinear term is a negative multiple of a
squared moment. For a fixed finite spectrum the extreme probabilities of mean zero use
at most two atoms, by the normalization and the mean equation. Indeed a nonzero
dependence preserving these two equations on a larger support can be followed in both
directions until a coordinate vanishes. The atom at zero is automatic since $a\le0$. The
other cases have atoms $-u,v$ with weights $v/(u+v),u/(u+v)$, $0<u\le1$, $0<v\le3$. Then
$T=uv$ and $R_z=uv/[(1-zu)(1+zv)]$.

Set $U=u/(1-\tau u)$, $V=v/(1+\tau v)$, $K_0=4k\tau^2(1-\tau)^2$. For $x=\epsilon r$
with $r>0$ and $\epsilon=\pm1$ write
\[
\fitdisplay{
f_\epsilon(r)=\frac{F(x)-(1-q_*(1+x))G(x)}r
       +\frac{4t\tau(1-\tau)r}{1+\tau x}
       -br-\sum_j\frac{c_j r}{1+z_j x}.
}
\]
Extend it to zero by $f_\epsilon(0)=0$. Multiply the proposed inequality by $(u+v)/(uv)$. It becomes
\[
\fittag{I.2}{
f_-(u)-a/u + f_+(v)-a/v - K_0 UV(U+V)\ \ge\ 0.
}\label{calc:spectrum-2}
\]
Here the subscripts denote $\epsilon=-1,+1$. This step uses $U+V=(u+v)/[(1-\tau
u)(1+\tau v)]$. In particular the last term still has the full squared-moment penalty.

\subsection{Curvature and interpolation}

Omit $-a/u,-a/v$ temporarily. The remaining left side in \eqref{calc:spectrum-2} has
second derivative at most $10$ in each separate variable within each of the
analytic pieces in \eqref{calc:score3-1} of the score proof. We give explicit bounds for
this assertion.

\stage{The Gaussian term}
The
contribution $F(\epsilon r)/r$ equals
\[
\fitdisplay{
\frac{4(0.20215)\tau r}{1+\epsilon\tau r}
        -2\tau^2 r\int_0^1\frac{w\,dw}{(1+\epsilon\tau r w)^2}.
}
\]
Differentiate the two terms. For the second, the second derivative of $r/(1+hr)^2$ is
$-2h(2-hr)/(1+hr)^4$. The sum of the two absolute bounds is at most
$8(0.20215)\tau^2/(1-\tau)^3+4\tau^3(2+3\tau)/(3(1-\tau)^4)<2.6$.

\stage{The piecewise spectral term}
In the middle
portion the $G$ contribution has absolute second derivative at most
$2(0.105)[q_*+(1-q_*)\rho]/(1-\rho)^3<0.35$.
On either outer portion write $G(x)=0.105(Ax-B)$ with $B=y^2/(1+\rho y)^2$ at $y=-0.30$ or
$0.12$. The only nonlinear term after division is $0.105(1-q_*)B/r$. The second derivative
is at most $2(0.105)(1-q_*)B/|y|^3<1.3$.

\stage{The tilt and the four rational terms}
The tilt
contributes at most $8(0.012)\tau^2/(1-\tau)^2<0.04$. The subtracted rational terms with
$c_j$ are concave on the negative side, and on the positive side have second derivative
at most $2\sum c_j\le3$.

\stage{The product term}
The negative
product in \eqref{calc:spectrum-2} is concave in $u$. Its second derivative in $v$ is at
most $2\tau K_0(U^2+2UV)<0.03$ using $U\le1/0.62$ and $V\le3/2.14$.

\stage{An error bound that vanishes at the origin}
These estimates are valid up to the endpoints within each piece. On an interval $[l,h]$
a function with second derivative at most 10 is bounded below by its chord minus
$5(r-l)(h-r)$. This follows by subtracting $5r^2$ and using concavity. Apply the bound
successively in the two variables, obtaining a bilinear interpolation of vertex lower
bounds with the two errors subtracted. For either axis use $5(h-l)^2/4$ at both
endpoints as the deduction. On the interval starting at zero deduct zero at zero and
$5h^2$ at $h$, since $5r(h-r)\le5rh$. At a shared vertex take the larger of the
deductions from the two intervals. This handles the approach to zero with no fixed error
there.

For $-a/r$ use the lower tangent to $1/r$ at the midpoint of the interval, multiplied by
$-a\ge0$. On the interval starting at zero use the tangent at its right endpoint,
extending the tangent itself to zero. At each shared vertex use the smaller of the two
tangent values. There is no division by a variable at the origin. The bilinear
interpolation of the resulting lower vertex bounds is a lower bound for
\eqref{calc:spectrum-2} everywhere it is required. At the origin the lower bound is
nonnegative by $a\le0$, and all other vertices are tested strictly. A strict comparison
in \eqref{calc:spectrum-2} for the two-atom distributions is stronger than needed.

\subsection{Rational verification of the spectral inequalities}

Use the grid points $(j/800)^2$, $j=0,\ldots,800$, on both
axes. Insert $u=0.30$ and $v=0.12$ on their respective axes and
append $1+2j/800$, $1\le j\le800$, on the positive axis. The
two grids have $802$ and $1602$ points. Each interval stays
within a single piece of the curvature estimate.

We interpret each compiled binary64 support parameter as its exact rational value. The
grid points, the piecewise formula for $G$, the reciprocal tangents, the error terms and
the product $K_0UV(U+V)$ are evaluated in GMP rational arithmetic. For $s=1/(1+\tau
x)>0$ put $t=(s-1)/(s+1)$. Then $|t|<1/2$ and
\[
\fitdisplay{
\log s\ge 2\sum_{j=0}^{44}\frac{t^{2j+1}}{2j+1}
             -\frac{2|t|^{91}}{91(1-t^2)} .
}
\]
This follows by integration of the geometric series. The coefficient of $\log s$ in $F$
is positive. For positive radius the code rounds $(F-G)/r$ down to a multiple of
$10^{-13}$ after this substitution, adds the remaining rational terms including the
$q_*$ term, then rounds the resulting lower bounds down on the same scale. The product
to be subtracted is rounded up. Each scaled integer is checked to have magnitude below
$2^{60}$, so summing two and subtracting one is safe in a signed 64-bit integer. The
zero-radius terms are handled directly.

\stage{A Monge comparison}
The mixed term allows many comparisons to be inferred from others.
Write $X_i,Y_j$ for the two scaled, rounded axis values, and set
$U_i=u_i/(1-\tau u_i)$ and $V_j=v_j/(1+\tau v_j)$ at the two grids.
For $\kappa=10^{13}K_0$ the integer tested at a vertex is
\[
 I_{ij}=X_i+Y_j-\lceil\kappa U_iV_j(U_i+V_j)\rceil
       =\lfloor H_{ij}\rfloor,\qquad
 H_{ij}=X_i+Y_j-\kappa U_iV_j(U_i+V_j).
\]
Both moment lists are increasing. Thus for $i\le k$, $j\le l$,
\[
 H_{il}+H_{kj}-H_{ij}-H_{kl}
  =\kappa(U_k-U_i)(V_l-V_j)(U_i+U_k+V_j+V_l)\ge0 .
\]
We apply this Monge inequality to $H$. It need not survive rounding.

Check the first row directly, with a non-strict comparison at the
origin only. In the remaining rectangle scan the middle row $m$.
Require a unique minimum of its integer values, at column $p$.
This also minimizes $H_{mj}$ because a strictly smaller floor
implies a strictly smaller real number. If $i<m$ and $j>p$, then
\[
       H_{ij}-H_{ip}\ge H_{mj}-H_{mp}\ge0 .
\]
Hence columns beyond $p$ can be discarded above $m$. Below $m$
discard columns before $p$ by the same inequality. Recurse on the
two remaining rectangles, retaining column $p$ in both. A missing
strict minimum on a scanned middle row causes rejection.

At each depth the column spans sum to at most $1601$. The $801$
middle rows take at most ten levels, so a support requires at most
$1601+801+10\cdot1601$ integer evaluations besides the origin.
Across all $606$ supports the search evaluated $10\,843\,648$
entries. A separate exhaustive comparison gave the same minimum
for every support.

The smallest integer comparison gives a margin of $1695\cdot10^{-13}$ at the
$606(802\cdot1602-1)$ nonorigin vertices across the supports. The 606 origins have
nonnegative lower bounds. This margin applies to the interpolating bounds at the
nonorigin vertices in \eqref{calc:spectrum-2}. It can tend to zero after multiplication
by a vanishing second moment in \eqref{calc:spectrum-1}.

\subsection{Passing to linear row bounds}

When at least one other selected slot has squared correlation $H$ with the pole, the
Schur complement in the two-law estimates, \eqref{calc:estimators-2}, with $n=1$, gives
$R_z\ge H/(1-z^2 H)$ for each $0<z<1$. It also holds at $z=0$ by $T\ge H$. This bound
increases with $H$ and may use a smaller value, for instance an average of squared
correlations of a nonempty subset of the other selected slots. The value zero is always
available. At any $H_0\in[0,1]$ the affine lower tangent is
\[
\fitdisplay{
\frac{H-z^2 H_0^2}{(1-z^2 H_0)^2}.
}
\]
Insert a tangent into each summand with its nonnegative coefficient. The resulting
linear estimate can be integrated with each mask indicator. Different masks can use
different lines subject to the single choice of $t$ for the pole and $q_i\ge q_*$.

\section{The transfer at the third quotient}\label{sec:ends3}
At three the spectral lower bound depends on the tilt. The same
transfer works for both choices, so the boundary argument in
Appendix~\ref{sec:ends} applies before the choice is made.
Write $K=K_i$, $v=v_i$.
Use $L_i(t)$ of the score comparison, \eqref{calc:score3-7} and set
\[
\fitdisplay{
L_i^*(t)= L_i(t)+0.014[(3+v)q_i-1]/q_i .
}
\]
Summed with weights $q_i$, the new term is zero by symmetry and $\sum_i q_i x_{ij}=1$.
It is the same for both choices of $t$. Write $D=0.081$ at $t=0$ and $D=0.095$ at
$t=0.012$. By \hyperref[sec:spectrum]{the spectral supports}, the selected spectral terms
alone give at least
\[
\fitdisplay{
\frac D{q_i}\sum_{j\ne i}x_j p_{ij}.
}
\]
The remaining score and absent spectral terms are nonnegative. Also $U_i\ge0$ in that
comparison. The sum of the last display with the transfer is at least
\[
\fittag{J.1}{
\frac {D K}{2(3+v)} .
}\label{calc:ends3-1}
\]
Indeed \eqref{eq:K} applies with $d=D$ and $\eta=0.014$, since
$D(1-q_i)/2\ge0.081/3$. In particular we have
\[
\fittag{J.2}{
L_i^*(t)\ \ge\ \frac{D K}{2(3+v)}-4.2t^2+\mathbb E B_i,
}\label{calc:ends3-2}
\]
where $B_i$ is the appropriate score in \eqref{calc:score3-6} of the score comparison.

Thus $\max_t L_i^*(t)$ satisfies both bounds of \eqref{calc:ends-1}.

\Needspace{14\baselineskip}
\section{Joint constraints at the third quotient}\label{sec:rows3}
We now test the interior rows left by Proposition~\ref{prop:ends},
using the transfer of Appendix~\ref{sec:ends3}.
All arguments concern a pair attaining the maximum over counts at
fixed complementary rank. See Sections~\ref{sec:geometry} and~\ref{sec:auxiliary},
especially \eqref{calc:geometry-G1}, \eqref{calc:geometry-G2}, \eqref{calc:geometry-G5},
\eqref{calc:geometry-G6} and \eqref{calc:geometry-G8}. The common estimates for the two
quotients are proved in \hyperref[sec:rows]{the fourth-quotient specification},
subsections 1--5 and 7--9. Here $a=3$, $m=4$, $b=4/3$, $\ell=1/4$, $u=1/3$. The symbol
$k$ in this appendix counts the nonpole labels in a leading group, independently of
projection dimension. The parameter $0.0145$ in \hyperref[sec:score3]{the score
comparison} retains its numerical value.

Unlike the domain in Appendix~\ref{sec:rows}, the box here keeps
the pole leverage as a fifth coordinate. There are two reasons for
doing so. The local constraints couple this leverage to the other
entries of the projection. The entropy comparison also benefits
from its curvature as a function of the leverage.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Part of the comparison & Sections\\\midrule
Domain and common constraints &\ref{sub:rows3-1}--\ref{sub:rows3-2}\\
Additional geometric restrictions &\ref{sub:rows3-3}, \ref{sub:rows3-6}\\
Lower bound and entropy comparison &\ref{sub:rows3-4}--\ref{sub:rows3-5}\\
Choice of tilt and conclusion &\ref{sub:rows3-7}\\\bottomrule
\end{tabular}
\end{center}
\subsection{Cover of the interior}\label{sub:rows3-1}

Take $r\ge2$. At the pole $i$ order $x_l=(u_i^\top u_l)^2$ decreasingly, with $i$ first
in a tie. Use subscripts in parentheses for the order statistics. Put $v=\sum_l x_l-3$
and $\epsilon=1/2048$. The interval to be tested is $\epsilon\le v\le1-\epsilon$. Let
$s_0$ be the upper endpoint of the program's enclosure of $337/1000$, between $0.337$ and
$0.337001$. Proposition~\ref{prop:ends} covers $x_{(2)}\le s_0$. All
nonzero correlations with $x_l\ge s_0$ have positive sign by the distance estimate in
Section~\ref{sub:geometry-4}.

Keep $c$ entries consisting of $i$ and a group $H$ of size $k=c-1$. Next are labels
$j,j'$ with entries $z=x_{(c+1)},t=x_{(c+2)}$. Write $y$ for a lower bound on the
entries of $H$, $d_h=1-x_h$ for $h\in H$, $L=\sum_H d_h$, and $w=\sum_{T_*}x_l$ on the
remaining positions. As $N\ge6$ there is at least one such position. Write $A,B,C,E$ for
the binary64 constants $0.43,0.57,0.755,0.808$, respectively, used on \emph{both} sides of
each interface. The following table has fourteen roots after sign choices.

\begin{center}\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.16}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}cccccc@{}}\toprule
Mode & $c$ & Initial $y$ & $z$ & $t$ & Roots\\\midrule
0 & 3 & $s_0$ & $[0,A]$ & $[0,1]$ & 4\\
1 & 3 & $C$ & $[A,B]$ & $[0,1]$ & 2\\
2 & 3 & $E$ & $[B,1]$ & $[0,1]$ & 2\\
3 & 2 & $s_0$ & $[0,s_0]$ & $[0,1]$ & 4\\
4 & 2 & $s_0$ & $[A,C]$ & $[A,1]$ & 1\\
5 & 2 & $s_0$ & $[C,E]$ & $[B,1]$ & 1\\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

For each explicit position take both signs, intersecting its interval with $[0,s_0]$ in
the negative case. Discard only empty intersections. This gives fourteen roots. Zero
correlation allows either choice. To check the union, if $x_{(3)}\le s_0$ take mode 3.
Otherwise if $x_{(4)}\le A$ take mode 0. If $A\le x_{(4)}\le B$, take mode 1 for
$x_{(3)}\ge C$ and mode 4 otherwise. For $x_{(4)}\ge B$ use mode 2 for $x_{(3)}\ge E$,
mode 5 on $[C,E]$ and mode 4 below $C$.

Initial intervals are $0\le L\le k$, $0\le w\le3$, $\ell\le q_i\le u$ with the upper
endpoint rounded out. In particular $w\le3$ since $\sum x_l\le4$ and $x_i=1$. Trimming
uses $z\ge t$, $y\ge\max(z,1-L)$ as an improved lower bound, $L\le k(1-y)$, $z\le1-L/k$,
and
\[
\fitdisplay{
z+t+w-L=3-c+v .
}
\]
Repeated intersections are safe because each operation retains every actual ordered
list. A split retains the midpoint in both children. The pretest bounds $K=\sum_l
x_l(1-x_l)$ below by the larger of the two expressions in \eqref{calc:rows-2} of the
common specification. It tests, by outward enclosures,
\[
\fittag{K.1}{
\frac{D K}{2(3+v)}-4.2\theta^2 >
                         P(v_0)+P'(v_0)(v-v_0),
}\label{calc:rows3-1}
\]
where $P(v)=2[\log(1+v/3)-v\log b]$, $v_0$ is the midpoint of the trimmed interval, and
$(\theta,D)$ is $(0,0.081)$ or $(0.012,0.095)$. We use $\theta$ for the threshold tilt to
distinguish it from the ordered entry $t$. The endpoint proof, \eqref{calc:ends3-2} and
concavity justify accepting a box when either comparison succeeds.

\subsection{Common finite constraints}\label{sub:rows3-2}

The masks and integrated quantities are exactly those in Section~\ref{sub:rows-3}. There
are $8(k+1)$ masks. Even when a mask has mass zero the variables use \emph{integrals},
with zero values available. Write $q=q_i$, $q_H=\sum_H q_h$, $D_H=\sum_H q_h d_h$,
$Q_z=q_jz$, $Q_t=q_{j'}t$. Write $q_0,q_1$ for lower and upper bounds on $q$,
intersected with the leverage window up to outward rounding. All programs use the
following tests on the same law.

\stage{Mass and geometry}
Sections~\ref{sub:rows-3}
and~\ref{sub:rows-4} give the mass, ordering, isotropy, pair, triple, distance and
mixed-vector inequalities, including the McCormick bounds for products. Use $B=1.5$ in
\eqref{calc:rows-4} of that specification. The caps on $p_{ij}$ and $p_{ij'}$ retain the
subtracted $z_{\min}/2$ and $t_{\min}/2$ respectively. The ratio of a residual entry to
$w$ is replaced at $w=0$ by deterministic unit weight on a residual label, as in that
specification.

\stage{Changes of labels and conditional tests}
Section~\ref{sub:rows-5}
gives simultaneous deletions and coalescence, also with one additional residual label
averaged using these weights. Section~\ref{sub:rows-7} gives the upper and lower
conditional bounds for no hit and multiple hits. Section~\ref{sub:rows-8} gives the
simultaneous exponential tests. Use \hyperref[sec:estimators]{the two-law estimates} and
real multiplicities, \eqref{calc:interpolation-1}--\eqref{calc:interpolation-4}. In
particular a negative correlation at an explicit position has the corresponding signed
square root in both selected and centered terms. The parameter $t_*$ in the last two
exponential tests is an upper bound on every residual $x_l$ and is strictly positive.

\stage{Additional constraints and the objective}
The next
subsection supplies additional consequences of the same geometry. The row bound and
entropy term are given in Sections~\ref{sub:rows3-4} and~\ref{sub:rows3-5}. The dual
bound and arithmetic are those of Section~\ref{sub:rows-9}.

The event probability and integrated score variables in the conditional and exponential
tests are shared with those in the objective. In particular the argument never
substitutes a hypothetical independent law for part of the incidence vector.

\subsection{Additional consequences of stationarity and replacements}\label{sub:rows3-3}

\subsubsection*{Leverage differences and the two explicit pairs}

Use $p_{iH}=\sum_H p_{ih}$, $D_q=\sum_H|q_h-q|$, and $N_H=qD_H=\sum_H\nu_{ih}$. The
auxiliary products are $qL$ and $N_H$. For any $d_{\max}>0$ above every $d_h$ we have
\[
\fitdisplay{
D_q\ge |q_H-kq|,\qquad
 D_q\ge\left|2(D_H-qL)/d_{\max}-(q_H-kq)\right|,\qquad
 2p_{iH}\ge N_H+D_q .
}
\]
The middle inequality uses $|2d_h/d_{\max}-1|\le1$. The last sums the pair lower bounds.
These conclusions hold at $L=0$ using any positive $d_{\max}$.

For an explicit label $l$, with entry $X$, use $p=p_{il}$, $\nu=q q_l(1-X)$,
$\gamma=q+q_l-2Q_{il}$. For every $h_0\ge0$ the geometric bound \eqref{calc:geometry-G8}
gives
\[
\fittag{K.2}{
2p-\nu-|q-q_l|\ \ge\
              4h_0(\nu-p)-h_0^2\gamma(2-q-q_l-2Q_{il}).
}\label{calc:rows3-2}
\]
Indeed put $f=e_i+e_l$. Since $P\theta_{il}=\theta_{il}$,
$\langle\theta_{il},Pf\rangle=2(p-\nu)$ and
$\|Pf\|^2=2-q-q_l-2Q_{il}$. Expand
$\|\theta_{il}+\gamma h_0Pf\|^2\ge0$, insert the upper bound
from \eqref{calc:geometry-G8} and divide by $\gamma$.
If $\gamma=0$ the columns coincide and both sides vanish.
Upper-bound the nonnegative factors of the quadratic loss using the sign and intervals
for $q,q_l,X$. For both choices of sign \eqref{calc:geometry-G1} gives
\[
\fitdisplay{
(1\pm(q-q_l)-p)^2\le1\pm(q-q_l)-\nu .
}
\]
Use every chosen lower tangent to the square.

For $Q_{il}\le0$ there is a shorter proof of \eqref{calc:rows3-2}.
Delete $l$, double $i$ and multiply both copies by $1+h_0$.
Equation~\eqref{calc:geometry-G1} gives
\[
 [1-q_l+(1+2h_0)(q-p)]^2
 \le 1-q_l+(2(1+h_0)^2-1)(q-\nu).
\]
Replace the square by its tangent at one. Interchanging $i,l$
then gives the two signs in \eqref{calc:rows3-2}, with quadratic
penalties $2(q-\nu)$ and $2(q_l-\nu)$. Both are at most $2/3$.
Since $1/2\le q+q_l\le2/3$, the penalty in \eqref{calc:rows3-2}
is at least $(q+q_l)(2-q-q_l)\ge3/4$.

\subsubsection*{Using the difference of the two leading entries}

This part applies only if $k=2$. Denote the labels of $H$ by $0,1$ within this paragraph
and write their leverages as $q_{h_0},q_{h_1}$. For each $l=i,j,j'$ let
\[
\fitdisplay{
p_{lH}=p_{0l}+p_{1l},\qquad d_{lH}=d_0p_{0l}+d_1p_{1l}.
}
\]
We control the selected deficit by the inequality
\[
\fittag{K.3}{
\left|d_{lH}-\tfrac L2p_{lH}\right|
             \le\left(uL+\frac{\sqrt{2(u+u^2)L}}{\ell}\right)p_{01}.
}\label{calc:rows3-3}
\]

To prove it, use \eqref{calc:geometry-G1} with copies $(2,0)$ on $H$ and scale $1+s$ at
$l$, then copies $(0,2)$ and scale $1-s$ at $l$, $|s|<1$. In each inequality replace the
square of the left expectation $x$ by its lower tangent $2x-1$, then add. The terms
involving $p_{01l}$ cancel, giving
\[
\fitdisplay{
2s(p_{0l}-p_{1l}-\nu_{0l}+\nu_{1l})
                 \le 2p_{01}-\nu_{01}+s^2(q_l-\nu_{01l}) .
}
\]
If $2p_{01}-\nu_{01}\le q_l$, optimize after increasing the last coefficient to $q_l$,
using one-sided limits at $|s|=1$ or $s=0$. For $\delta=q_{h_0}-q_{h_1}$,
\[
\fitdisplay{
|\nu_{0l}-\nu_{1l}|\le q_l(|\delta|+\sqrt{\nu_{01}}).
}
\]
Indeed the difference divided by $q_l$ is $\delta$ minus the quadratic form at $u_l$ of
$w_0w_0^\top-w_1w_1^\top$. Its two possible nonzero eigenvalues solve $x^2-\delta
x-\nu_{01}=0$, counting a zero as needed. The optimal choice
of $|s|$ above is $\sqrt{(2p_{01}-\nu_{01})/q_l}$. Thus the
two square-root terms to combine are
$\sqrt{q_l}\sqrt{2p_{01}-\nu_{01}}$ and $q_l\sqrt{\nu_{01}}$.
The Cauchy--Schwarz inequality bounds their sum by
$\sqrt{2(q_l+q_l^2)p_{01}}$, so
\[
\fitdisplay{
|p_{0l}-p_{1l}|\le u|\delta|+\sqrt{2(u+u^2)p_{01}} .
}
\]
If $2p_{01}-\nu_{01}>q_l$, the same conclusion follows from $|p_{0l}-p_{1l}|\le q_l$.

The orthogonal decomposition along the pole gives
\[
\fitdisplay{
1-(u_0^\top u_1)^2
     \ge \big(\sqrt{d_1(1-d_0)}-\sqrt{d_0(1-d_1)}\big)^2
     \ge (\sqrt{d_1}-\sqrt{d_0})^2 .
}
\]
For the second inequality, suppose $d_1\ge d_0$ and use that $(1-\sqrt{1-d})/\sqrt d$
increases on $[0,1]$, extending at zero. Thus $|d_0-d_1|\le\sqrt{2L\nu_{01}}/\ell$. Also
$|d_0-d_1|\le L$. Use $\nu_{01},|\delta|\le2p_{01}$ in the two respective terms of
$\tfrac12|d_0-d_1||p_{0l}-p_{1l}|$ to obtain \eqref{calc:rows3-3}. The program uses the
upper endpoint of $L$ in the right-hand coefficient and both endpoints for the center.

\subsubsection*{Completing the square over a common group}

For a pair $i,h$ with $h\in H$ use
\[
\fitdisplay{
\begin{gathered}
A_h=q_h-Q_{ih},\quad B_h=q-Q_{ih},\quad
 \gamma_h=A_h+B_h,\\
\Gamma=\sum_H\gamma_h,\quad
 f=2/(1+\sqrt y),\quad r_0=L_{\max}.
\end{gathered}
}
\]
Here $r_0$ is an interval endpoint. It bears no relation to rank. Both $A_h,B_h$ are
nonnegative by \eqref{calc:geometry-G5}. We have
\[
\fitdisplay{
\gamma_h\le f\sqrt{q q_h}\,d_h+0.08|q-q_h|,\qquad
 \Gamma\le fuL+0.08D_q .
}
\]
The squared difference of square roots divided by the absolute leverage difference is at
most $(\sqrt u-\sqrt\ell)/(\sqrt u+\sqrt\ell)<0.08$. At coincidence the original
inequality holds directly.

In the square-completion test of Section~\ref{sub:rows-4} one can therefore keep the
left side $2p_{iH}-N_H-D_q$, the right-side lower bound $2N_H-ng_0+(n-2)\ell^2(1-L)L$
for the negative sum of vector entries, and the bound $fuL+0.08D_q$ for $\Gamma$. Here
$g_0=p_{iH}$ and $n=2$ or $c$ according as each test set consists of the pair or of all
of $S=\{i\}\cup H$. The latter choice is used only at $r_0<1$. The projection norm
factors may be bounded by $2-2\ell(1+\sqrt y)$ or $c-\ell(c-L/(1+\sqrt y))^2$
respectively. The free nonnegative multiplier is common to the pairs before summing.

For $k=2$, $r_0<0.9$, we can retain another part of the correlation with the third position. Set
\[
\fitdisplay{
\begin{aligned}
 G_0&= fN_H/q_0+(0.08+0.58fr_0)D_q,\qquad
 g_u=(f+0.08)u r_0,\\
 B_0&=3N_H-u^2r_0 L/2-u r_0(G_0+D_q)/4-3p_{iH}.
 \end{aligned}
}
\]
Use the upper enclosure of $f$ in the computations. Then $\Gamma\le G_0$ since $\sqrt{q
q_h}\le q_h+0.58|q-q_h|$. Also $\Gamma\le g_u$ since $Q_{ih}\le\min(q,q_h)$ implies
$|q-q_h|\le u d_h$. With $\gamma_{01}=\|w_0-w_1\|^2$ we have
\[
\fitdisplay{
\gamma_{01}\le 2\Gamma,\qquad
       \gamma_{01}\le\frac{4p_{01}}{\ell(2-r_0)} .
}
\]
For the first insert $w_i$ between the two columns. For the second use $u_0^\top
u_1\ge1-L$ from Section~\ref{sub:rows-4} to bound the angular part by
$2\nu_{01}/[\ell(2-r_0)]$. Bound the squared difference of lengths by the absolute
leverage difference and use $|\delta|+\nu_{01}\le2p_{01}$. Since
\[
\fitdisplay{
\|P\mathbf1_S\|^2=3-3\sum_{l\in S}q_l+\Gamma+\gamma_{01},
}
\]
each of the following two expressions bounds $\Gamma\|P\mathbf1_S\|^2$ from above,
\[
\fitdisplay{
B_1=(3-9q_0)_+G_0+g_u(3D_q+G_0+J),\qquad
                 J\in\{2G_0,4p_{01}/[\ell(2-r_0)]\}.
}
\]

For the other member $l$ of $H$ distinct from $h$, the extra term from \eqref{calc:geometry-G8} is
\[
\fitdisplay{
\begin{aligned}
 V_h &= A_h Q_{li}+B_h Q_{lh}\\
     &=\nu_{ih}\sqrt{q_l/q}\,\rho_{il}
           + B_h\sqrt{q_lq_h}(\rho_{lh}-\rho_{il}\rho_{ih})\\
     &\ge\nu_{ih}(1-d_l)-B_h u\sqrt{d_l d_h}.
 \end{aligned}
}
\]
For the first term use $\rho_{il}\sqrt{q/q_l}\le1$ and positivity
of the leading correlations. In the second term the parenthesis
is the inner product of the components perpendicular to $u_i$.
By the Cauchy--Schwarz inequality its magnitude is at most
$\sqrt{d_l d_h}$. Summing gives
\[
\fitdisplay{
\sum_H V_h\ge N_H-u^2 r_0 L/2-u r_0(G_0+D_q)/4
}
\]
by $2d_0d_1\le L^2/2$, $\sqrt{d_0d_1}\le r_0/2$ and $2\sum_H B_h\le\Gamma+D_q$. This
proves $-\sum_H\langle\theta_{ih},\mathbf1_S\rangle\ge B_0$. Completing the same squares
as in \eqref{calc:rows3-2} gives the valid tests, for any $\lambda\ge0$,
\[
\fittag{K.4}{
2p_{iH}-N_H-D_q\ge2\lambda B_0-\lambda^2 B_1.
}\label{calc:rows3-4}
\]
The inequalities use upper bounds only with coefficients of the indicated sign. No
geometric realization is inferred from satisfying the relaxation.

\subsubsection*{Keeping both leading distances}

Take $k=2$ and $r_0=L_{\max}<0.9$, as for \eqref{calc:rows3-4}. We use two further tests.
The first takes the same $S,\gamma_h,\Gamma,V_h$ and $g_u$. Set
\[
\fitdisplay{
\begin{aligned}
 G_2&=f(D_H+qL)/2+0.08D_q,\qquad
 J\in\{2G_2,4p_{01}/[\ell(2-r_0)]\},\\
 U_2&=3N_H-\frac{u r_0}{4}(2qL+G_2+2q-q_H)-3p_{iH},\\
 E_2&=3G_2-9N_H+g_u(3D_q+J).
 \end{aligned}
}
\]
For any $\lambda\ge0$ we have
\[
\fittag{K.4a}{
2p_{iH}-N_H-D_q\ge 2\lambda U_2-\lambda^2 E_2.
}\label{calc:rows3-4a}
\]
Indeed $\Gamma\le G_2$ by $\sqrt{q q_h}\le(q+q_h)/2$. The formula for $V_h$ gives a
lower bound on $-\sum_H\langle\theta_{ih},\mathbf1_S\rangle$ of $U_2$, since
\[
\fitdisplay{
\sum_H\nu_{ih}d_{h'}=q q_H d_0d_1\le u r_0 qL/2,\qquad
   2\sum_H B_h=\Gamma+2q-q_H ,
}
\]
where $h'$ is the other member of $H$. We claim $\Gamma\|P\mathbf1_S\|^2\le E_2$. The identities
\[
\fitdisplay{
q\gamma_h=\nu_{ih}+B_h^2,\qquad
       q_h\gamma_h=\nu_{ih}+A_h^2
}
\]
give $(q+q_h)\gamma_h\ge2\nu_{ih}+\gamma_h^2/2$. Also,
\[
\fitdisplay{
\sum_{l\in S}q_l=\tfrac32(q+q_h)+(q_{h'}-q)-\tfrac12(q_h-q)
             \ge\tfrac32(q+q_h)-D_q .
}
\]
Multiply this bound by $\gamma_h$, sum in $h$, and use the exact projection identity
preceding \eqref{calc:rows3-4}. The result is
\[
\fitdisplay{
\Gamma\|P\mathbf1_S\|^2\le
 3\Gamma-9N_H+3\Gamma D_q+\Gamma\gamma_{01}
                  +\Gamma^2-\tfrac94\sum_H\gamma_h^2 .
}
\]
The final two terms together are at most $-\Gamma^2/8$. The other terms give the claimed
bound by $\Gamma\le g_u$, $\gamma_{01}\le J$. This proves \eqref{calc:rows3-4a} by
completing the same squares as in \eqref{calc:rows3-4}.

For the second test put
\[
\fitdisplay{
e_{\max}=\min(r_0,\max(0,2d_{\max}-L_{\min})),\qquad
    A_0=\max\left(\frac{u(2r_0-r_0^2)}{2\ell},\frac{u r_0^2}4\right).
}
\]
Use
\[
\fittag{K.4b}{
d_{iH}\le\frac{r_0}2 p_{iH}
                   +\frac{e_{\max}}4(2p_{iH}-N_H)+A_0 p_{01}.
}\label{calc:rows3-4b}
\]
Relabel the two positions so that $e_d=d_0-d_1\ge0$, whence $e_d\le e_{\max}$. Since
$2p_{ih}-\nu_{ih}\ge0$, writing $\bar q_H=q_H/2$ and $\delta_{01}=q_{h_0}-q_{h_1}$ gives
\[
\fitdisplay{
\begin{aligned}
 d_{iH}-\tfrac L2p_{iH}
  &=\tfrac{e_d}2(p_{i0}-p_{i1})\\
  &\le \tfrac{e_d}4(2p_{iH}-N_H)
                  +\tfrac q4\bar q_H e_d^2
                  +\tfrac u8 L^2|\delta_{01}|.
 \end{aligned}
}
\]
Put $d_j=\sin^2\alpha_j$ for $j=0,1$, $0\le\alpha_j\le\pi/2$. Then
\[
\fitdisplay{
e_d=\sin(\alpha_0+\alpha_1)\sin(\alpha_0-\alpha_1),
 \qquad 1-L=\cos(\alpha_0+\alpha_1)\cos(\alpha_0-\alpha_1).
}
\]
The decomposition along $u_i$ gives $|\rho_{01}|\le\cos(\alpha_0-\alpha_1)$. Hence
$e_d^2\le (2L-L^2)(1-\rho_{01}^2)$. In particular $\bar q_H
e_d^2\le(2r_0-r_0^2)\nu_{01}/\ell$, since $\bar q_H/(q_{h_0}q_{h_1})\le1/\ell$. Finally
$\nu_{01}+|\delta_{01}|\le2p_{01}$. This gives \eqref{calc:rows3-4b}, including the case
of coinciding columns.

\subsubsection*{Weighting the pair bounds by an angular deficit}

Here $k=2$, $r_0<0.9$. Put $D=d_{\max}>0$, $b_h=d_h$ or $D-d_h$ for every $h$, and use $l=i,j,j'$. Then
\[
\fittag{K.4c}{
2\sum_H b_h p_{lh}\ \ge\
   \left|\sum_H b_h(q_l-q_h)\right|+\sum_H b_h\nu_{lh}.
}\label{calc:rows3-4c}
\]
The only quantities needed for the difference are $q_H,D_H,q_l$ and $Lq_l$. The last
product is enclosed by rectangle constraints. At $l=i$ the last sum in
\eqref{calc:rows3-4c} is bounded below by $\ell^2 L_{\min}L/2$ if $b_h=d_h$, and by zero
for the other choice. This follows from $\sum_H d_h^2\ge L^2/2$.

At $l=j,j'$ let $X_+$ be the upper endpoint of its squared correlation with the pole and define
\[
\fitdisplay{
g(d)=\left(\sqrt{(1-X_+)(1-d)}-\sqrt{X_+d}\right)_+^2 .
}
\]
It is decreasing and convex on $[0,1]$. Up to $1-X_+$ it is affine minus a nonnegative
multiple of $\sqrt{d(1-d)}$, then constant zero. The one-sided slopes are ordered at the
join, also when $X_+$ is zero or one. By the orthogonal decomposition along the pole,
\[
\fitdisplay{
|\rho_{lh}|\le\sqrt{X(1-d_h)}+\sqrt{(1-X)d_h},
  \qquad \nu_{lh}\ge\ell^2 g(d_h).
}
\]
Here the positive part justifies replacing $X$ by the upper bound $X_+$. In
\eqref{calc:rows3-4c} we can therefore use $\ell^2 g(D)L$ at weights $d_h$, and
$\ell^2g(r_0/2)(2D-L)$ at weights $D-d_h$. Indeed their weighted average of the deficits
for the latter choice is at most $L/2$ by $\sum d_h^2\ge L^2/2$. At zero total weight
the comparison is immediate. In these formulas $D\le r_0<0.9$ for the implemented tests,
apart from the harmless lower cutoff $10^{-9}$ which itself lies in $[0,1]$.

We use one more version of \eqref{calc:rows3-3} for the two explicit positions. Set
$c=p_{01},\ \nu=\nu_{01}$ and write $\delta_{01}$ as in \eqref{calc:rows3-4b}. For
$l=j,j'$,
\[
\fittag{K.4d}{
\left|d_{lH}-\tfrac L2 p_{lH}\right|
 \le \left(u r_0+\frac{u+\sqrt u}{2\ell}\sqrt{2r_0-r_0^2}\right)c.
}\label{calc:rows3-4d}
\]
In the proof of \eqref{calc:rows3-3} use factors $1+s(\xi_l-u)$ and $1-s(\xi_l-u)$
instead of $1+s\xi_l,1-s\xi_l$, for $|s|<1/(1-u)$. This is valid by homogeneity. For
example, factor out $1-su$ from the first change on every basis and use scale
$(1+(1-u)s)/(1-su)$ at $l$. The same argument after taking the tangent and summing gives
\[
\fitdisplay{
2s(p_{0l}-p_{1l}-\nu_{0l}+\nu_{1l})
 \le 2c-\nu+s^2[(1-2u)(q_l-\nu_{01l})+u^2(1-\nu)] .
}
\]
The centering terms of degree one cancel since the two laws have the same marginals on
$0,1$. The coefficient of $s^2$ is at most $u-u^2$. If $2c-\nu\le u/(1-u)$, optimize in
$s$, taking limits at equality or zero. The spectral estimate from \eqref{calc:rows3-3}
gives
\[
\fitdisplay{
|p_{0l}-p_{1l}|\le\sqrt{(u-u^2)(2c-\nu)}+
                                  u\sqrt{\nu}+u|\delta_{01}|.
}
\]
If $2c-\nu>u/(1-u)$ the displayed bound follows from $|p_{0l}-p_{1l}|\le u$. The first
two terms multiplied by $\sqrt\nu$ sum to at most $(u+\sqrt u)c$. For $c>0$ apply
the Cauchy--Schwarz inequality to $(\nu-c,\sqrt{\nu(2c-\nu)})$, whose Euclidean norm is $c$, and
$(u,\sqrt{u-u^2})$, of norm $\sqrt u$. At $c=0$ we have $\nu=0$. Multiply the preceding bound
by $|d_0-d_1|/2$, using the bound on its square in the proof of \eqref{calc:rows3-4b}
for the first two terms and $|d_0-d_1|\le r_0,\ |\delta_{01}|\le2c$ for the last. This
proves \eqref{calc:rows3-4d}.

\subsection{Lower bounds on each selection event}\label{sub:rows3-4}

Use $S_i,s_i$ as in \hyperref[sec:score3]{the score comparison}. For a selected pole
write $T_i=S_i-1$, and put
\[
\fitdisplay{
R_i=\int [F(x)-(1-q(1+x))G(x)]\,d\beta_i-4(0.0145)\delta_i^2-4\theta\delta_i .
}
\]
The \hyperref[sec:spectrum]{spectral supports} give $R_i\ge D T_i$. Separate the genuine costs as
\[
\fitdisplay{
\begin{aligned}
 D_{\rm all}&=\mathbb E[\xi_i R_i],\qquad D_{\rm main}=D\,\mathbb E[\xi_i T_i],\\
 B_{\rm all}&=\mathbb E\left[\theta U_i+
       \begin{cases}
          \int G\,d\alpha_i+B^- & \xi_i=0,\\
          B^+ & \xi_i=1 .
       \end{cases}\right]
 \end{aligned}
}
\]
All terms are nonnegative, including $D_{\rm all}-D_{\rm main}$. Terms defined only in a
selected slot are taken as zero off that slot. For a fixed positive scalar $q_*$ use in
each mask the contribution to
\[
\fittag{K.5}{
B_{\rm all}+(D_{\rm all}-D_{\rm main})/q_* .
}\label{calc:rows3-5}
\]
Here $q_*=(3+v_0)^{-1}$, where $v_0$ is the midpoint of the trimmed interval for $v$.
Each mask variable integrates its contribution under the original law.

To obtain the affine lower supports, for $0\le z'<1$ use
\[
\fitdisplay{
\psi_{z'}(x)\ \ge\ (2v'-z'(v')^2)x-(v')^2,\qquad
                        v'=h/(1+z'h)
}
\]
at any $h\in[-1,3]$. This is a lower tangent. Thus $\theta U_i$ has such a lower bound
at \emph{every} slot by using the $\alpha_i$ mean $S_i-1$, including at selected
positions. At absent positions add the tangent for $G$ from its middle interval and the
applicable score test in Section~\ref{sub:score3-5}, with its prescribed subtraction
from that same tangent if the slope is positive. At selected positions use the tests
from \eqref{calc:score3-6} there, the concave upper bound \eqref{calc:score3-4} there on
$|\delta_i|$, and $d_*=1/q_0-1$ for the positive shift. Every test uses a single score
alternative.

In a selected mask take any line in the support list allowed by the tilt and by its
leverage threshold $\le q_0$. Write it as $(q_{\rm line},a_0,b_0,z_l,c_l)$. For a
further selected position let $H_0$ denote its squared correlation with the pole. By the
one-slot Schur complement, \eqref{calc:estimators-2},
\[
\fitdisplay{
\int\psi_{z_l}\,d\beta_i
                          \ge H_0/(1-z_l^2H_0).
}
\]
When $h'>0$ positions of $H$ are selected, the same left
side dominates the average of their right sides. Jensen's
inequality for the convex map $x\mapsto x/(1-z_l^2x)$ allows
us to take $H_0$ equal to their mean squared correlation
$1-\sum_{h\in H}\xi_h d_h/h'$. With no further position use
$H_0=0$. Subtract $DT_i$ from the support and take the
tangent at any $h_0\in[0,1]$. This yields the lower bound
\[
\fittag{K.6}{
a_0+(b_0-D)T_i+
       \sum_l \frac{c_l(H_0-z_l^2h_0^2)}{(1-z_l^2h_0)^2}
                     \le R_i-DT_i .
}\label{calc:rows3-6}
\]
It is also permissible to use zero. The integrated right-hand side of each generated
test for \eqref{calc:rows3-5} is affine in the mask variables. Scalar tangency points
may be chosen from a numerical solution, subject to the stated interval restrictions.

\subsection{Using the curvature of the pole entropy}\label{sub:rows3-5}

Write $p_0=P(v_0)$, $p'_0=P'(v_0)$, $\eta=0.014$, $b_0'=4.2\theta^2$, and $J_*$ as in the
entropy identity, \eqref{calc:rows-1}. Then $F_i=p_0+p'_0(v-v_0)-J_*$. A failure
$L_i^*(\theta)\le F_i$ implies
\[
\fittag{K.7}{
X=D_{\rm all}+q(B_{\rm all}+J_*)+
       \eta[(3+v)q-1]-q[p_0+p'_0(v-v_0)+b_0']\le0 .
}\label{calc:rows3-7}
\]
The identity \eqref{calc:rows3-7} keeps the full dependence on the leverage of the pole.
We bound the four nonpole parts of $J_*$ by the affine supports \eqref{calc:rows-3} on a
grid of positive parameters in $[\ell,u]$.

Separate the pole term $J_i=2[q\log(q/q_*)-q+q_*]$ from $J_*$. Put
\[
\fitdisplay{
\begin{aligned}
 C_0 &= B_{\rm all}+J_*-J_i+(\eta-p'_0)(v-v_0),\\
 \delta&=q-q_*,\qquad \lambda=q_0/\max(q_1,q_*).
 \end{aligned}
}
\]
The value and derivative of $J_i$ vanish at $q_*$. Its second
derivative $2/q$ gives $qJ_i\ge\lambda\delta^2$, also for any
smaller positive $\lambda$. For a failing row we have
\[
\fittag{K.8}{
(\eta-p'_0)(v-v_0)\le C_0
       \le p_0+b_0'+\eta(v-v_0)-\frac{D K}{2(3+v)}.
}\label{calc:rows3-8}
\]
The lower bound uses $B_{\rm all}\ge0$ and $J_*\ge J_i$.
For the upper bound divide \eqref{calc:rows3-7} by $q$, use
$J_i\ge0$ and $D_{\rm all}\ge D_{\rm main}$, and collect the
transfer with the selected cost. Their sum
$D_{\rm main}/q+\eta(3+v-1/q)$ is at least $DK/(2(3+v))$
by \eqref{calc:ends3-1}. Only a failing row needs to provide
a feasible point of the linear program.

Enclose the two sides of \eqref{calc:rows3-8} on the whole box, using
\eqref{calc:rows-2} of the common specification for $K$. Let $c_0$ and $R_0$ be the
center and radius of a containing interval. If the upper endpoint lies below the lower
one there is already no failure. To avoid square roots choose the column
\[
 J_{\rm aux}=\min\left\{\lambda\delta^2,\
    \lambda\delta^2-R_0|\delta|+\frac{R_0^2}{4\lambda}\right\}.
\]
Then
\[
\fittag{K.9}{
 q C_0+qJ_i\ge q_* C_0+c_0\delta+\lambda\delta^2-R_0|\delta|
   \ge q_* C_0+c_0\delta-\frac{R_0^2}{4\lambda}+J_{\rm aux}.
}\label{calc:rows3-9}
\]
Both branches dominate $2\lambda h|\delta|-R_0h-\lambda h^2$ for
$h\ge0$. Their excesses are $\lambda(|\delta|-h)^2+R_0h$ and
$[2\lambda(|\delta|-h)-R_0]^2/(4\lambda)$, respectively. This proves
both signs of every required support, including nonnegativity at $h=0$.
Using \eqref{calc:rows3-9} in \eqref{calc:rows3-7} and dividing by $q_*$ gives the
objective
\[
\fittag{K.10}{
\frac{D_{\rm all}}{q_*}+ C_0+
 \frac{[\eta(3+v_0)-p_0-b_0']q-\eta+c_0\delta-R_0^2/(4\lambda)+J_{\rm aux}}
      {q_*}.
}\label{calc:rows3-10}
\]
In \eqref{calc:rows3-10}, represent $D_{\rm all}/q_*+B_{\rm all}$ by
\eqref{calc:rows3-5} and $D_{\rm main}/q_*$. This counts the entropy term for the pole
exactly once via \eqref{calc:rows3-9}. It removes the product $qv$ from the comparison.
The unscaled tilt penalty remains $4.2\theta^2$.

\stage{Upper bounds used for dual residuals}
By the bound on $U$ following \eqref{calc:rows-3}, failure implies
\[
 D_{\rm all}+q(B_{\rm all}+J_*)\le q(1/6+0.001)+0.014<1/8.
\]
Here $b_0'<0.001$ and $q\le1/3$. Since $q,q_*\ge1/4$, every cost in
\eqref{calc:rows3-5} and every entropy charge is below one.
Also $0\le J_{\rm aux}\le\lambda\delta^2\le1$. The two score columns
are bounded as in Section~\ref{sub:rows-3}. The remaining bounds follow directly
from the masks and leverage interval. In particular the variables for $qL,D_q,N_H$ are
all bounded by four. The slack variable used to help produce numerical multipliers can
always be set to zero on the actual point.

\subsection{Tests using a common projection}\label{sub:rows3-6}

We refine \eqref{calc:rows3-2} at each explicit position $l$. In this section
$p=p_{il}$, $\nu=\nu_{il}$, $q'=q_l$, $X=\rho_{il}^2$, $Y_0=q+q'$, $\delta'=q-q'$,
$\gamma=q+q'-2Q_{il}$. Let $\sigma$ be a certified lower bound on the signed
correlation, with $-1\le\sigma\le1$. Write $e_0=0.08\max(0,\sigma)$. Then
\[
\fitdisplay{
\begin{aligned}
 \gamma&\le (1-\sigma)Y_0+e_0|\delta'|,\\
 \|P\mathbf1_{\{i,l\}}\|^2&\le 2-(1+\sigma)Y_0+e_0|\delta'|.
 \end{aligned}
}
\]
For $\sigma\ge0$ these follow from the bound on the squared difference of square roots
in Section~\ref{sub:rows3-3}. For $\sigma<0$ use $2\sqrt{q q'}\le Y_0$. The product of
these upper bounds is at most
\[
\fitdisplay{
2(1-\sigma)Y_0-(1-\sigma^2)Y_0^2+2e_0|\delta'|.
}
\]
Indeed the excess beyond the terms shown is $e_0|\delta'|(e_0|\delta'|-2\sigma
Y_0)\le0$. Replace the concave quadratic by its upper tangent at $2q_*$. Substitute into
\eqref{calc:rows3-2}, writing the absolute difference as two signed tests with
coefficient $1-2h_0^2 e_0\ge0$. The last inequality is checked for each slope before
forming the rows.

Suppose now $\sigma>0$. For $a_H,a_l\ge0$ set
\[
\fitdisplay{
\begin{gathered}
g=e_i+a_l e_l+a_H\sum_{h\in H} e_h,\\
\Gamma_* = 2u(1-\sigma)+e_0(u-\ell),\qquad
      B_*=\tfrac12[(1-\sigma)Y_0+e_0(u-\ell)+\delta'] .
\end{gathered}
}
\]
Thus $\gamma\le\Gamma_*$ and $0\le q-Q_{il}\le B_*$. Using the third-position
calculation of Section~\ref{sub:rows3-3} with the pair $i,l$, for every $h\in H$ we
obtain
\[
\fitdisplay{
(q'-Q_{il})Q_{hi}+(q-Q_{il})Q_{hl}
       \ge \nu(1-d_h)-B_*u\sqrt{(1-X)d_h}.
}
\]
Consequently
\[
\fitdisplay{
\begin{aligned}
 -\langle\theta_{il},g\rangle\ \ge\ U
   &=(1+a_l)(\nu-p)\\
   &\quad+a_H\big[(k-L_{\max})\nu
                 -B_*u\sqrt{(1-X)kL}-kp\big] .
 \end{aligned}
}
\]
Here we apply \eqref{calc:geometry-G8} on each further coordinate.
The Cauchy--Schwarz inequality gives
$\sum_{h\in H}\sqrt{(1-X)d_h}\le\sqrt{(1-X)kL}$. In the LP the factor involving $\sqrt{(1-X)kL}$ is
enclosed on the box. Put $g_0(x)=0.2679+0.928x$. This affine function lies below
$\sqrt{x}$ on $[\ell,u]$ by its endpoint values and concavity. For the complementary
frame $W_{\rm fr}$,
\[
\fitdisplay{
u_i^\top W_{\rm fr}g
   \ge D_g=g_0(q)+a_l\sigma g_0(q')
        +a_H\left(0.2679k+0.928q_H-\frac{\sqrt u L}{1+\sqrt y}\right).
}
\]
For any $d\ge0$, projection onto $u_i$ and the tangent to a square now give
\[
\fitdisplay{
\|Pg\|^2\le E_g=1+a_l^2+k a_H^2+d^2-2dD_g .
}
\]
We conclude that for every $h_0\ge0$,
\[
\fittag{K.11}{
2p-\nu-|\delta'|\ \ge\ 2h_0 U-h_0^2\Gamma_* E_g .
}\label{calc:rows3-11}
\]
Indeed apply the square-completion test to $g$ in place of the earlier indicator. If
$\gamma=0$ then $\nu=p=0$ and $U\le0$. The bound on $E_g$ remains valid. All the
coefficients used here satisfy the indicated signs. The extra tests involve every member
of $H$ through its projection onto a common direction, even when the corresponding masks
have zero mass.

\subsubsection*{A refined projection estimate for explicit pairs}

We use the setting of \eqref{calc:rows3-11} with $\sigma>0$. We replace $\Gamma_* E_g$
there by a sharper bound containing both leverages. Use
\[
\fitdisplay{
R=|\delta'|,\quad W_d=q_H-kq,\quad
  \mu=u+\ell,\quad d_w=u-\ell,\quad
  \Lambda_0=(1-\sigma)Y_0+e_0 R .
}
\]
In the actual point take the auxiliary variable $R$ equal to this absolute value. The
code requires only $R\ge\pm\delta'$, $R\le2p-\nu$. Then $\gamma\le\Lambda_0$ and in
\eqref{calc:rows3-11} $B_*$ may be decreased to $(\Lambda_0+\delta')/2$.

Use $a_H,a_l$ as before, with $1+ka_H-a_l\sigma>0$, and set
\[
\fitdisplay{
\begin{aligned}
 C&=1+ka_H+a_l\sigma,\quad n_g=1+ka_H^2+a_l^2,\quad
 C_*=C-a_H L_{\max}/(1+\sqrt y),\\
 E_*&=(n_g-\ell C_*^2)_+,\qquad
 L_*=\frac{a_H L_{\max}(\sqrt{q_*}+u/\sqrt{q_*})}{2(1+\sqrt y)} .
 \end{aligned}
}
\]
The estimate $u_i^\top W_{\rm fr}g\ge\sqrt\ell C_*$ gives $\|Pg\|^2\le E_*$, as $C_*>0$.
Also $L_*\ge a_H\sqrt u L/(1+\sqrt y)$ by the arithmetic--geometric mean inequality.
With $\beta_0=0.2679,\ \beta_1=0.928$, take any $d>0$ and put
\[
\fitdisplay{
\begin{aligned}
 c_0&=n_g+d^2-2d(\beta_0 C-L_*),\qquad c_1=d\beta_1 C,\\
 c_2&=d\beta_1(1+ka_H-a_l\sigma),\qquad c_3=2d\beta_1 a_H .
 \end{aligned}
}
\]
Then the tangent argument for \eqref{calc:rows3-11} gives
\[
\fitdisplay{
\|Pg\|^2\le c_0-c_1Y_0-c_2\delta'-c_3 W_d .
}
\]
Use this bound in $(1-\sigma)Y_0\|Pg\|^2$, and the constant bound $E_*$ in $e_0
R\|Pg\|^2$. Since $|Y_0-\mu|\le d_w$, $|W_d|\le D_q$, a valid upper bound for
$\gamma\|Pg\|^2$ is
\[
\fitdisplay{
\begin{aligned}
 (1-\sigma)\big[ &(c_0-2c_1 s_*)Y_0+c_1s_*^2
  \\ &+c_2(d_w R-\mu\delta')+c_3(d_w D_q-\mu W_d)\big]+e_0 E_*R,
             \qquad s_*=2q_* .
 \end{aligned}
}
\]
The only quadratic bound used here is the upper tangent to $-Y_0^2$.

We also apply \eqref{calc:geometry-G8} to each pair $h,l$ with $h\in H$, using the third
coordinate $i$. Denote $\gamma_{hl}=\|w_h-w_l\|^2$, $q_{\rm low}=\ell\min(\sqrt
y,\sigma)$ and $E_{\rm high}=(3-\ell(1+\sqrt y+\sigma)^2)_+$. Then $Q_{ih},Q_{il}\ge
q_{\rm low}$ and $\|P\mathbf1_{\{h,l,i\}}\|^2\le E_{\rm high}$ by projection onto $u_i$.
The nonnegative coefficients of these cross entries in \eqref{calc:geometry-G8} sum to
$\gamma_{hl}$. For $b_1\ge0$ with $B_1=2b_1q_{\rm low}-b_1^2 E_{\rm high}\ge0$, the same
completed square gives
\[
\fitdisplay{
(2+6b_1)p_{hl}\ge |q_h-q_l|+(1+4b_1)\nu_{hl}+B_1\gamma_{hl}.
}
\]
Use $\gamma_{hl}\ge\nu_{hl}/u$. Let $D=\min(1-y,L_{\max})$ and use $g(D)$ of
\eqref{calc:rows3-4c}, valid also at $k=1$. As $\nu_{hl}\ge q_hq_l g(D)$, summation
yields
\[
\fitdisplay{
(2+6b_1)p_{lH}\ge |q_H-kq_l|+(1+4b_1+B_1/u)g(D) q_H q_l .
}
\]
Enclose the product $q_H q_l$ by rectangle inequalities, with its auxiliary variable
bounded by two. The bound covers a coinciding pair since then $g(D)=0$.

\subsubsection*{Using the individual angles in a simultaneous replacement}

The further exponential tests use \eqref{calc:rows-11}--\eqref{calc:rows-13} of
\hyperref[sec:rows]{the common specification}, with a separate choice of multiplicity
and scale for each leading label. Keep a common $\alpha>-1$, a common residual test and
the same two explicit positions. Only the nonpole group $H$ of size two is changed. Let
$D>0$ be an upper bound on every $d_h$ and set $\omega=d_h/D\in[0,1]$ for each $h\in H$.
Choose positive endpoint multiplicities $a_0,a_1\le3$ and positive endpoint scale
parameters $r_0',r_1'$. At this $h$ use
\[
\fitdisplay{
a(\omega)=a_0^{1-\omega}a_1^\omega,\qquad
       r(\omega)=(r_0')^{1-\omega}(r_1')^\omega,\qquad
       c(\omega)=\sqrt{a(\omega)r(\omega)} .
}
\]
These play the roles of $d_l,b'_l,c_l$ in the common exponential test. They are fixed
for the list and are independent of the selected mask. The left integrated log in a mask
of mass $p_n$ with $h'$ leading hits and integrated deficit $d_n$ uses exactly
\[
\fitdisplay{
h'p_n\log c(0)+(\log c(1)-\log c(0))d_n/D .
}
\]
\stage{An upper bound for the change in count}
For the right side, $x\mapsto\log f(e^x)$ is convex on $x\le\log 3$. On each piece it is
a constant plus $\log(3-j+e^x)$ for $j=0,1,2$. Its derivative jumps upwards at the two
internal joins. Thus the total multiplicity cost on $H$, before the divisor two, is
bounded above by
\[
\fitdisplay{
k\log f(a_0)+(\log f(a_1)-\log f(a_0))L/D .
}
\]
\stage{The contribution of the rescaled columns}
Put $U_0=r_0'(1+\alpha)$, $U_1=r_1'(1+\alpha(1-D))$. The factor $1+\alpha(1-d_h)$ is
positive. Majorize $r(\omega)$ by its chord and multiply out. The product exceeds the
chord between $U_0,U_1$ by at most
\[
\fitdisplay{
\alpha(r_1'-r_0')D\omega(1-\omega)
                      \ \le\ B=(\alpha(r_1'-r_0')D)_+/4 .
}
\]
It follows that the sum of $q_h[r(\omega)(1+\alpha x_h)-1]$ is at most
\[
\fitdisplay{
(U_0+B-1)q_H+(U_1-U_0)D_H/D .
}
\]

All remaining terms in the affine upper exponent are unchanged. When enclosing its range
by \eqref{calc:rows-13} of the common specification, add the new coefficient of $L$
multiplied by its interval. This handles either sign of this coefficient. The resulting
exponential test again uses one law for every term. The search for favorable parameters
can use previous approximate solutions. Only the checked inequalities enter the lower
bound.

\subsection{Exclusion of a failing row}\label{sub:rows3-7}

For a fixed tilt all the preceding tests apply simultaneously to
the same mask integrals. We use $\theta=0.012$ when the midpoint
of the interval for $v$ lies between the binary64 thresholds $0.046$
and $0.959$, inclusive, and $\theta=0$ elsewhere. This choice only
selects one of two valid lower bounds. By the construction of
\eqref{calc:rows3-10}, a failure of that comparison would give a
bounded feasible point with objective at most zero. A positive
value of \eqref{calc:rows-14} rules out this possibility.

The traversal begins with the fourteen roots of
Section~\ref{sub:rows3-1}. After trimming, a box is either empty,
settled by \eqref{calc:rows3-1} or the dual bound, or divided along
one of $L,z,t,w,q$. The other quotients use the same traversal with
the first four split coordinates. Both children are retained,
including the common endpoint. A group of at most eight boxes at
three may share trial parameters. Each inequality is reconstructed
and each dual sum evaluated on its own box. Thus the results in
Table~\ref{tab:cover} give strict separation on the remaining
closed interval for every admissible rank.

\section{A cubic estimate for the second quotient}\label{sec:cubic}
We prove Lemma~\ref{lem:cubic} by varying the thresholds of \eqref{eq:threshold}.
We use the threshold family of Appendix~\ref{sec:score3},
now allowing the tilt to depend on the label. We need a cubic spectral estimate on the full interval $[-1,2]$.
The reason is the identity in Section~\ref{sec:ordered} that
expresses $\tr H^3$ as a sum of signed products on triples.
On an absent label we will take a tangent at the prescribed
predictor.

Let $q=q_i$, $u_i=w_i/\sqrt{q_i}$, $\rho_{ij}=\langle u_i,u_j\rangle$, and set
\[
\fitdisplay{
M_B=\sum_i(\xi_i-q_i)u_i,\quad s_i=\langle u_i,M_B\rangle,\quad
 E=\sum_{i\in B}u_i u_i^\top-I,\quad H=(\rho_{ij})_{i,j\in B}-I .
}
\]
Write $h_i=h(q_i)$ and $t_i=0.026h_i$ as in
Section~\ref{sec:predict}.

\subsection{Normal estimates}

Use the notation $k_t,a_t,A_t^*,B_t^*,b_t^*$ of Section~\ref{sub:score3-2}. For $0<t\le
0.026$ and $1/1.76\le v\le 1/0.62$ we use
\[
\fittag{L.1}{
\begin{gathered}
1.15<b_t^*<1.24,\quad k_t''\ge-2.3,\qquad
3t(A_t^*(1)+b_t^*-1)\ge-3.21t^2,\\
(A_t^*)'(1)\ge0.45,\quad (A_t^*)''(v)\ge 0.60,\qquad
 -1.59\le (B_t^*)'(v)\le-0.93.
\end{gathered}
}\label{calc:cubic-1}
\]
The integer calculation uses the same normal grid, allows $t\le0.030$ in the enclosures
of the integrals and uses $754/1024\le\sqrt v\le1302/1024$. On both sides of the origin
use $D\le(e^{tD}-1)/t\le D+0.52tD^2$ for $D=b_t^*-x^2$ since $e^{0.030(1.24)}<1.04$. The
tail estimates for the integrals in that proof are unchanged. The common curvature estimate in
Section~\ref{sub:score3-2} gives $k_t''\ge-1222/625>-2.3$ on the
whole enlarged tilt range. For the penalty
use $3(0.52)(2+0.24^2)<3.21$.

\subsection{Translation in the two signs of the score}

Set $\gamma=0.53$, $\tau=0.38$, $\Sigma=(I+\tau E)^{-1}$, $\delta=u_i^\top(\Sigma-I)u_i$,
$\xi=\xi_i$, $s=s_i$, $t=t_i$ and $D=1/q-1$. For a selected label let $\beta$ be its
spectral probability measure for $H$. For every label let $\alpha$ be its spectral
measure for $E$. Both matrices have spectrum in $[-1,2]$, and at a selected label $\int
x\,d\beta=0$, $d\alpha=(1+x)d\beta$, $\delta=-\tau(1-\tau)\int x^2/(1+\tau x)\,d\beta$.
At all labels $|\delta|\le 0.613$ and $\mathbb E\delta=\tau^2\mathbb E\int x^2/(1+\tau
x)\,d\alpha$.

Use the independent tilted thresholds and the Gaussian with mean $-\gamma M_B$ and
covariance $\Sigma$ as in Section~\ref{sub:score3-3}. That proof of the variational
inequality permits each label's own fixed distribution. Its normal bounds on $f,\mu,v_0$
apply with the same constants since our variance interval is contained in the former
one. Keep
\[
\fitdisplay{
F(x)=1.5\bigg[\frac{0.4043\tau x^2+\tau x}{1+\tau x}-\log(1+\tau x)\bigg]
}
\]
as a trace, without redistribution to the absent slots. The linear translation and mean
cost supply $3(0.903\gamma-\gamma^2/2)\sum q_i s_i^2$. Reserve $0.14$ times this sum of
squares without its coefficient, using $\sum q_i s_i^2=\|M_B\|^2=\sum \xi_i s_i-\sum q_i
s_i$ and $\mathbb E s_i=0$. The remaining coefficient is $K=0.87442$. In units divided by
$q$, the tilt supplies, after expectation, at least
\[
\fittag{L.2}{
-3.21t^2+3t\left[-\frac{\xi}{q}\delta
 +0.45\tau^2\int\frac{x^2}{1+\tau x}\,d\alpha
 +0.30\delta^2-\gamma b'\delta s-\gamma^2(1.15+\xi/q)s^2\right]
}\label{calc:cubic-2}
\]
where $-1.59\le b'\le-0.93$ by \eqref{calc:cubic-1}. The term in
$d\alpha$ in \eqref{calc:cubic-2} is retained on both selected and
absent labels. The selected labels contribute to the trace bound
below. For absent labels the integral controls the shift of the predictor.

On a selected slot set
\[
\fitdisplay{
B=K-3\gamma^2[(2.15+D)t+0.405D/2],\qquad C=1.5\gamma(0.108D+1.59t).
}
\]
For $s\ge0$ the score left after the terms kept for the spectrum is at least
$B s^2-2C|\delta|s-3(0.00875D-0.30t)\delta^2$
by Section~\ref{sub:score3-4}. For $s<0$ the mixed term is favorable and may be
discarded, with $0.405$ replaced by one in $B$. This smaller $B$ is still positive.
Indeed $(1+1.15q)t\le1.575(0.676)(q-1/3)\le1.5(q-1/3)$ and $K>3\gamma^2$. In both signs
the amount to subtract in the spectrum before dividing by $q$ is at most $0.036\delta^2$.
To check this, $q[3(0.00875D-0.30t)+C^2/B]$ is bounded above by
\[
\fitdisplay{
0.02625(1-q)-0.30t+
 \frac{[0.795(0.108(1-q)+1.59t/2)]^2}
 {0.87442q-0.8427[1.575t+0.2025(1-q)]}.
}
\]
The denominator is positive and the expression is convex on the trapezoid $0\le
t\le0.026$, $1/3+t/0.676\le q\le0.5$. At the four vertices the values are below $0.036$ by
rational substitution.

\subsection{The scalar spectral bound}

The trace of $F(E)$ is the sum of the $\beta$ integrals of $F$. We verify
\[
\fittag{L.3}{
F(x)\ \ge\ 0.122151 x^2-0.03269938 x^3+0.009\,\frac{x^4}{1+0.38x},
 \qquad -1\le x\le2.
}\label{calc:cubic-3}
\]
Put $y=0.38x$. The equality
\[
\fitdisplay{
\frac{(1+y)\log(1+y)-y}{y^2}
 =\int_0^1\frac{1-j}{1+jy}\,dj
}
\]
uses the continuous value at zero. Expand through first order in $y$ with exact
remainder. In $(1+y)F(x)/x^2$ this leaves the coefficient of $x^2$ equal to
$-1.5(0.38)^4\int_0^1 j^2(1-j)/(1+jy)\,dj$. The integral is at most $\sum_{n=0}^2
0.38^n/((n+3)(n+4))+0.38^3/(0.62\cdot6\cdot7)$, by the geometric series at $y=-0.38$. Thus
after bringing the cubic in \eqref{calc:cubic-3} to the left the coefficient is above
$0.009$.

The two retained linear terms in $t$ on selection, before dividing by $q$, add inside the integral
\[
\fitdisplay{
3t\tau x^2\frac{1-\tau+0.45q\tau(1+x)}{1+\tau x}.
}
\]
Expanding the fraction exactly to first order gives the remaining parts of $c_i,-d_i$
and the coefficient $3t\tau^3(1-\tau)(1-0.45q)\ge0.078t$ of $x^4/(1+\tau x)$. By the
convex chord on $[-1,2]$ and the zero mean, $\int 1/(1+\tau
x)\,d\beta\le(2/0.62+1/1.76)/3<1.27$.
In the formula for $\delta$ in \eqref{calc:score3-4}, apply the
Cauchy--Schwarz inequality in $L^2(\beta)$ to
$x^2/\sqrt{1+\tau x}$ and $1/\sqrt{1+\tau x}$. This gives
\[
\fitdisplay{
\delta^2\le1.27\tau^2(1-\tau)^2\int\frac{x^4}{1+\tau x}\,d\beta .
}
\]
Pair the first function instead with $\sqrt{1+\tau x}$, of
squared norm $\int(1+\tau x)\,d\beta=1$. The same inequality
bounds the last integral below by $(\int x^2\,d\beta)^2$.
Since $0.009-0.036(1.27)(0.38)^2(0.62)^2>0.00625$, we obtain
the three selected terms in \eqref{eq:cubic}, also at $t=0$.

\subsection{The predictor on an absent label}

It remains to bound the score and the unused integral in
\eqref{calc:cubic-2} for $\xi=0$. In units divided by $q$ we need
the lower bound
\[
\fittag{L.4}{
2z_i(s_i+0.02128 h_i(S_i-1))
 -\left[\frac{1-h_i}{0.50}+\frac{h_i}{0.97}\right]z_i^2,
}\label{calc:cubic-4}
\]
where $S_i=u_i^\top(E+I)u_i$. Write $z=z_i$. It suffices that
$z\le0.31$, with no lower bound. The choice may depend on the
whole basis and geometry.

Set aside the integral for now. As in Section~\ref{sub:score3-4},
the residual score dominates
\[
 (K-3.45\gamma^2t)s^2-2b\delta s+3(0.00484+0.30t)\delta^2,\quad
 1.5\gamma(0.092-1.59t)\le b\le1.5\gamma(0.108-0.93t).
\]
For $s\le1$ the integrated curvature estimate of that section
raises the lower bound on the first diagonal entry to
\[
\fitdisplay{
K-3.45\gamma^2 t+1.5\gamma^2(0.38)-0.5\gamma^3(0.31).
}
\]
At $t=0$ the quadratic dominates $0.50s^2$. At $t=0.026$ it dominates
$0.97(s-0.056\delta)^2$ by the two by two determinant test, at both endpoints
$1.5\gamma(0.092-1.59t),1.5\gamma(0.108-0.93t)$ for the mixed coefficient $b$. These
endpoints are affine in $t$ and the worst choice for either sign of $\delta s$ is an
endpoint. Taking the tangent of each square at slope $2z$ and combining with weights
$1-h_i,h_i$ therefore gives
\[
\fitdisplay{
2z(s-0.056h_i\delta)-[(1-h_i)/0.50+h_i/0.97]z^2 .
}
\]
For $s>1$ this last expression is at most $0.62(1+0.056\cdot 0.613)s^2$, since $s-0.056
h_i\delta>0$ and $z\le0.31$. Already the unaugmented quadratic gives at least
$(K-3.45\gamma^2(0.026)-3\gamma(0.108)(0.613))s^2$, which is larger. Now
$\delta=-\tau(S_i-1)+\tau^2\int x^2/(1+\tau x)\,d\alpha$.
Substitute this identity in the term $-2z(0.056)h_i\delta$.
Since $2(0.31)(0.056)<3(0.45)(0.026)$ and $t=0.026h_i$, the contribution
of the integral in \eqref{calc:cubic-2} covers the entire possible
loss. The resulting shift is $0.056\tau h_i=0.02128h_i$ and
$(1-h_i)/0.50+h_i/0.97=2-(94/97)h_i$. This proves
\eqref{calc:cubic-4} and hence Lemma~\ref{lem:cubic}.

\section{Conditional costs after changing labels}\label{sec:conditional}
We use $a=2$ and \eqref{calc:geometry-G1} of \hyperref[sec:geometry]{the geometric
reduction} at an attaining pair across counts. Write $b=3/2$ and
\[
\fitdisplay{
f(d)=b^{\lfloor d\rfloor-1}\left(1+\frac{d-\lfloor d\rfloor}{2}\right),
 \qquad I(h)=\max_{0\le d\le2}\{h\log d-\log f(d)\}.
}
\]
Use $0\log0=0$. Write $D(x,y)=x\log(x/y)-x+y$ and $K(x,y)=D(x,y)+D(1-x,1-y)$ with the
extended-real conventions for zero denominators.

The same change of labels gives two kinds of information.
It has a cost at each marginal, measured by $I$, and also
changes the law of the remaining labels. We keep both terms.
In particular we can test the change at label $j$ after acting
on the pair $\{i,h\}$ in Section~\ref{sec:change}.
\subsection{Conditional divergence lemma}

\begin{lem}[Conditional divergence]\label{lem:conddiv}
Let $\pi\ll p$ be any probability law on the bases and $h_j=\mathbb E_\pi \xi_j$. Fix a
set $H$ of labels and real $v_j$, $j\in H$. Put
\[
\fitdisplay{
L=\exp\Big(\sum_{j\in H} v_j\xi_j\Big),\qquad
 Z=\mathbb E_\nu L,\qquad
 d\widehat\nu=(L/Z)\,d\nu,\qquad
 m_j=\mathbb E_{\widehat\nu}\xi_j .
}
\]
The same data satisfy all three inequalities
\[
\fitdisplay{
\sum_j I(h_j)+\mathbb E_\pi\log L-\log Z+
 \sum_{j\notin H} F(h_j,m_j)
 \ \le\ 2D_{\rm KL}(\pi\Vert p),
}
\]
where $F(x,y)$ can be any one of
\[
\fitdisplay{
D(x,y),\qquad \mathbf1_{\{x\ge y\}}K(x,y),\qquad
 \mathbf1_{\{x\le y\}}K(x,y).
}
\]
One chooses the same alternative throughout the sum. At a position where a multiplicity
has already been prescribed we may retain its defining expression in place of the
supremum. The copy cost $I$ is retained even at a slot whose one-sided term vanishes.
The assertion permits an infinite tilt whenever its limit has $Z>0$ and contains the
support of $\pi$, after multiplying $L$ by a normalizing constant in taking the limit.

\end{lem}
\begin{proof}
By \eqref{calc:interpolation-1}, real multiplicities $d_j\ge0$
have cost $\prod_j f(d_j)$. Use strictly positive multiplicities first. With scales
$e^{v_j/2}/\sqrt{d_j}$ on $H$ and $e^{w_j/2}/\sqrt{d_j}$ elsewhere,
the square on the left is $(\mathbb E_p e^{f/2})^2$, where
\[
        f=\sum_j\xi_j\log d_j+\log L+\sum_{j\notin H}w_j\xi_j .
\]
The change of measure in Section~\ref{sec:rowsummary} gives
$2\log\mathbb E_p e^{f/2}\ge\mathbb E_\pi f-2D_{\rm KL}(\pi\Vert p)$.
On the right of \eqref{calc:interpolation-1}, absorb $L$ into
$\widehat\nu$ and retain its normalizing factor $Z$. This yields
\[
\fitdisplay{
\begin{aligned}\sum_j(h_j\log d_j-\log f(d_j))&+\mathbb E_\pi\log L-\log Z\\ &
 +\sum_{j\notin H} w_j h_j-\log\mathbb E_{\widehat\nu}
                   \exp\Big(\sum_{j\notin H}w_j\xi_j\Big)
 \le 2D_{\rm KL}(\pi\Vert p).\end{aligned}
}
\]
The first sum optimizes coordinatewise, allowing zero by a limit. For finite $v$ the
tilted law is the squared-minor law of the frame obtained by multiplying the columns in
$H$ by $e^{v_j/2}$ and whitening. Write $\widehat Q$ for its orthogonal projector and
$U=[N]\setminus H$. Apply the Cauchy--Binet formula to this
whitened frame with weights one on $H$ and $e^{w_j}$ on $U$.
As in Proposition~\ref{prop:common}, moving the rectangular
factor across the determinant expresses the final logarithm as
\[
\fitdisplay{
\log\det(I+\widehat Q_{UU}\operatorname{diag}(e^{w_j}-1)).
}
\]
\stage{An unrestricted test}
Write $A=\widehat Q_{UU}$ and $D_w=\diag(e^{w_j}-1)$.
Since $0\preceq A\preceq I$ and $D_w\succ-I$, the matrix
$I+A^{1/2}D_w A^{1/2}$ is positive definite. Thus
\[
   \log\det(I+AD_w)
      =\log\det(I+A^{1/2}D_w A^{1/2})
      \le\tr(AD_w)=\sum_{j\in U}m_j(e^{w_j}-1).
\]
Optimizing each $w_j$ separately gives $D(h_j,m_j)$.

\stage{The two one-sided tests}
Take all $w_j$ of the same weak sign. With $B=|D_w|^{1/2}$,
the matrix $I\pm BAB$ has diagonal $1-m_j+m_j e^{w_j}$.
Hadamard's determinant inequality gives
\[
 \log\det(I+AD_w)=\log\det(I\pm BAB)
         \le\sum_{j\in U}\log(1-m_j+m_j e^{w_j}).
\]
Both matrices on the right of the equality are positive definite
for the corresponding signs. For instance in the negative case
$BAB\preceq B^2\prec I$. The unrestricted Bernoulli optimum
is attained in the direction of $h_j-m_j$, with a limit at the
endpoints. On the other half-line the optimum is at zero. This
gives the two stated alternatives. If $m_j$ is zero or one,
absolute continuity forces $h_j=m_j$.

For the limiting tilt one can first hold all $w_j$ finite, pass to the limit in the
determinant bounds on the finite probability space, and then optimize. The head term is
invariant under adding a constant to $\log L$.
\end{proof}

\section{Pair restrictions and coefficients}\label{sec:angular}
\subsection{The domain of the comparison}
We give the restrictions used in Lemma~\ref{lem:angles}.
Use the local notation of Section~\ref{sec:ordered} for each
orientation, and write $b_0=Q_{ih}=\sqrt{qt}\,x$. The $3$ by $3$
principal matrix of $Q$ is positive semidefinite and bounded by
the identity. Under $p$ the eight probabilities of the membership
patterns on these labels must all be nonnegative. They are determined
by the three marginals, the three pair probabilities and $T$. In
particular the probability of avoiding all three is
$1-q-t-a_0+p_{ih}+p_{ij}+p_{hj}-T$.

For each pair put $\delta=|q-t|/2$ and
$U=(q+t)/2-b_0$, $C=(q+t)/2+b_0$.
Sections~\ref{sec:geometry} and~\ref{sec:auxiliary} give
\begin{equation}\label{eq:piwindow}
 \begin{gathered}
  1/3\le q,t\le1/2,\quad x\ge-11/16,\quad
  \delta\le U\le9/16,\quad 0\le C\le1-U,\\
  \delta-\nu/2\le p-\nu\le
  \min\{2U-\delta-3\nu/2,(5/4-q-t-\nu)/2,(q+t-5/9-\nu)/2\}.
 \end{gathered}
\end{equation}
Indeed $2U\le9/8$ implies the indicated lower bound on a negative
correlation. Nonnegativity of the leading coefficient of \eqref{calc:geometry-G8a}
in both orientations gives the additional restrictions
\begin{equation}\label{eq:jointscale}
               q(1+x^2)\le2t,\qquad t(1+x^2)\le2q .
\end{equation}
There are also the bounds in both orientations
\begin{equation}\label{eq:ends2}
 \begin{aligned}
 |p-\nu|^2 &\le
       (1/2-q)(t+\nu)(1+q-t-\nu)/(1+q),\\
 |p-\nu|^2 &\le
       (q-1/3)(t-\nu)(1-q-t+\nu)/(1-q).
 \end{aligned}
\end{equation}
To see this, double or delete $i$ and vary the scale of $h$ in \eqref{calc:geometry-G1}.
With $Z=1\pm q$, $L=t\pm p$ and $W=t\pm\nu$, maximizing over
the scale gives
\[
              L^2/W+(Z-L)^2/(Z-W)\le(3/2)^{\pm1}.
\]
This follows by choosing the ratio of the two least-squares
coefficients $L/W$ and $(Z-L)/(Z-W)$, allowing endpoint limits.
An event of zero weight for the squared-minor law has zero weight
for the positive law. Subtracting $Z$ proves \eqref{eq:ends2}.

\subsection{The midpoint section of a lift}\label{sec:midpoint}
At the second quotient we have the additional restriction
\begin{equation}\label{eq:midpoint}
             \gamma^2\le\tfrac34(\gamma+2\nu),
           \qquad \gamma=\|w_i-w_h\|^2=2U .
\end{equation}
We compute the volume of a lift in two ways. Its upper and
lower facets see the squared distance $\gamma$. Its central
section is a projection problem with one fewer label.

\stage{The central section}
Give the primal vertices $x_i,x_h$ heights $1,-1$
and all others height zero. Here $x_i,x_h$ denote columns of $X$.
The two triangulations in Section~\ref{sub:geometry-4} give the lower bound
$V\gamma$ on the lifted factorial-normalized volume, since
$(e_i-e_h)^\top Q(e_i-e_h)=\gamma$.
The section at height zero is exactly the hull $K$ obtained by
replacing these two vertices by their midpoint. Indeed their
coefficients in any convex representation at height zero must
be equal. Each half of the hull is the pyramid over $K$ from
the vertex of the corresponding sign, as is seen by first
removing the excess of the larger coefficient. Hence the lifted
factorial-normalized volume is $2k!\vol_k K$.

\stage{The change of count}
Let $Z$ denote the two-column matrix $[x_i,x_h]$ and
$f=(1,1)^\top$. The scatter of the list defining $K$ has determinant
\[
 \begin{aligned}
 \det(I-ZZ^\top+Zff^\top Z^\top/4)
 &=\det(Q_2+(I-Q_2)ff^\top/4)\\
 &=\nu+(\gamma-2\nu)/4=(\gamma+2\nu)/4,
 \end{aligned}
\]
where $Q_2=I-Z^\top Z$ is the two-label principal matrix.
The second equality uses $f^\top\operatorname{adj}(Q_2)f=\gamma$.
For $\gamma>0$ whiten this list and adjoin zero. Taking the free
sum with the two-vertex balanced block restores complementary
rank $r$ at count $N+1$ and multiplies squared normalized volume
by two. By the defining maximum over counts,
\[
 \frac{2(V\gamma/2)^2}{(\gamma+2\nu)/4}
             \le U_{N+1,k+1}^2\le(3/2)V^2.
\]
This gives \eqref{eq:midpoint}. At $\gamma=0$ it is immediate.
The proof uses no optimality assumption on the midpoint list.

\subsection{A lower bound from the third coordinate}
The following argument keeps the projection constraint $Q\theta=0$
in \eqref{calc:geometry-G8}. Write
\[
 y=\sqrt{(1-U)(1-C)},\qquad H=U/(1+y),\qquad
 L=\sqrt{(1-C)/(1-U)},\qquad \kappa=U/L+\delta H.
\]
Excluding the isolated pair $\ell_{ih}=0$ of Section~\ref{sec:predict},
we have $C<1$ and
$R=I-Q_{\{i,h\},\{i,h\}}$ has determinant
$1-q-t+\nu=y^2-\delta^2>0$. Also $2H\le1$.
For $U>1/2$ the last assertion follows from
$y\ge\sqrt{U(1-U)}$ and $U\le9/16$.

Order the pair so that $q\ge t$. The shortest vector in $\ker Q$
with entries $p-\nu$ at $i,h$ is
\[
 h^*=(p-\nu)P_{:,\{i,h\}}R^{-1}\mathbf1,\qquad
 \|h^*\|^2=(p-\nu)^2\frac{2(1-U)}{y^2-\delta^2}
                   \ge\frac{2(p-\nu)^2}{1-C}.
\]
It has the prescribed entries and is orthogonal to all possible
differences. Use \eqref{calc:geometry-G8a} at $-2H$ and subtract this last lower bound.
For $d=\theta-h^*$ this gives
\[
 \begin{aligned}
  \|d\|^2\le M(p)={}&
     2U(2p-\nu-2\delta)-4H(U-\delta)(p-2\delta)\\
   &+4H^2(\nu/2-2t\delta)-2(p-\nu)^2/(1-C).
 \end{aligned}
\]
At $p_*=CH-\delta^2$ the concave polynomial has derivative
$4\kappa$ and value
\[
 -4U\delta(1-H)^2-2\delta^2[U(1-2H)+H(4-3H)]-4H\delta^3 .
\]
Consequently $\|d\|^2\le4\kappa(p-p_0)$, where
\begin{equation}\label{eq:basepair}
 p_0=CH-\delta^2+
 \frac{\delta L}{1+\delta L/(1+y)}
 \left[(1-H)^2+\frac{\delta}{2}
      \left(1-2H+\frac{4-3H}{1+y}\right)+\frac{\delta^2}{1+y}\right].
\end{equation}
In particular $p\ge p_0$, also when $U=0$, for then $p=p_0=0$.

The projection onto the subspace of $\ker Q$ with zeros at $i,h$
has diagonal entry at $j$ equal to
\[
  R_3=\frac{\det(I-Q_{\{i,h,j\},\{i,h,j\}})}{\det R}
\]
by the Schur complement. Indeed setting entries $i,h$ to zero
in $\ker Q$ means projecting off the span of $Pe_i,Pe_h$,
whose Gram matrix is $R$. The squared residual length of $Pe_j$
is the ratio of the two Gram determinants above. Write
\[
 \begin{aligned}
 G_*&=\frac{(1-t+b_0)Q_{ij}+(1-q+b_0)Q_{hj}}{\det R},\\
 Y(p)&=(t-b_0)Q_{ij}+(q-b_0)Q_{hj}-\nu-(1+G_*)(p-\nu).
 \end{aligned}
\]
Since $h^*_j=-(p-\nu)G_*$, \eqref{calc:geometry-G8} gives $-d_j\ge Y(p)$.
Write $P_0$ for the projection just described. Since $P_0d=d$,
the Cauchy--Schwarz inequality gives
\[
 Y(p)_+^2\le |d_j|^2=|\langle P_0e_j,d\rangle|^2
       \le R_3\|d\|^2\le4\kappa R_3(p-p_0).
\]
With $S=Y(p_0)_+$ and $K=(1+G_*)_+$ we conclude that
\begin{equation}\label{eq:third}
 p\ \ge\ p_0+
 \frac{S^2}{(\sqrt{\kappa R_3}+\sqrt{\kappa R_3+KS})^2}.
\end{equation}
Indeed $S\le K(p-p_0)+2\sqrt{\kappa R_3(p-p_0)}$.
When the denominator vanishes this forces $S=0$ and we use
just $p\ge p_0$. The correction can also be omitted whenever
the denominator has no strictly positive lower bound on a box. None of the tests require that
these necessary conditions characterize the realizable triples.

\subsection{The coefficients}\label{sec:coefficients}
The $232$ entries of \texttt{triples/coefficients.txt} are
hexadecimal representations of dyadic rationals. The first two
are $\omega$ and the cutoff $x_*$, the nearest binary64 numbers
to $0.82$ and $-0.4$ respectively. The next eight rows, two for
each $b_i$, contain twelve balance coefficients each. Eighteen
rows of seven coefficients give the entropy weights, ordered by
operation, event and level. The last row gives $P_0,\ldots,P_7$
in the predictor below. The coefficient $0.14$ in \eqref{eq:cubic}
is the rational number as printed.

Put $s=(20\max(x,x_*)-9)/11$, $L=s^2-1$ and
$J=2(m-t/(1-q))$. Then
\[
 f(q,t,x,m)=P_0h(q)+P_1(s-1)+L(P_2+P_3s)
               +J[P_4+P_5s+P_6(s^2-0.4)+P_7Ls] .
\]
Since $P_0<0$ and $-2\le J\le1$, an upper bound follows by dropping
the first term and using both endpoints of $J$. On the interval
for $s$ divided into eight equal parts the cubic Bernstein coefficients
are all less than $0.157$, by rational arithmetic.
Indeed at the left endpoint of each part translate and rescale to
$[0,1]$. For monomial coefficients $c_j$ the Bernstein coefficients
are $\sum_{j=0}^k c_j\binom{k}{j}/\binom{3}{j}$, $0\le k\le3$.
This proves the required predictor bound, including the truncation.

\stage{Piecewise polynomial weights}
We interpolate the two arrays as follows. For a row of
$n$ coefficients indexed from $0$, put
\[
 X=\frac{(10x+7)(n-2)}{17},\qquad
 k=\min(\lfloor X\rfloor,n-3),\qquad u=X-k.
\]
The weights on entries $k,k+1,k+2$ are
$(1-u)^2/2,\ 1/2+u(1-u),\ u^2/2$. Combine successive rows by
the Bernstein weights of degree one or two at $3(q+t)-2$.
Both interpolations are convex combinations. For the balances take
four consecutive arrays of two rows of length $12$, giving
preliminary coefficients $\widetilde b_0,\ldots,\widetilde b_3$.
Use $b_j=\widetilde b_j$ in \eqref{eq:add} except for
\[
 b_1=\widetilde b_1-\tfrac1{32}(-x)_+
                    [72(q-t)^2-1]_+^2 .
\]
This correction changes the allocation for a negative correlation
between two labels with well separated leverages. It is symmetric in
the two labels and independent of the outside index, so its total
contribution vanishes by \eqref{eq:balance}. It is zero in the
neighborhood of three equal columns used below. The coefficient
$b_0$ here is separate from the entry $Q_{ih}$ above.
For the entropy terms take six arrays of three rows of length $7$,
in order $D,K_+,K_-$ for deletion, followed by the same order
for duplication. Multiply the first three interpolated values by
\[
             \min\{1,(1-q-t+(1-x)/2)/0.145\}
\]
to obtain $\alpha_F$, and the last three by $1/2$ to obtain $\beta_F$.
The underlying entropy array has nonnegative entries.

\stage{A pair close to isolation}
For $0<\ell\le1/64$ we use the special coefficients
\[
 \begin{gathered}
 b_0=0.02,\qquad b_1=b_2=b_3=0,\\
 (\alpha_D,\alpha_{K_+},\alpha_{K_-})=(0,0.56\ell,0.56\ell),\qquad
 (\beta_D,\beta_{K_+},\beta_{K_-})=(0.08,0,0).
 \end{gathered}
\]
This choice depends only on the changed pair. In particular the
balance cancellation and the entropy comparisons hold even when
some pairs in a triple use the exception and others do not.
\section{The limit of three equal columns}\label{sec:corner}
\subsection{Three nearly identical columns}
Use the notation of Section~\ref{sec:triad}. In this appendix
$r_j$ denotes the correlation opposite $j$ in a triple of labels
$0,1,2$. Similarly $p_j,\nu_j$ denote the probabilities for that
pair. Put
\[
 D=\sum_j(1-r_j),\quad Y=\sum_i(6q_i-2),\quad
 B=\sum_j p_j,\qquad T=p_{012}.
\]
We first prove Lemma~\ref{lem:angles} on $D\le1/8192$. This
neighborhood contains a zero of the comparison, so a uniform
positive constant would be impossible here.

Write $S=\sum_iq_i=1+Y/6$. Test $Q\preceq I$ on the vector
with entries $\sqrt{q_i}$ on the triple and zero outside. This gives
\begin{equation}\label{eq:qnear}
              S(S-1)\le2\sum_j q_iq_h(1-r_j),
\end{equation}
where $i,h$ are opposite $j$. First using $q_i\le1/2$ gives
$Y\le3D$ and hence $q_i\le 0.334$. Using this again gives
$Y\le1.35D$. Avoidance of the triple has nonnegative probability,
so $T\le B-Y/6$.

For any of the three pairs put $d=1-r_j$,
$\nu=q_iq_h(1-r_j^2)$ and $\gamma=q_i+q_h-2Q_{ih}$.

\stage{A lower bound for the incidence}
We claim $p_j\ge 0.22d$. This holds if $p_j\ge\nu$, since
$\nu\ge(2-D)d/9$. Otherwise $\nu\le\sqrt{q_iq_h}\gamma
\le0.334\gamma$, and \eqref{calc:geometry-G8} gives $\|\theta\|^2\le0.334\gamma^2$.
The two nonnegative coefficients in the bound for $\theta_j$
sum to $\gamma$ and $Q_{ij},Q_{hj}\ge(1-D)/3$.
Let $f$ be the indicator vector of the triple. Then
\[
       C=f^\top P f=3-S-2\sum_{i<h}Q_{ih}\le 2D/3
\]
by the lower bounds $Q_{ih}\ge r_j/3$. Since $P\theta=\theta$,
\[
 -\sqrt{0.334\cdot2D/3}\,\gamma
 \le\theta_i+\theta_h+\theta_j
 \le3p_j-2\nu-\tfrac{1-D}{3}\gamma.
\]
The square root is at most $0.0053$. Using $\gamma\ge2d/3$
proves the claim. In particular $B\ge0.22D$.

\subsection{An affine lower estimate}
Omit the nonnegative terms $F$ in \eqref{eq:fee}. For deletion
use $M_j^*\log2-Z\log(3/2)$ as a lower bound on $ZI$ and for
duplication use zero. Put $V'=(3/2)^{d-2}V_*$, with $d$ again
denoting the number of copies. Bound $Z\log(Z^2/V')$ from below
by its tangent plane at $(Z,V')=(1/3,4/27)$ for deletion and at
$(1,1)$ for duplication. The Hessian has diagonal
$2/Z,Z/(V')^2$ and off-diagonal $-1/V'$, hence is positive definite.
In terms of $V_*$ the respective planes are
\[
  (2+\log(3/4))Z-1/3-V_*,\qquad 2Z-1-V_*.
\]
Denote the resulting lower estimate by $L$. It is affine in
$p_0,p_1,p_2,T$ with coefficients depending on the geometry.
At $D=Y=B=T=0$ it vanishes. Indeed only patterns selecting one
label occur. The predictor on an absent row vanishes by cancellation
between the two neighbors, and the signed score, spectral terms
and tilt vanish. For deletion $M_j^*=Z=1/3$ and $z=1$, giving
exact cancellation. The other entropy terms vanish as well.

On the rectangle $0\le1-r_i\le1/8192$,
$0\le6q_i-2\le1.35/8192$ the tilt is in its first linear piece,
both angular splines are in their last piece, the truncation in
$f$ is inactive and the taper is one. The following derivative
bounds hold on the rectangle, with the geometric derivatives
evaluated at all incidences zero,
\[
 L_{1-r_i}\ge-0.085,\qquad L_{6q_i-2}\ge-0.073,\qquad
 L_{p_i}\ge0.85,\qquad L_T\ge-0.405.
\]
The program \texttt{coincidence.py} evaluates \eqref{eq:ordered}
and \eqref{eq:add} with the planes just given, differentiating
by the product and inverse rules. By symmetry it suffices to
distinguish one slot. Each operation rounds both interval endpoints
out to multiples of $2^{-88}$. For the logarithm of an endpoint
$x$ put $u=(x-1)/(x+1)$ and use twice the odd series through degree
$59$ with absolute error at most $2|u|^{61}/[61(1-u^2)]$.
The logarithmic derivative uses the reciprocal interval.
The check is over one closed rectangle.

Integrating along a segment at zero incidences, then using affinity,
gives
\[
 \begin{aligned}
 L&\ge-0.085D-0.073Y+0.85 B-0.405T\\
  &\ge-0.085D-0.0055Y+0.445B\\
  &\ge(0.445\cdot0.22-0.085-0.0055\cdot1.35)D>0.0054D
                         \qquad(D>0).
 \end{aligned}
\]
This proves the assertion also at $D=0$ by the preceding zero
calculation.

\subsection{A further sufficient test}\label{sec:cone}
On larger boxes with all $r_j>0$, the code can use the same
planes together with the following estimate for any $m>0$.
Write $b_0=Q_{ih}$ and $C=f^\top P f$ as above. Then
\begin{equation}\label{eq:cone}
 \begin{aligned}
 (3+1/(2m))(p_j-\nu_j)\ \ge{}&
  (q_h-b_0)Q_{ij}+(q_i-b_0)Q_{hj}\\
  &-(1+1/(4m))\nu_j-m\gamma C .
 \end{aligned}
\end{equation}
Indeed \eqref{calc:geometry-G8} bounds $\theta^\top f$ from below by
$-\sqrt{\gamma C(2p_j-\nu_j)}$. Bound the square root from above
by $m\gamma C+(2p_j-\nu_j)/(4m)$ and use the three coordinate
bounds in \eqref{calc:geometry-G8}. When the coefficient of $T$ in $L$ is nonpositive,
substitute $T\le\sum p_j-Y/6$. When the resulting pair coefficients
are nonnegative, use \eqref{eq:cone}. One can subtract any
nonnegative multiple of $C$ from the resulting lower bound.
The function \texttt{cone} in \texttt{affine\_bound.hpp} applies this
test after the common positive normalization of the next appendix,
checking all coefficient signs on the box. If the upper bound
on $C$ is negative, the box has no admissible triple and is also
counted as a success of this test.
\section{Coordinates and entropy bounds on triples}\label{sec:coordinates}
\subsection{Six geometric coordinates}
We describe the computation proving Lemma~\ref{lem:angles}.
It eliminates four probability variables on each box of six
geometric variables. The inequalities used for the elimination
apply to every feasible choice of the four probabilities.
The coordinates below separate a common scale from the
relative sizes of the three correlations. A second choice
in Section~\ref{sec:chart} keeps the bounds finite close to
a pair of equal columns isolated from the third.

Number the slots $0,1,2$ and denote the correlation opposite $j$
by $r_j$. Permuting the three slots permits the order
$|r_0|\ge|r_1|\ge|r_2|$. Write
\[
  q_i=(2+y_i)/6,\qquad
  (r_0,r_1,r_2)=(\epsilon_0R,\epsilon_1RU,\epsilon_2RUF),
              \quad \epsilon_i\in\{-1,1\}.
\]
The ordinary coordinates $(y_0,y_1,y_2,R,U,F)$ belong to $[0,1]^6$.
For $\epsilon_0=-1$ reduce the upper endpoint of $R$ to $11/16$
by \eqref{eq:piwindow}. Use $p_j,\nu_j$ in this appendix for the
probabilities of including the pair opposite $j$, and
$\nu_*=\det Q_{\{0,1,2\},\{0,1,2\}}$. Set
\[
 k=(R,RU,RU),\qquad l=(RU,R,R),\qquad
 p_j=\nu_j+k_j X_j,\qquad
 T=\nu_*+\sum_{j=0}^2q_jk_jX_j+RU X_3 .
\]
For now $RU>0$. Divide the entire comparison by
$R^4 U^2=k_j^2l_j^2$. At the pair opposite $j$ put
$x=r_j$, $u=r_h$, $v=r_i$ as in \eqref{eq:ordered}, and use
$\hat u=u/l_j$, $\hat v=v/l_j$. Each is a signed product of
a subset of $U,F$. Thus $w/k_j^2$ and $z/l_j^2$ are regular
when a correlation goes to zero, provided $\ell$ stays positive.

We give some details of the formulas in \texttt{ordered\_sum.hpp} to
specify how the apparent negative powers are removed. Write
$\delta_j=p_j-\nu_j$, $\delta_*=RU X_3$. The cubic and predictor
cross terms use
\[
 \begin{aligned}
 T-a_0p_j={}&a_0qt(-u^2-v^2+2xuv)+q\delta_i+t\delta_h+\delta_*,\\
 \sum_m f_m(M_m-a_0D_m)={}&f_0(a_0qu^2-\delta_h)\\
 &+(f_1-f_0)\big[(1-q)\delta_i-t\delta_h-\delta_*\\
 &\hspace{57pt}{}+a_0t(qu^2-(1-q)v^2-2qxuv)\big].
 \end{aligned}
\]
In the first line $xuv/(R^4U^2)=\epsilon_0\epsilon_1\epsilon_2F/R$.
In the second and third lines all $\delta$ terms are divisible
by $l_j$ in the given parametrization. The part from $a_0 D_m$
is combined with the terms in $B_{ih}$. This gives an affine
function of $X=(X_0,\ldots,X_3)$ for \eqref{eq:ordered} and the
balances. The same parametrization gives affine functions for
the eight membership probabilities by inclusion--exclusion.

For \eqref{eq:fee} put $A=\beta-1$, $B=\beta^2/d-1$, with the
same convention at deletion. Then
\[
 \begin{aligned}
 Z&=1+A(q-p_j)-t,\qquad V_*=1+B(q-\nu_j)-t,\\
 M_j^*&=a_0+A p_h-p_i-A T,\qquad
 \mu_j=(a_0+B\nu_h-\nu_i-B\nu_*)/V_* .
 \end{aligned}
\]
With $l=l_j$, $\mu=\mu_j$ and $D_*=(M_j^*-\mu Z)/l$ the regular
form is
\begin{equation}\label{eq:regular}
\begin{aligned}
 \mu_2=\frac{\mu-a_0}{l^2}
 &=\frac{a_0}{V_*}
    [-Bq(1-t)\hat u^2+t(1+Bq)\hat v^2-2Bqt x\hat u\hat v],\\
 D_*&=\frac{l(B-A)a_0q}{V_*}[(1-t)\hat u+tx\hat v]^2\\
 &\quad+\frac{-(1+Aq)\delta_i+A(1-t)\delta_h-A\delta_*}{l}
                  +A l\mu_2\delta_j .
\end{aligned}
\end{equation}
These identities follow by inserting the three pair determinants
and $\nu_*=a_0qt(1-x^2-u^2-v^2+2xuv)$.
The division by $l$ in the last line uses only ratios $1,U$ before
the additional change below.

\subsection{Coordinates close to an isolated pair}\label{sec:chart}
Suppose for a pair that $\ell\le(11/32)^2<1/8$.
Then $q+t\ge1-\ell$ and $x^2\ge1-2\ell$, so $x>0$.
No other pair can have absolute correlation as large.
In fact at either shared label the two contributions from the pair,
including the diagonal, sum to at least
$q+tx^2\ge1-2\ell$. Another correlation of at least this magnitude
would add at least $(1-2\ell)/3$, exceeding one in total.
Thus this pair is opposite $0$. In particular the exception of
Section~\ref{sec:coefficients} can occur only there.

Use ordinary coordinates for $\ell_{12}\ge(11/32)^2$.
For $0<\ell_{12}\le(11/32)^2$ use the following change, writing
$\lambda=\ell_{12}$ and $\rho=\sqrt\lambda$.
\[
 \begin{aligned}
 H&=(1-q_1-q_2)/\lambda,&
 D&=(q_1-q_2)/\lambda,\\
 A_r&=2(1-H)/(1-\lambda H),&
 R&=\sqrt{1-\lambda A_r},\qquad B_r=A_r/(1+R),\\
 q_1&=[1-\lambda(H-D)]/2,&
 q_2&=[1-\lambda(H+D)]/2,\qquad RU=\rho v_* .
 \end{aligned}
\]
Here $0\le H\le1$, and \eqref{eq:jointscale} gives
\[
       |D|\le\min\{H,2(1-H)/(3+R^2)\}.
\]
At slot $2$, isotropy and $|r_1|=RU$ give
\[
 q_0(RU)^2\le 1-q_2-q_1R^2
      =2\lambda-(1-q_1-q_2R^2)\le2\lambda .
\]
The subtracted term is nonnegative by isotropy at slot $1$.
Thus $v_*\le\sqrt6$ since $q_0\ge1/3$.
Use coordinates $(y_0,H,Y,\rho,v_*,F)$ with $y_0,Y,F$ in $[0,1]$
and $v_*\in[0,5/2]$. For $0\le H\le1/3$ set $D=(2Y-1)H$.
For $1/3\le H\le1$ set $D=(2Y-1)2(1-H)/(3+R^2)$.
If the multiplier of $2Y-1$ vanishes, the bound
forces $D=0$ and we may take $Y=0$. Either
formula can enlarge the domain. Split $\rho$ at $1/8$. Assign the
shared endpoint to the lower interval, using the exceptional
coefficients there. The upper interval may also test the general
coefficients at the endpoint. Limits are taken through positive
$\rho,RU$. The vanishing cases were treated separately.

Replace only the first probability scale by $\lambda$,
so $\delta_0=\lambda X_0$ also in the formula for $T$.
Both $\nu_0$ and $\det R_{\rm pair}=1-q_1-q_2+\nu_0$
have a factor $\lambda$, with quotients $q_1q_2 A_r$ and
$H+q_1q_2 A_r$, respectively.
In \eqref{eq:regular} and the predictor formulas the new ratio
when $0$ is a member of the changed pair is $\lambda/R$.
For the pair $1,2$, set $s_i=(1-2q_i)/\lambda$ temporarily.
We have $0\le s_i\le1$, $q_i>7/16$ and
\[
 \begin{aligned}
 h(q_i)&=8\lambda s_i,\qquad 1-R=\lambda B_r,\\
 G(q_i)/\lambda&=\tfrac32 s_i[q_i\,\mathcal E(\lambda s_i)-\log(3/2)],
 &\mathcal E(x)&=-\log(1-x)/x .
 \end{aligned}
\]
Use $\mathcal E(0)=1$.
The bound $s_i\le1$ follows from $|D|\le 2(1-H)/(3+R^2)$.
Also $f_{ih}(1)$ has a factor $\lambda$ because $h(q_i)$,
$R-1$ and $1-q_h/(1-q_i)$ do. The factors cancel against
$\ell_{12}$ in $z$. In \eqref{eq:basepair} the half-distance
$U$ of Appendix~\ref{sec:angular} is evaluated as
$(\nu+\delta^2)/C$, so the bound on $X_0$ has no division by
a small difference. The determinant tests for $Q$ and $I-Q$
also cancel $\lambda$ before evaluation.

\subsection{Supporting inequalities for the entropy terms}\label{sec:support}
We describe the verified lower bounds. All supporting slopes can be
chosen separately on each box. Write $P_*=(3/2)^{d-2}V_*$,
$h_*=M_j^*/Z$ and $\bar z=z/l^2$.
After taking the factor $w_0/k_j^2$ and the appropriate coefficient
of \eqref{eq:add} outside, the expression to bound is
\begin{equation}\label{eq:normalized}
 \frac Z{l^2}[I(h_*)+F(h_*,\mu)]
          +\bar z Z\log(Z^2/P_*) .
\end{equation}
For $I$ one can use zero or any supporting term in its defining
supremum. For small $l$ a useful choice has $\log d'=al$.
For $a\le0$ put $(c,C)=(1/3,1/9)$, and for
$0\le al\le\log 2$ put $(c,C)=(1/2,1/8)$. Then
\begin{equation}\label{eq:flex}
 \frac Z{l^2}I(h_*)\ge
       aD_*+Z\left[a\left(l\mu_2+\frac{a_0-c}{l}\right)-Ca^2\right].
\end{equation}
Indeed $\log f(d')=\log(1-c+c e^{al})$ has derivative $c$ in $al$
at zero and second derivative at most $2C$ on the stated half-line.
The code bounds the signed quotient in this formula by its worst
endpoint on the box, using $a=0$ if a safe slope is unavailable.

For $m,y>0$ the function $D(\,\cdot\,,m)$ has second derivative
$1/x$ and vanishes to first order at $m$. The density $2(1-t)$
on $[0,1]$ has mean $1/3$. Applying Jensen's inequality to the
reciprocal in the integral remainder gives
\[
 D(y,m)=(y-m)^2\int_0^1\frac{1-t}{m+t(y-m)}\,dt
          \ge\frac{(y-m)^2}{2(m+(y-m)/3)}.
\]
Use continuity at $y=0$, and the conventions of
Appendix~\ref{sec:conditional} at $m=0$, with $0/0=0$ here.
Thus the normalized $D$ term is at least $D_*^2/(2d_0)$
where $d_0=\mu Z+lD_*/3$. The complementary term in $K$ uses
$d_1=Z-d_0$. Use the bound
\begin{equation}\label{eq:perspective}
 \frac{D_*^2}{2d_i}\ \ge\
        vD_*-\tfrac12 v^2d_i+
            \frac{(D_*-vd_i)^2}{2d_{i,\max}} .
\end{equation}
The first two terms are the tangent and the last is the exact
remainder with the denominator enlarged. Take
$d_{0,\max}=(2\mu_{\max}+1)Z_{\max}/3$ and
$d_{1,\max}=(3-2\mu_{\min})Z_{\max}/3$ by $0\le h_*\le1$.
Use both remainders on the part common to the two one-sided
weights, and the first on the weight of $D$. For an excess
one-sided weight use only the tangent with the matching sign
of $v$. The tangent is nonpositive on the opposite side.
If $d_i=0$, then $h_*=\mu=i$ since $d_0=Z(2\mu+h_*)/3$
and $d_1=Z-d_0$. In particular $D_*=0$. The corresponding
divergence is zero and the tangent and remainder on the right
of \eqref{eq:perspective} both vanish. Use zero on the left as well.

For any $s>0$ the same inequality for $D(Z,s\sqrt{P_*})$ gives
\begin{equation}\label{eq:price}
 \begin{aligned}
 Z\log(Z^2/P_*)\ \ge{}&
      (2\log s+2)Z-2s\sqrt{P_*}\\
 &+\frac{3(Z-s\sqrt{P_*})^2}{Z_{\max}+2s\sqrt{P_{*,\max}}}.
 \end{aligned}
\end{equation}
For ordinary deletion $Z_{\max}=0.667$ suffices by $Z\le1-t$.
For duplication $Z\le1+(1+\omega)q-t<1.607$.

\subsection{Entropy terms in the additional coordinates}
The following substitutions only concern the pair $1,2$.
For deletion let $Z=\lambda\widehat Z$,
$P_*=\lambda\widehat P$ and
$z_*=\lambda\bar z=q_0(1+F^2)/2$.
For the first term of \eqref{eq:normalized} take
$\widehat l=l/\lambda$ and $\widehat\mu_2=\lambda^2\mu_2$.
Indeed
\[
 \mu-a_0=l^2\mu_2=\widehat l^2\widehat\mu_2,\qquad
 D_*=\frac{\widehat Z(h_*-\mu)}{\widehat l},\qquad
 \alpha_F\frac Z{l^2}
       =\frac{\alpha_F}{\lambda}\frac{\widehat Z}{\widehat l^2}.
\]
In \texttt{ordered\_sum.hpp} the use of $V_*/\lambda$ in
\eqref{eq:regular} first gives $\lambda\mu_2$. The second factor
of $\lambda$ is applied when changing $l$ to $\widehat l$.
Divide the coefficient $\alpha_F$ by $\lambda$ and apply the
preceding formulas with hats. For the logarithmic term use
$z_*\lambda\widehat Z\log(\lambda\widehat Z^2/\widehat P)$
inside this modified coefficient. The bound
$\widehat Z\le2.20$ follows from $p\le2U$ of
\eqref{eq:piwindow} and
\[
 C>0.81,\qquad \nu/\lambda\le 0.57(1-H),\qquad
 \delta^2/\lambda\le 0.03,\qquad
 \widehat Z\le H+2(\nu+\delta^2)/(\lambda C).
\]
For $\lambda\le1/64$, the two equal weights $0.56\lambda$
allow a simpler expression. Drop $I$ for deletion and use
$K(h_*,\mu)\ge2(h_*-\mu)^2$, by adding the two rational
bounds above. The total deletion contribution inside $w_0/k_0^2$
is bounded below by
\[
 1.12\left[D_*^2/\widehat Z
   +z_*\lambda\widehat Z\log(\lambda\widehat Z^2/\widehat P)\right].
\]
Apply \eqref{eq:perspective} to the first term. For the second,
use \eqref{eq:price} without its last term, and the tangent
$\lambda\log\lambda\ge(1+\log\lambda_0)\lambda-\lambda_0$
for any $\lambda_0>0$.

For duplication, $Z=1+\lambda Z_1$, $P_*=1+\lambda P_1$,
where $Z_1$ is affine in $X_0$. This follows by substitution of
$1-R^2=\lambda A_r$ and $q_1-q_2=\lambda D$.
We have $Z\le1.39$ since $1-R^2\le2\lambda$ and $\omega<0.83$.
Use \eqref{eq:price} without its last term at
$s=1+\lambda\phi$, $|\phi|\le1$. The quotients are evaluated by
\[
 \frac{\log s}{\lambda}=\phi\mathcal E(-\lambda\phi),\qquad
 \frac{Z-s\sqrt{P_*}}{\lambda}
        =Z_1-\frac{P_1}{1+\sqrt{P_*}}-\phi\sqrt{P_*}.
\]
With these substitutions all supporting expressions are sums of
affine functions and positively weighted squares of affine functions
of the four probability variables. No limiting formula at a
singular matrix is used to deduce a bound in its interior.
\section{Verification of the triple comparison}\label{sec:arithmetic}
\subsection{The inequality on a box}
We now bound the normalized sum uniformly over the four
probability coordinates. Only the six geometric coordinates
will need to be subdivided.

Fix a geometric box, and let $X^*$ be any vector of four numbers.
Write $Y=X-X^*$. The function \texttt{charges} in \texttt{entropy\_supports.hpp}
uses Appendix~\ref{sec:coordinates}. The function \texttt{facets}
uses the pair bounds of Appendix~\ref{sec:angular} and nonnegativity
of the eight membership probabilities. It subtracts nonnegative
multiples of these slacks from the affine part and stores them
separately. Thus the normalized expression is bounded below by
\begin{equation}\label{eq:quad}
 c+g^\top Y+
       \sum_{i\in I}s_i^2(c_i+a_i^\top Y)^2+
       \sum_{i\in J}m_i(c_i+a_i^\top Y),
\end{equation}
where $m_i>0$ and $c_i+a_i^\top Y\ge0$ on $J$. All coefficients
except the positive scales $s_i,m_i$ may depend on the geometry.
The square weights are rounded down. The same affine expression
occurs in a stored slack and its subtraction. Fewer terms can
always be used.

\stage{Choice of trial point}
The point $X^*$ is a center of expansion. It need neither be
feasible nor minimize the expression. In \texttt{trial\_multipliers.hpp}
a floating-point search uses a quadratic approximation in four
variables with six pair bounds and eight membership constraints.
The search adds $10^{-10}$ to the nominal Hessian diagonal and
may shorten a step or relax trial constraints.

The function \texttt{assist} in \texttt{subdivision.hpp} discards
a proposal unless the trial value is finite and the coordinates
and multipliers satisfy
\[
       |X^*_j|<10^6,\qquad 0\le y_i<10^{10}.
\]
It reconstructs \eqref{eq:quad} using the original pair bounds
and membership slacks. For any such slack $l\ge0$, subtracting
$y_i l$ and retaining the same term separately is an identity.
The sign condition allows us to discard any unused part of this
term. Only a strictly positive lower bound obtained from the
reconstructed expression can close the box by this test.

\stage{Direct control of the affine part}
A first test bounds $|Y_j|$ for $j<3$ by the intervals for
$p_j-\nu_j$ divided by the probability scales and translated by
$X^*$. For the last coordinate use the membership slacks with
coefficients $\pm RU$. Take the upper bound on each slack at
$X^*$ plus the bounds on the first three variations, and divide
by a positive lower bound on $RU$. This gives upper and lower
bounds for $Y_3$. If the required bounds are finite, it suffices
that $\inf c>\sum_i\sup|g_i|\sup|Y_i|$. The program omits this
test if any radius is unavailable.

\stage{Eliminating the four slopes}
A second test uses all of \eqref{eq:quad} without requiring a box
in the probability variables. Give the slacks any additional
positive scales $s_i$, $i\in J$. Form the matrix $B$ with rows
$s_i a_i^\top$ and the vector $u=(s_ic_i)$. For any multiplier
vector $v$ such that $2s_i v_i\le m_i$ on $J$, completing the
squares gives the lower bound
\[
       c+2u^\top v-\|v_I\|^2+(g+2B^\top v)^\top Y .
\]
We allow an arbitrary affine trial $v$ in the six geometric
coordinates. Set $r=g/2+B^\top v$ and choose a square matrix $T$
of order four. Suppose one has verified throughout the box that
\[
 \sigma_{\min}(BT)\ge\sigma>0,\qquad
 \|T^\top r\|/\sigma\le\epsilon,\qquad
             v_i+\epsilon\le m_i/(2s_i)\quad(i\in J).
\]
Write $w=u+BY$, $D=c+2u^\top v-\|v_I\|^2$,
$L=\|w_I-v_I\|$, $Z=\sum_{j\in J}w_j$ and
$U=\|u-v_I\|$, extending $v_I$ by zero in the last expression.
Since $w_J\ge0$, the triangle inequality gives $\|BY\|\le L+Z+U$.
The positive singular value bound implies that $T$ is invertible.
Consequently
\[
 |r^\top Y|\le\|T^\top r\|\,\|T^{-1}Y\|
 \le\epsilon\|BY\|\le\epsilon(L+Z+U).
\]
Expanding the squares in \eqref{eq:quad} now gives
\[
 D+2r^\top Y+L^2+\sum_{j\in J}(m_j/s_j-2v_j)w_j
 \ge D-2\epsilon U-\epsilon^2+(L-\epsilon)^2.
\]
Here $s_j>0$ and $v_j+\epsilon\le m_j/(2s_j)$.
Dropping the last square gives a sufficient uniform test without
constructing a correction to the slopes.

\begin{equation}\label{eq:correct}
 \inf\left(c+2u^\top v-\|v_I\|^2\right)
       >2\epsilon\sup\|u-v_I\|+\epsilon^2 .
\end{equation}
The trial used by \texttt{affine\_bound} in
\texttt{cube\_minimum.hpp} retains the constant and first-order
parts of a numerical projection. A second version takes $v=0$.
Both check the residual after the choice of trial.

\stage{Certifying the singular value}
To obtain $\sigma$, \texttt{slope\_correction.hpp} chooses $T$ by
numerical orthogonalization. Let $Z_0$ be the computed product of
the central row matrix and $T$. Verify a lower bound $b$ on the
smallest eigenvalue of $Z_0^\top Z_0$ by subtracting the sum of
the absolute off-diagonal entries from each diagonal entry and
taking the minimum. If $E$ bounds $\|BT-Z_0\|_{\rm F}$ throughout
the box, one can take $\sigma=\sqrt b-E$. Only a verified positive
value is used.

\subsection{Polynomial enclosures}
On the cube $[-1,1]^6$, the type \texttt{J} in \texttt{taylor\_model.hpp}
stores
\[
                c+L(y)+Q(y)+[-e,e],
\]
where $L,Q$ are homogeneous of degrees one and two. The norm of a
polynomial here is the sum of the absolute values of its coefficients.
Write $x=\|L\|$, $p=\|Q\|+e$, $w=x+p$. The range about $c$ has
radius at most $w$. The $21$ quadratic coefficients include each
mixed term only once. The six squares come first, followed by
the fifteen mixed terms in lexicographic order.

\stage{Addition and multiplication}
For addition use the sum of the errors. For multiplication use
the product through degree two and, before roundoff, the error
\[
 |c_1|e_2+|c_2|e_1+p_1(x_2+p_2)+x_1p_2 .
\]
For a scalar function with value $f(c)$, slope $t$ and half second
derivative $u$ use $f(c)+t(L+Q)+uL^2$ and error
$|t|e+|u|p(2x+p)+r$. For reciprocal, logarithm and square root,
respectively, the bounds on $r$ are
\[
 \frac{(w/c)^3}{c-w},\qquad
 \frac{(w/c)^2w}{3(c-w)},\qquad
 \frac{w^3}{16(c-w)^{5/2}} .
\]
For the reciprocal and logarithm sum the geometric tail
starting at degree three, using $1/j\le1/3$ for the logarithm.
For the square root, Taylor's theorem gives the third bound since
$|(\sqrt{x})'''|/6=1/(16x^{5/2})$ and $x\ge c-w$. Reciprocals and logarithms
require $c>w$. For square roots near zero use the interval hull of
the square roots of the nonnegative parts of the endpoints. All
radicands in these tests are nonnegative on the admissible set.
For $x\mapsto x_+$ on an interval $[a,b]$ crossing zero, choose
any $0\le t\le1$ and use
\[
      0\le x_+-tx\le\max\{-at,b(1-t)\}.
\]
This also gives enclosures for absolute value and minimum.
The quadratic spline in \texttt{interpolation.hpp} uses the polynomial on
a central piece plus corrections at every crossed knot. For each
crossing add half the change in second derivative times the square
of the distance beyond the knot, with the direction of the change
taken outward from the central piece.

The function \texttt{polylo} uses a sharper lower bound. Replace
each positive diagonal term of $Q$ by a tangent on $[-1,1]$.
Bound each negative diagonal term by its value at a unit endpoint.
The remaining polynomial is affine in each coordinate, and its
minimum is attained at one of $64$ corners. Evaluate these
values by introducing one sign at a time and adding its
products with each of the preceding signs. Apply this also
to the negative polynomial to obtain an upper bound. In
particular we bound the components of $T^\top r$ this way
before squaring in \eqref{eq:correct}.

\subsection{Rounding in the triple comparison}\label{sec:anglemargins}

We specify the arithmetic of \texttt{enclosures.hpp} and
\texttt{taylor\_model.hpp}. Use binary64 with round-to-nearest,
gradual underflow, no reassociation and no contraction of products
and sums. Put $u=2^{-53}$, $m=2^{-1074}$ and $s=2^{-750}$.
For one operation $+,-,\times,/$ or square root with exact result $z$
and rounded result $x$, we have
\[
 |z-x|\le u|z|+m\le u|x|+u|z-x|+m,\qquad
 |z-x|\le 2u|x|+2m .
\]
Write $\mathrm{fl}$ for rounding and define
\[
 U(x)=\mathrm{fl}\bigl(x+
       \mathrm{fl}(\mathrm{fl}(8u|x|)+s)\bigr),
 \qquad L(x)=-U(-x).
\]
Indeed the error bound on each of the three operations gives
\[
 U(x)-x\ \ge\
 [8u(1-u)^3-u]|x|+(1-u)^2s-3m>2u|x|+2m .
\]
Thus $[L(x),U(x)]$ contains $z$, also in the subnormal range.
We can replace a negative lower endpoint for a square root by zero.
A failed domain check, overflow, division by zero or invalid
operation during the test prevents acceptance of the box.
For logarithms we use the two directed MPFR evaluations of
Appendix~\ref{sec:rows}, including the conversion to binary64.
The values in \texttt{coefficients.txt} are exact dyadics.
For a rational constant formed by dividing two small integers
we use the rounded quotient $x$ with radius $2^{-51}|x|$ rounded
up. All such nonzero quotients are normal.

\stage{The logarithmic remainder}
In the coordinates of Section~\ref{sec:chart} we use
$\mathcal E(z)=-\log(1-z)/z$, with its continuous value at zero.
For $|z|\le 0.15$ evaluate $\sum_{j=0}^{12}z^j/(j+1)$ and add
an error $\frac{0.15^{13}}{14(1-0.15)}<2\cdot10^{-12}$,
using the larger number. The computation checks the domain
before using the polynomial.

\stage{Propagation of rounding errors}
For the initial affine map from the unit cube to a box, bound
the absolute error of each coordinate at its two endpoints.
The maximum suffices by affinity. A constant interval is treated
by bounding the two distances from its stored center.
The following rules add rounding errors to the truncation errors
of the preceding subsection. All upper estimates of errors and
norms are evaluated outwards.
\begin{enumerate}
\item In a sum, difference or multiplication by a scalar, each
of the $28$ stored coefficients has at most one rounding.
Add $8u$ times the sum of their absolute values, plus $28s$.
For addition of a scalar only the constant term requires this rule.
\item In a product of two polynomials compute a separate enclosure
for every coefficient retained. Store its upper endpoint and add
the full width to the error. This is valid since every monomial has
absolute value at most one.
\item For a scalar function take the upper endpoints of enclosures
of $f(c),f'(c),f''(c)/2$. In the Taylor polynomial and error formula
use these endpoint values. If the widths are $\delta_0,\delta_1,\delta_2$,
allow a further $\delta_0+w\delta_1+w^2\delta_2$ for this choice.
Indeed the full argument differs from $c$ by at most $w$.
Enclose each coefficient formed with the chosen derivatives as in
the product rule. The constant coefficient already accounts for
$\delta_0$.
\end{enumerate}
For reciprocals and logarithms the code also requires
$2^{-130}<c<2^{130}$. When $c>w$, the gap is either larger
than $c/2$ or at least $2^{-184}$ by binary64 spacing. Hence
the padding $2^{-750}$ leaves the downward bounds on $c-w$ and
$3(c-w)$ positive. For square roots the expansion is used only
if $2^{-100}\le c\le2^{100}$ and $c\ge3w/2$, with the interval
bound elsewhere.

\stage{The test for the smallest singular value}
Enclose each entry of
$BT$ by a sum of four interval products. Sum upper bounds on
the squared differences from the corresponding entries of $Z_0$
to bound $E^2$. Enclose the entries of $Z_0^\top Z_0$ by the same
arithmetic. Subtract the upper bound on $E$ from the lower bound
on $\sqrt b$, rounding down. A value greater than $0.001$ is
required for this test. We bound $\epsilon$ from above, check
each available slope margin from below and subtract an upper
bound for the right hand side of \eqref{eq:correct}. A strict
test succeeds only if its resulting lower bound is positive.

\subsection{Exhaustion}
The function \texttt{roots} in \texttt{subdivision.hpp}
generates two covers.
\[
 \begin{array}{lccc}
   &\text{signs}&\text{interval choices}&\text{roots}\\\hline
 \text{Ordinary coordinates}&8&3^3&216\\
 \text{Coordinates of Section~\ref{sec:chart}}&4&2\cdot2\cdot3&48
 \end{array}
\]
Each $y_i$ in the first cover is cut at the stored values of
$3/13$ and $5/8$. The second uses two intervals each for $H,\rho$
and three for $y_0$. The intervals for $H$ overlap across $1/3$.

The ordinary roots need only certify $\ell_{12}\ge(11/32)^2$.
The additional roots are checked unconditionally and cover every
$0<\ell_{12}<(11/32)^2$, even if an ordinary box crossing the
boundary passes a test with the general coefficients. Thus coverage
of the exceptional region is independent of the transfer count.

\stage{The stopping rule}
A box can be excluded by the domain inequalities,
including \eqref{eq:qnear} for three positive correlations,
or assigned to the other coordinates or the neighborhood of
Appendix~\ref{sec:corner}. Otherwise use a strict inequality
from \eqref{eq:cone}, \eqref{eq:quad} or \eqref{eq:correct}.
If none succeeds choose one coordinate and bisect. The two
children share the same stored endpoint. The choice of coordinate
and all trial numerical solves affect the size of the tree only.
The driver checks that the number of leaves is the number of roots
plus the number of splits, rejects every unfinished branch and
returns failure if a depth or work limit prevents a decision.

Table~\ref{tab:angle} counts each box by its terminating test.
A transfer is counted once on the original box.
\begin{table}[ht]
\centering\small
\caption{Reference triple comparison, starting with $264$ roots.
The terminal counts sum to $264$ plus the number of splits.}
\label{tab:angle}
\begin{tabular}{@{}lr@{}}\toprule
Test & Boxes\\\midrule
Excluded by the domain restrictions & 1\,218\,455\\
Transferred to Section~\ref{sec:chart} & 115\,318\\
Covered by the estimate at coincidence & 1\\
Affine estimate of Section~\ref{sec:cone} & 242\,382\\
Strict bound from \eqref{eq:quad} or \eqref{eq:correct} & 23\,535\,024\\
\midrule
Total terminal boxes & 25\,111\,180\\
Bisections & 25\,110\,916\\
Greatest depth & 85\\
\bottomrule\end{tabular}
\end{table}
The cover and the analytic cases prove Lemma~\ref{lem:angles}.

\FloatBarrier
\Needspace{14\baselineskip}
\section{Checking the finite comparisons}\label{sec:verification}

To reproduce Tables~\ref{tab:cover} and~\ref{tab:angle}, run
the following in the ancillary directory \texttt{anc}
(\texttt{reference} in the full verification package).
\begin{verbatim}
sha256sum -c SHA256SUMS
python3 -B verify.py --jobs 4
\end{verbatim}
The verifier rebuilds the covers and requires an empty queue.
HiGHS~\cite{highs} proposes weights. The checks use binary64 as in
Appendices~\ref{sec:rows} and~\ref{sec:arithmetic}, GMP and MPFR~\cite{mpfr}.
A full run ends with \texttt{PASS all finite comparisons}.

\paragraph{Scalar comparisons.}
For the logarithms reduce a positive rational argument to $1\le x\le2$
by reciprocation and powers of two.
With $z=(x-1)/(x+1)$ the lower sum and error bound are
\[
   2\sum_{j=0}^{39}\frac{z^{2j+1}}{2j+1},
   \qquad 0\le\text{error}\le\frac{2z^{81}}{81(1-z^2)} .
\]
Use this also at two, reversing bounds for reciprocals.
The common boundary comparisons are in \texttt{estimates/endpoints.py}.
The two Python checks in \texttt{triples} verify the coefficient
data, scalar bounds and neighborhood of Appendix~\ref{sec:corner}.
In \texttt{rows}, \texttt{verify\_spectrum.cpp} checks the spectral
supports, \texttt{domain.hpp} covers both signs including their
boundary and \texttt{row\_model.hpp} constructs the programs.

\paragraph{Integer dual bounds for $3\le a\le6$.}

Multiply all stored coefficients, caps and proposed multipliers
by a common power of two $s$ so they are integers. Write
$\widehat A,\widehat b,\widehat c,\widehat c_0,\widehat U,y$
for these integers, taking positive parts for $y$. For the
scaled variables $x=sX$ the constraints become
$\widehat A x\ge s\widehat b$ and $0\le x\le\widehat U$.
The integer
\[
 R=s(s\widehat c_0+y^\top\widehat b)
    +\sum_j\widehat U_j\min\{0,s\widehat c_j-(y^\top\widehat A)_j\}
\]
is precisely $s^3$ times \eqref{calc:rows-14}. Thus the strict
test is $10^{11}R>s^3$. In addition, $R/s^3$ must dominate the
interval lower bound.

For $a=3,4$, \texttt{exact\_dual\_bound} in
\texttt{rows/linear\_program.hpp} evaluates the same residual
directly in GMP rationals. For $a=5,6$, the driver sends every
proposed terminal to an OCaml checker extracted from
\texttt{dual/Dual.v}. The Coq theorem \texttt{dual\_sound}
implies the strict lower bound for every feasible point of the
supplied system. The reader converts binary64 inputs to integers,
transposes the sparse rows and checks the number of records and
end of stream. Coverage, construction of the systems, conversion
and execution remain part of the computer-assisted argument.

\paragraph{Triple comparison.}
In \texttt{triples}, \texttt{verify\_triples.cpp} exhausts the boxes
of Appendix~\ref{sec:arithmetic}. The tests in \texttt{subdivision.hpp}
combine the geometric restrictions, six orders and entropy supports.
See \texttt{cube\_minimum.hpp} and \texttt{slope\_correction.hpp}
for \eqref{eq:correct}, and Table~\ref{tab:angle} for the counts.

\paragraph{Scope of the formal checks.}
The ancillary calculation uses the extracted checker at five
and six. A separate Lean development verifies the angle criterion,
\eqref{eq:tilt} and the reduction to \eqref{eq:local}. For seven
subdivision trees it checks $113\,867$ rows of $911$ programs,
using one vector per program, conditional on the pole comparisons
and the scalar enclosures for simultaneous replacements. The latter
have a separate rational check. The Lean checks cover only part
of the argument. The global estimates, the other roots and the
full triple comparison still require the proofs and computations
described here.

\FloatBarrier
\section{Four rounding estimates}\label{sec:prices}
We prove the four row bounds of Section~\ref{sub:common} in
decreasing order of $a$. Each argument uses the same allocation
throughout its comparisons at a pole.
\subsection{The tenth quotient}\label{sub:ten}
\begin{prop}\label{prop:ten}
For $a=10$ the bounds in Lemma~\ref{lem:rows} hold at every rank.
In particular, an attaining pair has $\Delta=0$.
\end{prop}
\begin{proof}[Proof of Proposition~\ref{prop:ten}]
Take $C=3.86$, so $C(m+2.5)=52.11$. We prove that
$L_i=mY_i/(424q_i)$ works. The sum bound follows from
\eqref{eq:common-cost}. Fix a pole and write $v=v_i$, $g=v(1-v)$,
$y=10+v$. We need only consider $0<v<1$. We will prove
\begin{equation}\label{eq:ten-price}
 Y_i\ge212.01q_i\left[\log(1+v/10)-v\log(11/10)\right].
\end{equation}
The strict comparison follows since $2\cdot212.01>424$.

Suppose \eqref{eq:ten-price} fails. Set $\beta=0.996-0.06v$.
The integral bound in Section~\ref{sub:rounded} gives
$212.01H(v)/100\le\beta$ by checking the two endpoints.
Also $y\beta\le10.3$. By \eqref{eq:K} and \eqref{eq:all-caps},
\begin{equation}\label{eq:ten-family}
 11\mathbb E_p[U_W(S)/\beta]+kK<g
 \quad\text{if } W,k\ge0,\qquad 20.6k\le4.54-W .
\end{equation}
Here $k$ is a local coefficient. Indeed $(4.54-W)T_i/q_i\ge
k\beta K$. All tests below concern this one row.

\stage{The two possible directions}
Use $t,u,D,e_j,d$ and $T$ from the rounding argument, with
\[
 \rho=0.151,\qquad \theta=(21t-u)/20,\qquad
 Z=1.151D-0.151u^2,\qquad E_B=\sum_{j\in B}e_j .
\]
For the pair bound, use the calculation at eleven with
$l_0=1/11$, $h_0=1/10$ and retain the square of $Q_{jl}$.
It gives $11p_{jl}+5.5Q_{jl}^2\le146081/968000<\rho$
for distinct labels. Hence \eqref{eq:round-pairs} holds with
this $\rho$. As $1\le11q_j\le1.1$, the signed error calculation
gives $11\mathbb E_p T\ge\theta$. Before taking absolute values
we have
\[
 \begin{array}{lll}
 \epsilon=1:&T\le S-1+E_B,& \beta\le0.936+0.06t,\\
 \epsilon=-1:&T\le1-S+E_B.&
 \end{array}
\]
The first line uses $n\ge11$, so $t=n-y\ge1-v$.
This is where a missing selection and an extra selection have
different costs.

Write $R_B=D_B-P_B(u')$ as in the diagonal argument. Thus
$11\mathbb E_pR_B\ge Z$. For $W\ge0.483$,
\[
 U_W(S)\ge 0.965\min\{1/4,(S-1)^2\}\ge0.965 R_B .
\]
Indeed $3.86/4=0.965$, and the linear cap has slope at least
$0.965/2$. Taking $W=0.484$ in \eqref{eq:ten-family} gives
\begin{equation}\label{eq:ten-diag}
 k_0(u-D)<g,\qquad 0.965 Z+k_0(u-D)<g,\qquad k_0=0.1968 .
\end{equation}
In particular $0\le\theta$ by $D\le u/2$ and $g\le t$.
These two bounds also imply
\[
 k_0(u-0.132u^2)<g,\qquad u\le1.63 .
\]
For the first inequality eliminate $D$, using $0.151/1.151<0.132$.
For the second, first use $g\le1/4$ to get $u<3$.
The concave quadratic on the left exceeds $1/4$ at $1.63$ and $3$.

\stage{Small count discrepancy}
Suppose $\theta\le0.151$. We first have $u\le1$. Otherwise use
$g\le 0.6t+0.04$ from \eqref{eq:round-price} and
$t=(20\theta+u)/21$. The lower quadratic
$k_0(u-0.132u^2)$ exceeds this upper bound at both $u=1$ and
$u=1.63$, even with $\theta=0.151$.

Set $W=0.78$ and
\[
             M(d)=\min\{0.889-1.42d,\ 0.825-0.88d\}.
\]
On $T\ge1$ we claim $U_W(S)/\beta\ge M(d)T$.
Assume $M(d)>0$, so $d<1$. For $\epsilon=1$ we have
$S-1\ge T-d\ge(1-d)T$. From $t\le d$ and the two lines defining
$M$ we obtain
\[
 \beta M(d)\le 0.8355-1.309d,\qquad
 \beta M(d)\le0.78(1-d).
\]
For example, subtract $(0.936+0.06d)(0.889-1.42d)$ from the first
right side and complete the square. The spectral bound follows from
\[
 3.86\Phi_*(1+z)\ge0.8355+1.309(z-1)\quad(z\ge0)
\]
at $z=S-1$, since $T\ge1$. The second line handles the cap.
For $\epsilon=-1$, put $z=1-S\ge(1-d)T$. Then
$3.86\Phi_*(S)\ge1.1z^2\ge0.889+1.42(z-1)$, and $\beta\le1$.

Subtract $0.18 R_B$ and use $R_B\le D$ on $T\ge1$.
On all other bases the remainder is nonnegative. Thus
\eqref{eq:ten-family} with $k=0.18$ implies
\[
 (M(d)-0.18D)\theta+0.18Z+0.18(u-D)<g .
\]
If the coefficient of $\theta$ is negative, nonnegativity of the
remainder gives the same conclusion. The coefficient of $D$ on
the left is $0.18(0.151-\theta)\ge0$. Discard it and subtract
$t(1-t)\ge g$. For either line $M=A-bd$, the resulting expression
\[
 (A-bd)\theta+0.18(u-0.151u^2)-t(1-t)
\]
is concave in $u$ at fixed $\theta$. At $u=\theta$ it equals
$\theta[A-0.82+(1-b-0.18\cdot0.151)\theta]\ge0$.
At $u=1$ it decreases on $[0,0.151]$ and exceeds $0.0045$ at $0.151$.
This contradicts the strict inequality.

\stage{A joint test for larger discrepancies}
Let $\theta\ge0.151$. Each line of the table below is a test on a
specified interval of $u$. The last column gives a lower bound
used in the final quadratic check. We write $f$ for a scale factor
and $j$ for a positive coefficient.
\[
\setlength{\arraycolsep}{3.4pt}
\begin{array}{@{}c r r r r r r r r r r@{}}
\toprule
 {}[l,h]&f&k&c&j&w&b&A_0&W&s&\mu\\
\midrule
{}[0.151,0.24]&0.951&0.1828&0.740&4.4&0.75&1.349&0.8434&0.7741&0&0.0006\\
{}[0.24,0.31]&0.955&0.1848&0.6853&2.825&0.92&1.268&0.8276&0.7329&0&0.0013\\
{}[0.31,0.35]&0.957&0.1865&0.6387&2.1&0.92&1.196&0.809&0.6965&0&0.0007\\
{}[0.35,0.44]&0.963&0.1873&0.6187&1.875&0.87&1.155&0.7966&0.6805&0&0.0003\\
{}[0.44,0.58]&0.971&0.1887&0.5827&1.55&0.70&1.097&0.7768&0.6511&0&0.0011\\
{}[0.58,0.79]&0.984&0.1911&0.5253&1.175&0.57&0.997&0.7368&0.6026&0.1&0.0024\\
{}[0.79,1.14]&1&0.1948&0.4394&0.80&0.50&0.847&0.6636&0.5258&0.05&0.0036\\
{}[1.14,1.63]&1&0.1968&0.2996&0.425&0.42&0.586&0.5016&0.484&0.1&0.0036\\
\bottomrule
\end{array}
\]
Here $W\ge0.483$, $20.6k\le4.54-W$ and $0\le w\le\min(j,0.965 f)$.
We claim that on $T\ge1$,
\begin{equation}\label{eq:ten-support}
             fU_W(S)/\beta\ge cT-jE_B^2 .
\end{equation}
If $E_B\ge T$, this follows from $j\ge c\ge0$.
Otherwise $z=\epsilon(S-1)\ge T-E_B>0$.

For $\epsilon=1$ we have $f\ge\beta$, since $f=1$ or
$f\ge0.936+0.06h$. The spectral and linear parts can be estimated
separately. Direct substitution gives $0\le A_0\le b<3.86$ and
\[
 (2.5b+A_0)^2\le14(3.86-b)(b-A_0),\quad
 b^2\le4j(A_0-c),\quad W^2\le4j(W-c).
\]
The first is the discriminant condition for
$3.86\Phi_*(1+z)\ge A_0+b(z-1)$.
Thus the spectral part dominates $A_0T-bE_B$ and the linear part
dominates $WT-WE_B$. Completing the square in $E_B$ gives
\eqref{eq:ten-support} for both.

For $\epsilon=-1$ there is no cap. Put $A=3.86f/3.5$. Since $3.5jc\le3.86 f(j-c)$,
we have $c(1/A+1/j)\le1$. Apply the Cauchy--Schwarz
inequality to $(\sqrt A\,z,\sqrt j\,E_B)$ and
$(1/\sqrt A,1/\sqrt j)$ to get
\[
 fU_W(S)/\beta+jE_B^2
 \ge (3.86f/3.5)z^2+jE_B^2\ge c(z+E_B)^2\ge cT .
\]

Now $fU_W(S)/\beta-wR_B\ge0$. On $T\ge1$ use
$R_B+P_B(e)\le D$ and $E_B^2\le D_++P_B(e)$ to bound this
remainder below by
\[
 (c-wD-jD_+)T-(j-w)P_B(e).
\]
The same expectation argument as in \eqref{eq:round-tests} applies
because $\theta\ge\rho$. Multiplying \eqref{eq:ten-family} by $f$
therefore gives
\begin{equation}\label{eq:ten-test}
 (c-(j+w)D)\theta-(j-w)\rho(d^2-D)+wZ+fk(u-D)<fg .
\end{equation}
The last two tests have $f=1$, so they hold for every $u$.

\stage{Verifying the table}
Move the right side to the left. The coefficient of $D$ is
$e=w(1-\theta)-j(\theta-\rho)-fk$. For $e\ge0$ set $D=0$.
For $e\le0$ substitute the upper bound
\[
 D\le D_s(l,h):=
 \frac{st+(1-s)^2/4-0.1968u+0.145715((l+h)u-lh)}{0.913915}.
\]
This follows from \eqref{eq:ten-diag}, \eqref{eq:round-price}
and $(u-l)(h-u)\ge0$.

First exclude $1\le t\le u\le1.63$. Use the last test,
$g\le1/4$ and $D_0(1,1.63)$ since $e<0$. The resulting quadratic
is concave in $t$ and concave along $t=1$ and $t=u$ as a function
of $u$. Its values at $(1,1),(1,1.63),(1.63,1.63)$ exceed
$0.0608,0.0073,0.0113$, respectively.

Finally $t\le1$ and $0.151\le\theta\le t\le u\le1.63$.
Replace $g$ by $t(1-t)$ in \eqref{eq:ten-test} and use the
indicated substitutions for $D$. The first three lines need only
$D=0$, since $e\ge0$ for $\theta\le h$ there.
For clarity, each of the resulting thirteen checks uses just the polynomial
\[
 Q=c\theta-j\rho d^2-w\rho(u^2-d^2)+fk u-ft(1-t)+eD .
\]
Write $Q=\alpha t^2+B(u)t+C(u)$. In every check
$\alpha>0.76$ and $C(u)-B(u)^2/(4\alpha)$ is concave with
quadratic coefficient below $-0.06$. Its values at $l,h$ exceed
the tabulated $\mu$. Thus $Q>0$, contrary to \eqref{eq:ten-test}.
This proves \eqref{eq:ten-price} and the proposition.
\end{proof}

\subsection{The ninth quotient and the slack in a transfer}\label{sub:nine}

For a pair of distinct labels the two opposite transfers leave
a nonnegative difference $2p_{ij}-\nu_{ij}$. At nine we need
to keep this difference. When it is large it pays directly for a
fractional entry. When it is small it limits the probability that
two other labels are selected together. The second effect will
control the cross terms of the rounding errors.

\begin{prop}\label{prop:nine}
For $a=9$ the bounds in Lemma~\ref{lem:rows} hold for all ranks.
\end{prop}

\stage{Two consequences of the same transfer}
First allow any $a\ge2$. Fix the pole $i$, abbreviate $x_j=x_{ij}$
and set
\[
 s_i=0,\qquad s_j=2p_{ij}-\nu_{ij}\ge |q_i-q_j|\quad(j\ne i),
 \qquad R=10\sum_j x_j s_j .
\]
The normalization of $R$ is fixed here even when $m\ne10$.
Since $\nu_{ij}=q_iq_j(1-x_j)$ and $1/m\le q_j\le1/a$,
\begin{equation}\label{eq:nine-slack}
 \frac{T_i}{q_i}=\frac1{q_i}\sum_{j\ne i}p_{ij}x_j
       \ge\frac{K_i}{2m}+\frac{aR}{20}.
\end{equation}
For distinct $i,j,l$ use the change $(3,0,0)$ of
Section~\ref{sub:geometry-3}. Drop $4p_{ijl}$ and use
$q_j+q_l-2q_i\le s_j+s_l$ to obtain
\[
 2p_{jl}\le\nu_{jl}+2\nu_{ijl}+3(s_j+s_l).
\]
Each inclusion probability under $\nu$ is a principal Gram
determinant with diagonal entries at most $1/a$. Hadamard's
inequality therefore gives $\nu_{jl}+2\nu_{ijl}\le a^{-2}+2a^{-3}$. Alternatively the Gram estimate in the proof of
\eqref{calc:geometry-G4} bounds them by
$3(\nu_{ij}+\nu_{il})$. Thus
\begin{equation}\label{eq:nine-pair}
 10p_{jl}\le15(s_j+s_l)+
 \min\left\{\frac{5(a+2)}{a^3},\,\frac{15}{a^2}(2-x_j-x_l)\right\}.
\end{equation}
No inversion of a Gram matrix is required.

Here is the useful way to sum this estimate. Let $f$ be
nonnegative with $f_i=0$, $F=\sum_j f_j$ and
$f_j(F-f_j)\le B_0 x_j$. If the minimum in
\eqref{eq:nine-pair} is at most $z$ on distinct pairs in the
support of $f$, then
\begin{equation}\label{eq:nine-ordered}
 10\mathbb E_p P_B(f)
 \le z\left(F^2-\sum_j f_j^2\right)+3B_0R .
\end{equation}
Indeed the slack terms sum to $30\sum_j s_j f_j(F-f_j)$.
This calculation uses ordered pairs.

\begin{proof}[Proof of Proposition~\ref{prop:nine}]
Set $m=10$, $C=4.783$, $M=4.45$ and
$\Phi(x)=(x-1)^2/(x+2.9)$. Replace \eqref{eq:common-cost} by
\[
 Y_i=\mathbb E_p[(10q_i-\xi_i)C u_i^\top\Phi(A)u_i+
                       \xi_i M(S_i-1)] .
\]
Then $\sum_iY_i\le424D_2$ by \eqref{eq:short-spectrum}.
Indeed the cost per eigenvalue is $(10-x)C\Phi(x)+M(x-1)^2$,
and the required scalar inequality follows from
\[
 3.77(x+2.9)(x+2.5)+(10-x)C(x+2.5)\le52.11(x+2.9).
\]
The difference is a quadratic with positive leading coefficient
and negative discriminant.

\stage{A common pole for every cap}
Take $L_i=10Y_i/(424q_i)$. Nonnegativity treats both endpoints.
If the comparison
\[
      Y_i\ge212.01q_i[\log(1+v_i/9)-v_i\log(10/9)]
\]
fails at an interior pole, fix this pole until the end of the proof.
Write $y=9+v_i$, $S=S_i$, $K=K_i$. Define $U_W$ as in
Section~\ref{sub:common} with $C\Phi$ in place of $C\Phi_*$.
Retain the signed variance $V_i=\|(A-SI)u_i\|^2$ on absent bases.
For $0\le x\le10$, the tangent remainder is
\[
 \Phi(x)-\Phi(S)-\Phi'(S)(x-S)
    =\frac{3.9^2(x-S)^2}{(x+2.9)(S+2.9)^2}.
\]
Integrating against the spectral measure of $A$ at $u_i$, whose
mean is $S$, gives
\[
 u_i^\top\Phi(A)u_i\ge\Phi(S)+
       \frac{3.9^2 V_i}{12.9(S+2.9)^2}.
\]
The denominator uses $\|A\|\le10$. Subtract the same reserve in
every test by putting
\[
 g=212.01[\log(1+v_i/9)-v_i\log(10/9)]
    -10C\mathbb E_p\!\left[(1-\xi_i)
             \frac{3.9^2 V_i}{12.9(S+2.9)^2}\right].
\]
The proof of \eqref{eq:all-caps} and \eqref{eq:nine-slack} now give
\begin{equation}\label{eq:nine-family}
 10\mathbb E_p U_W(S)+k(K+9R)<g
 \quad(W\ge0.544,\ k\ge0,\ 20k\le M-W).
\end{equation}
In particular, no lower bound on $V_i$ beyond nonnegativity will
be needed. The gain in the argument below comes from using the
same $R$ in the two error estimates.

\stage{Two lists of errors}
Use $t,u,D,d,e_j,u'_j,T,E_B$ from Section~\ref{sub:ten}.
Thus $K=u-D$, $10\mathbb E_pT\ge\theta=(19t-u)/18$ and
$d=(u+t)/2$. Put $P(f)=10\mathbb E_p P_B(f)$.
The secant calculation following \eqref{eq:direct-pair}, with
$l_0=1/10$ and $h_0=1/9$, gives $10p_{jl}<0.168$.
Apply \eqref{eq:nine-ordered} first to $u'$.
Since $u'_j\le x_j$ and $5(9+2)/9^3<0.076$,
\[
 P(u')\le\min\{0.168(u^2-D),\ 0.076(u^2-D)+3uR\}.
\]
Next use $f=e$. We have $P(e)\le zd^2+m_0 R$ with either row of the following table or with larger coefficients.
\[
 \begin{array}{c|cc}
 & z & m_0\\\hline
 \epsilon=1&\min\{0.076,0.186d\}&1.5d^2\\
 \epsilon=-1&0.076&3d .
 \end{array}
\]
Indeed, in the positive direction $e_j>0$ implies
$x_j>1/2$ and $1-x_j=e_j$. On distinct pairs in its support,
$2-x_j-x_l\le d$. Also $e_j(d-e_j)\le d^2/4\le x_jd^2/2$ there.
In the negative direction use $e_j\le x_j$.

\stage{A scalar comparison}
Let $R_B=D_B-P_B(u')$, where $D_B$ is the sum of squared
errors on the selected basis. The diagonal argument gives
$U_W(S)\ge1.086R_B$, since $C/4.4>1.086$ and $W\ge0.544$.
For a local interpolation coefficient $0.076\le p\le0.168$ write
$Z_p=(1+p)D-pu^2$. Interpolating the two bounds for $P(u')$ gives
\[
 10\mathbb E_p R_B\ge Z_p-3u(0.168-p)R/0.092 .
\]
With $k_0=0.1953$ and $W=0.544$, \eqref{eq:nine-family} implies
\begin{equation}\label{eq:nine-base}
 wZ_p+k_0(u-D)<g
 \quad\text{if }0\le w\le1.086,\qquad 3wu(0.168-p)\le0.828k_0 .
\end{equation}

By Section~\ref{sub:rounded}, $g\le0.306$ and, for $t\le1$,
\begin{equation}\label{eq:nine-price}
 g\le t(1-t)
 \begin{cases}
 1.141+0.081t,&\epsilon=1,\\
 1.222-0.08t,&\epsilon=-1 .
 \end{cases}
\end{equation}
Indeed the two values of $v_i$ are $1-t$ and $t$.
Compare the affine factors with $212.01H(v_i)/81$ at both
endpoints. The bound $g\le0.306$ also follows directly from
$H(v_i)\le H(0)$. In particular $g\le1.222t$ for all $t$.
Taking $w=0$ in \eqref{eq:nine-base} gives $0<g$, $u<3.14$
and $\theta>0$, using $D\le u/2$.
Interpolate this test with $(w,p)=(1.086,0.168)$ to get
$k_0(u-0.144u^2)<g$, which implies $u<2.4$.
Now use $(w,p)=(0.24,0.076)$ in the same way to obtain
$k_0(u-0.071u^2)<g$. Thus $u<1.8$. In both steps the concave
quadratic exceeds $0.306$ at the endpoints of the excluded interval.

The count test uses $0<c\le j$, $0\le w\le\min\{j,1.086\}$
and $k=(M-W)/20$ with $0.544\le W\le M$. For $T\ge1$ we have
$U_W(S)\ge cT-jE_B^2$ under the conditions below.
\begin{equation}\label{eq:nine-support}
\begin{array}{ll}
 \epsilon=1:&0\le A_0\le b<C,\qquad
      (2.9b+A_0)^2\le15.6(C-b)(b-A_0),\\
 & b^2\le4j(A_0-c),\qquad W^2\le4j(W-c),\\
 \epsilon=-1:&3.9jc\le C(j-c).
\end{array}
\end{equation}
This is precisely the square completion in \eqref{eq:ten-support}
with the new shift and unit scaling.
On $T\ge1$ the selected errors satisfy
$R_B+P_B(e)\le D$ and $E_B^2\le D+P_B(e)$. Hence
\[
 U_W(S)-wR_B\ge(c-(j+w)D)T-(j-w)P_B(e).
\]
If the coefficient of $T$ is nonnegative this holds also for
$T\le0$. If it is negative use the nonnegativity of the left side
and $\theta>0$ after taking expectations. In either case
\eqref{eq:nine-family} gives
\begin{equation}\label{eq:nine-test}
 (c-(j+w)D)\theta-(j-w)zd^2+wZ_p+k(u-D)<g
\end{equation}
provided that
\begin{equation}\label{eq:nine-budget}
             3wu(0.168-p)+0.092(j-w)m_0\le 0.828k .
\end{equation}
This last inequality spends the transfer slack only once.

\stage{Small errors}
For $0<u\le0.1$ use the parameters below.
\[
 \begin{array}{c|rrrrrrrrr}
 \epsilon& j&w&c&W&A_0&b&p&z&m_0\\\hline
 1&0.86/u&1.086&0.975-0.86u&0.975&0.975&1.72&0.076&0.186u&1.5u^2\\
 -1&6.8&1.086&1.038&0.544&0&0&0.168&0.076&0.3
 \end{array}
\]
The case $u=0$ is excluded by $0<g\le1.222t$. Substitution gives
\eqref{eq:nine-support} and \eqref{eq:nine-budget}.
In \eqref{eq:nine-test} the coefficient of $D$ is nonnegative
since $\theta\le u$. Use $d\le u$ and subtract the price
\eqref{eq:nine-price}. In the first line the difference is at least
\[
 (0.975-0.86u)\theta-0.243u^2+0.17375u-1.141t+1.06t^2 .
\]
With $z'=u-t$ this is bounded below by
$0.034u^2-0.094uz'+1.06(z')^2$ using $u\ge10u^2$ and
$z'\ge10uz'$. In the second line the corresponding bound is
\[
 1.038\theta-0.617u^2+0.1953u-1.222t+1.222t^2
 \ge 0.759u^2-1.263ut+1.222t^2 .
\]
Both quadratic forms are positive definite, a contradiction.

\stage{Checking the remaining intervals}
We include all data for the last calculation. Each line covers
$l\le u\le h$ and $L\le t\le H$, intersected with $t\le u$.
First use lines 1--3 for $1\le t\le u$, in either direction.
For $t\le1$, lines 4--37 and 38--65 cover the positive and negative
directions respectively. Within each strip $[l,h]$ the successive
$t$-intervals run down from $\min(h,1)$ to zero.

In the positive direction take $\bar d=(h+H)/2$,
$z=\min\{0.076,0.186\bar d\}$ and $m_0=1.5\bar d^2$.
In the negative direction take $z=0.076$, $m_0=3\bar d$.
In the first three lines $j=w$, so these two coefficients drop
out. Check \eqref{eq:nine-support} and \eqref{eq:nine-budget},
using $u=h$ in the latter. For \eqref{eq:nine-base} use $p_0$
in the table and
\[
 w_0=\begin{cases}
 1.086,&l<1.5,\\
 \lfloor585.9/h\rfloor/1000,&l\ge1.5.
 \end{cases}
\]
Each line has $3 w_0h(0.168-p_0)\le0.828k_0$ and
$G=w_0(1+p_0)-k_0>0$.

Write $g\le P(t)\le st+\gamma$. For lines 1--3 take
$P(t)=\gamma=0.306$ and $s=0$. Otherwise use
$P(t)=Xt-Yt^2$, $\gamma=(X-s)^2/(4Y)$, where
\[
 (X,Y)=
 \begin{cases}
 (1.141+0.081\alpha^2,1.06+0.162\alpha),&\epsilon=1,\\
 (1.222,1.222+0.08(1-H)),&\epsilon=-1 .
 \end{cases}
\]
This uses $t(t-\alpha)^2\ge0$ or $t\le H$ in \eqref{eq:nine-price}.
Equation~\eqref{eq:nine-base} and $u^2\le(l+h)u-lh$ now give
\[
 0\le D\le D_*=\frac{st+\gamma-k_0u+w_0p_0((l+h)u-lh)}G .
\]

For reproducibility the entire arithmetic check reduces to the
quadratic below for $D'=0,D_*$.
\[
 \begin{aligned}
 Q(t,u)&=c\theta-(j-w)zd^2-wpu^2+ku-P(t)-\lambda(u-t)
             +e(\theta)D',\\
 e(\theta)&=w(1+p)-k-(j+w)\theta .
 \end{aligned}
\]
If $e(H)\ge0$ use only zero. If $e((19L-h)/18)\le0$
use only $D_*$. These choices follow from
$(19L-h)/18\le\theta\le t\le H$.
There are 121 quadratics. In each, the coefficient of $u^2$
is nonpositive, so set $u=l,h$ in turn. For each resulting
$At^2+Bt+C'$ test $L,H$ and also $-B/(2A)$ when $A>0$
and this point lies in $[L,H]$. With the displayed rational data
all these values exceed $0.000069$, with the smallest in line 20. Since $\lambda\ge0$,
this contradicts \eqref{eq:nine-test}. We have proved the price
bound at every interior pole. As in Proposition~\ref{prop:ten},
$2\cdot212.01>424$ gives strictness.
\end{proof}

\clearpage
\stage{Data for the ninth quotient}
Divide the entries in columns $c,W,A_0$ by $10^5$ and all other
entries except the line numbers by $10^4$. Lines 1--3 use both
directions, and lines 4--37 use $\epsilon=1$.

\begin{center}\footnotesize\setlength{\tabcolsep}{1.9pt}\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}r rr rr rr rrr r rr rrr@{}}\toprule
&$l$&$h$&$L$&$H$&$j$&$w$&$c$&$W$&$A_0$&$b$&$p$&$p_0$&$s$&$\lambda$&$\alpha$\\\midrule
1 & 10000 & 15500 & 10000 & 15500 & 4234 & 4234 & 30918 & 54400 & 53077 & 6126 & 859 & 1360 & 0 & 0 & 0\\
2 & 15500 & 16800 & 10000 & 16800 & 3486 & 3486 & 26788 & 54400 & 47093 & 5321 & 760 & 760 & 0 & 0 & 0\\
3 & 16800 & 18000 & 10000 & 18000 & 3254 & 3254 & 25414 & 54400 & 45015 & 5051 & 760 & 760 & 0 & 0 & 0\\
\midrule
4 & 1000 & 1150 & 0 & 1150 & 75333 & 10859 & 88202 & 90947 & 96868 & 16159 & 760 & 760 & 10930 & 90 & 990\\
5 & 1150 & 1320 & 0 & 1320 & 64203 & 10859 & 86721 & 89866 & 96609 & 15935 & 760 & 760 & 7280 & 9 & 1160\\
6 & 1320 & 1500 & 0 & 1500 & 55098 & 10855 & 85112 & 88681 & 96282 & 15690 & 760 & 760 & 12140 & 3 & 1280\\
7 & 1500 & 1750 & 1531 & 1750 & 45965 & 10843 & 82940 & 87063 & 95763 & 15354 & 760 & 760 & 1610 & 804 & 1440\\
8 & 1500 & 1750 & 0 & 1531 & 53956 & 10852 & 84876 & 88506 & 96229 & 15653 & 760 & 760 & 820 & 1 & 1330\\
9 & 1750 & 2050 & 1794 & 2050 & 37999 & 10859 & 80324 & 85088 & 95017 & 14944 & 760 & 760 & 1840 & 840 & 1670\\
10 & 1750 & 2050 & 0 & 1794 & 44710 & 10852 & 82582 & 86795 & 95668 & 15298 & 760 & 760 & 1500 & 3 & 1590\\
11 & 2050 & 2400 & 2100 & 2400 & 31233 & 10859 & 77245 & 82723 & 93966 & 14453 & 760 & 760 & 2220 & 814 & 2100\\
12 & 2050 & 2400 & 0 & 2100 & 37035 & 10858 & 79943 & 84797 & 94898 & 14884 & 760 & 760 & 1860 & 0 & 1160\\
13 & 2400 & 2850 & 2449 & 2850 & 25191 & 10850 & 73408 & 79715 & 92385 & 13828 & 760 & 760 & 2620 & 806 & 3010\\
14 & 2400 & 2850 & 1875 & 2449 & 30672 & 10852 & 76941 & 82487 & 93852 & 14404 & 760 & 760 & 2230 & 3 & 1840\\
15 & 2400 & 2850 & 0 & 1875 & 43280 & 10851 & 82151 & 86471 & 95552 & 15231 & 760 & 760 & 1440 & 3 & 1310\\
16 & 2850 & 3400 & 2868 & 3400 & 20161 & 10859 & 68928 & 76112 & 90147 & 13081 & 760 & 760 & 3010 & 769 & 3150\\
17 & 2850 & 3400 & 2196 & 2868 & 25331 & 10858 & 73513 & 79798 & 92431 & 13845 & 760 & 760 & 2570 & 2 & 2460\\
\midrule
18 & 2850 & 3400 & 0 & 2196 & 35763 & 10855 & 79414 & 84393 & 94726 & 14800 & 760 & 760 & 1680 & 3 & 1280\\
19 & 3400 & 4100 & 3268 & 4100 & 16416 & 10860 & 64373 & 72344 & 87429 & 12304 & 760 & 760 & 2250 & 747 & 3560\\
20 & 3400 & 4100 & 2349 & 3268 & 21938 & 10860 & 70686 & 77538 & 91075 & 13376 & 760 & 760 & 2800 & 0 & 2650\\
21 & 3400 & 4100 & 0 & 2349 & 32118 & 10506 & 77708 & 83081 & 94135 & 14527 & 761 & 760 & 1910 & 1 & 1850\\
22 & 4100 & 5000 & 3281 & 5000 & 14708 & 10856 & 61794 & 70162 & 85687 & 11856 & 809 & 760 & 110 & 1 & 4130\\
23 & 4100 & 5000 & 2153 & 3281 & 22468 & 10620 & 71170 & 77927 & 91320 & 13457 & 902 & 760 & 2790 & 1 & 2450\\
24 & 4100 & 5000 & 0 & 2153 & 27589 & 8469 & 75090 & 81042 & 93116 & 14104 & 760 & 760 & 2220 & 0 & 1880\\
25 & 5000 & 6000 & 3094 & 6000 & 16357 & 10841 & 64291 & 72275 & 87377 & 12290 & 1030 & 853 & 40 & 1 & 3880\\
26 & 5000 & 6000 & 0 & 3094 & 18046 & 8524 & 66519 & 74133 & 88765 & 12672 & 857 & 853 & 3390 & 0 & 2400\\
27 & 6000 & 7200 & 3263 & 7200 & 14310 & 9415 & 61136 & 69599 & 85219 & 11741 & 1088 & 991 & 770 & 1 & 3610\\
28 & 6000 & 7200 & 0 & 3263 & 14649 & 7603 & 61697 & 70078 & 85618 & 11839 & 897 & 991 & 4150 & 0 & 2700\\
\midrule
29 & 7200 & 8500 & 3453 & 8500 & 11760 & 8064 & 56295 & 65383 & 81469 & 10882 & 1095 & 1097 & 1170 & 0 & 3930\\
30 & 7200 & 8500 & 0 & 3453 & 11481 & 6782 & 55689 & 64846 & 80966 & 10774 & 904 & 1097 & 3790 & 0 & 3140\\
31 & 8500 & 10300 & 3750 & 10000 & 9119 & 7077 & 49791 & 59496 & 75592 & 9701 & 1083 & 1199 & 1590 & 0 & 4130\\
32 & 8500 & 10300 & 0 & 3750 & 8953 & 6200 & 49317 & 59056 & 75127 & 9614 & 944 & 1199 & 3520 & 0 & 3510\\
33 & 10300 & 12500 & 3438 & 10000 & 6935 & 5841 & 42758 & 54400 & 68146 & 8392 & 1029 & 1284 & 1320 & 0 & 4190\\
34 & 10300 & 12500 & 0 & 3438 & 7377 & 5254 & 44333 & 54400 & 69913 & 8688 & 954 & 1284 & 3580 & 0 & 3410\\
35 & 12500 & 15000 & 0 & 10000 & 5222 & 5221 & 35749 & 54400 & 59605 & 7059 & 992 & 1350 & 850 & 0 & 4700\\
36 & 15000 & 16400 & 0 & 10000 & 3572 & 3572 & 27285 & 54400 & 47831 & 5418 & 760 & 760 & 150 & 0 & 4960\\
37 & 16400 & 18000 & 0 & 10000 & 3255 & 3251 & 25419 & 54400 & 45022 & 5052 & 760 & 760 & 470 & 0 & 4740\\
\bottomrule\end{tabular}\end{center}
\clearpage\stage{Missing selections} Rows 38--65 have $\epsilon=-1$. The positive-direction tangent is unused, so its columns are zero. The same scales apply, $10^5$ for $c,W,A_0$ and $10^4$ for the other parameters.
\begin{center}\footnotesize\setlength{\tabcolsep}{1.9pt}\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}r rr rr rr rrr r rr rrr@{}}\toprule
&$l$&$h$&$L$&$H$&$j$&$w$&$c$&$W$&$A_0$&$b$&$p$&$p_0$&$s$&$\lambda$&$\alpha$\\\midrule
38 & 1000 & 2200 & 1203 & 2200 & 37489 & 10858 & 92410 & 54400 & 0 & 0 & 1680 & 760 & -770 & 572 & 0\\
39 & 1000 & 2200 & 0 & 1203 & 45294 & 10860 & 96509 & 54400 & 0 & 0 & 1680 & 760 & 4720 & 3 & 0\\
40 & 2200 & 3100 & 0 & 3100 & 27956 & 10856 & 85244 & 54400 & 0 & 0 & 1528 & 760 & 2810 & 1 & 0\\
41 & 3100 & 4150 & 2204 & 4150 & 20942 & 10860 & 77345 & 54400 & 0 & 0 & 1339 & 760 & 1720 & 1 & 0\\
42 & 3100 & 4150 & 0 & 2204 & 26057 & 7622 & 83391 & 54400 & 0 & 0 & 1680 & 760 & 3060 & 0 & 0\\
43 & 4150 & 5200 & 2519 & 5200 & 18411 & 9840 & 73608 & 54400 & 0 & 0 & 1428 & 760 & 150 & 0 & 0\\
44 & 4150 & 5200 & 0 & 2519 & 21921 & 7321 & 78642 & 54400 & 0 & 0 & 1626 & 760 & 3710 & 0 & 0\\
45 & 5200 & 6200 & 2906 & 6200 & 15342 & 8553 & 68157 & 54400 & 0 & 0 & 1394 & 880 & 950 & 0 & 0\\
46 & 5200 & 6200 & 0 & 2906 & 17064 & 6972 & 71356 & 54400 & 0 & 0 & 1411 & 880 & 4600 & 0 & 0\\
47 & 6200 & 7400 & 3352 & 7400 & 12721 & 7965 & 62441 & 54400 & 0 & 0 & 1315 & 1010 & 1340 & 0 & 0\\
48 & 6200 & 7400 & 2462 & 3352 & 14711 & 6975 & 66882 & 54400 & 0 & 0 & 1377 & 1010 & 3550 & 0 & 0\\
\midrule
49 & 6200 & 7400 & 0 & 2462 & 14358 & 5622 & 66143 & 54400 & 0 & 0 & 1337 & 1010 & 4920 & 0 & 0\\
50 & 7400 & 8500 & 3586 & 8500 & 10891 & 7446 & 57684 & 54400 & 0 & 0 & 1254 & 1097 & 1770 & 0 & 0\\
51 & 7400 & 8500 & 2745 & 3586 & 12022 & 6504 & 60709 & 54400 & 0 & 0 & 1260 & 1097 & 3200 & 0 & 0\\
52 & 7400 & 8500 & 0 & 2745 & 11303 & 5397 & 58819 & 54400 & 0 & 0 & 1171 & 1097 & 4920 & 0 & 0\\
53 & 8500 & 9600 & 3900 & 9600 & 9417 & 7279 & 53268 & 54400 & 0 & 0 & 1179 & 1164 & 1630 & 0 & 0\\
54 & 8500 & 9600 & 2985 & 3900 & 9821 & 6109 & 54537 & 54400 & 0 & 0 & 1154 & 1164 & 2160 & 0 & 0\\
55 & 8500 & 9600 & 0 & 2985 & 9225 & 5190 & 52648 & 54400 & 0 & 0 & 1067 & 1164 & 5520 & 0 & 0\\
56 & 9600 & 10800 & 4062 & 10000 & 8258 & 6942 & 49350 & 54400 & 0 & 0 & 1129 & 1221 & 1780 & 0 & 0\\
57 & 9600 & 10800 & 0 & 4062 & 7303 & 5486 & 45773 & 54400 & 0 & 0 & 980 & 1221 & 1890 & 0 & 0\\
58 & 10800 & 12000 & 4062 & 10000 & 6267 & 5997 & 41475 & 54400 & 0 & 0 & 969 & 1267 & 970 & 0 & 0\\
\midrule
59 & 10800 & 12000 & 0 & 4062 & 5863 & 5115 & 39666 & 54400 & 0 & 0 & 892 & 1267 & 1810 & 0 & 0\\
60 & 12000 & 13600 & 4062 & 10000 & 5629 & 5627 & 38581 & 54400 & 0 & 0 & 976 & 1316 & 770 & 0 & 0\\
61 & 12000 & 13600 & 0 & 4062 & 4776 & 4773 & 34373 & 54400 & 0 & 0 & 850 & 1316 & 1770 & 0 & 0\\
62 & 13600 & 15000 & 0 & 10000 & 4936 & 4936 & 35194 & 54400 & 0 & 0 & 952 & 1350 & 490 & 0 & 0\\
63 & 15000 & 16400 & 5312 & 10000 & 3576 & 3576 & 27686 & 54400 & 0 & 0 & 761 & 760 & -770 & 0 & 0\\
64 & 15000 & 16400 & 0 & 5312 & 3592 & 3592 & 27782 & 54400 & 0 & 0 & 765 & 760 & 250 & 0 & 0\\
65 & 16400 & 18000 & 0 & 10000 & 3255 & 3254 & 25722 & 54400 & 0 & 0 & 760 & 760 & 300 & 0 & 0\\
\bottomrule\end{tabular}\end{center}

\subsection{The eighth quotient and simultaneous replacement}\label{sub:eight}

Consider a row whose entries consist of nine near ones and many
near zeros. A basis that contains the pole will usually miss the
other eight large entries. Replacing all nine labels by copies of
the pole tests precisely this event. The resulting inequality
controls the slack in the transfers even if the small entries are
spread over arbitrarily many labels.

\begin{prop}\label{prop:eight}
For $a=8$ take $C=4.53$ in \eqref{eq:common-cost}. At every
attaining pair and every pole $i$,
\begin{equation}\label{eq:eight-row}
 Y_i\ge212.01q_i\{\log(1+v_i/8)-v_i\log(9/8)\}.
\end{equation}
Consequently Lemma~\ref{lem:rows} holds for $a=8$ in every rank.
\end{prop}

Indeed $4.53(9+2.5)=52.095<52.11$, so we can take
$L_i=9Y_i/(424q_i)$ as in the proof at ten. We first derive
the replacement inequality for a general quotient.

\stage{Keeping just one label of a set}
Let $i\in J$, $n=|J|$, and consider the events
\[
 E=\{B\cap J=\{i\}\},\qquad O=\{B\cap J=\varnothing\}.
\]
In \eqref{calc:geometry-G1} give the pole multiplicity $n$ and
scale $\lambda>0$, delete $J\setminus\{i\}$ and leave all other
labels unchanged. The count stays fixed. We obtain
\[
 [p(O)+n\lambda p(E)]^2\le\nu(O)+n\lambda^2\nu(E).
\]
Divide by $n\lambda^2$ and let $\lambda\to\infty$. Thus
\begin{equation}\label{eq:solo}
       n p(E)^2\le\nu(E),\qquad 2p(E)\le 1/n+\nu(E).
\end{equation}
These bounds include $\nu(E)=0$. Put $\sigma_j=s_j$ as defined in
Section~\ref{sub:nine}. Subtract from the event $i\in B$ the
union of the events $\{i,j\in B\}$ for $j\in J\setminus\{i\}$.
The union bound gives $p(E)\ge q_i-\sum_j p_{ij}$. Keeping
pair intersections as well in the Bonferroni inequalities gives
$\nu(E)\le q_i-\sum_j\nu_{ij}+\sum_{j<k}\nu_{ijk}$, with the
same index set. Insert these bounds in \eqref{eq:solo} to obtain
\begin{equation}\label{eq:solo-slack}
 q_i-1/n\le\sum_{j\in J}\sigma_j+
                  \sum_{\{j,k\}\subset J\setminus\{i\}}\nu_{ijk}.
\end{equation}
The last sum is over unordered pairs. For distinct $i,j,k$,
\begin{equation}\label{eq:solo-three}
 \nu_{ijk}\le q_iq_jq_k(1-x_j)(1-x_k),\qquad x_j=x_{ij}.
\end{equation}
Indeed, project the two unit vectors $u_j,u_k$ off $u_i$ and
bound their squared area by the product of their squared lengths.

\stage{Two sides of rounding}
Return to eight. Fix the pole and write $y=8+v=\sum_jx_j$,
$Y=Y_i/q_i$ and $G=212.01[\log(1+v/8)-v\log(9/8)]$.
Use the set $J=\{j:x_j>1/2\}$, which contains $i$. Define
\[
 h_j=(1-x_j)\mathbf1_{j\in J},\qquad
 l_j=x_j\mathbf1_{j\notin J},\qquad
 R=\sum_j x_j\sigma_j,\qquad L=\sum_j l_j\sigma_j.
\]
Here $R$ is one tenth of the quantity in Section~\ref{sub:nine}.
Use sign $+$ if $\sum h_j\ge\sum l_j$ and sign $-$ otherwise.
Let $(g,e)=(h,l)$ for $+$ and $(l,h)$ for $-$. In either case set
\[
 \begin{aligned}
 d&=\sum_j g_j,& f&=\sum_j e_j,& u&=d+f,& t&=d-f=|n-y|,\\
 T&=\sum_j g_j^2,& D&=T+\sum_j e_j^2,& P&=T_i/q_i .
 \end{aligned}
\]
Since $K_i=u-D$, \eqref{eq:nine-slack} becomes
\begin{equation}\label{eq:eight-spread}
                       18P\ge u-D+72R .
\end{equation}

The main use of \eqref{eq:solo-slack} is for $+$ and $n=9$.
For any upper bound $b_0\le1/2$ on the $h_j$ we claim
\begin{equation}\label{eq:eight-merge}
 \mu\left(\frac{t}{9}-\frac{d^2-T}{128}\right)\le R-L+\mu L,
 \qquad 0\le\mu,\quad(10-b_0)\mu\le1-b_0 .
\end{equation}
To see this, write $S_0=\sum_{j\in J}\sigma_j$,
$B_0=(d^2-T)/128$. By \eqref{eq:solo-three} the sum of triples
is at most $q_iB_0$, and hence $q_i(1-B_0)\le1/9+S_0$.
Also $1=\sum_j q_jx_j\le q_i y+R$ by transfer. If $B_0\le1$,
multiply this last estimate by $1-B_0$ to get
\[
       1-B_0\le y/9+yS_0+R .
\]
This is automatic if $B_0>1$. Now $y=9-t\le9$ and
$(1-b_0)S_0\le R-L$. Substitution proves \eqref{eq:eight-merge}.

\stage{The price of two selected errors}
Use the ordered pair sum $P_B$ of Section~\ref{sub:diagonal}.
Separate the contribution of the larger side from the rest,
\[
 A_0=9\mathbb E_p P_B(g),\qquad
 B_1=9\mathbb E_p P_B(g+e)-A_0.
\]
For distinct $j,k$ different from $i$ we have
\[
 9p_{jk}\le0.19,\qquad
 9p_{jk}\le0.088+13.5(\sigma_j+\sigma_k).
\]
For the first bound repeat the argument at eleven following
\eqref{eq:direct-pair} with leverage interval $[1/9,1/8]$.
The second follows from \eqref{eq:nine-pair}. Put
$s(w)=\sum_j w_j\sigma_j$, so $s(l)=L$ and
$s(h)\le b_0(R-L)/(1-b_0)$. Summing, since $g_i=e_i=0$, gives
\begin{equation}\label{eq:eight-products}
\begin{aligned}
 A_0&\le\min\{0.19(d^2-T),\ 0.088(d^2-T)+27d\,s(g)\},\\
 B_1&\le\min\{0.19 f(2d+f),\ 0.088 f(2d+f)+27[f s(g)+u s(e)]\},\\
 A_0+B_1&\le 0.088(u^2-D)+27uR .
\end{aligned}
\end{equation}
Both orders of a mixed pair occur in the second line.

For $+$ we can do better. Choose $\gamma\ge0$ with
$x(d-x)\le\gamma(1-x)$ for $0\le x\le1/2$. Then
\begin{equation}\label{eq:eight-gram}
 A_0\le\frac9{64}dT-\frac{27}{512}T^2+27\gamma(R-L).
\end{equation}
Indeed, keep both minors in the three-label argument preceding
\eqref{eq:nine-pair}. By \eqref{eq:solo-three},
\[
 9p_{jk}\le \tfrac9{128}(1-x_{jk})+
             \tfrac9{512}(1-x_j)(1-x_k)+13.5(\sigma_j+\sigma_k).
\]
Multiply by $h_jh_k$ and sum. For the first term take the
Frobenius inner product with $u_i u_i^\top$, which has norm one.
The Cauchy--Schwarz inequality gives
\[
 \sum_{j,k}h_jh_k x_{jk}
 =\left\|\sum_j h_j u_ju_j^\top\right\|_{\rm F}^2
 \ge\left(\sum_j h_j x_j\right)^2=(d-T)^2 .
\]
The second term costs at most $9T^2/512$ and the last costs
$27\sum_j h_j(d-h_j)\sigma_j\le27\gamma(R-L)$, as claimed.

\stage{Two lower bounds on the same expense}
Assume $0\le w\le1.1325$ and $w\le2W$. We use
\begin{align}
 Y&\ge w(D-A_0-B_1)+(5.21-W)P,\label{eq:eight-diag}\\
 Y&\ge w(D-B_1)-j A_0+(5.21-W)P
             +[c-(j+w)T](d-1.125 f).\label{eq:eight-dir}
\end{align}
For the second bound assume $1.125 f\le d$ and
\begin{equation}\label{eq:eight-dir-test}
 j>0,\qquad w\le j,\qquad b'\ge0,\qquad
 a'\le b',\qquad (b')^2\le4j(a'-c).
\end{equation}
The additional conditions for each sign are
\[
\begin{array}{rl}
 +:& b'<4.53,\quad (2.5b'+a')^2\le14(4.53-b')(b'-a'),\\
   & w\le2b',\qquad W^2\le4j(W-c),\\[2pt]
 -:& (a'+9.06-2.5b')^2\le4(4.53+b')(4.53-2.5a').
\end{array}
\]

Here is the pointwise argument. Set $X=|B\cap J|$, $N_B=\pm(X-1)$
with the chosen sign, and let
\[
 E_B=\sum_{j\in B}g_j,\quad F_B=\sum_{j\in B}e_j,\quad
 Q_B=P_B(g),\quad R_B=\sum_{j\in B}(g_j+e_j)^2-P_B(g+e).
\]
Write $S=S_i$. By the diagonal estimate of
Section~\ref{sub:diagonal}, $R_B\le\min\{1/4,(S-1)^2\}$.
Splitting at $|S-1|=1/2$ gives $U_W(S)\ge wR_B$ since
$4w\le4.53$ and $w\le2W$. As $9q_j\ge1$, averaging and
applying \eqref{eq:all-caps} proves \eqref{eq:eight-diag}.

When $N_B\ge1$ we have the further bound
\[
 U_W(S)\ge cN_B-jE_B^2+wF_B/2.
\]
Indeed $cN_B-jE_B^2\le a'N_B-b'E_B$ by completing a square.
The two discriminant tests give the respective lower bounds
$a'+b'(S-2)$ and $a'-b'S$ for $4.53\Phi_*(S)$.
For $+$ substitute $S=1+N_B-E_B+F_B$ and use $a'\le b'$.
For the linear cap use $cN_B-jE_B^2\le W(N_B-E_B)$.
For $-$, necessarily $X=0$, $N_B=1$, $S=E_B$ and $F_B=0$.
If $S\ge1$ then $a'-b'S\le0$, so the cap causes no difficulty.

To keep the diagonal as well, use
$E_B^2-Q_B\le T$ and $R_B\le E_B^2-2Q_B+F_B/2$.
The latter follows by discarding the other ordered pairs and
using $e_j^2\le e_j/2$. Together these give
\[
 U_W(S)\ge w R_B+[c-(j+w)T]_+ N_B-(j-w)Q_B.
\]
If $N_B\le0$ or $c\le(j+w)T$, the diagonal estimate alone suffices.
In the remaining case use $T\le TN_B$ in the preceding calculation.
Finally $\mathbb E_p S=1$ implies
\[
 9\mathbb E_p N_B=9\mathbb E_p(E_B-F_B)\ge d-1.125 f
\]
by the leverage interval. This proves \eqref{eq:eight-dir}
after averaging and applying \eqref{eq:all-caps}. The positive
part can be removed because $d-1.125 f\ge0$.

\begin{proof}[Proof of Proposition~\ref{prop:eight}]
Suppose $Y<G$. By Section~\ref{sub:rounded},
\begin{equation}\label{eq:eight-price}
 0\le5.21P\le Y<G\le (1.534-0.112v)v(1-v)\le0.384 .
\end{equation}
Here we used \eqref{eq:eight-diag} with $w=W=0$ and compared
$212.01H(v)/64$ at $v=0,1$. Thus $8<y<9$, and $G\le1.534t$.

\stage{Restricting the count}
Since $D\le u/2$, \eqref{eq:eight-spread} first gives $u\le2.7$.
Take $(w,W)=(0.26,0.13)$ in \eqref{eq:eight-diag}. By
\eqref{eq:eight-products} and \eqref{eq:eight-spread},
\[
 Y\ge 0.26(1.088D-0.088u^2-27uR)+5.08P
   \ge 0.282u-0.023u^2 .
\]
The last quadratic exceeds $0.384$ at both ends of $[1.6,2.7]$.
It follows that $u\le1.6$ and $Y\ge0.245u$. Comparing with
$1.534(d-f)$ gives $d>0$ and $f\le0.73d$.

If $t\ge1$, integrality and $t\le1.6$ give $v=t-1$ or $2-t$.
Hence $G\le1.534(t-1)(2-t)\le0.264t$, by completing the square.
To exclude this case, combine \eqref{eq:eight-diag} at
$(w,W)=(1.125,0.5625)$ with \eqref{eq:eight-dir} at
\[
     (W,w,c,j,a',b')=(0.25,0,0.17,0.2,0.315,0.34)
\]
in proportions $0.4$ and $0.6$. We obtain
\[
 \begin{aligned}
 Y&\ge 0.45D-0.57A_0-0.45B_1+4.835P
          +(0.102-0.12T)(d-1.125 f)\\
  &\ge 0.269d-0.12f\ge 0.264t .
 \end{aligned}
\]
For the second line take weight $0.775$ on the local bound for
$A_0$ in \eqref{eq:eight-products} and $0.225$ on the uniform one.
This gives $A_0\le0.111(d^2-T)+33.48R$. Substitute
$B_1\le0.19(2d+f)f$ and \eqref{eq:eight-spread}, and use
$d\le1.6$, $2d+f\le3.2$, $D\ge T$ and $Tf\ge0$.
We conclude that $t<1$. Thus $n=9$ for $+$ and $n=8$ for $-$.

\stage{Near nine ones}
Suppose the sign is $+$ and $d\le0.1$. The following test uses
the direction of the unique selected large label when there is one.
Write $X=|B\cap J|$, $E=\sum_{j\in B} h_j$,
$F=\sum_{j\in B}l_j$ and $S=S_i=X-E+F$. For $j\in J$ let
\[
 w_j=\rho_{ij}u_j-u_i,\qquad
 Z=\sum_{j\in B\cap J}\sum_{k\in B}\langle w_j,u_k\rangle^2 .
\]
Since $w_j\perp u_j$, $\|w_j\|^2=h_j$ and $p_{jk}\le1.5q_jq_k$
for $j\ne k$, isotropy gives $\mathbb E_p Z\le1.5\mathbb E_p E$.
When $X=1$ with large label $j$, the contribution of $j$ to
$\langle Au_i,w_j\rangle$ vanishes. Over the other selected
labels $k$, the lists $\langle u_i,u_k\rangle$ and
$\langle w_j,u_k\rangle$ have squared norms $F$ and $Z$.
The Cauchy--Schwarz inequality bounds their inner product below
by $-\sqrt{FZ}$. Thus \eqref{eq:signed-res}
at $z=\lambda w_j$ gives
\[
  CR_i^*\ge C(2\lambda-2.5\lambda^2)E
                  -2C\lambda\sqrt{FZ}-C\lambda^2Z
            \ge\alpha E-\beta F-\gamma Z
\]
with the following parameters,
\[
 (t_*,W,c,\alpha,\beta,\gamma,\lambda)
       =(0.1,0.926,0.7909,0.424,0.505,0.113,0.05) .
\]
Here $t_*$ is the upper bound on $d$. In fact
$\beta(\gamma-C\lambda^2)\ge(C\lambda)^2$,
$\alpha\le C(2\lambda-2.5\lambda^2)$,
$c+\alpha t_*\le W(1-t_*)$ and $W(4.5-t_*)\le C(1-t_*)$.
On all bases put $U=c(X-1)+\alpha E-\beta F-\gamma Z$.
If $X=0$ then $U\le0$. If $X=1$ we just proved $U\le CR_i^*$,
and when the pole is present $E=0$. For $X\ge2$,
$S-1\ge(1-t_*)(X-1)$ gives
\[
 U\le(c+\alpha t_*)(X-1)\le W(S-1)\le C\Phi_*(S).
\]
The last step uses the monotonicity of $(S-1)/(S+2.5)$.
Consequently $U\le CR_i^*$ always and $U\le W(S-1)$ on
$\{i\in B\}$. Apply the argument of \eqref{eq:all-caps} with
$U$ in place of $U_W$. Since $\mathbb E_p(X-1)=\mathbb E_p(E-F)$,
$9\mathbb E_p E\ge d$ and $9\mathbb E_p F\le1.125f$, we obtain
\[
 Y\ge(0.7909+0.424-1.5\cdot0.113)d
       -1.125(0.7909+0.505)f+4.284P .
\]
Now $18P\ge0.9(d+f)+72R$ and, by \eqref{eq:eight-merge} with
$b_0=0.1$ and $\mu=0.09$, $R\ge0.09(t/9-d^2/128)$.
Using $d^2\le0.1d$ gives
\[
 Y\ge1.4297d-1.4151f\ge1.422t\ge G,
\]
where the last bound follows from \eqref{eq:eight-price} at
$v=1-t$. Thus for $+$ we can assume $d\ge0.1$.

\stage{A comparison in three variables}
It remains to check the two signs on
\[
 0<d\le1.6,\qquad z=f/d\in[0,0.73],\qquad H=T/d\in[0,\min\{d,1/2\}].
\]
We give the arithmetic in full. The entries of
Table~\ref{tab:eight} specify closed rectangles
$[\ell,h_*]\times[u_0,v_0]$ for $(d,z)$ and the constants to
use on each rectangle. Put
\[
 r_h=(R-L)/d,\quad r_l=L/d,\quad
 b_0=\begin{cases}
 \min\{1/2,h_*\},&+,\\
 \min\{1/2,h_* v_0\},&-,
 \end{cases}
 \qquad \tau=b_0/(1-b_0).
\]
Take weight $\theta$ on \eqref{eq:eight-dir} and $1-\theta$
on \eqref{eq:eight-diag} with $(w,W)=(1.1325,0.56625)$.
With
\[
 \begin{aligned}
 V&=\theta w+(1-\theta)1.1325,& J_0&=\theta j+(1-\theta)1.1325,\\
 k&=(5.21-\theta W-(1-\theta)0.56625)/18,&
 T_*&=\theta[c-(j+w)dH],
 \end{aligned}
\]
use \eqref{eq:eight-spread} and $0\le k\le V$ to obtain
\begin{equation}\label{eq:eight-blend}
 \begin{aligned}
 Y/d\ge{}& k(1+z)+(V-k)H+T_*(1-1.125z)\\
         &-J_0 A_0/d-V B_1/d+72k(r_h+r_l).
 \end{aligned}
\end{equation}
In particular we could discard $(V-k)(D-T)/d$.

To estimate $VB_1$ in \eqref{eq:eight-products}, take coefficient
$\beta$ on the local bound and $V-\beta$ on the uniform one.
Set $\rho=0.19V-0.102\beta$. For $+$ apply \eqref{eq:eight-gram},
using the tangent of the concave quadratic in $H$ at $1/4$,
\[
 A_0/d\le 0.0033d+0.1143dH+27\gamma r_h .
\]
For $-$ take coefficients $\alpha$ and $J_0-\alpha$ on the
local and uniform bounds for $A_0$. The resulting coefficients
of $r_h,r_l$ in \eqref{eq:eight-blend} are bounded below by
$R_1,R_2$ in the following array. The charge for $A_0$, apart
from those coefficients, is at most $a_0d+a_1H+a_2dH$.
\[
\begin{array}{c|cc}
 &+&-\\\hline
 a_0&0.0033J_0&0.19J_0-0.102\alpha\\
 a_1&0&-a_0\\
 a_2&0.1143J_0&0\\
 R_1&72k-27[J_0\gamma+h_*\beta v_0\tau]&72k-27h_*\beta(1+v_0)\tau\\
 R_2&72k-27h_*\beta(1+v_0)&72k-27h_*(\alpha+v_0\beta)
\end{array}
\]
In both columns $R_1\ge0$ and $0\le\nu_0\le R_2$. For $-$ take
$\nu_0=0$. For $+$ we require $(10-b_0)\nu_0\le(1-b_0)R_1$.
Then \eqref{eq:eight-merge} with $\mu=\nu_0/R_1$ gives
\[
 R_1r_h+R_2r_l\ge\nu_0[(1-z)/9-(d-H)/128].
\]
If $R_1=0$ this holds directly since $\nu_0=0$. Thus $Y/d$ is at
least
\begin{equation}\label{eq:eight-lower}
 \begin{aligned}
 \mathcal L={}& k(1+z)+(V-k)H+T_*(1-1.125z)
                    -a_0d-a_1H-a_2dH\\
              &-\rho d z(2+z)+\nu_0[(1-z)/9-(d-H)/128].
 \end{aligned}
\end{equation}

On the other hand, write
$q_*=\min\{1/2,(\ell+h_*)(2-u_0-v_0)/4\}$. By
\eqref{eq:eight-price}, with $t=d(1-z)$, we have
\[
 Y/d<\mathcal U=Y_*(1-z)-Z_*d(1-z)^2,\,
 \begin{array}{c|cc}
 &Y_*&Z_*\\\hline
 +&1.422+0.112q_*^2&1.31+0.224q_*\\
 -&1.534&1.646-0.112\min\{1,h_*(1-u_0)\}.
 \end{array}
\]
For $+$ use $(t-q_*)^2\ge0$ to bound the negative square in
$(1.422+0.112t)(1-t)$. For $-$ use $t\le\min\{1,h_*(1-u_0)\}$
in $(1.534-0.112t)(1-t)$.

\stage{Checking the table}
For each row check $0\le\theta\le1$, $0\le k\le V$,
$0\le\alpha\le J_0$, $0\le\beta\le V$, the tests for $w,W$
and \eqref{eq:eight-dir-test} with the displayed sign conditions,
and the inequalities for $R_1,R_2,\nu_0$ above.
For $+$, $\gamma\ge0$ satisfies either
\[
 (h_*+\gamma)^2\le4\gamma
 \quad\text{or}\quad h_*\ge3/4,\quad h_*-1/2\le\gamma .
\]
The first test completes the square in $x(h_*-x)-\gamma(1-x)$.
In the second use
$(1/2-x)(2h_*-1-x)\ge0$ on $[0,1/2]$.

The difference $\mathcal L-\mathcal U$ is affine separately in
$d,H$. Evaluate it at the four corners
\[
       d\in\{\ell,h_*\},\qquad H\in\{0,\min(1/2,h_*)\}.
\]
In each of the resulting 128 quadratics $F(z)=c_0+c_1z+c_2z^2$
the two endpoint values are nonnegative and at least one of
\[
  F'(u_0)\ge0,\qquad F'(v_0)\le0,\qquad c_1^2\le4c_0c_2
\]
holds. These rational checks suffice. A concave quadratic has
its minimum at an endpoint, and a convex one can have a smaller
minimum only at its vertex. For each sign the middle interval
$0.43\le d\le0.92$ is covered in three strips cut at $z=0.32,0.52$.
Outside it the rows cover the full range of $z$. Hence
$\mathcal L\ge\mathcal U$ everywhere, a contradiction.
\end{proof}

\begin{table}[!ht]
\centering
\caption{Supports for the eighth quotient. Divide every numerical
entry by $1000$. The first four columns after the sign are the
bounds of the rectangle. The next seven give the weight and the
directional estimate. The last four control the ordered pairs and
the simultaneous replacement.}\label{tab:eight}
\begingroup
\small\setlength{\tabcolsep}{2.9pt}
\begin{tabular}{@{}crrrr rrrrrrr rrrr@{}}
\toprule
 & $\ell$ & $h_*$ & $u_0$ & $v_0$ & $\theta$ & $j$ & $w$ & $W$ &
 $b'$ & $a'$ & $c$ & $\gamma$ & $\alpha$ & $\beta$ & $\nu_0$\\
\midrule
% BEGIN EIGHT
$+$ & 100 & 140 & 0 & 730 & 1000 & 7114 & 1132 & 933 & 1643 & 997 & 902 & 6 & 0 & 0 & 1391\\
$+$ & 140 & 190 & 0 & 730 & 1000 & 4775 & 1132 & 900 & 1577 & 988 & 857 & 10 & 0 & 0 & 1317\\
$+$ & 190 & 250 & 0 & 730 & 1000 & 3235 & 1132 & 856 & 1487 & 970 & 799 & 18 & 0 & 0 & 1218\\
$+$ & 250 & 320 & 0 & 730 & 1000 & 2231 & 1132 & 799 & 1373 & 939 & 727 & 31 & 0 & 0 & 1108\\
$+$ & 320 & 380 & 0 & 730 & 1000 & 1673 & 1132 & 747 & 1264 & 902 & 663 & 46 & 0 & 0 & 1016\\
$+$ & 380 & 430 & 0 & 730 & 1000 & 1429 & 1132 & 713 & 1198 & 876 & 624 & 61 & 0 & 0 & 931\\
\addlinespace[2pt]
$+$ & 430 & 470 & 0 & 320 & 1000 & 1258 & 1132 & 686 & 1141 & 851 & 592 & 74 & 0 & 0 & 866\\
$+$ & 470 & 520 & 0 & 320 & 1000 & 1134 & 1132 & 662 & 1093 & 829 & 565 & 95 & 0 & 0 & 804\\
$+$ & 520 & 630 & 0 & 320 & 956 & 1133 & 1132 & 661 & 1093 & 828 & 564 & 154 & 0 & 0 & 710\\
$+$ & 630 & 780 & 0 & 320 & 825 & 1133 & 1132 & 661 & 1093 & 828 & 564 & 280 & 0 & 300 & 403\\
$+$ & 780 & 920 & 0 & 320 & 702 & 800 & 800 & 576 & 924 & 739 & 472 & 420 & 0 & 559 & 205\\
\addlinespace[2pt]
$+$ & 430 & 610 & 320 & 520 & 1000 & 1373 & 1132 & 705 & 1180 & 868 & 614 & 142 & 0 & 705 & 353\\
$+$ & 610 & 720 & 320 & 520 & 908 & 993 & 993 & 629 & 1030 & 797 & 529 & 222 & 0 & 610 & 322\\
$+$ & 720 & 800 & 320 & 520 & 813 & 800 & 800 & 576 & 924 & 739 & 472 & 300 & 0 & 556 & 279\\
$+$ & 800 & 920 & 320 & 520 & 761 & 570 & 570 & 488 & 758 & 636 & 383 & 420 & 0 & 492 & 235\\
\addlinespace[2pt]
$+$ & 430 & 750 & 520 & 730 & 1000 & 900 & 698 & 605 & 982 & 771 & 503 & 250 & 0 & 519 & 238\\
$+$ & 750 & 920 & 520 & 730 & 877 & 521 & 521 & 465 & 715 & 607 & 361 & 420 & 0 & 435 & 225\\
\addlinespace[2pt]
$+$ & 920 & 1180 & 0 & 730 & 631 & 295 & 0 & 329 & 473 & 427 & 237 & 680 & 0 & 347 & 0\\
$+$ & 1180 & 1600 & 0 & 730 & 760 & 190 & 0 & 240 & 329 & 307 & 164 & 1100 & 0 & 228 & 0\\
\midrule
$-$ & 0 & 280 & 0 & 730 & 1000 & 6073 & 502 & 251 & 2878 & 1645 & 1304 & 0 & 2257 & 502 & 0\\
$-$ & 280 & 430 & 0 & 730 & 1000 & 2651 & 881 & 441 & 2093 & 1398 & 984 & 0 & 999 & 881 & 0\\
\addlinespace[2pt]
$-$ & 430 & 600 & 0 & 320 & 1000 & 1970 & 1132 & 566 & 1808 & 1277 & 862 & 0 & 784 & 1132 & 0\\
$-$ & 600 & 780 & 0 & 320 & 1000 & 1290 & 1132 & 566 & 1425 & 1084 & 690 & 0 & 519 & 1132 & 0\\
$-$ & 780 & 920 & 0 & 320 & 885 & 961 & 961 & 481 & 1184 & 943 & 578 & 0 & 446 & 980 & 0\\
\addlinespace[2pt]
$-$ & 430 & 620 & 320 & 520 & 1000 & 1800 & 884 & 442 & 1724 & 1238 & 825 & 0 & 679 & 884 & 0\\
$-$ & 620 & 750 & 320 & 520 & 1000 & 1000 & 798 & 399 & 1216 & 962 & 592 & 0 & 535 & 798 & 0\\
$-$ & 750 & 830 & 320 & 520 & 1000 & 808 & 808 & 404 & 1054 & 861 & 517 & 0 & 471 & 743 & 0\\
$-$ & 830 & 920 & 320 & 520 & 820 & 660 & 445 & 223 & 914 & 767 & 450 & 0 & 497 & 568 & 0\\
\addlinespace[2pt]
$-$ & 430 & 750 & 520 & 730 & 1000 & 1187 & 563 & 282 & 1355 & 1045 & 658 & 0 & 563 & 562 & 0\\
$-$ & 750 & 920 & 520 & 730 & 959 & 610 & 510 & 255 & 863 & 731 & 425 & 0 & 460 & 460 & 0\\
\addlinespace[2pt]
$-$ & 920 & 1090 & 0 & 730 & 698 & 500 & 17 & 9 & 744 & 644 & 367 & 0 & 426 & 353 & 0\\
$-$ & 1090 & 1600 & 0 & 730 & 742 & 190 & 0 & 0 & 334 & 312 & 165 & 0 & 271 & 271 & 0\\
% END EIGHT
\bottomrule
\end{tabular}
\endgroup
\end{table}
\FloatBarrier

\subsection{The seventh quotient and the event of a single large label}
\label{sub:seven}

At eight we replaced a set $J$ of large labels by copies of the
pole. At seven we will use two such comparisons together. First
replace $J$, then adjoin one small label to $J$ and repeat the
test. Averaging the second inequality over the choice of the new
label detects how much of the transfer slack lies outside $J$.

A second improvement comes from the event $|B\cap J|=1$. On this
event let $j$ be the unique selected large label. Even when the
scalar sum $S_i$ is close to one, the vector
$\rho_{ij}u_j-u_i$ can have appreciable length. We use it as a
second test direction in \eqref{eq:signed-res}, with coefficient
depending on $1-x_j$. The first two moments of the rounding errors
then have to be supplemented by a third.

\Needspace{7\baselineskip}
\begin{prop}\label{prop:seven}
For $a=7$ take $C=1737/350$ in \eqref{eq:common-cost}. For every
attaining pair and every pole $i$,
\begin{equation}\label{eq:seven-row}
 Y_i\ge212.01q_i\{\log(1+v_i/7)-v_i\log(8/7)\}.
\end{equation}
Consequently Lemma~\ref{lem:rows} holds for $a=7$ in every rank.
\end{prop}

Here $10.5C=52.11$, and $M_0=C+0.68=79/14$. The implication
for Lemma~\ref{lem:rows} uses $L_i=8Y_i/(424q_i)$. We give the
geometric reduction here. Appendix~\ref{sec:seven} gives the
remaining comparisons, including the rational parameters.

\begin{proof}
Keep $J,n,h_j,l_j,d,f,u,t,R,L$ and the signs of
Section~\ref{sub:eight}. Thus $y=\sum_jx_j=7+v$,
$t=d-f=|n-y|$ and $u=d+f$. Write
\[
 D=\sum_j(h_j^2+l_j^2),\qquad P_0=T_i/q_i,\qquad Y=Y_i/q_i .
\]
Suppose \eqref{eq:seven-row} fails. By the logarithmic bound in
Section~\ref{sub:rounded},
\begin{equation}\label{eq:seven-chord}
 \begin{gathered}
 M_0P_0\le Y < (I-Sv)v(1-v)\le\min\{0.496,1.984t\},\\
 I=\frac{212.01}{49}\left(\frac12-\frac1{24}\right),\qquad
 S=\frac{212.01}{49}\left(\frac1{24}-\frac1{256}\right).
 \end{gathered}
\end{equation}
Indeed \eqref{eq:all-caps} with $W=0$ gives the first inequality.
We have $I<1.984$, $S>0.163$ and $\min\{v,1-v\}\le t$.
In particular $7<y<8$.

\stage{Restricting the size of the errors}
By \eqref{eq:nine-slack} and the argument for \eqref{eq:eight-products},
\begin{equation}\label{eq:seven-init}
 \begin{aligned}
 16P_0&\ge u-D+56R,\\
 8\mathbb E_p P_B(h+l)&\le (36/343)(u^2-D)+24uR .
 \end{aligned}
\end{equation}
Here $D\le u/2$. First $u\le2.82$ and $R\le0.026$ by the first
line and \eqref{eq:seven-chord}. Next use the diagonal estimate of
Section~\ref{sub:eight} with $(w,W)=(0.31,0.155)$. It gives
\[
 \begin{aligned}
 Y&\ge 0.31\{D-8\mathbb E_p P_B(h+l)\}+(M_0-0.155)P_0\\
  &\ge 0.3427u-0.03254u^2+(19.20-7.44u)R .
 \end{aligned}
\]
Using $u^2\le2.82u$ and $R\le0.026$ first gives $u\le2.4$.
The coefficient of $R$ is now positive. The quadratic exceeds
$0.496$ at both ends of $[1.74,2.4]$. Thus $u\le1.74$ and
$Y\ge0.286u$. By \eqref{eq:seven-chord}, $d>0$ and $f\le0.75d$.

\stage{A normalization valid on both sides}
Keep the letters $T,K$ for the two second moments in the order
large, small, regardless of the sign. Normalize by $d$, setting
\begin{equation}\label{eq:seven-profile}
 \begin{aligned}
 z&=f/d,& T&=\sum_j h_j^2/d,& K&=\sum_j l_j^2/d,& U&=\sum_j h_j^3/d,\\
 r_h&=(R-L)/d,& r_l&=L/d,& P&=P_0/d,& p_*&=Y/d .
 \end{aligned}
\end{equation}
We also normalize the ordered pair sums
\[
 A=\frac8d\mathbb E_p P_B(h),\qquad
 B_0=\frac8d\mathbb E_p P_B(l),\qquad
 X=\frac{16}d\mathbb E_p\left[\left(\sum_{j\in B}h_j\right)
                                \left(\sum_{k\in B}l_k\right)\right].
\]
All these quantities are nonnegative. By \eqref{eq:seven-init},
\begin{equation}\label{eq:seven-base}
 \begin{gathered}
 d(1+z)\le1.74,\qquad 0\le z\le0.75,\qquad
 16P\ge1+z-T-K+56(r_h+r_l).
 \end{gathered}
\end{equation}
Write $(h,l)=(1,z)$ on the $+$ side and $(h,l)=(z,1)$ on the
$-$ side, so $\sum h_j=dh$, $\sum l_j=dl$. Then
\begin{equation}\label{eq:seven-count}
 \frac{dh^2}{n-1}\le T\le h\min\{1/2,dh\},\qquad
 K\le l\min\{1/2,dl\}.
\end{equation}
Indeed $n\ge6$ since $y>7$ and $t\le1.74$, and $h_i=0$.
For the other $n-1$ labels the Cauchy--Schwarz inequality gives
$(dh)^2=(\sum_j h_j)^2\le(n-1)\sum_j h_j^2=(n-1)dT$.
For the upper bounds use $h_j\le\min\{1/2,dh\}$ and
$l_j\le\min\{1/2,dl\}$.

\stage{Separating the three kinds of pairs}
Put $\pi=8517825/39337984$. For distinct $j,k$, the two changes
$(2,2)$ and $(0,0)$ used in \eqref{eq:direct-pair} give
\[
 8p_{jk}\le4\min\{(8/7)^2-1-s,(7/8)^2-1+s\}+s^2\le\pi ,
 \qquad s=q_j+q_k .
\]
The maximum on $[0,1]$ is at $s=1695/6272$. Consequently
\begin{equation}\label{eq:seven-uniform}
 A\le\pi(dh^2-T),\qquad B_0\le\pi(dl^2-K),\qquad X\le2\pi dz .
\end{equation}
For local bounds let $e=\min\{1/2,dh\}$, $\tau\ge e/(1-e)$,
$a_0=\min\{1,dh\}$, and choose $g\ge0$ with
$x(dh-x)\le g(1-x)$ for $0\le x\le1/2$. Then
\begin{equation}\label{eq:seven-local}
 \begin{aligned}
 A&\le\frac{56a_0-26a_0^2}{343}(dh^2-T)+24g r_h,\\
 B_0&\le\frac{36}{343}(dl^2-K)+24dl r_l,\\
 X&\le\frac8{49}dz+\frac{16}{343}dlT+24d(l\tau r_h+h r_l).
 \end{aligned}
\end{equation}
To prove this, for distinct $i,j,k$ use \eqref{eq:solo-three}
in the argument for \eqref{eq:nine-pair} to obtain
\[
 8p_{jk}\le\tfrac4{49}(1-x_{jk})
     +\tfrac8{343}(1-x_j)(1-x_k)+12(\sigma_j+\sigma_k).
\]
For $j,k\in J$, $1-h_j-h_k\le|\rho_{jk}|$ since the largest
eigenvalue of $u_ju_j^\top+u_ku_k^\top$ is $1+|\rho_{jk}|$.
With $s=h_j+h_k\le a_0$ the first two terms are at most
$(56s-26s^2)/343$, increasing for $0\le s\le1$. Sum against
$h_jh_k$ and use $\sum_j h_j(dh-h_j)\sigma_j\le g(R-L)$.
For two small labels use the constant $36/343$. For a mixed pair
use $(1-x_j)(1-x_k)\le h_j$ when $j\in J$ and $k\notin J$,
and $\sum_jh_j\sigma_j\le\tau(R-L)$. This proves all three bounds.

\stage{The two scalar tests}
Let $\delta=1-8z/7$ and write $(D_*,A_*)=(T,A)$ on the $+$
side and $(K,B_0)$ on the $-$ side. Put
\[
 \mathcal D=w(T+K-A-B_0-X)+(M_0-W)P .
\]
The proof of \eqref{eq:eight-diag}--\eqref{eq:eight-dir} gives
\begin{equation}\label{eq:seven-direction}
 p_*\ge\mathcal D,\qquad
 p_*\ge\mathcal D+[c-(j+w)dD_*]\delta-(j-w)A_* .
\end{equation}
Use $0\le w\le\min\{C/4,2W\}$ in the first test. In the second
also require \eqref{eq:eight-dir-test} and its sign conditions
with $4.53,9.06$ replaced by $C,2C$. Indeed the leverage interval
is now $[1/8,1/7]$, so the factor after normalization is
$\delta\ge0$. In Appendix~\ref{sub:seven-far} these bounds
exclude $t\ge1$. Thus $n=7$ on the $-$ side and $n=8$ on the
$+$ side.

\stage{A replacement with a variable number of copies}
Let $J'$ contain $i$ and replace its labels by eight copies of
the pole. In the proof of \eqref{eq:solo}, the right side now
carries a factor $(8/7)^{8-|J'|}$ by \eqref{calc:geometry-G1}.
After passage to the limit the arithmetic--geometric mean gives
\[
 2p(B\cap J'=\{i\})\le\nu(B\cap J'=\{i\})+b(J'),\qquad
 b(J')=\tfrac18(8/7)^{8-|J'|}.
\]
Consequently \eqref{eq:solo-slack}--\eqref{eq:solo-three} give
\[
 q_i(1-F)\le b(J')+\sum_{j\in J'}\sigma_j,\qquad
 F=\frac1{98}\sum_{\substack{j,k\in J'\\j\ne k}}(1-x_j)(1-x_k).
\]
Since $1\le q_i y+R$, we have
$1-F-yb(J')\le R+y\sum_{j\in J'}\sigma_j$ also when $F>1$.

Apply this first with $J'=J$ on the $+$ side. Next take
$J'=J\cup\{k\}$, $k\notin J$, and sum with weights $l_k$ on
either side. The additional terms in $98F$ are
$2dh(1-l_k)$, and $(1-e)\sum_{j\in J}\sigma_j\le R-L$.
For the $-$ side $b(J\cup\{k\})=1/8$. We get
\begin{equation}\label{eq:seven-low-merge}
 \frac{1-t}{8}-\frac{d^2z^2-dT+2dz(1-K)}{98}
 \le d\left(1+\frac{y}{1-e}\right)r_h+(d+y)r_l .
\end{equation}
For the $+$ side $b(J)=1/8$ and $b(J\cup\{k\})=7/64$.
Write $G=1+y-e$ and
\[
 L_1=\frac{1-z}{8}-\frac{d-T}{98},\qquad
 L_2=dzL_1+\frac{yz}{64}-\frac{d(z-K)}{49}.
\]
The two inequalities are
\begin{equation}\label{eq:seven-high-merge}
 \begin{aligned}
 (1-e)L_1&\le G r_h+(1-e)r_l,\\
 (1-e)L_2&\le dzG r_h+(1-e)(dz+y)r_l .
 \end{aligned}
\end{equation}
In particular the second bound holds at $z=0$, when $K=0$.
The two choices of $J'$ use the same pole and slacks.

\stage{Centering at the upper count}
For the $+$ side we strengthen \eqref{eq:seven-base} to
\begin{equation}\label{eq:seven-center}
 2P\ge\frac{1+z-T-K}{y}
    +\left(\frac y{1.026}-e\right)r_h
    +\left(\frac y{1.026}-1\right)r_l .
\end{equation}
In fact $q_i y\le1+R\le1.026$ by transfer. Let
$k_0=K_i/y=d(1+z-T-K)/y$. Then $0\le k_0\le e$ by
\eqref{eq:seven-base} and $y>7$. Isotropy gives
\[
 \sum_j q_jx_j(1-x_j)-k_0
   =\sum_j(q_j-q_i)x_j(1-x_j-k_0)\ge-e(R-L)-L .
\]
Here $|1-x_j-k_0|\le e$ on $J$ and at most one elsewhere.
Add $R/q_i$ to this bound and use the identity
$2P_0=\sum_j q_jx_j(1-x_j)+R/q_i$.

Finally Appendix~\ref{sub:seven-low} combines \eqref{eq:seven-low-merge}
with the two scalar tests to exclude the $-$ side. On the $+$
side Appendix~\ref{sub:seven-single} derives a third test on
$|B\cap J|=1$. Appendix~\ref{sub:seven-high} combines it with
\eqref{eq:seven-high-merge} and \eqref{eq:seven-center} to exclude
the remaining rows. This contradicts \eqref{eq:seven-chord}.
\end{proof}

\FloatBarrier
\section{The two counts at the seventh quotient}\label{sec:seven}

We complete the proof of Proposition~\ref{prop:seven}. The variables
are those in \eqref{eq:seven-profile}. A useful feature of the
normalization is that we can check closed rectangles reaching $d=0$,
even though $d>0$ at any putative counterexample. The lower side
uses quadratic polynomials. On the upper side we need one further
signed estimate and polynomials of degree at most five in each
of two variables.

\subsection{Excluding the more distant counts}\label{sub:seven-far}

Suppose $1\le t=d(1-z)$. Then $1+z\le d\le1.74$ and $v=t-1$
or $2-t$. By \eqref{eq:seven-chord},
\begin{equation}\label{eq:seven-far-target}
                 dp_*<1.984(t-1)(2-t).
\end{equation}
Take the first test of \eqref{eq:seven-direction} at
$(w,W)=(1.175,0.5875)$ and the second at
\[
 (w,c,j,a',b')=(0,0.21,0.25,0.387,0.42),\qquad
 W=\begin{cases}0.31,&+,\\0,&-.\end{cases}
\]
These satisfy the displayed tests by substitution. Use weights
$0.4,0.6$ respectively. With $A^\circ=A+B_0-A_*$ we obtain
\[
 \begin{aligned}
 p_*\ge{}&0.126\delta+0.47(T+K)-0.15d\delta D_*\\
 &-0.62 A_*-0.47(A^\circ+X)+(M_0-0.235-0.6W)P .
 \end{aligned}
\]
In both cases $0.47(A^\circ+X)\le0.355z$ by
\eqref{eq:seven-uniform} and $d(2+z)\le3.48$. We claim that
\[
 \begin{array}{ll}
 +:& 0.62 A\le0.056(d-T)+56\cdot0.326r_h,\\
 -:& 0.62 B_0\le0.0842(d-K)+56\cdot0.3379r_l .
 \end{array}
\]
For $+$ use coefficients $0.61,0.01$ on the local and uniform bounds
with $a_0=1$ and $g=d-1/2$ in \eqref{eq:seven-local}. For $-$
use $0.453,0.167$ in the same order.

Substitute these bounds, using \eqref{eq:seven-base} with
coefficient $0.326$ or $0.3379$ respectively. On dropping
nonnegative terms we get
\begin{equation}\label{eq:seven-far-line}
 p_*\ge0.4639-0.0842d-0.1611z+D_*(0.2163-0.15d\delta).
\end{equation}
For $+$ the extra margin needed here follows from
$0.0282d\ge0.0119(1+z)+0.0163D_*$, since $D_*\le1/2$.
Multiplying the right hand side by $d$ gives at least
\[
 t\bigl(0.4639-0.0842t+D_*(0.2163-0.15t)\bigr).
\]
Indeed the difference is $dz$ times
\[
 0.3028-0.0842(d+t)+D_*\bigl(0.2163-0.15(t-d/7)\bigr)\ge0
\]
by $0\le D_*\le1/2$ and $t\le d\le1.74$. Finally subtract
$1.984(t-1)(2-t)$ at $D_*=0,1/2$. The resulting quadratics
have positive leading coefficient and negative discriminant.
By affinity in $D_*$ this contradicts \eqref{eq:seven-far-target}.
Hence $t<1$.

\subsection{The lower side}\label{sub:seven-low}

Here $n=7$, $y=7+t$ and $d<1.37$ by adding $t<1$ and
$d(1+z)\le1.74$. Fix a row of Table~\ref{tab:seven-low}.
On its rectangle $[\ell,h_*]\times[u_0,v_0]$ put
\[
 \begin{aligned}
 s&=\min\{h_*v_0,1.74-\ell\},& e_*&=\min\{1/2,s\},&
 \tau&=e_* /(1-e_*),\\
 t_*&=\min\{1,h_*(1-u_0)\},& y_*&=7+t_*.&&
 \end{aligned}
\]
Thus $dz\le s$, $e\le e_*$ and $t\le t_*$. Take weight $\rho$
on the second test of \eqref{eq:seven-direction} with $W=w/2$,
and $1-\rho$ on the first with $(w,W)=(1.24,0.62)$. Put
\[
 \begin{aligned}
 V&=\rho w+(1-\rho)1.24,& J_0&=\rho j+(1-\rho)1.24,\\
 D_0&=\rho(j+w),& \beta&=(M_0-V/2)/16,\\
 k_0&=0.217J_0-0.112m,&
 H&=1.088V-\beta-0.047n_0h_*+\alpha\ell/98 .
 \end{aligned}
\]
Then
\[
 p_*\ge V(T+K-A-X)-J_0B_0+(\rho c-D_0dK)\delta+16\beta P .
\]

\stage{Paying for the pair sums}
Equations \eqref{eq:seven-uniform} and \eqref{eq:seven-local} imply
\[
 \begin{aligned}
 VA&\le 0.088V(dz^2-T)+12Vs^2r_h,\\
 J_0B_0&\le k_0(d-K)+24mh_*r_l,\\
 VX&\le (0.434V-0.270n_0)dz+0.047n_0h_*T+
                24n_0(h_*\tau r_h+s r_l).
 \end{aligned}
\]
For the first line take $g=(dz)^2/2$, since
$x(dz-x)\le(dz)^2/4$ and $1-x\ge1/2$. For the last two take
coefficients $m,n_0$ respectively on the local estimates and
$J_0-m,V-n_0$ on the uniform ones. By \eqref{eq:seven-low-merge}
we also have
\[
 \frac{1-t}{8}-\frac{dz(s+2-2K)-\ell T}{98}
 \le h_*\left(1+\frac{y_*}{1-e_*}\right)r_h+(h_*+y_*)r_l .
\]
The table satisfies the tests of \eqref{eq:seven-direction},
$0\le\rho\le1$, $0\le w\le1.24$, $0\le m\le J_0$,
$0\le n_0\le V$, $\alpha,\beta,H\ge0$ and
\[
 \begin{aligned}
 12Vs^2+24n_0h_*\tau+\alpha h_*(1+y_* /(1-e_*))&\le56\beta,\\
 24(mh_*+n_0s)+\alpha(h_*+y_*)&\le56\beta .
 \end{aligned}
\]
Use the preceding replacement inequality with coefficient
$\alpha$ and \eqref{eq:seven-base} with coefficient $\beta$.
These last two tests permit us to drop the remaining multiples
of $r_h,r_l$. The coefficient of $T$ is $H$, so
\eqref{eq:seven-count} permits $T$ to be replaced by $dz^2/6$.

\stage{The final quadratic}
We have proved $p_*\ge\mathcal L$, where
\begin{equation}\label{eq:seven-low-L}
 \begin{aligned}
 \mathcal L={}&\rho c\delta+\beta(1+z)-k_0d
              + (H/6-0.088V)dz^2-(0.434V-0.270n_0)dz\\
  &+\alpha\left(\frac{1-t}{8}-\frac{dz(s+2)}{98}\right)\\
  &+K\left(V-D_0d\delta+k_0-\beta+\frac{2\alpha dz}{98}\right).
 \end{aligned}
\end{equation}
On the other hand \eqref{eq:seven-chord} gives
$p_*<\mathcal U=1.984(1-z)-(2.147-0.163t_*)d(1-z)^2$.
The difference is separately affine in $d,K$. At
$d\in\{\ell,h_*\}$, $K\in\{0,\min(1/2,h_*)\}$ test the
quadratic $\mathcal L-\mathcal U$ on $[u_0,v_0]$ exactly as for
Table~\ref{tab:eight}. All 132 tests are nonnegative.
The eight strips in Table~\ref{tab:seven-low} cover the closed
rectangle $[0,1.37]\times[0,0.75]$. This rules out the lower side.

\begin{table}[!ht]
\centering
\caption{The lower side at seven. Divide every entry by $10^5$.
The first four columns describe a rectangle. The next six specify
the convex combination, and the last three give the weights
on the local bounds and the replacement.}\label{tab:seven-low}
\begingroup
\footnotesize\setlength{\tabcolsep}{2.65pt}
\begin{tabular}{@{}rrrr rrrrrr rrr@{}}
\toprule
$\ell$ & $h_*$ & $u_0$ & $v_0$ & $\rho$ & $j$ & $w$ & $c$ &
$a'$ & $b'$ & $m$ & $n_0$ & $\alpha$\\
\midrule
% BEGIN SEVEN LOW
0 & 35000 & 0 & 75000 & 100000 & 571210 & 82093 & 137072 & 176515 & 300198 & 0 & 0 & 237834\\
\addlinespace[2pt]
35000 & 55000 & 0 & 16800 & 100000 & 249936 & 124000 & 101239 & 146785 & 213386 & 0 & 0 & 217020\\
35000 & 55000 & 16800 & 43400 & 100000 & 222038 & 101441 & 95849 & 141352 & 201031 & 0 & 0 & 224470\\
35000 & 55000 & 43400 & 75000 & 100000 & 169881 & 58913 & 83771 & 128279 & 173908 & 737 & 0 & 236874\\
\addlinespace[2pt]
55000 & 70000 & 0 & 22000 & 100000 & 158413 & 124000 & 80675 & 124727 & 167072 & 0 & 113844 & 159177\\
55000 & 70000 & 22000 & 29600 & 100000 & 149905 & 107757 & 78255 & 121892 & 161757 & 0 & 107755 & 151656\\
55000 & 70000 & 29600 & 36800 & 100000 & 133418 & 88892 & 73229 & 115843 & 150803 & 0 & 88890 & 154997\\
55000 & 70000 & 36800 & 48000 & 100000 & 133418 & 85106 & 73229 & 115843 & 150803 & 11669 & 0 & 200184\\
55000 & 70000 & 48000 & 75000 & 100000 & 118745 & 66288 & 68332 & 109737 & 140236 & 39162 & 0 & 148936\\
\addlinespace[2pt]
70000 & 80000 & 0 & 29200 & 96764 & 118745 & 118745 & 68332 & 109737 & 140236 & 7529 & 96787 & 125541\\
70000 & 80000 & 29200 & 36600 & 100000 & 104869 & 101091 & 63277 & 103210 & 129424 & 15190 & 101089 & 95142\\
70000 & 80000 & 36600 & 41600 & 100000 & 94112 & 85687 & 59031 & 97550 & 120417 & 20095 & 85685 & 90856\\
70000 & 80000 & 41600 & 47400 & 100000 & 88268 & 76694 & 56590 & 94222 & 115268 & 26098 & 76692 & 77617\\
70000 & 80000 & 47400 & 56800 & 100000 & 83361 & 66984 & 54461 & 91275 & 110794 & 35959 & 66982 & 53136\\
70000 & 80000 & 56800 & 75000 & 100000 & 59022 & 54466 & 42652 & 74154 & 86238 & 42323 & 0 & 130994\\
\addlinespace[2pt]
80000 & 90000 & 0 & 30000 & 86852 & 105685 & 105685 & 63587 & 103617 & 130084 & 18553 & 108091 & 77793\\
80000 & 90000 & 30000 & 35600 & 92761 & 105685 & 105685 & 63587 & 103617 & 130084 & 24350 & 107009 & 51447\\
80000 & 90000 & 35600 & 38600 & 95990 & 100256 & 100256 & 61493 & 100852 & 125633 & 27307 & 101206 & 42945\\
80000 & 90000 & 38600 & 41000 & 97560 & 94368 & 94368 & 59136 & 97692 & 120639 & 29585 & 95089 & 38729\\
80000 & 90000 & 41000 & 43200 & 98854 & 89976 & 89976 & 57314 & 95215 & 116793 & 31684 & 90364 & 34302\\
80000 & 90000 & 43200 & 45600 & 100000 & 86111 & 86111 & 55663 & 92945 & 113319 & 33992 & 86109 & 28754\\
80000 & 90000 & 45600 & 48600 & 100000 & 79880 & 79880 & 52904 & 89093 & 107531 & 36781 & 79878 & 24094\\
80000 & 90000 & 48600 & 53600 & 100000 & 74092 & 74092 & 50224 & 85284 & 101934 & 41619 & 74090 & 10583\\
80000 & 90000 & 53600 & 75000 & 100000 & 62331 & 62331 & 44395 & 76764 & 89835 & 38213 & 41840 & 43596\\
\addlinespace[2pt]
90000 & 95000 & 0 & 37200 & 83500 & 74510 & 74510 & 50421 & 85567 & 102346 & 28622 & 82674 & 53532\\
90000 & 95000 & 37200 & 45200 & 85163 & 59022 & 59022 & 42652 & 74154 & 86238 & 35848 & 68660 & 38594\\
90000 & 95000 & 45200 & 51600 & 85858 & 52531 & 52531 & 39091 & 68725 & 78909 & 41758 & 62636 & 20816\\
90000 & 95000 & 51600 & 75000 & 88485 & 46753 & 46753 & 35747 & 63512 & 72057 & 34032 & 55646 & 17840\\
\addlinespace[2pt]
95000 & 105000 & 0 & 39200 & 80895 & 59022 & 59022 & 42652 & 74154 & 86238 & 34968 & 71434 & 29065\\
95000 & 105000 & 39200 & 48400 & 71990 & 46753 & 9536 & 35747 & 63512 & 72057 & 40723 & 41596 & 42420\\
95000 & 105000 & 48400 & 68800 & 79301 & 41611 & 28308 & 32620 & 58533 & 65673 & 34316 & 48114 & 22320\\
95000 & 105000 & 68800 & 75000 & 87562 & 26110 & 26110 & 22196 & 41185 & 44533 & 33685 & 38284 & 40045\\
\addlinespace[2pt]
105000 & 137000 & 0 & 75000 & 71693 & 29337 & 0 & 24503 & 45127 & 49195 & 33679 & 35099 & 23996\\
% END SEVEN LOW
\bottomrule
\end{tabular}
\endgroup
\end{table}
\FloatBarrier

\subsection{The signed estimate for one large label}\label{sub:seven-single}

We now have the $+$ sign and $n=8$. The expense $Y$ is the
same for all the following tests. In this subsection write $A_B$
for the frame operator denoted by $A$ in \eqref{eq:signed-res}.
Let
\[
 N_B=|B\cap J|,\qquad E_B=\sum_{j\in B}h_j,\qquad F_B=\sum_{k\in B}l_k.
\]
For $j\in J$ use
\[
 w_j=\rho_{ij}u_j-u_i,\qquad
 Z_j(B)=\sum_{k\in B\setminus J}\langle w_j,u_k\rangle^2 .
\]
Then $w_j\perp u_j$, $\langle u_i,w_j\rangle=-h_j$ and
$\|w_j\|^2=h_j$. In particular
\begin{equation}\label{eq:seven-Z}
 \mathbb E_p[\xi_j Z_j]\le1.5q_j h_j
\end{equation}
by summing $p_{jk}\le1.5q_jq_k$ over $k\ne j$ with weights
$\langle w_j,u_k\rangle^2$ and using isotropy.

\stage{A test depending on the selected error}
Take parameters $\sigma,\mu\ge0$ and $b>0$. Put
\[
 \begin{array}{ll}
 a=2\sigma+2\mu-3.5\sigma^2,& v_0=\sigma^2-5\sigma\mu-2.5\mu^2,\\
 b_1=2\sigma+\mu/b,& b_2=\sigma^2+\mu\sigma/b,\\
 r_1=\mu b,&r_2=\mu^2+\mu b\sigma .
 \end{array}
\]
Here $a,b$ are local real parameters. Set
\[
 \alpha(x)=C(ax^2+v_0x^3),\qquad
 \beta(x)=C(b_1x+b_2x^2),\qquad
 \gamma(x)=C(r_1x+r_2x^2).
\]
Assume $a-1.5r_1+(v_0-1.5r_2)x\ge0$ at $x=0,e$.
Thus $\alpha(x)\ge1.5x\gamma(x)\ge0$ throughout $[0,e]$.

When $N_B=1$ with selected label $j$ and $x=h_j$, we claim
\begin{equation}\label{eq:seven-sole}
 CR_i^*\ge\alpha(x)-\beta(x)F_B-\gamma(x)Z_j(B).
\end{equation}
In \eqref{eq:signed-res} use $s u_i+\lambda w_j$ with
$s=-\sigma x$, $\lambda=\mu x$. Since
$\langle A_Bu_i,u_i\rangle=1-x+F_B$, the expression on the
right in \eqref{eq:signed-res} is
\[
 \begin{aligned}
 &-2sx-(3.5-x)s^2+
       \bigl[2(1+2.5s)\lambda-2.5\lambda^2\bigr]x\\
 &\quad +(2s-s^2)F_B-\lambda^2Z_j(B)
       +2(1-s)\lambda\langle A_Bu_i,w_j\rangle .
 \end{aligned}
\]
The first line is $\alpha(x)/C$. The last inner product has
absolute value at most $\sqrt{F_B Z_j(B)}$. Use
$2\sqrt{F_B Z_j(B)}\le F_B/b+bZ_j(B)$ to get
\eqref{eq:seven-sole}. This also treats $j=i$, when $x=0$.

\stage{Combining all three events}
Use a directional test as in \eqref{eq:seven-direction} with
$w=0$, and set
\[
 \eta=c-jdT-Cd(aT+v_0U),\qquad -\eta\le C\Phi_*(dz) .
\]
The inequality is a condition on the test. In the next display
$j$ is the directional coefficient and $k$ indexes the labels.
Define
\[
 \begin{aligned}
 U_B={}&\eta(N_B-1)-jP_B(h)\\
 &+\sum_{k\in B\cap J}
    \bigl(\alpha(h_k)-\beta(h_k)F_B-\gamma(h_k)Z_k(B)\bigr).
 \end{aligned}
\]
We have $U_B\le CR_i^*$, and $U_B\le W(S_i-1)$ when $i\in B$.
We check the three possibilities.
\begin{itemize}[leftmargin=1.7em,itemsep=3pt]
\item If $N_B=0$, then $S_i=F_B\le dz\le1$, since
$d(1+z)\le1.74$ and $z\le0.75$. Use the decrease of $\Phi_*$
up to one and the condition on $-\eta$.
\item If $N_B=1$, use \eqref{eq:seven-sole}. When $i\in B$
the only large label is $i$ and $U_B=0$.
\item If $N_B\ge2$, then $(N_B-1)dT\ge\sum_{k\in B}h_k^2$
and $(N_B-1)Cd(aT+v_0U)\ge\sum_{k\in B\cap J}\alpha(h_k)$.
Thus $U_B\le c(N_B-1)-j E_B^2$. The two bounds follow from
the repeated-label case of \eqref{eq:eight-dir} with the
constants of \eqref{eq:seven-direction}.
\end{itemize}
Averaging as in \eqref{eq:all-caps} gives
$p_*\ge (8/d)\mathbb E_p U_B+(M_0-W)P$.
By the leverage interval and \eqref{eq:seven-Z},
\[
 \frac8d\sum_{k\in J}\mathbb E_p
   [\xi_k\{\alpha(h_k)-\gamma(h_k)Z_k\}]
 \ge C\{(a-1.5r_1)T+(v_0-1.5r_2)U\}.
\]
Also $(8/d)\mathbb E_p E_B F_B=X/2$ and
\[
 \frac8d\mathbb E_p\bigg[F_B\sum_{k\in B}h_k^2\bigg]\le\pi dzT
\]
by the pair estimate in \eqref{eq:seven-uniform}.
Finally $8\mathbb E_p(N_B-1)/d$ belongs to
$[\delta,\delta']$, where $\delta'=8/7-z$, since
$\mathbb E_p S_i=1$. We have proved
\begin{equation}\label{eq:seven-signed}
 \begin{aligned}
 p_*\ge{}&(M_0-W)P-jA+\min\{\eta\delta,\eta\delta'\}\\
 &+C\{(a-1.5r_1)T+(v_0-1.5r_2)U-b_1 X/2-b_2\pi dzT\}.
 \end{aligned}
\end{equation}
The coefficient of the mixed term now depends on the size of the
selected large error. This is where the third moment enters.

\subsection{The upper side}\label{sub:seven-high}

The remaining comparison is affine in two moments once the
parameters of the signed test have been chosen. We first record
the allowed range of those moments.

\stage{The third moment and its scale}
For $j,k\in J\setminus\{i\}$, $j\ne k$, we have
$(h_j-h_k)^2(d-h_j-h_k)\ge0$. Sum over these pairs, including
the vanishing diagonal. With $g_j=h_j(d-h_j)$ this gives
$7\sum h_jg_j\ge d\sum g_j$. Therefore
\begin{equation}\label{eq:seven-third}
 T^2\le U\le eT,\qquad 7U\le 8dT-d^2 .
\end{equation}
For the lower bound take the probability weights $h_j/d$.
The mean of $h_j$ is $T$ and its second moment is $U$, so
$U-T^2$ is a variance. The upper bound uses $h_j\le e$.
Set
\[
 s=\begin{cases}d,&\text{in strips ending at or below }1/2,\\
                 1,&\text{in the remaining strips},\end{cases}
 \qquad (D,E,H,V)=(d/s,e/s,T/s,U/s^2).
\]
Thus $(D,E)=(1,1)$ or $(d,1/2)$ respectively. In the first
regime the definitions $D=E=1$ extend to $d=0$ without division.
The moment conditions are now
\begin{equation}\label{eq:seven-scaled}
 D/7\le H\le E,\qquad 0\le K\le dz^2,\qquad
 H^2\le V\le EH,\qquad 7V\le8DH-D^2 .
\end{equation}

\stage{Reading the table}
In Table~\ref{tab:seven-high}, the first two columns are the
right endpoint $d_*$ of a strip and the endpoint value $g_*$ of
a continuous piecewise affine function $g(d)$. Start at $(0,0)$.
Within a strip $z_*$ lists the successive upper endpoints,
starting from $z=0$ and ending at $0.75$. Each active rectangle
specifies a convex combination of one or two bounds with weights
$\theta$. For a row of type D use the diagonal test with
$j=w$, $W=w/2$. Type R uses the second test in
\eqref{eq:seven-direction}. Type S uses \eqref{eq:seven-signed}
with $w=0$ and $\mu=m/s$. All the required slope and
discriminant conditions are checked with these choices.

Each bound has the form
\begin{equation}\label{eq:seven-price}
 p_*\ge B(H)+w(K-B_0)-jA-x X/s+p_0P,\qquad p_0=M_0-W ,
\end{equation}
where $B$ is affine in $H$. For D and R take $x=sw$ and
\[
 \begin{array}{ll}
 \mathrm{D}: & B(H)=wT,\\
 \mathrm{R}: & B(H)=wT+[c-(j+w)dT]\delta .
 \end{array}
\]
For S the choice of $m$ permits $\mu$ to grow as $d$ tends to
zero. All coefficients needed for the check stay bounded. Put
\[
 \begin{array}{ll}
 a_0=(2\sigma-3.5\sigma^2)s+2m,&
 v_1=\sigma^2s^2-5\sigma ms-2.5m^2,\\
 R_1=mb,&R_2=m^2+mb\sigma s,\\
 B_1=2\sigma s+m/b,&B_2=\sigma^2s+m\sigma/b .
 \end{array}
\]
These are $sa,s^2v_0,sr_1,s^2r_2,sb_1,sb_2$ in order.
Require $b>0$, $\sigma,m\ge0$, and for $u=0,E$ check
\[
   1.5(R_1+R_2u)\le a_0+v_1u\le B_* .
\]
In particular $0\le a_0H+v_1V\le B_*H$ by \eqref{eq:seven-scaled}.
The flag $\nu$ determines which of the following conditions to use.
\[
 \begin{array}{c|l|l}
 \nu & \Omega &\text{conditions}\\\hline
 1&1-d\delta &(js+CB_*)dE\le c\\
 0&1-d\delta'&jsdE\le c,\qquad
       B_*dE(2.5+dz)\le(1-dz)^2 .
 \end{array}
\]
For $\nu=1$ these imply $\eta\ge0$. For $\nu=0$ bound
$c-jsdH$ from below by zero and charge the nonnegative
$Cd(a_0H+v_1V)$ at $\delta'$. This gives a lower bound on the
minimum in \eqref{eq:seven-signed} for either sign of $\eta$,
and also ensures $-\eta\le C\Phi_*(dz)$.

For S use $x=CB_1/2$ and
\begin{equation}\label{eq:seven-affine}
 \begin{aligned}
 B(H)={}&(c-jdT)\delta\\
 &+C\{\Omega(a_0H+v_1V_*)-1.5(R_1H+R_2V_*)-B_2\pi dzH\}.
 \end{aligned}
\end{equation}
If $\kappa=0$ take $V_*=(8DH-D^2)/7$ and check
$\Omega v_1-1.5R_2\le0$. If $\kappa=1,2$ set $\lambda=\kappa/4$,
take $V_*=2\lambda H-\lambda^2$ and check the reverse sign.
Thus the substitution decreases the lower bound by
\eqref{eq:seven-scaled}. This proves \eqref{eq:seven-price}
in all cases.

\stage{Using both replacements}
Average $B,w,j,x,p_0$ with weights $\theta$ on the rectangle.
Write $F=(56a_0'-26(a_0')^2)/343$, $a_0'=\min(d,1)$.
For every endpoint pair $(d,g)$ in the table we have
$(d+g)^2\le4g$ or both $d\ge3/4$ and $d-1/2\le g$.
As in Table~\ref{tab:eight}, these conditions imply the required
peak bound for $g$. For fixed $x'\in[0,1/2]$ the inequality
$x'(d-x')\le g(d)(1-x')$ then holds by linear interpolation
throughout the strip.

Substitute \eqref{eq:seven-local} for $A$,
\eqref{eq:seven-uniform} for $B_0,X$ and \eqref{eq:seven-center}
for $P$ in \eqref{eq:seven-price}. We obtain
\[
 2p_*\ge2B_*'+p_0(1+z-T-K)/y+\alpha r_h+\beta r_l ,
\]
where
\[
 \begin{aligned}
 B_*'&=B(H)+wK-jF(d-T)-w\pi(dz^2-K)-2x\pi Dz,\\
 \alpha&=p_0(y/1.026-e)-48jg,\qquad
 \beta=p_0(y/1.026-1).
 \end{aligned}
\]
Using $G,L_1,L_2$ from \eqref{eq:seven-high-merge}, put
\[
 V_0=\frac{G\beta-(1-e)\alpha}{\gamma},
 \qquad U_0=y(1-e)\alpha-dzV_0 .
\]
Here $\gamma$ is the integer $1$ or $2$ in the table.
We check $U_0,V_0\ge0$. Multiply the two inequalities in
\eqref{eq:seven-high-merge} by $U_0,V_0$ respectively and
divide by $1-e$. Since $V_0\le G\beta-(1-e)\alpha$,
\[
          U_0L_1+V_0L_2\le yG(\alpha r_h+\beta r_l).
\]
Thus to contradict \eqref{eq:seven-chord} at $v=1-t$ it suffices
to check the single polynomial inequality
\begin{equation}\label{eq:seven-final}
 \begin{aligned}
 0\le{}&2yG\{B_*'-(I-S+St)(1-z)(1-t)\}\\
       &+Gp_0(1+z-T-K)+U_0L_1+V_0L_2 .
 \end{aligned}
\end{equation}

\stage{A closed-rectangle check}
The right side is affine separately in $H,K$. Take
$H\in\{D/7,E\}$ and $K\in\{0,dz^2\}$. Each strip lies on
one side of both $d=1/2$ and $d=1$, using its own formulas
at a shared boundary. All sign tests and the four resulting
polynomials in $d,z$ have degree at most five in each variable.
For clarity, the following is one way to check their signs
using only rational arithmetic.

Map the rectangle affinely from $[0,1]^2$ and expand a test
as $\sum c_{kl}u^k v^l$. For $0\le i,j\le5$ form
\[
  b_{ij}=\sum_{k\le i,\ l\le j} c_{kl}
       \frac{\binom ik\binom jl}{\binom5k\binom5l}.
\]
These are the coefficients in the product Bernstein basis
of bidegree $(5,5)$, by the binomial theorem. Every $b_{ij}$
is nonnegative, which suffices also on the four edges. For
the 168 corner tests in \eqref{eq:seven-final} all exceed $0.0038$.
Equivalently one may clear positive denominators after substituting
$u=x/(1+x),\,v=y'/(1+y')$ and check the resulting power
coefficients, using continuity at the two upper endpoints.
The 16 strips cover $0\le d\le1.74$. Of the 43 rectangles,
one is excluded by \eqref{eq:seven-base}. The remaining 42 use
53 bounds. This completes the proof of Proposition~\ref{prop:seven}.

\stage{One entry of the upper table}
For example, let $0.48\le d\le0.50$ and $0.15\le z\le0.22$.
Use $s=d$, $D=E=1$, and interpolate $g$ between $0.0778$
and $0.0858$. The two lines ending at $z_*=0.22$ have common
parameters
\[
        (j,W,c,a',b')=(1.534,0.7785,0.6797,0.9562,1.3025).
\]
Take weight $0.8$ on the signed test with
$(\sigma,m,b)=(0.25,0.018,0.23)$ and $0.2$ on the directional
test with $w=1.24$. The flags $\nu=0,\kappa=2$ select
$\Omega=1-d\delta'$ and $V_*=H-1/4$, respectively.
Thus the four corners in \eqref{eq:seven-final} use
$H=1/7,1$ and $K=0,dz^2$.

\begin{table}[!ht]
\centering
\caption{The upper side at seven for $0\le d\le1/2$. The entries $\gamma$, type,
$\nu$ and $\kappa$ are unscaled. Divide the remaining numbers
by $10^4$. A blank first group continues the same rectangle.
Here $s=d$ and $D=E=1$.}\label{tab:seven-high}
\begingroup
\fontsize{8.5}{10.9}\selectfont\setlength{\tabcolsep}{2.1pt}
\begin{tabular}{@{}rrrr rc rrrrrr rrrrrr@{}}
\toprule
$d_*$ & $g_*$ & $z_*$ & $\gamma$ & $\theta$ & Type &
$w$ & $j$ & $W$ & $c$ & $a'$ & $b'$ & $\sigma$ & $m$ & $b$ &
$\nu$ & $\kappa$ & $B_*$\\
\midrule
% BEGIN SEVEN SMALL
1500 & 61 & 1850 & 1 & 10000 & S &  & 141800 & 10579 & 10381 & 10998 & 18706 & 1080 & 2530 & 3080 & 1 & 0 & 5323\\
1500 & 61 & 7500 & 1 & 10000 & S &  & 147780 & 10595 & 10405 & 11000 & 18742 & 1020 & 2220 & 4040 & 1 & 0 & 4692\\
\addlinespace[1.5pt]
2500 & 180 & 1600 & 1 & 10000 & S &  & 67040 & 10110 & 9728 & 10904 & 17758 & 1680 & 1830 & 2960 & 1 & 0 & 4254\\
2500 & 180 & 7500 & 1 & 10000 & S &  & 63640 & 10063 & 9665 & 10891 & 17665 & 1510 & 1630 & 4060 & 1 & 0 & 3816\\
\addlinespace[1.5pt]
3100 & 287 & 1300 & 1 & 10000 & S &  & 45290 & 9710 & 9189 & 10774 & 16945 & 1860 & 1180 & 3110 & 1 & 0 & 3138\\
3100 & 287 & 7500 & 1 & 10000 & S &  & 44010 & 9675 & 9143 & 10761 & 16875 & 1650 & 1220 & 3940 & 1 & 0 & 3168\\
\addlinespace[1.5pt]
3600 & 400 & 1200 & 1 & 10000 & S &  & 34810 & 9362 & 8732 & 10625 & 16235 & 2110 & 700 & 2720 & 1 & 0 & 2359\\
3600 & 400 & 7500 & 1 & 10000 & S &  & 35340 & 9383 & 8760 & 10635 & 16280 & 1900 & 650 & 3680 & 1 & 0 & 2214\\
\addlinespace[1.5pt]
4070 & 529 & 1200 & 1 & 10000 & S &  & 26670 & 8934 & 8185 & 10397 & 15361 & 2440 & 360 & 2250 & 1 & 0 & 1859\\
4070 & 529 & 7500 & 1 & 10000 & S &  & 27500 & 8987 & 8252 & 10428 & 15470 & 2110 & 330 & 3470 & 1 & 0 & 1744\\
\addlinespace[1.5pt]
4490 & 665 & 1150 & 1 & 10000 & S &  & 19490 & 8324 & 7435 & 9993 & 14120 & 2240 & 170 & 1780 & 1 & 0 & 1572\\
4490 & 665 & 7500 & 1 & 10000 & S &  & 21380 & 8517 & 7668 & 10130 & 14510 & 2050 & 160 & 3130 & 1 & 0 & 1506\\
\addlinespace[1.5pt]
4800 & 778 & 1050 & 1 & 10000 & S &  & 17500 & 8089 & 7154 & 9813 & 13642 & 2610 & 510 & 1440 & 0 & 0 & 2382\\
4800 & 778 & 1800 & 1 & 10000 & S &  & 15730 & 7844 & 6866 & 9613 & 13146 & 2050 & 0 & 10000 & 1 & 2 & 1359\\
4800 & 778 & 7500 & 1 & 10000 & S &  & 17700 & 8114 & 7184 & 9833 & 13694 & 1900 & 0 & 10000 & 1 & 2 & 1301\\
\addlinespace[1.5pt]
5000 & 858 & 1100 & 1 & 10000 & S &  & 15240 & 7770 & 6779 & 9549 & 12994 & 2720 & 410 & 1330 & 0 & 0 & 2246\\
5000 & 858 & 1500 & 1 & 10000 & S &  & 15210 & 7764 & 6773 & 9544 & 12984 & 2690 & 210 & 1850 & 0 & 0 & 1873\\
5000 & 858 & 2200 & 1 & 8000 & S &  & 15340 & 7785 & 6797 & 9562 & 13025 & 2500 & 180 & 2300 & 0 & 2 & 1802\\
 &  &  &  & 2000 & R & 12400 & 15340 & 7785 & 6797 & 9562 & 13025 &  &  &  &  &  & \\
5000 & 858 & 7500 & 1 & 10000 & S &  & 14690 & 7680 & 6676 & 9471 & 12815 & 1580 & 0 & 10000 & 1 & 2 & 1206\\
% END SEVEN SMALL
\bottomrule
\end{tabular}
\endgroup
\end{table}
\FloatBarrier

\begin{table}[!ht]
\ContinuedFloat
\centering
\caption[]{The upper side at seven, continued for $1/2\le d\le1.74$.
Start at $(d,g)=(0.5,0.0858)$, and use $s=1$, $D=d$ and $E=1/2$.
The units are unchanged. The final rectangle is empty by $d(1+z)\le1.74$.}
\begingroup
\fontsize{8.5}{10.9}\selectfont\setlength{\tabcolsep}{2.1pt}
\begin{tabular}{@{}rrrr rc rrrrrr rrrrrr@{}}
\toprule
$d_*$ & $g_*$ & $z_*$ & $\gamma$ & $\theta$ & Type &
$w$ & $j$ & $W$ & $c$ & $a'$ & $b'$ & $\sigma$ & $m$ & $b$ &
$\nu$ & $\kappa$ & $B_*$\\
\midrule
% BEGIN SEVEN LARGE
5300 & 989 & 1200 & 1 & 10000 & S &  & 13340 & 7442 & 6404 & 9256 & 12336 & 2860 & 460 & 1340 & 0 & 0 & 3831\\
5300 & 989 & 1550 & 1 & 10000 & S &  & 13820 & 7531 & 6505 & 9338 & 12514 & 2660 & 420 & 1850 & 0 & 0 & 3736\\
5300 & 989 & 2100 & 1 & 8000 & S &  & 14060 & 7573 & 6553 & 9376 & 12600 & 2500 & 380 & 2230 & 0 & 1 & 3630\\
 &  &  &  & 2000 & R & 12400 & 14060 & 7573 & 6553 & 9376 & 12600 &  &  &  &  &  & \\
5300 & 989 & 7500 & 1 & 8000 & S &  & 14380 & 7629 & 6617 & 9426 & 12711 & 2220 & 0 & 10000 & 0 & 1 & 2962\\
 &  &  &  & 2000 & R & 12400 & 14380 & 7629 & 6617 & 9426 & 12711 &  &  &  &  &  & \\
\addlinespace[1.5pt]
5750 & 1212 & 1450 & 1 & 10000 & S &  & 11370 & 7030 & 5943 & 8857 & 11512 & 2680 & 420 & 1560 & 0 & 0 & 3742\\
5750 & 1212 & 1900 & 1 & 7900 & S &  & 11940 & 7158 & 6085 & 8985 & 11768 & 2670 & 420 & 1780 & 0 & 0 & 3739\\
 &  &  &  & 2100 & R & 11940 & 11940 & 7158 & 6085 & 8985 & 11768 &  &  &  &  &  & \\
5750 & 1212 & 6900 & 1 & 7990 & S &  & 12410 & 7257 & 6196 & 9082 & 11968 & 2340 & 0 & 10000 & 0 & 1 & 3038\\
 &  &  &  & 2010 & R & 12400 & 12410 & 7257 & 6196 & 9082 & 11968 &  &  &  &  &  & \\
5750 & 1212 & 7500 & 1 & 10000 & D & 0 &  &  &  &  &  &  &  &  &  &  & \\
\addlinespace[1.5pt]
6500 & 1668 & 1450 & 1 & 10000 & S &  & 8200 & 6135 & 4987 & 7891 & 9759 & 2490 & 380 & 1810 & 0 & 0 & 3626\\
6500 & 1668 & 2000 & 1 & 10000 & S &  & 9110 & 6428 & 5294 & 8222 & 10329 & 2590 & 0 & 10000 & 0 & 1 & 3168\\
6500 & 1668 & 5950 & 1 & 7430 & S &  & 9720 & 6607 & 5484 & 8417 & 10678 & 2500 & 0 & 10000 & 0 & 1 & 3125\\
 &  &  &  & 2570 & R & 9720 & 9720 & 6607 & 5484 & 8417 & 10678 &  &  &  &  &  & \\
6500 & 1668 & 7500 & 1 & 10000 & D & 2500 &  &  &  &  &  &  &  &  &  &  & \\
\addlinespace[1.5pt]
7600 & 2600 & 3200 & 1 & 8770 & R & 12400 & 12400 & 7256 & 6194 & 9080 & 11964 &  &  &  &  &  & \\
 &  &  &  & 1230 & D & 12400 &  &  &  &  &  &  &  &  &  &  & \\
7600 & 2600 & 4900 & 1 & 10000 & S &  & 6690 & 5561 & 4405 & 7211 & 8665 & 1790 & 0 & 10000 & 0 & 1 & 2619\\
7600 & 2600 & 7500 & 2 & 10000 & R & 7030 & 7030 & 5700 & 4544 & 7380 & 8929 &  &  &  &  &  & \\
\addlinespace[1.5pt]
8800 & 3800 & 4050 & 1 & 7660 & R & 4420 & 4420 & 4415 & 3312 & 5750 & 6565 &  &  &  &  &  & \\
 &  &  &  & 2340 & D & 12400 &  &  &  &  &  &  &  &  &  &  & \\
8800 & 3800 & 4750 & 1 & 7770 & R & 1950 & 1950 & 2521 & 1706 & 3194 & 3406 &  &  &  &  &  & \\
 &  &  &  & 2230 & D & 12400 &  &  &  &  &  &  &  &  &  &  & \\
8800 & 3800 & 7500 & 2 & 8940 & R & 5420 & 5420 & 4969 & 3830 & 6472 & 7568 &  &  &  &  &  & \\
 &  &  &  & 1060 & D & 12400 &  &  &  &  &  &  &  &  &  &  & \\
\addlinespace[1.5pt]
10000 & 5000 & 4700 & 2 & 6550 & R & 0 & 4610 & 4526 & 3415 & 5898 & 6766 &  &  &  &  &  & \\
 &  &  &  & 3450 & D & 12400 &  &  &  &  &  &  &  &  &  &  & \\
10000 & 5000 & 7500 & 2 & 10000 & D & 3000 &  &  &  &  &  &  &  &  &  &  & \\
\addlinespace[1.5pt]
12250 & 7250 & 6400 & 2 & 10000 & D & 2600 &  &  &  &  &  &  &  &  &  &  & \\
12250 & 7250 & 7500 & 2 & 10000 & D & 1000 &  &  &  &  &  &  &  &  &  &  & \\
\addlinespace[1.5pt]
17400 & 12400 & 5500 & 2 & 10000 & D & 500 &  &  &  &  &  &  &  &  &  &  & \\
17400 & 12400 & 7500 & 1 &  & E &  &  &  &  &  &  &  &  &  &  &  & \\
% END SEVEN LARGE
\bottomrule
\end{tabular}
\endgroup
\end{table}
\FloatBarrier

\fi
\Needspace{4\baselineskip}
\paragraph{Use of generative AI.}
ChatGPT was used to develop and check mathematical arguments, to write
and test verification programs, and to draft and revise the exposition.

\ifdefined\Overview\else\clearpage\fi
\phantomsection

\end{document}